\documentclass[a4paper,reqno]{amsart}

\PassOptionsToPackage{bibencoding=utf8,texencoding=ascii}{biblatex}
  \usepackage{amsmath,amssymb,amsthm,mathtools}
  \usepackage{libertine,libertinust1math,enumerate}
  \makeatletter
  \def\@enum@{\list{\csname label\@enumctr\endcsname}{\usecounter{\@enumctr}\def\makelabel##1{\hss\llap{\upshape##1}}}}
  \makeatother
\DeclareSymbolFont{libertinepunct}{T1}{LinuxLibertineT-TLF}{m}{n}
  \SetSymbolFont{libertinepunct}{bold}{T1}{LinuxLibertineT-TLF}{b}{n}
  \DeclareMathSymbol{:}{\mathrel}{libertinepunct}{`:}
  \usepackage[backend=biber,style=alphabetic,maxnames=6,giveninits=true,isbn=false]{biblatex}
  \DeclareSourcemap{\maps[datatype=bibtex]{\map{
    \step[fieldsource=doi,final]\step[fieldset=url,null]}}}
  \usepackage[hidelinks]{hyperref}
  \usepackage{microtype}
  \allowdisplaybreaks
  \numberwithin{equation}{section}
  \newtheorem{theorem}{Theorem}[section]
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{corollary}[theorem]{Corollary}
  \newtheorem{proposition}[theorem]{Proposition}
  \theoremstyle{definition}
  
  \newtheorem{example}[theorem]{Example}
  \newtheorem{remark}[theorem]{Remark}
\makeatletter
\newcommand{\xpreprintAuthor}[4]{\author{#1}\@ifnotempty{#2#3#4}{\address{#1\@ifnotempty{#2}{\newline #2}\@ifnotempty{#3}{\newline #3}\@ifnotempty{#4}{\newline
        \href{mailto:#4}{\normalfont\sffamily\fontencoding{T1}\selectfont
          \urlstyle{same}\nolinkurl{#4}}}}}}
  \DeclareFieldFormat[article,inbook,incollection,inproceedings,patent,thesis,unpublished]
    {title}{#1\isdot}
\makeatother
\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem*{corollary*}{Corollary}
\theoremstyle{definition}
\AtBeginBibliography{\raggedright}

\hypersetup{
  pdftitle={Explicit generation of maximal abelian extensions and complex-analytic reconstruction},
  pdfsubject={Abelian extensions of number fields and Hilbert's twelfth problem},
  pdfkeywords={Hilbert's twelfth problem, explicit class field theory, Weil restriction, cyclotomic tori}
}

\DeclareFontFamily{U}{stixcalsmall}{\skewchar\font=127}
\DeclareFontShape{U}{stixcalsmall}{m}{n}{<-> s * [0.75] stix-mathcal}{}
\DeclareFontShape{U}{stixcalsmall}{b}{n}{<-> s * [0.75] stix-mathcal-bold}{}
\DeclareMathAlphabet{\mathcalsmall}{U}{stixcalsmall}{m}{n}
\SetMathAlphabet{\mathcalsmall}{bold}{U}{stixcalsmall}{b}{n}
\DeclareMathAlphabet{\mathcmmi}{OML}{cmm}{m}{it}

\newcommand{\Z}{\mathbb{Z}}\newcommand{\Q}{\mathbb{Q}}\newcommand{\R}{\mathbb{R}}\newcommand{\C}{\mathbb{C}}\newcommand{\F}{\mathbb{F}}\newcommand{\ints}{\mathcalsmall{O}}\newcommand{\iu}{\mathcmmi{i}}

\newcommand{\ab}{\mathrm{ab}}\newcommand{\alg}{\mathrm{alg}}\newcommand{\an}{\mathrm{an}}\newcommand{\fl}{\mathrm{fl}}

\newcommand{\dif}{\mathrm{d}}\newcommand{\Mat}{\mathrm{M}}\newcommand{\GL}{\mathrm{GL}}\newcommand{\GO}{\mathrm{GO}}\newcommand{\Norm}{\mathrm{N}}\newcommand{\Cl}{\mathrm{Cl}}\newcommand{\Cent}{\mathrm{Z}}\newcommand{\Char}{\mathrm{X}}\newcommand{\Tr}{\mathrm{Tr}}\newcommand{\tr}{\mathrm{tr}}\newcommand{\Spec}{\operatorname{Spec}}\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Frob}{\operatorname{Frob}}\newcommand{\Res}{\mathrm{R}}\newcommand{\End}{\operatorname{End}}\newcommand{\Aut}{\operatorname{Aut}}\newcommand{\Exp}{\operatorname{Exp}}\renewcommand{\Re}{\operatorname{\mathfrak{R}}}\renewcommand{\Im}{\operatorname{\mathfrak{I}}}

\newcommand{\PrimePowers}{\operatorname{Irr}_{\vee}(\mathbb{N},\mid)}\newcommand{\AdmissiblePairs}[1]{\bigl(\PrimePowers\times\ints_{#1}[X]\bigr)_{\mathrm{adm}}}

\newcommand{\Cov}{\mathbf{Cov}}\newcommand{\mc}[1]{\mathcal{#1}}\newcommand{\surj}{\twoheadrightarrow}\newcommand{\hook}{\hookrightarrow}\let\SetminusGlyph\setminus
\renewcommand{\setminus}{\mathbin{\nonscript\mkern-2mu\SetminusGlyph\nonscript\mkern-2mu}}
\newcommand{\set}[1]{\{\,#1\,\}}\newcommand{\scomp}[2]{\{\,#1\mid#2\,\}}\newcommand{\fpart}[1]{\mathopen{\mathchoice{\raisebox{-0.39ex}{$\displaystyle\llcorner$}}{\raisebox{-0.39ex}{$\textstyle\llcorner$}}{\raisebox{-0.28ex}{$\scriptstyle\llcorner$}}{\raisebox{-0.20ex}{$\scriptscriptstyle\llcorner$}}}#1\mathclose{\mathchoice{\raisebox{-0.39ex}{$\displaystyle\lrcorner$}}{\raisebox{-0.39ex}{$\textstyle\lrcorner$}}{\raisebox{-0.28ex}{$\scriptstyle\lrcorner$}}{\raisebox{-0.20ex}{$\scriptscriptstyle\lrcorner$}}}}\newcommand{\m}{\mathfrak m}\newcommand{\p}{\mathfrak p}\newcommand{\q}{\mathfrak q}\newcommand{\id}{\mathrm{id}}\newcommand{\stacktag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{Tag~#1}}

\title[Explicit generation of maximal abelian extensions and complex-analytic reconstruction]{Explicit generation of maximal abelian extensions\\and\\complex-analytic reconstruction}
\xpreprintAuthor{Yiqi Xu}{Universit{\"a}t Stuttgart}{Stuttgart, Germany}{xuyiqi1@gmail.com}
\hypersetup{pdfauthor={\authors}}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
Hilbert's twelfth problem asks for analytic functions whose special values generate the maximal
abelian extension of an arbitrary number field, as the exponential function does over $\Q$ and
elliptic modular functions do over imaginary quadratic fields. We offer one possible
complex-analytic answer valid for every signature.

For any number field $K$ with a fixed complex embedding, we prove without assuming global class
field theory that its maximal abelian extension $K^{\ab}$ is generated over $K$ by
algebraic-integer values of the single bivariate function
\[
  \Exp(z,w) = \exp\!\left(\frac{\log z\cdot\log w}{2\pi\iu}\right)
\]
at $(\zeta_q,q\theta_q(f)(\zeta_q))$ for admissible pairs $(q,f)$
with $q$ a prime power and $f\in\ints_K[X]$. Here $\zeta_q$ is the $q$-th root of
unity of least positive argument and $\theta_q$ is the Stickelberger element.

Analytic continuation of $\Exp$ recovers the diagonal power maps from the central endomorphisms
of its graph and the primitive roots of unity from the monodromy of its slices. For each prime
power $q$, monodromy and Weil restriction yield a pointed cyclic cover $\pi_q$ of a torus.
This cyclic cover is characterized by two universal properties, one analytic and the other
arithmetic, concerning respectively lifts of power maps and abelian splitting fields of fibres
over rational points. It admits canonical Frobenius lifts and, for odd prime powers, descends
to a minimal quotient torus.

For a field $K$ of characteristic zero, consider the fibres of $\pi_q$ over all $K$-points
of the base torus as $q$ ranges over prime powers. Their splitting fields may generate
a proper subfield of $K^{\ab}$. The Galois group over this subfield is canonically Pontryagin
dual to the first
cohomology group of the real $2$-power cyclotomic extension with coefficients in the group of
nonzero sums of two squares. This cohomology group vanishes for number fields. In an explicit
tower of function fields of conics over $\Q$, its dimension over $\F_2$ increases by one at each
step and is countably infinite at the union.

Finally, we determine which cyclotomic coefficient fields are necessary and show that no degree
bound on the polynomials works uniformly over number fields. Under a nonvanishing hypothesis,
a sequence satisfying an algebraic difference equation over a number field $K$ cannot generate
$K^{\ab}$. The same holds for the values at the integers of certain entire functions of finite
exponential type.
\end{abstract}
\maketitle

\begingroup
\small
\hypersetup{linktoc=page}
\makeatletter
\def\l@section{\@tocline{1}{3pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{1.5em}{}{}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:intro}

The story of explicit class field theory begins over $\Q$ with the Kronecker--Weber theorem:
every finite abelian extension of $\Q$ is contained in a cyclotomic field~\cite[p.~29]{Hilbert1896},
or equivalently,
\[
  \Q^{\ab}=\Q\bigl(\mathrm{e}^{2\pi\iu x}:x\in\Q\bigr),
\]
generated by the values of a single complex-analytic function at all rational points.

Seeking an elliptic analogue of this formula for imaginary quadratic fields,
Kronecker described his \emph{Jugendtraum} in a letter to Dedekind of 15 March
1880~\cite[p.~453]{Kronecker1880}.
\begin{samepage}
\begin{quote}
``Es handelt sich um meinen liebsten \emph{Jugendtraum}, n\"amlich um den Nachweis, dass die
Abel'schen Gleichungen mit Quadratwurzeln rationaler Zahlen durch die Transformations-Gleichungen
elliptischer Functionen mit singul\"aren Moduln grade so ersch\"opft werden, wie die ganzzahligen
Abel'schen Gleichungen durch die Kreistheilungsgleichungen.''\footnote{``It concerns my
dearest dream of youth, namely the proof that the abelian equations with square roots of rational
numbers are exhausted by the transformation equations of elliptic functions with singular moduli in
just the same way as the integral abelian equations by the cyclotomic equations.''}
\end{quote}
\end{samepage}
\noindent In modern complex multiplication theory, this assertion separates into two complementary
phenomena: modular invariants of bounded level fall short, whereas division values of arbitrary
order exhaust the maximal abelian extension.\footnote{For a historical account of Kronecker's
transformation equations, see Schappacher~\cite[pp.~248, 260--261]{Schappacher}. Weber's proposed
reduction to ring class fields and cyclotomic fields~\cite[\S169, no.~6]{Weber08} fails in a case
exhibited by Fueter~\cite[p.~253]{Fueter14}. For the role of division values in completing the
proof, see Takagi~\cite[Satz~37]{Takagi} and Hasse~\cite[S\"atze~24--25]{Hasse}.
S\"ohngen~\cite[Satz~IV]{Sohngen35} treats the obstruction for a finite family under his
hypotheses.}
Over an imaginary quadratic~field $K$, the singular moduli (the values of the modular invariant $j$
at points of $K$ in the upper half-plane), and more generally all finite values at these points of any
fixed finite family of arithmetic modular functions containing $j$, even together with all roots of
unity, still leave an infinite extension of exponent two inside $K^{\ab}$~\cite[Thms.~2.1 and~4.4]{Stevenhagen}.
By contrast, all of $K^{\ab}$ is obtained once arbitrary torsion orders are admitted, either by
evaluating arithmetic modular functions of all levels at a single point of $K$ in the upper
half-plane, or, in closer analogy with $\mathrm{e}^{2\pi\iu x}$, by adjoining the $j$-invariant of
the elliptic curve $\C/\ints_K$ together with the values of its Weber function at all nonzero
torsion points~\cite[Thms.~2.2--2.3]{Stevenhagen}.

Taking these two classical cases as his model, Hilbert posed his twelfth problem in
1900~\cite[pp.~277--279]{Hilbert}. After recalling the Kronecker--Weber theorem and Kronecker's
conjecture for imaginary quadratic fields, he called for
\begin{quote}
``[\dots] die Ausdehnung des Kroneckerschen Satzes auf den Fall, da\ss{} an Stelle des
Bereichs der rationalen Zahlen oder des imagin\"aren quadratischen Zahlenbereiches ein beliebiger
algebraischer Zahlk\"orper als Rationalit\"atsbereich zu Grunde gelegt wird'',
\end{quote}
\noindent and closed the problem by asking
\begin{quote}
``diejenigen Functionen aufzufinden und zu diskutiren, die f\"ur einen beliebigen
algebraischen Zahlk\"orper die entsprechende Rolle spielen, wie die Exponentialfunction f\"ur den
K\"orper der rationalen Zahlen und die elliptische Modulfunction f\"ur den imagin\"aren
quadratischen Zahlk\"orper.''\footnote{``[\dots] the extension of Kronecker's
theorem to the case where, in place of the realm of rational numbers or of the imaginary quadratic
number field, an arbitrary algebraic number field is laid down as the realm of rationality''; ``to
find and discuss those functions that play, for an arbitrary algebraic number field, the role
corresponding to that played by the exponential function for the field of rational numbers and by
the elliptic modular function for the imaginary quadratic number field.'' Over $\Q$, ``Kronecker's
theorem'' here refers to the Kronecker--Weber theorem, which Hilbert's phrasing groups together
with Kronecker's imaginary quadratic assertion: Kronecker stated the cyclic case
in~1853, and Weber gave the first general proof via cyclotomic periods
in~1886~\cite{Weber86} (a gap in his resolvent argument was noticed much later, leaving
Hilbert~\cite{Hilbert1896} as the first complete proof; see~\cite[\S2, pp.~250--253]{Schappacher}).}
\end{quote}
\noindent Which complex-analytic functions, then, have special values that generate
the maximal abelian extension $K^{\ab}$ of an arbitrary number field $K$?

Addressing Hilbert's question beyond these two classical settings has proved formidable, and the
known partial solutions depend markedly on important invariants of the ground field $K$,
especially its signature. Already for a CM field $K$ of
degree greater than two with maximal totally real subfield $F$, Shimura and
Taniyama~\cite[p.~vi]{ST} noted that complex multiplication of a single abelian variety cannot
exhaust the abelian extensions of its reflex field. Combining $F^{\ab}$ with complex
multiplication, Shimura~\cite[Thms.~1 and~4]{Shimura62} reached $K^{\ab}$ up to an extension of
exponent at most two~\cite[pp.~36--37]{Shimura62}.
Ovseevich~\cite[Thm.~4.1]{Ovseevich74} then proved that even after adjoining to $F^{\ab}$ the
fields generated by moduli and torsion points of all polarized CM abelian varieties with reflex
field contained in $K$, the remaining extension inside $K^{\ab}$ is infinite of exponent two (a
limitation extended to all CM-motives by Wei~\cite[Cor.~1.5.2, Thm.~2.1 and Cor.~2.3]{Wei}; see
also~\cite[Thm.~1.10]{DK}).

Even this partial reduction presupposes the abelian extensions of the totally real base $F$, where
no complex-multiplication varieties are available and a different analytic approach was needed.
Following Stark's proposal~\cite[Conj.~1]{StarkIV} to recover abelian units from first derivatives
of $L$-functions at zero, Shintani~\cite[Thms.~1--2, (0-9)]{Shintani78} expressed real quadratic
ray class invariants through the Barnes double gamma function and generated certain subfields of ray
class fields from suitable powers of them, while Darmon and Dasgupta~\cite[Conj.~2.14]{DD06}
conjectured a $p$-adic counterpart via multiplicative integrals. Building on this $p$-adic
direction, Dasgupta and Kakde~\cite[Thms.~1.9--1.10]{DK} proved that for any totally real field $K$
of degree $n$, $K^{\ab}$ is generated by the conjugates of certain Brumer--Stark units together with
the square roots of $n-1$ elements of $K^\times$ whose signatures, together with that of $-1$, form
an $\F_2$-basis of $\{\pm1\}^n$; they recover these conjugates up to roots of unity from $p$-adic
multiplicative integrals defined by Shintani zeta functions across infinitely many rational primes
$p$~\cite[p.~1477, Thm.~1.6 and (14)]{DK}, thereby also supplying $F^{\ab}$ in the CM case.

Along a related $p$-adic route for narrow ring class fields of real quadratic
fields~\cite[p.~3988]{DPV}, Darmon and Vonk~\cite[Conj.~1]{DV21} conjectured that a rigid
meromorphic cocycle evaluated at a real multiplication point lies in the compositum of the
cocycle's field of definition and the point's narrow ring class field, and for a fundamental
discriminant and an inert prime $p$, Darmon, Pozzi and Vonk~\cite[Thm.~B]{DPV} identified the
Dedekind--Rademacher value with the twelfth power of a Gross--Stark unit of the narrow Hilbert
class field up to local torsion and powers of $p$. Assuming the rank-one abelian Stark conjecture,
Dasgupta~\cite[Conj.~1.4, Thm.~1.5]{CDM} further extended the Brumer--Stark generation theorem to
almost totally real fields.

These complex-analytic and $p$-adic constructions bring into sharp relief
what an analytic solution
to Hilbert's problem must demand of the function itself. Indeed, for any fixed $K$ one can
enumerate the monic polynomials over $\ints_K$ with abelian splitting fields, rescale their roots
by nonzero rational factors to ensure rapid decay, and interpolate the resulting sequence at the
nonnegative integers by a damped Whittaker cardinal series~\cite{Whittaker1915} generating
$K^{\ab}$ over $K$ (Theorem~\ref{thm:interpolation-separation}(a)). Such an interpolant, however,
presupposes the generators it produces: unlike the exponential and elliptic functions, whose period
lattices and multiplication endomorphisms determine both the torsion points and the Galois action
on the division values, interpolating a list of generators in this way gives no arithmetic reason to choose these arguments, no
explanation of why the values lie in an abelian extension, and no description of the Galois action
on them. As Dasgupta~\cite[\S1.2, p.~124]{CDM} and Stevenhagen~\cite[\S1, p.~162]{Stevenhagen}
emphasize, the construction should instead depend on the ground field $K$ without prior knowledge
of the target class fields, as in the local ground-field computations of Dasgupta and
Kakde~\cite[\S2.3, p.~1495]{DK}. Together, these restrictions on invariants of the ground field and this non-circularity
requirement lead to a single question: is there a complex-analytic function whose values generate
$K^{\ab}$ for every number field $K$, without restricting invariants of $K$ such as its signature,
and whose own analytic structure canonically dictates the parameter spaces, special points, finite
\'etale torsors, and Frobenius lifts entering the construction?

In this paper we answer this question in the affirmative, offering one possible complex-analytic
answer to Hilbert's twelfth problem for every number field $K$ with a fixed
complex embedding and proving Theorem~\ref{thm:main-I} without invoking
global Artin reciprocity, the existence theorem of class field theory, the Chebotarev density
theorem, or $L$-functions. We use the slit planes
\[
  \C^-\coloneqq\C\setminus(-\infty,0],
  \qquad
  \iu\C^-=\C\setminus\iu(-\infty,0].
\]
On $\iu\C^-$ we take the branch of $\log$ for which $\log 1=0$.
It maps this slit plane onto the strip $\R+\iu\,(-\pi/2,3\pi/2)$.

We define the \emph{bivariate exponential function} by
\begin{equation}\label{eq:intro-exp}
  \Exp\colon\iu\C^-\times\iu\C^-\longrightarrow\C^\times,
  \qquad
  \Exp(z,w)\coloneqq\exp\!\left(\frac{\log z\cdot\log w}{2\pi\iu}\right).
\end{equation}
For $q\ge2$, let $\zeta_q$ denote the $q$-th root of unity of least positive argument.
The slice $\Exp(\zeta_q,-)$ is then a branch of the $q$-th root.
The exponent $q$ records the
order of slice monodromy. The central power maps of the graph of the continued
germ relate these slices and determine the coefficients of the Stickelberger element modulo $q$.

Fix an integer $q\ge2$. Let $\mu_q^*=\Spec\Q[\zeta_q]$ be the finite \'etale
$\Q$-scheme of primitive $q$-th roots of unity. We also denote its set
of complex points by $\mu_q^*$. Evaluation at $\zeta_q$ identifies $\Q[X]/\Phi_q$
with $\Q[\zeta_q]$, where $\Phi_q$ is the $q$-th cyclotomic polynomial.
We denote by $A[X]/\Phi_q$ the quotient by the ideal generated by $\Phi_q$.
For every field $K$ of characteristic zero, the Weil restriction of the
multiplicative group along $\mu_q^*\to\Spec\Q$ has the following group of
$K$-points.\footnote{We simply denote Weil restriction by $\Res$.
Since $\mathbb{G}_{\mathrm{m}}$ is defined over $\Q$, this torus is also the
internal Hom from $\mu_q^*$ to $\mathbb{G}_{\mathrm{m}}$ in $\Q$-schemes.
Its $T$-points are the $\Q$-morphisms $T\times_{\Q}\mu_q^*\to\mathbb{G}_{\mathrm{m}}$,
functorially in the $\Q$-scheme $T$.}
\[
  \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)=\bigl(K[X]/\Phi_q\bigr)^\times.
\]
These points are represented by polynomials $f\in K[X]$ nonvanishing on
$\mu_q^*$. The group $(\Z/q\Z)^\times$
acts on the finite \'etale $K$-algebra $K[X]/\Phi_q$ by $K$-algebra automorphisms
$\sigma_a(X)=X^a$ ($a\in(\Z/q\Z)^\times$), inducing a multiplicative action of the group ring
$\Z[(\Z/q\Z)^\times]$ on $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$. Let $\fpart{-}\colon\R\to[0,1)$
denote the fractional part, $\fpart{x}\coloneqq x-\lfloor x\rfloor$ for $x\in\R$. It descends
to $\R/\Z$, so $q\fpart{a/q}\in\set{1,\dots,q-1}$ is the least positive representative
of $a\in(\Z/q\Z)^\times$. We form the classical \emph{Stickelberger element}
\begin{equation}\label{eq:intro-stickelberger}
  \theta_q \coloneqq \sum_{a\in(\Z/q\Z)^\times} \fpart{a/q}\,\sigma_a^{-1}
   \in \Q\bigl[(\Z/q\Z)^\times\bigr].
\end{equation}
The integral multiple $q\theta_q\in\Z[(\Z/q\Z)^\times]$ defines the endomorphism
\[
  q\theta_q\colon\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}\longrightarrow
  \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}.
\]
For a $K$-point represented by $f$, its image is given by
\begin{equation}\label{eq:intro-Dq}
\begin{aligned}
  q\theta_q(f)(X) &\coloneqq \prod_{a\in(\Z/q\Z)^\times}
  \sigma_a^{-1}(f)(X)^{q\fpart{a/q}} \bmod \Phi_q, \\
  q\theta_q(f)(\eta) &= \prod_{a\in(\Z/q\Z)^\times}
  f\bigl(\sigma_a^{-1}(\eta)\bigr)^{q\fpart{a/q}}
\end{aligned}
\end{equation}
for every $\eta\in\mu_q^*$ (where $\sigma_a^{-1}(\eta)\in\mu_q^*$ is the unique root $\xi$ with
$\xi^a=\eta$). If all conjugates of $q\theta_q(f)(\zeta_q)$ lie in $\iu\C^-$, the value
\[
  \Exp\bigl(\zeta_q,q\theta_q(f)(\zeta_q)\bigr)
\]
is a well-defined $q$-th root of $q\theta_q(f)(\zeta_q)$ in $K^{\ab}$.

There is also a description without representing torus points by polynomials.
Let
\[
  \Exp_*(\eta,w)=\mathrm{e}^{2\pi\iu xy}
\]
denote a continuation value with $\mathrm{e}^{2\pi\iu x}=\eta$ and $\mathrm{e}^{2\pi\iu y}=w$.
If $\eta=\zeta_q^b$ and $x=b/q+n$ with $b,n\in\Z$, then
$\Exp_*(\eta,w)^q=w^{b+qn}$. We choose the continuation values independently in each factor and set
\begin{equation}\label{eq:intro-VK}
  \mathrm{E}_K(\eta,w) \coloneqq \prod_{\sigma\in\Gal(K(\eta)/K)}\Exp_*\bigl(\sigma^{-1}\eta,\,\sigma w\bigr)
  \qquad\bigl(\eta\in\mu_\infty\setminus\{1\},\;w\in\ints_{K(\eta)}\setminus\{0\}\bigr).
\end{equation}

\subsection{Main theorems}
\label{subsec:intro-main-theorems}

Our main results fall into three groups.
\begin{itemize}
  \item a formula for $K^{\ab}$ in terms of special values of $\Exp$, valid for every
    number field $K$ and proved without assuming global class field theory;
  \item complex-analytic reconstruction of the parameter tori, finite \'etale torsors, minimal
    quotient tori, and Frobenius lifts from the pointed germ and its power maps;
  \item dyadic, characteristic-zero, and input-complexity obstructions measuring what arithmetic
    and analytic structure is genuinely needed.
\end{itemize}

\medskip\noindent\textbf{Special values of $\Exp$.}
The primary task of Hilbert's twelfth problem is to construct explicit complex-analytic values
generating the maximal abelian extension $K^{\ab}$ of an arbitrary number field $K$, without
restricting important invariants of the ground field $K$, especially its signature, and without
invoking global class field theory to define the generators. As recalled above, for CM fields of degree greater than two,
classical complex multiplication leaves an infinite extension of exponent two, while recent $p$-adic and Stark-unit
programmes treat totally real fields or rely on the rank-one abelian Stark conjecture for almost
totally real fields.

Let $(\mathbb{N},\mid)$ be the lattice of positive integers ordered by divisibility.
Its join-irreducible elements are precisely the prime powers $p^r$ with $r\ge1$.
Let $\PrimePowers$ denote this set and $\AdmissiblePairs{K}$ the set of
\emph{admissible pairs} $(q,f)$, where $q$ is a prime power, the polynomial
$f\in\ints_K[X]$ does not vanish on $\mu_q^*$, and
\[
  \jmath\bigl(q\theta_q(f)(\zeta_q)\bigr)\in\iu\C^-
  \qquad\text{for every embedding }\jmath\colon K(\zeta_q)\hook\C .
\]
Equivalently, the minimal polynomial of $\bigl(q\theta_q(f)(\zeta_q)\bigr)^2$
over $\Q$ has no nonpositive real root. Section~\ref{sec:cycle-inversion} gives
an enumeration of all admissible pairs using only $K$. For any given character
in the image of $\delta_q$, Lemma~\ref{lem:admissibility} gives an admissible
representative whose squared radicand generates $K[X]/\Phi_q$ over $\Q$.
Theorem~\ref{thm:main-I} establishes that admissible evaluations
of $\Exp$, or equivalently the values of the product~\eqref{eq:intro-VK}, generate
all of $K^{\ab}$ for every number field $K$, independently of branch choices.

Our proof of Theorem~\ref{thm:main-I} (Theorems~\ref{thm:generation} and~\ref{thm:contragredient-product})
reduces the case of inversion to a quadratic
norm equation. Lemma~\ref{lem:self-duality} derives the quadratic Hasse norm theorem
and Hilbert's quadratic product formula from the same calculation with $S$-units.
For Theorem~\ref{thm:main-I}, only the norm criterion is needed. For the fixed-exponent cokernel in
Theorem~\ref{thm:dyadic-cokernel} we also realize any family of local symbols at finitely
many nonsplit places, with zero elsewhere and total sum zero.

\begin{maintheorem}[Special values generating $K^{\ab}$]
\label{thm:main-I}
Let $K$ be a number field with a fixed complex embedding.
Every value
$\Exp(\zeta_q,q\theta_q(f)(\zeta_q))$ at an admissible pair $(q,f)$ is an algebraic integer in
$K^{\ab}$. With independent choices of continuation branches in the product~\eqref{eq:intro-VK},
one has
\begin{equation}
\begin{aligned}
  K^{\ab} &= K\Bigl(\Exp(\zeta_q,q\theta_q(f)(\zeta_q)) :
     (q,f)\in\AdmissiblePairs{K}\Bigr)\\
  &= K\bigl(\mathrm{E}_K(\eta,w):\eta\in\mu_\infty\setminus\{1\},\;w\in\ints_{K(\eta)}\setminus\{0\}\bigr).
\end{aligned}
\end{equation}
The first equality holds for arbitrary independent choices of the $q$-th roots of
$q\theta_q(f)(\zeta_q)$. For each finite abelian extension $E/K$, finitely many
admissible pairs can be chosen in advance so that the corresponding roots generate
a field containing $E$ for every such choice.
\end{maintheorem}

The values with $q>2$ already generate $K^{\ab}$ if and only if $K$ has at
most one real place (Corollary~\ref{cor:real-place-index}).

Readers interested primarily in Theorem~\ref{thm:main-I} may turn directly to
Theorem~\ref{thm:generation} and follow the references there as needed.
Apart from standard results in algebraic number theory, the arithmetic proof
of Theorem~\ref{thm:main-I} is elementary and self-contained.

\medskip\noindent\textbf{Complex-analytic reconstruction.}
A bare generating formula does not yet answer the conceptual demand of Hilbert's twelfth problem:
why should the primitive roots $\mu_q^*$, the Weil restriction $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$,
and the Stickelberger element $\theta_q$ appear at all, rather than having been inserted by hand? We show that they are determined up to unique isomorphism by universal properties of
$\Exp$ itself. Recall that analytic continuation of a nowhere-vanishing germ $H_{(1,1)}$ at
$(1,1)\in\C^\times\times\C^\times$ along a loop $\gamma\in\pi_1(\C^\times\times\C^\times,(1,1))$
multiplies $H_{(1,1)}$ by its \emph{factor of automorphy} $(\gamma_* H_{(1,1)})/H_{(1,1)}$ (among
multivalued germs normalized to~$1$ along the coordinate axes with character factors of automorphy
and a nontrivial power endomorphism, $\Exp_{(1,1)}$ already satisfies the universal factorization
property of Theorem~\ref{thm:kernel-unique}(a)). Let
$\Gamma_{\Exp}\subset(\C^\times\times\C^\times)\times\C^\times$ be the graph of the analytic
continuation of $\Exp$ from $((1,1),1)$. Without assuming any group structure on the ambient
manifolds, define its endomorphism monoid in pointed complex manifolds by
\[
  \End(\Gamma_{\Exp}) \coloneqq
  \scomp{(\Phi,\psi)}{(\Phi\times\psi)(\Gamma_{\Exp}) \subseteq \Gamma_{\Exp}},
\]
consisting of pairs of pointed holomorphic maps
$\Phi\colon(\C^\times\times\C^\times,(1,1))\to(\C^\times\times\C^\times,(1,1))$ and nonconstant
$\psi\colon(\C^\times,1)\to(\C^\times,1)$ preserving $\Gamma_{\Exp}$. Define the diagonal power map
and, for a prime power $q=p^r$, the coprime central submonoid by
\begin{gather*}
  \psi_u\colon \C^\times \times \C^\times \longrightarrow \C^\times \times \C^\times,
  \qquad \psi_u(z,w) \coloneqq (z^u, w^u), \\
  \Psi_{q'} \coloneqq \scomp{\psi_u}{u \in \Z_{>0},\ \gcd(u,q) = 1}.
\end{gather*}
On the finite-monodromy slice locus $\mu_q^*(\C)\times\C^\times$, the slicewise Riemann surface
$\mc E_q$ of $\Exp$ is the initial object of the category
$\Psi_{q'}\text{-}\Cov_*(\mu_q^*(\C)\times\C^\times)$ of pointed equivariant covering spaces and
algebraizes uniquely over~$\Q$ (Theorem~\ref{thm:slice-torsor}). Applying the right adjoint Weil
restriction $\Res_{\mu_q^*/\Q}$ along $\mu_q^*\to\Spec\Q$ and pushing out along the trace
$\tr_q\colon(\Z/q\Z)^{\mu_q^*}\surj\Z/q\Z$ produces a pointed finite \'etale $\Z/q\Z$-torsor
$\pi_q\colon\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}\to\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ on which
each $\psi_u\in\Psi_{q'}$ acts on the base by $(\psi_u(f))(\xi^u)=f(\xi)^u$ ($\xi\in\mu_q^*$).
For odd $q=p^r$, let $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ be the quotient $\Q$-torus
of $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ with character sublattice $\ker\Phi_{p-1}(g_{p-1})$,
where $g_{p-1}$ generates the subgroup of order $p-1$ in $(\Z/q\Z)^\times$; for $q=2^r$ ($r\ge2$),
set
\[
  (\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^-
  \coloneqq \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}\big/\Res_{\Q(\zeta_q+\zeta_q^{-1})/\Q}\mathbb{G}_{\mathrm{m}}.
\]
Morphisms of pointed covers below are basepoint-preserving maps
over the base torus, and a morphism between connected-kernel quotient maps
$\pi'_i\colon\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}\surj T'_i$ of $\Q$-tori is a homomorphism
$h\colon T'_1\to T'_2$ satisfying $\pi'_2=h\circ\pi'_1$.

\begin{maintheorem}[Complex-analytic reconstruction of the cyclic covers]
\label{thm:main-II}
The center of $\End(\Gamma_{\Exp})$ acts on $\C^\times\times\C^\times$ by precisely the diagonal
power maps $\psi_u$ ($u\in\Z\setminus\set{0}$), and for every prime power $q=p^r$ the slices
$\Exp(z,-)$ with finite branch count~$q$ are indexed by $z\in\mu_q^*(\C)$.
\begin{enumerate}[(a)]
  \item \textup{(Coincidence of analytic and arithmetic initial covers.)} The pointed cyclic cover
    \[
      \pi_q\colon\bigl(\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}},1\bigr)
      \longrightarrow\bigl(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}},1\bigr)
    \]
    of degree~$q$ is simultaneously characterized up to unique pointed isomorphism as:
    \begin{itemize}
      \item \textup{over $\C$,} the unique pointed $\Q$-algebraization of the initial object in the
        category of pointed connected covering spaces of
        $((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^{\an},1)$ on which every $\psi_u\in\Psi_{q'}$ admits a
        pointed lift commuting with all deck transformations;
      \item \textup{over $\Q$,} the initial object in the category of pointed geometrically
        connected finite \'etale covers of $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}},1)$ of $p$-power degree
        whose fibre splitting fields at all $\Q$-points lie in $\Q^{\ab}$.
    \end{itemize}
    After adjoining $\zeta_q$, its fibre over $f$ has equation $t^q=q\theta_q(f)(\zeta_q)$.
  \item \textup{(Terminal base descent.)} In the category of quotient maps
    $\pi'\colon\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}\surj T'$ of $\Q$-tori with connected kernel along
    which $\pi_q$ descends, the projection onto $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ (of
    dimension $p^{r-1}\varphi(p-1)$) is terminal for every odd prime power $q=p^r$. For $q=2^r$
    ($r\ge2$), the projection onto the $\Q$-rational quotient torus
    $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^-$ (of minimum target dimension $2^{r-2}$) is terminal at
    $q=4$, whereas no terminal object exists for $q\ge8$.
\end{enumerate}
\end{maintheorem}

For the proof of Theorem~\ref{thm:main-II}, see Theorems~\ref{thm:center},
\ref{thm:slice-torsor}, \ref{thm:universal-cover}, \ref{thm:minimal-tori}, and~\ref{thm:abelian-fibres}.
We denote the connecting map of $\pi_q$ by
$\delta_q\colon\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)\to H^1(K,\Z/q\Z)$.

Sections~\ref{sec:covers} and~\ref{sec:specialization} develop two further consequences of
Theorem~\ref{thm:main-II}. First, for odd prime powers $q=p^r$, the terminal target
$\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ of Theorem~\ref{thm:main-II}(b) is stably
and retract $\Q$-rational~\cite[Ch.~II, \S5.1, Cor.]{Vos98}, is $\Q$-rational whenever $p-1$ has at
most two prime factors~\cite[Thm.~2.1]{FvG17} (giving an explicit birational parametrization over
$\mathbb{A}_{\Q}^2$ at $q=7$). At $q=31$ its $\Q$-rationality is equivalent to that of the
$8$-dimensional cyclotomic torus
$T_{30}(\Q(\zeta_{31})/\Q)$~\cite[Ch.~II, \S6.3, p.~71]{Vos98} (Theorem~\ref{thm:minimal-tori}(a)).
Second, over any number field $K$, the initial object in the category of pointed geometrically
connected finite \'etale covers of $((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_K,1)$ with abelian
fibre splitting fields has geometric deck group
$(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[w_{K,q}](\overline{K}))_{G_K}$
(Theorem~\ref{thm:abelian-fibres}(b)); among all continuous permutation actions of the absolute
Galois group $G_K$ on $\mu_q^*$, the requirement that every equivariant tuple $(u_\eta)$ admit a
choice of branches with $\prod_{\eta\in\mu_q^*}\Exp_*(\eta,u_\eta)\in K^{\ab}$ singles out the
contragredient action $\eta\mapsto\sigma^{-1}\eta$ in~\eqref{eq:intro-VK}
(Theorem~\ref{thm:contragredient-product}), connecting the two generating formulas of
Theorem~\ref{thm:main-I} directly to Theorem~\ref{thm:main-II}; and $\pi_q$ extends over
$\ints_K[1/q]$ with Frobenius lifts induced by the central endomorphisms $\psi_{\Norm\p}$
(Proposition~\ref{prop:frobenius-lift}).

\medskip\noindent\textbf{Beyond number fields.}
Over which fields of characteristic zero do the radicals in
Theorem~\ref{thm:main-I} generate the maximal abelian extension?

Fix a compatible system of primitive roots of unity in an algebraic closure
$\overline K$ of such a field $K$. For each prime power $q$, let $K_{\pi_q}$
denote the compositum of the splitting fields of the fibres of $\pi_q$
over all $K$-points of the base torus. By Lemma~\ref{lem:radical-subfields}(a),
\[
  K_{\pi_q}(\mu_q) = K\Bigl(\sqrt[q]{q\theta_q(f)(\zeta_q)} :
  f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)\Bigr)
\]
for arbitrary independent choices of roots. The compositum $\bigvee_q K_{\pi_q}$ already contains
all roots of unity and hence equals the field generated by all these radicals.
Put
\[
  L=K(\mu_{2^\infty}^+)=\bigcup_{r\ge2} K(\zeta_{2^r}+\zeta_{2^r}^{-1}).
\]
Let $D_L(2)$ denote the multiplicative group of nonzero sums of two squares in $L$.
We use continuous cohomology with discrete coefficients and denote the
Pontryagin dual by $(-)^\vee$.

\begin{maintheorem}[The obstruction in characteristic zero]
\label{thm:main-III}
For every field $K$ of characteristic zero, there is a canonical isomorphism
of $\F_2$-vector spaces
\begin{equation}
  \Gal\Bigl(K^{\ab}\Big/\bigvee_q K_{\pi_q}\Bigr)^\vee
  \cong H^1\bigl(\Gal(L/K),D_L(2)\bigr).
\end{equation}
In particular, this vector space is zero for every number field $K$.

Furthermore, there exists a sequence of smooth conics $C_1,C_2,\ldots$ over
$\Q$ such that, with $K_n=\Q(C_1\times\cdots\times C_n)$, its dimension
is $n$ for $K=K_n$ and countably infinite for $K=\bigcup_{n\ge1}K_n$.
\end{maintheorem}

For the proof, see Theorem~\ref{thm:pythagorean-defect},
Corollary~\ref{cor:pythagorean-classes} and Theorem~\ref{thm:conic-counterexample}.
For number fields and a fixed exponent $2^r\ge4$, Theorem~\ref{thm:dyadic-cokernel}
describes the obstruction up to quadratic twists in terms of local Hilbert symbols.

Section~\ref{sec:complexity} discusses restrictions on the algebraic inputs and the
fields generated by values at the integers.

\subsection{Related works}
\label{subsec:intro-related-work}

The constructions surveyed in the opening paragraphs attach the generating functions to arithmetic
geometry or $L$-function invariants adapted to restricted classes of ground fields, above all
through their invariants and especially their signatures: modular functions and torsion
of CM abelian varieties or motives over imaginary quadratic and CM fields, or $p$-adic Shintani
multiplicative integrals, rigid meromorphic cocycles, and Stark units constructed from
$L$-derivatives across infinitely many non-archimedean completions for totally real and almost
totally real fields (recovering units in $\C_p$ up to roots of unity). Our approach differs in both
analytic medium and logical direction. Analytically, we evaluate a single fixed bivariate
complex-analytic function $\Exp$ directly in $\C$ for every number field $K$ without
restricting invariants of $K$, especially its signature (including fields with at least two
complex places), obtaining algebraic integers in
$K^{\ab}$ without root-of-unity ambiguity or hypotheses on $L$-values. Logically, rather than
assuming global class field theory to identify target ray class fields in advance,
Theorem~\ref{thm:main-II} reconstructs the parameter tori
$\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$, the finite \'etale $\Z/q\Z$-torsors $\pi_q$, the
endomorphisms $q\theta_q$, and the Frobenius lifts $\psi_{\Norm\p}$ from the analytic
continuation of $\Exp$ itself, and the proof of Theorem~\ref{thm:main-I} uses only
finite Galois theory, Hilbert's Theorem~90, and $S$-unit square-class self-duality.

Once Theorem~\ref{thm:main-II} produces the fibre equation $t^q=q\theta_q(f)(\zeta_q)$ at a fixed
prime power $q=p^r$, its algebraic descent connects directly to purely algebraic constructions of
cyclic extensions via Kummer theory and generic polynomials~\cite{Miki,Smith91,MS}, where no
complex-analytic kernel or covering-space reconstruction is present. To prove a Kummer-theoretic
form of the Grunwald--Hasse--Wang theorem, Miki~\cite[Lem.~1]{Miki} constructs cyclic
$p^n$-extensions when $K(\zeta_{p^n})/K$ is cyclic (assuming $\iu\in K$ whenever the exponent is
divisible by~$4$~\cite[Thm., condition~(ii)]{Miki}, so as to exclude noncyclic $2$-power cyclotomic
groups) and solves abelian embedding problems via valuation approximation and the Chebotarev
density theorem. In our setting, Miki's cyclic group-ring operator is the projection to a cyclic
decomposition group of the endomorphism $q\theta_q$ on
$\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ forced by $\Psi_{q'}$-equivariant monodromy; dropping the
hypothesis $\iu\in K$ at $p=2$ leads to the inversion of $\psi_{1-2p}-1$ on the subgroup of tuples
satisfying $z_{\xi^{-1}}=z_\xi^{-1}$ (Theorem~\ref{thm:cycle-inversion}), and $S$-unit square-class self-duality
(Lemma~\ref{lem:self-duality}) replaces Chebotarev's theorem in the proof of Theorem~\ref{thm:main-I}.

\looseness=1
For odd prime powers $q=p^r$, G.~W.~Smith~\cite[Thms.~5 and~11]{Smith91} constructs a generic
polynomial over $\Q$ for cyclic degree-$q$ extensions from products of Lagrange
resolvents weighted by the Stickelberger element and reduces the number of parameters from $\varphi(q)$ to $\varphi(q)/2+1$ (that is,
$\varphi(q)/2$ up to scaling) by cancelling real-cyclotomic factors across inverse pairs
$(\xi,\xi^{-1})$, noting that the argument fails for $q=2^r\ge8$ when $(\Z/q\Z)^\times$ ceases to
be cyclic~\cite[p.~3390]{Smith91}. Here the quotient by $\Res_{\Q(\zeta_q+\zeta_q^{-1})/\Q}\mathbb{G}_{\mathrm{m}}$
arises from the central endomorphisms of $\Gamma_{\Exp}$ and furnishes the unique $\Q$-rational
quotient $(\Res_{\mu_{2^r}^*/\Q}\mathbb{G}_{\mathrm{m}})^-$ of minimal dimension $2^{r-2}$ when $q=2^r$
(Theorem~\ref{thm:minimal-tori}(b)). For odd $q=p^r$, however, $\varphi(q)/2$ parameters are not
minimal whenever $p-1$ has an odd prime divisor: Theorem~\ref{thm:minimal-tori}(a) shows that
$\pi_q$ descends further to the terminal quotient torus
$\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}\cong\Res_{E_q/\Q}(T_m(\Q(\zeta_q)/E_q))$ of
dimension $p^{r-1}\varphi(p-1)<\varphi(q)/2$ (for example, dimension~$2$ at $q=7$), reducing
$\Q$-rationality to Voskresenski\u{\i}'s cyclotomic torus problem. Moreover, whereas generic
polynomials form symmetric functions of resolvents by finite Galois sums, Theorem~\ref{thm:main-I}
generates $K^{\ab}$ directly from single values $\Exp(\zeta_q,q\theta_q(f)(\zeta_q))$ without
finite sums (see Section~\ref{subsec:literature-scope} for the contrast with finite-sum
projections).

For $2$-power degrees $q=2^r\ge8$ over a field $K$ of characteristic zero with $\Gal(K(\zeta_q)/K)$
noncyclic, Martinais and Schneps~\cite[Lem.~3.1, Thms.~3.2--3.3 and~4.2]{MS} index a family of
parametrizing polynomials (already incorporating a quadratic parameter $A^2=T_{q/2}$ on the trivial
class) by Platonov's group $S_K$ of special projective conorms. Over a number field $K$, the
cokernel modulo quadratic twists in Theorem~\ref{thm:dyadic-cokernel}(b) identifies canonically
with $S_K$, and our $S$-unit calculation computes it without assuming global class field theory or
Grunwald--Wang as the weighted hyperplane $(\F_2^{S_q(K)})_0$ over noncyclic dyadic places, where
each $v\in S_q(K)$ enters with multiplicity $g_v$ equal to the number of places of
$K(\zeta_q+\zeta_q^{-1})$ above~$v$ (Proposition~\ref{prop:brauer-kummer}(b) gives the
corresponding Brauer-invariant comparison). This multiplicity $g_v$ explains why $S_K$ can be
nontrivial even when $K$ has a single dyadic place, contrary to~\cite[Thm.~3.6(ii)]{MS}: at $q=16$
over $K=\Q(\sqrt{34})$, the unique dyadic place has weight $g_v=2$ and $S_K\cong\F_2$
(Example~\ref{ex:ms-34}), while Theorem~\ref{thm:truncation} determines the sharp stabilization bound
$j_0(r,e)$ on $2$-power roots of unity. Passing across all prime powers $q$,
these fixed-exponent obstructions disappear in the dyadic tower over every number field $K$ (giving
Theorem~\ref{thm:main-I} from $\Exp$ alone without auxiliary families), whereas over arbitrary
characteristic-zero fields their colimit yields the cohomological obstruction
$H^1(\Gal(L/K),D_L(2))$ of Theorem~\ref{thm:main-III}. Local reciprocity, Brauer invariants, and
Chebotarev's theorem enter only in Proposition~\ref{prop:brauer-kummer}(b) and
Theorem~\ref{thm:truncation}, and are not used in Theorem~\ref{thm:main-I} or in the complexity
bounds of Section~\ref{sec:complexity}.

\subsection{Outline of the paper}
\label{subsec:intro-organization}

Section~\ref{sec:kernel} establishes automatic linearity, the center of the endomorphism monoid,
and uniqueness of $\Exp$.

Section~\ref{sec:covers} constructs the initial torsor $\mc E_q$ and the universal
cover $\pi_q$. For $q>2$ it determines the quotients of least dimension along
which $\pi_q$ descends and decides when the corresponding maps are terminal.

Section~\ref{sec:specialization} treats covers of $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{K}$ with abelian fibres,
the uniqueness of the contragredient action in the product~\eqref{eq:intro-VK}, and the Frobenius lift $\psi_{\Norm\p}$.

Section~\ref{sec:cycle-inversion} treats admissible polynomial representatives, inversion of the
difference operator $\psi_{1-2p}-1$, and the norm obstruction $\beta_q(\chi)$.

Section~\ref{sec:self-duality} proves $S$-unit square-class self-duality and applies it to prove
Theorem~\ref{thm:generation}.

Section~\ref{sec:dyadic} computes the $2$-power cokernel after quadratic twists,
compares it with Brauer invariants and proves the sharp stabilization bound $j_0(r,e)$.

Section~\ref{sec:pythagorean} proves Theorem~\ref{thm:main-III}, including
the explicit construction of the conics.

Section~\ref{sec:complexity} proves minimality of the cyclotomic coefficient fields, the
lower bounds on polynomial degrees, and the obstructions to generating $K^{\ab}$ at the integers
from algebraic difference equations as in Theorem~\ref{thm:interpolation-separation}(b) or linear
relations among translates at finite exponential type, and shows how finite Galois sums generate
$K^{\ab}[q]$.

\subsection*{Acknowledgements}

Explicit class field theory has been dear to the author's heart since his undergraduate days.
His longstanding interest in category theory led him to develop a topos-theoretic approach to
class field theory, which he has not yet made public. In the course of this work, he came to
believe that the problem of generating the maximal abelian extension of an arbitrary number
field should admit a remarkably simple and uniform solution. In his view, the decisive step in
the present work was to give this intuition the precise form it takes in
Theorem~\ref{thm:main-I}.

Two sources of inspiration deserve particular mention in the search for the explicit generators
of Theorem~\ref{thm:main-I}. The first is coGalois theory and its abstract generalization by
Albu and Basarab. The second is geometry over $\F_1$, particularly the approach of Connes and
Consani via Segal's $\Gamma$-sets, Haran's non-additive geometry, and Borger's
$\Lambda$-geometry. Topos theory, especially relative topos theory as developed by Caramello and
her students, has throughout provided the author with a conceptual framework for understanding
the structures underlying the problem.

Over four months of discussions with AI models, the author drew on six years of research
notes to arrive at the present formulation of Theorem~\ref{thm:main-I} with a proof based on
the theories mentioned above. The models were of considerable help in working out examples
and finding counterexamples to tentative conjectures. After the formulation had crystallized,
the models found an alternative proof of Theorem~\ref{thm:main-I} that required none of the theories
that had inspired the formula. This came as a surprise to the author and may delight some readers.

The author is mindful that some of these motivating theories may be unfamiliar to many number theorists. A
proper account of their role in the discovery of the formula would also have added considerably
to the length of this paper. He has therefore chosen to present the alternative proof of
Theorem~\ref{thm:main-I} in an elementary form, requiring only standard results in algebraic
number theory. He hopes to explain in future work how the results of this paper arise naturally
from those broader perspectives.

\section{Monodromy and rigidity of \texorpdfstring{$\Exp$}{Exp}}\label{sec:kernel}

\subsection{Factors of automorphy and the character lattice}

We use the pointed universal covering of $\C^\times\times\C^\times$ given by
\[
  (x,y)\longmapsto
  \bigl(\mathrm{e}^{2\pi\iu x},\mathrm{e}^{2\pi\iu y}\bigr).
\]
It sends $(0,0)$ to $(1,1)$, and its deck group $\Z^2$ acts by translation.
On $\iu\C^-$ we use the branch of $\log$ fixed in the introduction.
For every integer $q\ge 2$ the root of unity $\zeta_q\coloneqq \mathrm{e}^{2\pi\iu/q}$ lies in
$\iu\C^-$ with $\log\zeta_q=2\pi\iu/q$. In particular, $\log(-1)=\pi\iu$.
The \emph{bivariate exponential function} is given by
\[
  \Exp\colon\iu\C^-\times\iu\C^-\to\C^\times,
  \qquad \Exp(z,w)\coloneqq\exp\!\left(\frac{\log z\cdot\log w}{2\pi\iu}\right).
\]
Near $(0,0) \in \C \times \C$, the pullback of $\Exp$ along this covering agrees with the entire function
$\widetilde{\Exp}\colon \C \times \C \to \C^\times$ defined by
\[
  \widetilde{\Exp}(x,y) \coloneqq \mathrm{e}^{2\pi\iu xy}.
\]
Consequently, the holomorphic germ $\Exp_{(1,1)}$ of $\Exp$ at $(1,1)$ analytically continues
along every path in $\C^\times \times \C^\times$ to a nowhere-vanishing germ.

For any loop class $\gamma \in \pi_1(\C^\times \times \C^\times, (1,1))$, analytic continuation of a germ
$H_{(1,1)}$ at $(1,1)$ along $\gamma$ produces a germ $\gamma_* H_{(1,1)}$ at $(1,1)$; when
$H_{(1,1)}$ is nonvanishing, we call $(\gamma_* H_{(1,1)}) / H_{(1,1)}$ the
\emph{factor of automorphy} of $H_{(1,1)}$ along $\gamma$. Let $\Char^*(\C^\times \times \C^\times)$ denote
the free abelian group of algebraic characters $(z,w) \mapsto z^m w^n$ ($m,n \in \Z$). A
holomorphic germ $H_p$ obtained by analytically continuing $\Exp_{(1,1)}$ to a point
$p \in \C^\times \times \C^\times$ is called a \emph{critical germ} of $\Exp$ if its differential vanishes
at $p$, that is, $\dif H_p(p) = 0$.

\begin{proposition}\label{prop:char-lattice}
\begin{enumerate}[(a)]
  \item Let $\gamma_1,\gamma_2$ be the loops in $\C^\times\times\C^\times$ at $(1,1)$
    represented by $t\mapsto(\mathrm{e}^{2\pi\iu t},1)$ and $t\mapsto(1,\mathrm{e}^{2\pi\iu t})$ for $0\le t\le1$.
    For all $m, n \in \Z$,
    continuing $\Exp_{(1,1)}$ along $\gamma_1^m \gamma_2^n$ multiplies it by a character:
    \[
      \frac{(\gamma_1^m \gamma_2^n)_* \Exp_{(1,1)}}{\Exp_{(1,1)}}(z,w) = z^n w^m .
    \]
    Thus every factor of automorphy of $\Exp_{(1,1)}$ is the germ of a single-valued holomorphic
    map $\C^\times \times \C^\times \to \C^\times$, these factors form the full character lattice
    $\Char^*(\C^\times \times \C^\times) \cong \Z^2$, and evaluation at points canonically identifies
    $\C^\times \times \C^\times$ with the complex points of the split $\Q$-torus
    \[
      \Spec\bigl(\Q[\Char^*(\C^\times \times \C^\times)]\bigr) \cong \mathbb{G}_{\mathrm{m},\Q}^2.
    \]
  \item Among all germs of $\Exp$ reachable by analytic continuation at arbitrary points of
    $\C^\times \times \C^\times$, the initial germ $\Exp_{(1,1)}$ at $(1,1)$ is the unique critical germ, and
    the analytic continuations of the two irreducible local zero branches of $\Exp_{(1,1)} - 1$
    at $(1,1)$ are the two coordinate axes $\set{1}\times\C^\times$ and $\C^\times\times\set{1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The loop class $\gamma_1^m\gamma_2^n$ acts by $(x,y)\mapsto(x+m,y+n)$.
As $mn\in\Z$, the lifted factor of automorphy is
\[
  \frac{\widetilde{\Exp}(x+m,y+n)}{\widetilde{\Exp}(x,y)}
    =\exp\bigl(2\pi\iu(nx+my+mn)\bigr)=z^n w^m.
\]
Descending to $\C^\times \times \C^\times$ gives the single-valued
character $(z,w) \mapsto z^n w^m$. As $(m,n)$ ranges over $\Z^2$, these functions form the
entire group $\Char^*(\C^\times \times \C^\times) \cong \Z^2$ under pointwise multiplication. Point
evaluation
\[
  \C^\times \times \C^\times \longrightarrow \operatorname{Hom}\bigl(\Char^*(\C^\times \times \C^\times), \C^\times\bigr),
  \qquad p \longmapsto (\chi \mapsto \chi(p)),
\]
is biholomorphic, identifying $\C^\times \times \C^\times$ with $\Spec(\Q[\Char^*(\C^\times \times \C^\times)])(\C)$.

(b) Every reachable germ of $\Exp$ at $p\in\C^\times\times\C^\times$ lifts to
the germ of $\widetilde{\Exp}$ at some point $(x_0,y_0)$ above $p$.
Computing the differential on $\C \times \C$ gives
\[
  \dif\widetilde{\Exp}(x,y) = 2\pi\iu\, \mathrm{e}^{2\pi\iu xy}\,(y\,\dif x + x\,\dif y).
\]
Since $\widetilde{\Exp}$ never vanishes, $\dif\widetilde{\Exp}(x_0, y_0) = 0$ holds if and only if
$(x_0, y_0) = (0,0)$, which projects to $p = (1,1)$ and the initial germ $\Exp_{(1,1)}$. Near
$(0,0) \in \C \times \C$, for $|xy| < 1$ the equation $\widetilde{\Exp}(x,y)=1$ is equivalent to $xy = 0$, whose
two irreducible local analytic branches are $\set{x = 0}$ and $\set{y = 0}$. Their images and
analytic continuations in $\C^\times \times \C^\times$ are $\set{1}\times\C^\times$ and
$\C^\times\times\set{1}$.
\end{proof}

\subsection{The endomorphism monoid and its center}

Define the \emph{graph of the analytic continuation} of $\Exp$ from $((1,1), 1)$ by
\[
  \Gamma_{\Exp}
  \coloneqq \scomp{\bigl((\mathrm{e}^{2\pi\iu x}, \mathrm{e}^{2\pi\iu y}),\, \mathrm{e}^{2\pi\iu xy}\bigr)}{(x,y) \in \C \times \C}
  \subset (\C^\times \times \C^\times) \times \C^\times,
\]
which collects all pairs $((z,w),t)$ obtained by analytically continuing $\Exp_{(1,1)}$
along paths from $(1,1)$ to $(z,w)$ in $\C^\times \times \C^\times$. Let $\End(\Gamma_{\Exp})$ denote the monoid under
componentwise composition of all pairs $(\Phi, \psi)$ consisting of pointed holomorphic maps
$\Phi\colon (\C^\times \times \C^\times, (1,1)) \to (\C^\times \times \C^\times, (1,1))$ and
nonconstant $\psi\colon (\C^\times, 1) \to (\C^\times, 1)$ satisfying
\[
  (\Phi \times \psi)(\Gamma_{\Exp}) \subseteq \Gamma_{\Exp},
\]
with no group structure on $\C^\times \times \C^\times$ or $\C^\times$ assumed in advance. Put
\[
  J \coloneqq \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix} \in \Mat_2(\Z)
\]
for the symmetric exchange matrix. Let
\[
  \GO(J)(\Q) \coloneqq \scomp{A \in \GL_2(\Q)}{A^{\mathsf T} J A = m J\text{ for some } m \in \Q^\times}
\]
denote its \emph{orthogonal similitude group}. Its \emph{monoid of nondegenerate
integral orthogonal similitudes} is
\[
  \GO(J)(\Q) \cap \Mat_2(\Z)
  = \scomp{A \in \Mat_2(\Z)}{A^{\mathsf T} J A = m J\text{ for some } m \in \Z\setminus\set{0}}
\]
(since for $A \in \Mat_2(\Z)$ the $(1,2)$-entry of $A^{\mathsf T} J A$ is an integer and
$(\det A)^2 = m^2$). For each $u \in \Z \setminus \set{0}$, define the \emph{diagonal power map}
\[
  \psi_u\colon (\C^\times \times \C^\times, (1,1)) \longrightarrow (\C^\times \times \C^\times, (1,1)),
  \qquad \psi_u(z,w) \coloneqq (z^u, w^u).
\]

\begin{theorem}\label{thm:center}
\begin{enumerate}[(a)]
  \item For every $(\Phi, \psi) \in \End(\Gamma_{\Exp})$, there exists a unique nonzero integer
    $m \in \Z \setminus \set{0}$ such that $\psi(t) = t^m$ for all $t \in \C^\times$, and $\psi$
    is uniquely determined by $\Phi$.
  \item Projection $(\Phi, \psi) \mapsto \Phi$ embeds $\End(\Gamma_{\Exp})$ faithfully into the
    monoid of pointed holomorphic self-maps of $(\C^\times \times \C^\times, (1,1))$, and the induced action
    on $\pi_1(\C^\times \times \C^\times, (1,1)) \cong \Z^2$ yields an isomorphism of monoids
    \[
      \End(\Gamma_{\Exp})
       \xrightarrow{\;\sim\;}
      \GO(J)(\Q) \cap \Mat_2(\Z).
    \]
  \item Identifying elements of $\End(\Gamma_{\Exp})$ with their base maps $\Phi$, the center of
    $\End(\Gamma_{\Exp})$ is
    \[
      \Cent\bigl(\End(\Gamma_{\Exp})\bigr) = \scomp{\psi_u}{u \in \Z \setminus \set{0}}.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $(\Phi, \psi) \in \End(\Gamma_{\Exp})$ and write $\Phi = (\Phi_1, \Phi_2)$. Lift $\Phi$
and $\psi$ to pointed entire maps $(F,G)$ on $\C\times\C$ and $f$ on $\C$,
respectively, using the universal coverings above. Thus
\[
  \Phi(z,w) =
  \bigl(\mathrm{e}^{2\pi\iu F(x,y)},\mathrm{e}^{2\pi\iu G(x,y)}\bigr),
  \qquad
  \psi\bigl(\mathrm{e}^{2\pi\iu u}\bigr)=\mathrm{e}^{2\pi\iu f(u)}
\]
for all $x,y,u\in\C$, with $z=\mathrm{e}^{2\pi\iu x}$ and
$w=\mathrm{e}^{2\pi\iu y}$. The induced
endomorphism of $\pi_1(\C^\times \times \C^\times, (1,1)) \cong \Z^2$ gives a matrix
$A = \bigl(\begin{smallmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{smallmatrix}\bigr)
\in \Mat_2(\Z)$ such that for all $(x,y) \in \C \times \C$,
\[
  \begin{aligned}
    F(x+1, y) - F(x,y) &= a_{11}, &\qquad F(x, y+1) - F(x,y) &= a_{12},\\
    G(x+1, y) - G(x,y) &= a_{21}, &\qquad G(x, y+1) - G(x,y) &= a_{22}.
  \end{aligned}
\]
Put $t=\mathrm{e}^{2\pi\iu xy}$. Then $((z,w),t)$ and hence
$(\Phi(z,w),\psi(t))$ belong to $\Gamma_{\Exp}$. Every lift of $\Phi(z,w)$
is of the form $(F(x,y)+k,G(x,y)+\ell)$ with $k,\ell\in\Z$. Thus for each
$(x,y)$ there exist integers
$(k,\ell,r) \in \Z^3$ such that
\[
  f(xy) = \bigl(F(x,y) + k\bigr)\bigl(G(x,y) + \ell\bigr) + r.
\]
Fix $x\in[0,1]$. Some triple works for all $y$, since otherwise the
identity theorem would leave only finitely many $y\in[0,1]$ for each
of the countably many triples. Thus one triple $(k_0,\ell_0,r_0)$ works
for infinitely many $x\in[0,1]$ and all $y$. Applying the identity theorem
in $x$ gives the equality everywhere.
Put $v\coloneqq(x,y)$, $Q(v)\coloneqq xy$ and $H(v)\coloneqq(F(v)+k_0,G(v)+\ell_0)$.
Evaluating at $v=0$ gives $r_0=-Q(H(0))$. We obtain
\[
 f(Q(v))=Q(H(v))-Q(H(0)),\qquad H(v+e_j)=H(v)+Ae_j
\]
for the standard basis $e_1,e_2$. Taking the second difference in the
$e_2$ direction gives
\[
 f(xy+2x)-2f(xy+x)+f(xy)=2Q(Ae_2).
\]
First set $x=0$ and then $y=0$. Since $f(0)=0$, we get $f(2x)=2f(x)$.
Hence $f(x)=\lim_{j\to\infty}2^j f(2^{-j}x)=mx$ with
$m=f'(0)=f(1)\in\Z$, since $\psi(1)=1$. Thus $\psi(t)=t^m$, with $m\ne0$
by nonconstancy of $\psi$.

(b) Let $B(v,w)\coloneqq Q(v+w)-Q(v)-Q(w)=v^{\mathsf T}Jw$. Taking successive
differences in the directions $e_i,e_j$ in the same identity gives
\[
 B(Ae_i,Ae_j)=m B(e_i,e_j),\qquad A^{\mathsf T}JA=mJ .
\]
Thus $A$ determines $m$ and is invertible, proving the uniqueness in~(a).
Now $Q(Av)=mQ(v)$, so $Q(H(v))-Q(Av)$ is constant. Its first differences
give $B(H(v)-Av,Ae_j)=0$ for $j=1,2$. Nondegeneracy gives $H(v)=Av$.
In particular $k_0=\ell_0=0$ and $\Phi$ is determined by $A$.
Conversely, every $A \in \GO(J)(\Q) \cap \Mat_2(\Z)$ satisfies
$A^{\mathsf T} J A = m J$ for a unique $m \in \Z\setminus\set{0}$ and defines
\[
  \Phi_A\colon (\C^\times \times \C^\times, (1,1)) \longrightarrow (\C^\times \times \C^\times, (1,1)),
  \qquad \Phi_A(z,w) \coloneqq \bigl(z^{a_{11}}w^{a_{12}},\, z^{a_{21}}w^{a_{22}}\bigr),
\]
lifting to $(x,y) \mapsto (a_{11}x+a_{12}y, a_{21}x+a_{22}y)$, which
satisfies $(a_{11}x+a_{12}y)(a_{21}x+a_{22}y) = m xy$ and hence
$(\Phi_A, t \mapsto t^m) \in \End(\Gamma_{\Exp})$, with $\Phi_A \circ \Phi_B = \Phi_{AB}$.

(c) Let $C \in \GO(J)(\Q) \cap \Mat_2(\Z)$ lie in the center of $\GO(J)(\Q) \cap \Mat_2(\Z)$. Both
$\bigl(\begin{smallmatrix} 2 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$ (with $m = 2$) and $J$ (with
$m = 1$) belong to $\GO(J)(\Q) \cap \Mat_2(\Z)$. Commuting with
$\bigl(\begin{smallmatrix} 2 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)$ forces $C$ to be diagonal, and
commuting with $J$ forces its diagonal entries to coincide, so $C = u I_2$ for some
$u \in \Z \setminus \set{0}$ (since $(u I_2)^{\mathsf T} J (u I_2) = u^2 J$ requires $u \neq 0$).
Conversely, every scalar matrix $u I_2$ ($u \in \Z\setminus\set{0}$) commutes with $\Mat_2(\Z)$ and
corresponds to $\psi_u(z,w) = (z^u, w^u)$.
\end{proof}

\subsection{Characterization of the germ at \texorpdfstring{$(1,1)$}{(1,1)}}

For each $C = \bigl(\begin{smallmatrix} c_{11} & c_{12} \\ c_{21} & c_{22} \end{smallmatrix}\bigr)
\in \GL_2(\Z)$, define the pointed biholomorphic monomial automorphism by
\[
  \Psi_C\colon (\C^\times \times \C^\times, (1,1)) \longrightarrow (\C^\times \times \C^\times, (1,1)),
  \qquad \Psi_C(z,w) \coloneqq \bigl(z^{c_{11}}w^{c_{12}},\, z^{c_{21}}w^{c_{22}}\bigr),
\]
and let $\mathrm{O}(J)(\Z) \coloneqq \scomp{C \in \GL_2(\Z)}{C^{\mathsf T} J C = J} = \set{\pm I_2, \pm J}$.

\begin{theorem}\label{thm:kernel-unique}
Let $H_{(1,1)}$ be a holomorphic germ at $(1,1) \in \C^\times \times \C^\times$ that analytically continues
along all paths in $\C^\times \times \C^\times$ to nowhere-vanishing germs.
\begin{enumerate}[(a)]
  \item Suppose $H_{(1,1)}$ is not single-valued on $\C^\times \times \C^\times$, satisfies
    $H_{(1,1)}(z,1) = H_{(1,1)}(1,w) = 1$ near $(1,1)$, has every factor of automorphy
    $(\gamma_* H_{(1,1)}) / H_{(1,1)}$ ($\gamma \in \pi_1(\C^\times \times \C^\times, (1,1))$)
    extending to a character in $\Char^*(\C^\times \times \C^\times)$, and obeys
    $H_{(1,1)} \circ \Phi = H_{(1,1)}^m$ for some pointed holomorphic self-map
    $\Phi\colon (\C^\times \times \C^\times, (1,1)) \to (\C^\times \times \C^\times, (1,1))$ and
    integer $m > 1$. Then there exists a unique pointed holomorphic map
    $\phi\colon (\C^\times, 1) \to (\C^\times, 1)$ such that
    \[
      H_{(1,1)} = \Exp_{(1,1)} \circ (\phi \times \id_{\C^\times})
    \]
    as germs at $(1,1)$, and $\phi$ is necessarily a power map $\phi(z) = z^\beta$ for a unique
    nonzero integer $\beta$.
  \item Without assuming triviality along the coordinate axes, suppose that:
    \begin{enumerate}[(1)]
      \item $H_{(1,1)}(1,1) = 1$ and $\dif H_{(1,1)}(1,1) = 0$;
      \item as $\gamma$ ranges over $\pi_1(\C^\times \times \C^\times, (1,1))$, the factors of
        automorphy $(\gamma_* H_{(1,1)}) / H_{(1,1)}$ extend to single-valued functions forming
        the full character lattice $\Char^*(\C^\times \times \C^\times)$;
      \item there exist a pointed holomorphic map
        $\Phi\colon (\C^\times \times \C^\times, (1,1)) \to (\C^\times \times \C^\times, (1,1))$
        and an integer $m > 1$ such that $H_{(1,1)} \circ \Phi = H_{(1,1)}^m$ as germs at $(1,1)$.
    \end{enumerate}
There exists $C\in\GL_2(\Z)$ such that $H_{(1,1)}\circ\Psi_C=\Exp_{(1,1)}$.
    For any such $C$, the full set of solutions is $C\,\mathrm{O}(J)(\Z)$.
    Conversely, $\Exp_{(1,1)}\circ\Psi_C$ satisfies~\textup{(1)--(3)} for every $C\in\GL_2(\Z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Use column vectors and set $\Lambda=\Z^2$. In both cases $H_{(1,1)}(1,1)=1$.
By the monodromy theorem, continuation on the universal cover of the torus gives a
nowhere-vanishing entire function. It has a unique expression $\mathrm{e}^{2\pi\iu L}$ with
$L\colon\C\times\C\to\C$ entire and $L(0)=0$. The factors of automorphy multiply under
successive translations since they descend to the torus. The resulting homomorphism
$\chi\colon\Lambda\to\Lambda^\vee$ to the dual lattice determines an integral bilinear form $B$, which we extend
by complex linearity. For $n\in\Lambda$ the difference $L(x+n)-L(x)-B(n,x)$
is continuous and integer-valued. Evaluating at zero gives
\[
  L(x+n)-L(x)=B(n,x)+L(n),\qquad L(n)\in\Z.
\]
Commuting two differences shows that $B$ is symmetric.

The pointed lift $P\colon\C\times\C\to\C\times\C$ of $\Phi$ satisfies $P(x+n)=P(x)+An$ for
some $A\in\Mat_2(\Z)$. Both sides of the power identity lift with value zero
at the origin, so $L(P(x))=mL(x)$ on $\C\times\C$. Taking the difference along $n$
and subtracting its value at zero gives
\[
  B(An,P(x))=mB(n,x).
\]
Taking $x\in\Lambda$ gives $A^{\mathsf T}BA=mB$. If $B$ is nondegenerate,
$A$ is invertible and the displayed identity forces $P(x)=Ax$ for all $x$.
In this case put $Q(x)=B(x,x)/2$ and $F=L-Q$. Then
\[
 F(x+n)=F(x)+F(n),\qquad F(Ax)=mF(x).
\]
Thus $D(x)\coloneqq F(2x)-2F(x)$ is $\Lambda$-periodic and $D(Ax)=mD(x)$.
For $x\in\Q^2$ the points $A^j x$ have bounded denominators, so they
represent only finitely many classes modulo $\Lambda$. Since $m>1$, the
values $m^jD(x)$ can form a finite set only if $D(x)=0$. The identity
theorem in each variable now gives $F(2x)=2F(x)$ everywhere.
Applying the dilation argument of Theorem~\ref{thm:center}(a) to
$t\mapsto F(tx)$ gives $F(x)=\dif L(0)x$. This linear form vanishes
exactly when $\dif H_{(1,1)}(1,1)=0$, since the covering maps are
local isomorphisms.

(a) The restrictions of $L$ to the two coordinate axes vanish. Hence
$\dif L(0)=0$ and the translation formula gives $B_{11}=B_{22}=0$.
If $\beta=B_{12}$ were zero, every factor of automorphy would be trivial,
contrary to multivaluedness. Thus $B$ is nondegenerate and $L(x_1,x_2)=\beta x_1x_2$.
This gives the required factorization with $\phi(z)=z^\beta$.
For any such $\phi$ the pointed lift $f_1\colon\C\to\C$ satisfies
$f_1(x_1)x_2=\beta x_1x_2$ near zero by uniqueness of the pointed lift.
Hence $f_1(x_1)=\beta x_1$ everywhere.

(b) The homomorphism $\chi$ is surjective, so $B$ is unimodular.
Criticality gives $L=Q$. Since $Q$ takes integral values on $\Lambda$, it has the
form $a x_1^2+b x_1x_2+c x_2^2$ with $a,b,c\in\Z$. Its discriminant
$b^2-4ac=-\det B$ is $\pm1$ and is a square modulo four, so it is $1$.
Thus $Q$ is primitive and splits over $\Q$. By Gauss's lemma $Q=\ell_1\ell_2$
for integral linear forms $\ell_1,\ell_2$. If $M$ has these rows, then
$B=M^{\mathsf T}JM$ gives $\det M=\pm1$. Taking $C=M^{-1}$ gives
$H_{(1,1)}\circ\Psi_C=\Exp_{(1,1)}$.

With our convention $\Psi_C\circ\Psi_{C_0}=\Psi_{CC_0}$.
Thus $C_1\in\GL_2(\Z)$ is a solution if and only if
$\Exp_{(1,1)}\circ\Psi_{C^{-1}C_1}=\Exp_{(1,1)}$. Lifting at zero, this says
that $C^{-1}C_1$ preserves $x_1x_2$. By unique factorization the
only possibilities for $C^{-1}C_1$ are $\pm I_2$ and $\pm J$.
Conversely, for any $M\in\GL_2(\Z)$ the lifted exponent $(Mx)_1(Mx)_2$ has
zero differential at zero, its translation factors give the lattice isomorphism
$M^{\mathsf T}JM$, and doubling $x$ multiplies the exponent by four.
This proves~\textup{(1)--(3)}.
\end{proof}

\begin{example}\label{ex:critical-sharp}
The critical condition $\dif H_{(1,1)}(1,1) = 0$ in Theorem \ref{thm:kernel-unique}(b) cannot be
omitted. Consider $H\colon \iu\C^- \times \iu\C^- \to \C^\times$ defined by
\[
  H(z,w) \coloneqq z\,\Exp(z,w),
\]
which lifts on $\C \times \C$ to $\widetilde{H}\colon \C \times \C \to \C^\times$,
$\widetilde{H}(x,y) \coloneqq \exp\bigl(2\pi\iu(xy+x)\bigr)$. It satisfies $H(1,1) = 1$, has the
same factors of automorphy
\[
  \frac{\widetilde{H}(x+m_1, y+m_2)}{\widetilde{H}(x,y)}
  = \exp\bigl(2\pi\iu(m_2x+m_1y)\bigr)
  = z^{m_2} w^{m_1}
\]
generating $\Char^*(\C^\times \times \C^\times)$ as $\Exp$, and its germ $H_{(1,1)}$ at $(1,1)$
obeys the power-compatibility relation $H_{(1,1)} \circ \Phi = H_{(1,1)}^2$ ($m = 2 > 1$) for
\[
  \Phi\colon (\C^\times \times \C^\times, (1,1)) \longrightarrow (\C^\times \times \C^\times, (1,1)),
  \qquad \Phi(z,w) \coloneqq (z^2, w),
\]
since near $(0,0)$ its lift satisfies
\[
  \widetilde{H}(2x, y) = \exp\bigl(2\pi\iu(2xy + 2x)\bigr) = \widetilde{H}(x,y)^2
\]
(whereas globally on $\iu\C^- \times \iu\C^-$ the identity fails once $z$ crosses the branch cut
upon squaring, for instance at $z = -1$, $w = 2$).
However, $\dif H(1,1) = \dif z|_{(1,1)} \neq 0$, whereas the chain rule gives
$\dif(\Exp_{(1,1)} \circ \Psi_C)(1,1) = 0$ for every $C \in \GL_2(\Z)$; thus $H$ is not
$\GL_2(\Z)$-equivalent to $\Exp$. Dropping $\dif H_{(1,1)}(1,1) = 0$ even admits non-hyperbolic
quadratic exponents not differing from any $\Exp \circ \Psi_C$ by a character, such as the odd
unimodular function lifting to
\[
  \widetilde{H}_2\colon \C \times \C \longrightarrow \C^\times,
  \qquad \widetilde{H}_2(x_1, x_2) \coloneqq \exp\bigl(\pi\iu(x_1^2-x_2^2+x_1+x_2)\bigr),
\]
whose factors of automorphy are
$z^{m_1} w^{-m_2}$ and which satisfies $H_2(z^2 w, z w^2) = H_2(z,w)^3$.
\end{example}

\subsection{Special values and the Stickelberger element}

For each integer $q \ge 2$, let $\Phi_q \in \Z[X]$ denote the $q$-th cyclotomic polynomial, and
let $\mu_q^*$ denote both the set of primitive $q$-th roots of unity in $\overline{\Q} \subset \C$
and the finite \'etale $\Q$-scheme $\Spec\Q[\zeta_q]$. For a number field $K$ with a
fixed embedding $\jmath_0\colon K\hook\C$, let $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K) = (K[X]/\Phi_q)^\times$ carry the
$(\Z/q\Z)^\times$-action $\sigma_s(X) = X^s \bmod \Phi_q$ ($s \in (\Z/q\Z)^\times$). For an
element $\alpha = \sum_{s \in (\Z/q\Z)^\times} a_s \sigma_s \in \Z[(\Z/q\Z)^\times]$ and a
polynomial $f \in K[X]$ nonvanishing on $\mu_q^*$, put
\[
  \alpha(f)(X) \coloneqq \prod_{s \in (\Z/q\Z)^\times} \sigma_s(f)(X)^{a_s} \bmod \Phi_q,
  \qquad
  \alpha(f)(\eta) = \prod_{s \in (\Z/q\Z)^\times} f(\eta^s)^{a_s}
  \qquad (\eta \in \mu_q^*),
\]
and view $\Gal(K(\zeta_q)/K)$ as a subgroup of $(\Z/q\Z)^\times$ via $\sigma(\zeta_q) =
\zeta_q^{k(\sigma)}$. Recalling the fractional part $\fpart{x} = x - \lfloor x \rfloor \in [0,1)$
on $\R/\Z$, for the classical \emph{Stickelberger element}
\[
  \theta_q \coloneqq \sum_{a \in (\Z/q\Z)^\times} \fpart{a/q}\,\sigma_a^{-1}
   \in \Q\bigl[(\Z/q\Z)^\times\bigr],
\]
the integral multiple $q\theta_q \in \Z[(\Z/q\Z)^\times]$ acts by
\[
  q\theta_q(f)(\eta)
  = \prod_{a \in (\Z/q\Z)^\times} f\bigl(\sigma_a^{-1}(\eta)\bigr)^{q\fpart{a/q}}
  \qquad (\eta \in \mu_q^*).
\]
We say that a polynomial $f \in \ints_K[X]$ (or the pair $(q,f)$) is \emph{$q$-admissible} over $K$
if $f(\xi) \neq 0$ for every $\xi \in \mu_q^*$ and $\jmath(q\theta_q(f)(\zeta_q)) \in \iu\C^-$
for every field embedding $\jmath\colon K(\zeta_q) \hook \C$.
For prime powers $q$, this is equivalent to $(q,f)\in\AdmissiblePairs{K}$.

\begin{proposition}\label{prop:weight-holomorphic-rigidity}
\begin{enumerate}[(a)]
  \item Fix an integer $q \ge 2$, a number field $K$ with a fixed complex embedding, and a
    group-ring element $\alpha = \sum_{s \in (\Z/q\Z)^\times} a_s \sigma_s \in \Z[(\Z/q\Z)^\times]$.
    The following are equivalent:
    \begin{enumerate}[(i)]
      \item for every $f \in K[X]$ nonvanishing on $\mu_q^*$, every $q$-th root of
        $\alpha(f)(\zeta_q)$ lies in $K^{\ab}$;
      \item for every sufficiently large positive integer $n$, the number $\alpha(X + n)(\zeta_q)$
        has at least one $q$-th root in $K^{\ab}$;
      \item the residue class $s a_s \bmod q \in \Z/q\Z$ is constant on each
        $\Gal(K(\zeta_q)/K)$-coset in $(\Z/q\Z)^\times$.
    \end{enumerate}
    In particular, (i) or (ii) holds over $K = \Q$ if and only if there exists $c \in \Z/q\Z$ such
    that
    \[
      \alpha \equiv c\,q\theta_q \mod{q\Z\bigl[(\Z/q\Z)^\times\bigr]},
    \]
    and requiring $a_1 \equiv 1 \mod{q}$ with minimal positive representatives
    $a_s \in \set{1,\dots,q-1}$ singles out $q\theta_q$ uniquely.
  \item A holomorphic function $H\colon \iu\C^- \times \iu\C^- \to \C$ satisfies
    \[
      H\bigl(\zeta_q, q\theta_q(f)(\zeta_q)\bigr)^q = q\theta_q(f)(\zeta_q)
    \]
    for every prime power $q \ge 2$ and every polynomial $f \in \Z[X]$ that is $q$-admissible over $\Q$
    if and only if there exists $a \in \Z$ such that
    \[
      H(z,w) = z^a\,\Exp(z,w) \qquad \bigl((z,w) \in \iu\C^- \times \iu\C^-\bigr).
    \]
    If in addition $H(z,1) = 1$ for all $z \in \iu\C^-$ (or $H(\zeta_q, 1) = 1$ for infinitely many prime
    powers $q$, or $H(z,w) = H(w,z)$ on $\iu\C^- \times \iu\C^-$), then $a = 0$ and $H = \Exp$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Clearly (i) implies (ii). We first record a choice of primes used
also in Sections~\ref{sec:specialization} and~\ref{sec:complexity}.
For any number field $F$ containing $\mu_q$ we can choose a rational prime
$\ell\nmid q$ splitting completely in its normal closure and arbitrarily
large integers $n$ such that for each $\xi\in\mu_q^*$ some prime
$\mathfrak P_\xi$ of $F$ over $\ell$ satisfies
\[
 v_{\mathfrak P_\xi}(n+\eta)=
 \begin{cases}1&\eta=\xi,\\0&\eta\ne\xi\end{cases}
 \qquad(\eta\in\mu_q^*).
\]
Indeed, let $P$ be the minimal polynomial of a nonzero integral primitive
element of the normal closure. For $B=q|\operatorname{disc}(P)|$ and
large $j$, a prime divisor $\ell$ of $P(P(0)Bj)/P(0)\in1+Bj\Z$
avoids $B$. The root $P(0)Bj\bmod\ell$ of $P$ is simple and lifts to $\Q_\ell$,
so $\ell$ splits completely by normality. At one prime above $\ell$
choose $n$ in a residue class modulo $\ell^2$ with $v(n+\zeta_q)=1$.
The primitive roots have distinct reductions. Conjugating the prime
and restricting to $F$ gives the assertion.

We will also use the following observation in
Theorem~\ref{thm:contragredient-product}(c). Suppose $E/K$ is finite
Galois with $\mu_q\subseteq E$, $t\in K^{\ab}$ and $t^q\in E^\times$.
If $g(\zeta_q)=\zeta_q^k$ for $g\in G_K$, then $g(t)/t^k\in E$.
Indeed, for $\tau\in G_E$ we have $\tau(t)/t\in\mu_q$ and
$\tau g(t)=g\tau(t)$. Taking the valuation of $(g(t)/t^k)^q$
at $g\mathfrak P$ gives
\[
 v_{\mathfrak P}(t^q)\equiv k\,v_{g\mathfrak P}(t^q)\mod{q}
 \qquad\text{for every finite prime $\mathfrak P$ of $E$.}
\]

Assume (ii). Take $E=K(\zeta_q)$ and $n$ as above for $F=E$, large
enough that $t^q=\alpha(X+n)(\zeta_q)$ with $t\in K^{\ab}$.
At $\mathfrak P_{\zeta_q^s}$ the congruence reads
$a_s\equiv k a_{ks}\mod{q}$, proving (iii).

Conversely, assume (iii) and choose $r_s^q=f(\zeta_q^s)$.
Then $t\coloneqq\prod_s r_s^{a_s}$ is a $q$-th root of $\alpha(f)(\zeta_q)$.
For $g,h\in G_K$ acting on $\mu_q$ by the powers $k,l$, respectively, put
$g(r_s)=u_s r_{ks}$ and $h(r_s)=v_s r_{ls}$ with $u_s,v_s\in\mu_q$. We have
\[
 gh(t)=\prod_s (v_s^k u_{ls}r_{kls})^{a_s}
      =\prod_s (v_s^k u_s^l r_{kls})^{a_s}=hg(t),
\]
since $a_{l^{-1}s}\equiv l a_s\mod{q}$. Thus every commutator fixes $t$.
The other roots differ by elements of $\mu_q\subset K^{\ab}$, proving (i). Over
$K = \Q$, $\Gal(\Q(\zeta_q)/\Q) = (\Z/q\Z)^\times$ has a single coset, so (iii) means
$s a_s \equiv c \mod{q}$, equivalently $\alpha \equiv c\,q\theta_q \mod{q\Z[(\Z/q\Z)^\times]}$.

(b) For $a \in \Z$, $H(z,w) = z^a\,\Exp(z,w)$ satisfies
$H(\zeta_q, w)^q = \zeta_q^{aq}\mathrm{e}^{\log w} = w$ on $\iu\C^-$. Conversely, let $H\colon \iu\C^- \times \iu\C^- \to \C$
satisfy the root equations over $\Q$, and put $G\coloneqq H/\Exp$.
We use one observation. If $g$ is holomorphic near $1$, $g(1)=1$ and
$g(\zeta_n)^n=1$ for infinitely many $n$, then $g(z)=z^a$ near $1$
for some $a\in\Z$. Indeed, $\log g(z)/\log z$ extends holomorphically
at $1$ and takes integral values at those $\zeta_n$ sufficiently close
to $1$. These values are eventually constant, so the assertion follows
by the identity theorem.

For $h(z)\coloneqq G(z,1)$, the input $f=1$ gives $h(\zeta_q)^q=1$
for every prime power $q$. Hence $|h(1)|=1$. Apply the observation to
$h(z^2)/h(z)$ using $n=2^r$ with $r\ge2$. Thus $h(z)/z^a$ is unchanged
by squaring and is constant near $1$ by iteration of the local square root.
That constant is both a $2$-power and a $3$-power root of unity, hence $1$.

For $j\ge0$ and every odd prime $p$, the input $X^j$ is $p$-admissible
since $p\theta_p(X^j)(\zeta_p)=\zeta_p^{j(p-1)}=\zeta_p^{-j}$ and no
$p$-th root of unity lies on the cut. The same observation applied to
$G(z,z^{-j})$ now gives
\[
 G(z,z^{-j})=z^{a-jb},\qquad b\coloneqq\partial_wG(1,1)\in\Z.
\]
Indeed the exponent is the derivative at $1$, and $j=1$ gives $b\in\Z$.
If $G(z,w)-z^a w^b$ had a first nonzero homogeneous Taylor term at $(1,1)$,
it would vanish on every direction $(1,-j)$, an impossibility. Thus
$H(z,w)=z^a w^b\Exp(z,w)$ throughout $\iu\C^-\times\iu\C^-$.
Finally, at the
admissible pair $q = 2$, $f = 2$ (where $\zeta_2 = -1$, $2\theta_2(2)(-1) = 2$, and
$\Exp(-1,2) = \sqrt{2}$),
\[
  2 = H(-1, 2)^2 = \bigl((-1)^a\, 2^b\,\sqrt{2}\bigr)^2 = 2^{2b+1},
\]
forcing $b = 0$. Each of the stated normalizations immediately forces $a = 0$.
\end{proof}

\begin{example}\label{ex:separation}
The two characterizations in Proposition~\ref{prop:weight-holomorphic-rigidity} are logically
independent of generating all of $K^{\ab}$:
\begin{enumerate}[(1)]
  \item Over any number field $K$ with a fixed complex embedding, retain
    only $f\in\Z[X]$. For each $q\ge2$ the $q$-admissible tuples
    $(f(\xi))_{\xi\in\mu_q^*}$ are Zariski dense in $(\C^\times)^{\mu_q^*}$.
    Take $f=1+3g$ with $g\in\Z[X]$. All $f(\xi)$ and all conjugates of
    $q\theta_q(f)(\zeta_q)$ are congruent to $1$ modulo $3$ in $\Z[\zeta_q]$.
    No such conjugate can be purely imaginary, since adding its complex
    conjugate would give $0\equiv2\mod{3}$. Thus $f$ is $q$-admissible.
    For $\deg g<\varphi(q)$ the coefficient vectors of $f$ form a
    Zariski-dense translate of $3\Z^{\varphi(q)}$, and evaluation at the
    primitive roots is an invertible Vandermonde map.

    For every integer $N\ge3$, the polynomial $X+N$ is also $q$-admissible.
    For $\eta\in\mu_q^*$ we have $q\theta_q(X+N)(\eta)\equiv\eta^{\varphi(q)}\mod{N}$,
    since each factor reduces to $\eta$. If the product were purely
    imaginary, adding its complex conjugate would give
    $\eta^{2\varphi(q)}\equiv-1\mod{N}$. But $\eta^{2\varphi(q)}$ has odd
    order since the $2$-part of $q$ divides $2\varphi(q)$, so $N$ would divide $2$.

    The translates $X+N$ in Proposition~\ref{prop:weight-holomorphic-rigidity}(a)(ii)
    test~(i) for all $f\in K[X]$ nonvanishing on $\mu_q^*$.
    Part~(b) uses only $\Z[X]$.
    By Proposition~\ref{prop:weight-holomorphic-rigidity}(a) over $\Q$,
    all these values lie in $\Q^{\ab}$. Now take $K=\Q(\sqrt{2})\subseteq\Q^{\ab}$.
    The value $\sqrt{2}=\Exp(-1,2)$ obtained above is itself an admissible
    constant over $K$, giving
    \[
      t=\Exp(-1,\sqrt{2})=2^{1/4}.
    \]
    Choose $g\in\Gal(\overline{\Q}/\Q)$ with $g(\sqrt{2})=-\sqrt{2}$.
    Since $t$ is real and $g(t)^2=-\sqrt{2}$, complex conjugation commutes
    with $g$ on $\Q^{\ab}$ but not on $t$. Thus the retained values miss
    the quadratic extension $K(t)/K$.

    In fact, over any number field $K$, the retained values generate precisely
    $K(\mu_\infty)$, by the Kronecker--Weber theorem and the calculation for
    $f=X$ in~\eqref{eq:cyclotomic-bootstrap}.
  \item For any prime power $q$, form the exponent
    sum $S_q \coloneqq \sum_{a \in (\Z/q\Z)^\times} q\fpart{a/q}$. Rescaling any admissible
    $f \in \ints_K[X]$ to $n^q f$ ($n \in \Z_{>0}$) gives
    \[
      \begin{aligned}
        q\theta_q(n^q f)(\zeta_q) &= n^{q S_q}\,q\theta_q(f)(\zeta_q), \\
        \Exp\bigl(\zeta_q, q\theta_q(n^q f)(\zeta_q)\bigr)
          &= n^{S_q}\,\Exp\bigl(\zeta_q, q\theta_q(f)(\zeta_q)\bigr)
      \end{aligned}
    \]
    (for instance, for $q = 5$, one has $S_5 = 1 + 2 + 3 + 4 = 10$, so the
    fifth-power rescaling $f \mapsto n^5 f$ multiplies $5\theta_5(f)(\zeta_5)$ by $n^{50}$ and its
    fifth root by $n^{10}$), preserving admissibility and every pointwise extension
    $K(\Exp(\zeta_q, q\theta_q(f)(\zeta_q)))$. Retain across all number fields $K$ and all prime
    powers $q$ only those admissible pairs $(q,f)$ whose value $w = q\theta_q(f)(\zeta_q)$ has
    degree $d \coloneqq [\Q(w):\Q]$, minimum $\Q$-conjugate modulus $m_{\min}(w)$, and maximum
    $\Q$-conjugate modulus $m_{\max}(w)$ satisfying
    \[
      m_{\min}(w) \ge \max(2, d), \qquad m_{\max}(w) \le m_{\min}(w)^2.
    \]
    Choosing $n \in \Z_{>0}$ sufficiently large sends a rescaled copy $n^q f$ of every admissible
    polynomial into this subfamily, so the retained subfamily generates the same pointwise
    fields and compositum over every number field $K$.

    This subfamily contains every translate $X+N$ with $N\ge3$.
    Indeed, $N-1\le |N+\xi|\le N+1$ for $\xi\in\mu_q^*$ and $N+1\le(N-1)^2$.
    For $w=q\theta_q(X+N)(\zeta_q)$ we have $d\le\varphi(q)\le S_q$, whence
    \[
      \begin{aligned}
        m_{\min}(w)&\ge(N-1)^{S_q}\ge 2^{\varphi(q)}\ge\max(2,d),\\
        m_{\max}(w)&\le(N+1)^{S_q}\le(N-1)^{2S_q}\le m_{\min}(w)^2.
      \end{aligned}
    \]
    Together with~(1), this shows that the weight criterion in
    Proposition~\ref{prop:weight-holomorphic-rigidity}(a) still applies.

    Holomorphic uniqueness fails. Let $W$ denote the set of all algebraic
    integers satisfying both bounds. For $w\in W$ with $|w|\le R$ we have
    $d\le R$ and $m_{\max}(w)\le R^2$, bounding the coefficients of the
    monic minimal polynomial of $w$. Hence $W$ is locally finite.
    For any injection $j\colon W\hook\Z_{>0}$ and $\lambda\in\C$ put
    \[
      \begin{aligned}
        P(w)&\coloneqq\prod_{u\in W}\left(1-(w/u)^{j(u)}\right),\\
        H_\lambda(z,w)&\coloneqq
          \Exp(z,w)\,\exp\bigl(\lambda(z-1)(w-1)P(z)P(w)\bigr).
      \end{aligned}
    \]
    On $|w|\le R$ we have $|(w/u)^{j(u)}|\le 2^{-j(u)}$ for $|u|\ge2R$,
    excluding only finitely many $u$. Thus the product converges locally
    uniformly to an entire function with $P(0)=1$ and $P|_W=0$.
    The $H_\lambda$ are symmetric, nowhere vanishing and holomorphic on
    $\iu\C^-\times\iu\C^-$. They agree with $\Exp$ at all retained pairs
    and whenever either argument is $1$. If $H_\lambda=H_\mu$, local
    injectivity of $\exp$ at $0$ gives $(\lambda-\mu)(z-1)^2P(z)^2=0$
    on the diagonal near $1$. The identity theorem and $P(0)=1$ give
    $\lambda=\mu$.

  \item Restrict the family in~(2) further. When $q=p$ is an odd prime
    and the polynomial $f$ itself belongs to $\Z[X]$, require
    \[
      N\coloneqq\Norm_{\Q(\zeta_p)/\Q}\bigl(f(\zeta_p)\bigr)\in(\Q^\times)^p.
    \]
    For any such input in~(2), $N$ is a positive integer since its factors
    occur in nonzero conjugate pairs. Replacing $f$ by $Nf$ gives norm
    $N^{p-1}N=N^p$. Since $S_p=p(p-1)/2$, this multiplies the radicand
    by $N^{S_p}$ and the value of $\Exp$ by $N^{(p-1)/2}$. Admissibility,
    both bounds and the field generated by each value over $K$ are preserved.
    The $H_\lambda$ still agree at all retained pairs.

    For each prime power $q$ and each $q$-admissible $f\in\Z[X]$, choose
    $k\in\Z_{>0}$ such that $kf$ is retained. By~(2), every $n^q kf$ with
    $n\in\Z_{>0}$ still satisfies both bounds, and when $q=p$ is an odd prime
    the norm is multiplied by $n^{p(p-1)}$. Any Laurent polynomial vanishing
    on the retained tuples therefore vanishes at $(t f(\xi))_{\xi\in\mu_q^*}$
    for infinitely many $t=n^q k$, hence also at $t=1$, proving Zariski
    density by~(1).

    Over $\Q$ the weights $a_s=1$ now pass the restricted test at every
    odd prime $p$. The resulting product is the norm, whose $p$-th roots
    all lie in $\Q(\zeta_p)$. Yet $s a_s=s$ is nonconstant modulo $p$,
    so the weights fail the criterion in Proposition~\ref{prop:weight-holomorphic-rigidity}(a)(iii).
\end{enumerate}
\end{example}

\section{The cyclic covers associated with \texorpdfstring{$\Exp$}{Exp}}\label{sec:covers}

\subsection{Finite monodromy and roots of unity}

Fix an integer $q \ge 2$. For $z\in\C^\times$, choose a path from $(1,1)$ to $(z,1)$ in
$\C^\times\times\set{1}$. Its homotopy class relative to the endpoints amounts to a choice
of $x\in\C$ with $\mathrm{e}^{2\pi\iu x}=z$. This determines the germ
$\Exp_x(z,-)$ at $w=1$ on the slice $\set{z}\times\C^\times$, normalized to take the value $1$ there.
Analytic
continuation along the positively oriented generator of $\pi_1(\set{z}\times\C^\times, (z,1))$
around $w = 0$ lifts to $y \mapsto y + 1$ and multiplies the germ by $z$, independently of
the chosen path to $(z,1)$. Define the coprime central submonoid
\[
  \Psi_{q'}
  \coloneqq \scomp{\psi_u \in \Cent\bigl(\End(\Gamma_{\Exp})\bigr)}{u \in \Z_{>0},\ \gcd(u,q) = 1},
\]
which restricts to a monoid of self-maps
\[
  \psi_u\colon \mu_q^*(\C) \times \C^\times \longrightarrow \mu_q^*(\C) \times \C^\times,
  \qquad \psi_u(\xi, w) = (\xi^u, w^u),
\]
permuting the basepoint slice $\mu_q^*(\C) \times \set{1}$.

Define the category $\Psi_{q'}\text{-}\Cov_*(\mu_q^*(\C) \times \C^\times)$ as follows. An object is a
tuple $(p\colon E \to \mu_q^*(\C)\times\C^\times,\, A,\, \sigma,\,
(\widetilde{\psi}_u)_{\psi_u\in\Psi_{q'}})$ in which $A$ is a discrete group (not necessarily
finite or abelian), $p$ is a covering map equipped with a continuous, simply transitive
fibrewise left $A$-action, $\sigma\colon \mu_q^*(\C)\times\set{1} \to E$ is a continuous
section over $\mu_q^*(\C)\times\set{1}$, and $(\widetilde{\psi}_u)_{\psi_u\in\Psi_{q'}}$
is a monoid action of $\Psi_{q'}$ on $E$ by continuous maps lifting the $\Psi_{q'}$-action
on $\mu_q^*(\C)\times\C^\times$, satisfying
$\widetilde{\psi}_u(\sigma(\xi,1)) = \sigma(\xi^u, 1)$ and commuting with the left $A$-action. A
morphism $(E, A, \sigma, \widetilde{\psi}) \to (E', A', \sigma', \widetilde{\psi}')$ is a pair
$(F, \alpha)$ consisting of a group homomorphism $\alpha\colon A \to A'$ and a continuous map
$F\colon E \to E'$ over $\mu_q^*(\C)\times\C^\times$ satisfying $F \circ \sigma = \sigma'$,
$F(g \cdot e) = \alpha(g) \cdot F(e)$, and
$F \circ \widetilde{\psi}_u = \widetilde{\psi}'_u \circ F$.

Let $\mc E_q \to \mu_q^*(\C) \times \C^\times$ be the pointed $\Z/q\Z$-torsor
\[
  \mc E_q \coloneqq \scomp{(\xi, w, Y) \in \mu_q^*(\C) \times \C^\times \times \C^\times}{Y^q = w},
\]
equipped with the basepoint section, left $\Z/q\Z$-action, and $\Psi_{q'}$-action given by
\[
  \begin{aligned}
    \sigma_0\colon \mu_q^*(\C) \times \set{1} &\longrightarrow \mc E_q,
      &\qquad \sigma_0(\xi, 1) &\coloneqq (\xi, 1, 1), \\
    (c \bmod q) \cdot (\xi, w, Y) &\coloneqq (\xi, w, \xi^c Y), \\
    \widetilde{\psi}_u\colon \mc E_q &\longrightarrow \mc E_q,
      &\qquad \widetilde{\psi}_u(\xi, w, Y) &\coloneqq (\xi^u, w^u, Y^u).
  \end{aligned}
\]
On $\mu_q^*=\Spec\Q[\zeta_q]$ the universal primitive root $\mathbf{x}$ is
the image of $X\bmod\Phi_q$ under $X\mapsto\zeta_q$. Define the finite
\'etale cover over $\Q$
\[
  \mc E_q^{\alg}
  \coloneqq \Spec\bigl(\Q[\zeta_q,W,W^{-1},Y]/(Y^q-W)\bigr)
  \longrightarrow \mu_q^* \times \mathbb{G}_{\mathrm{m},\Q},
\]
with $\Q$-rational section, left $\Z/q\Z$-torsor action, and $\Psi_{q'}$-endomorphisms given by
\[
  \begin{aligned}
    \sigma^{\alg}\colon \mu_q^* \times \set{1} &\longrightarrow \mc E_q^{\alg},
      &\qquad \sigma^{\alg}(\mathbf{x}, 1) &= (\mathbf{x}, 1, 1), \\
    (c \bmod q) \cdot (\mathbf{x}, W, Y) &= (\mathbf{x}, W, \mathbf{x}^c Y), \\
    \widetilde{\psi}_u^{\alg}\colon \mc E_q^{\alg} &\longrightarrow \mc E_q^{\alg},
      &\qquad \widetilde{\psi}_u^{\alg}(\mathbf{x}, W, Y) &= (\mathbf{x}^u, W^u, Y^u).
  \end{aligned}
\]

\begin{theorem}\label{thm:slice-torsor}
\begin{enumerate}[(a)]
  \item For $z \in \C^\times$, the one-variable analytic continuation of $\Exp$ along the slice
    $\set{z} \times \C^\times$ from $(z,1)$ has finite branch count~$q$ if and only if
    $z \in \mu_q^*(\C)$, and the resulting slicewise Riemann surface over
    $\mu_q^*(\C) \times \C^\times$ is canonically isomorphic as a pointed covering space to
    $\mc E_q \to \mu_q^*(\C) \times \C^\times$.
  \item The object $\mc E_q$ (with structure group $\Z/q\Z$) is the unique initial object of
    $\Psi_{q'}\text{-}\Cov_*(\mu_q^*(\C) \times \C^\times)$ up to unique isomorphism; on each slice
    $\xi = \zeta_q^s$ ($\gcd(s,q) = 1$), the positively oriented loop around $w = 0$ acts on
    $\mc E_q$ by $+s^{-1} \bmod q \in \Z/q\Z$.
  \item The pointed finite \'etale $\Z/q\Z$-torsor
    $\mc E_q^{\alg} \to \mu_q^* \times \mathbb{G}_{\mathrm{m},\Q}$ is the unique $\Q$-algebraization of
    $\mc E_q$ admitting a $\Q$-rational section over $\mu_q^* \times \set{1}$, and its
    $\Psi_{q'}$-action is uniquely defined over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Iterating the positive loop around $w = 0$ on $\set{z}\times\C^\times$ multiplies $\Exp_x(z,-)$
by $z^n$ ($n \in \Z$). Constant multiples of a nonvanishing germ are distinct if and only if the
constants are distinct, so the germ has finite branch count~$q$ if and only if $z$ has
multiplicative order~$q$ in $\C^\times$, that is, $z \in \mu_q^*(\C)$. On the slice
$\xi = \zeta_q^s \in \mu_q^*(\C)$ ($\gcd(s,q) = 1$) with $x_s = s/q$, the continuation branches
$Z = \Exp_{x_s}(\xi, w)$ satisfy $Z^q = w^s$ with basepoint $Z = 1$ over $w = 1$. Choosing
$b, d \in \Z$ with $s b + q d = 1$, the maps $(\xi, w, Y) \mapsto (\xi, w, Y^s)$ and
$(\xi, w, Z) \mapsto (\xi, w, Z^b w^d)$ are mutually inverse biholomorphic isomorphisms of pointed
covering spaces over $\set{\xi}\times\C^\times$.

(b) On the slice at $\xi$ use the chosen point to identify the fibre
over $1$ with the group $A$. Since the left $A$-action is continuous,
transport around the positive loop is right multiplication by some
$m(\xi)\in A$. By the classification of coverings of $\C^\times$, these
elements determine the pointed torsor up to unique pointed isomorphism.
Indeed, a homomorphism $\alpha\colon A\to A'$ induces a unique pointed
equivariant map precisely when it intertwines the monodromies, that is,
when $\alpha(m(\xi))=m'(\xi)$ on every slice.

Pullback along $\psi_u$ replaces this monodromy by $m(\xi^u)^u$.
Hence the required lifts exist precisely when
\[
 m(\xi^u)^u=m(\xi)\qquad(\psi_u\in\Psi_{q'}).
\]
Their uniqueness gives the monoid law. Taking $u=1+q$ gives
$m(\xi)^q=1$. Taking $\xi=\zeta_q$ and $u=s$ prime to $q$ then gives
\[
 m(\zeta_q^s)=m(\zeta_q)^{s^{-1}},
\]
where $s^{-1}$ is taken modulo $q$. Conversely this formula satisfies
all the relations for any choice of $m(\zeta_q)$ killed by $q$.

Thus the category is equivalent to the category of groups under
$\Z/q\Z$, by sending a cover to the homomorphism $1\mapsto m(\zeta_q)$.
For $\mc E_q$ the given lifts commute with the action since
$(\xi^cY)^u=(\xi^u)^cY^u$. The positive loop lifts from $Y=1$ to
$Y=\zeta_q$, so $m(\zeta_q)=1\bmod q$. This gives the identity
homomorphism, the initial object.

(c) The equations give the required analytification. We use the following descent
argument here and in Theorems~\ref{thm:universal-cover} and~\ref{thm:abelian-fibres}.
Let $Y,Z$ be finite \'etale covers of a variety over a subfield $k\subset\C$.
Fix the image of one $\overline k$-point on each geometric connected component
of $Y$, with these assignments $G_k$-equivariant. An analytic map of covers with these
values descends uniquely to $k$. Indeed, by Riemann existence
\cite[Exp.~XII, Thm.~5.1, pp.~332--333]{SGA1} its graph is algebraic over $\C$.
It is open and closed in the fibre product, hence defined over $\overline k$ by
invariance of connected components \cite[\stacktag{0363}]{stacks-project}. Its
projection to the source is an isomorphism by faithful flatness. A lift is
determined on each connected component by one value, so its Galois conjugates
agree and the map descends.

Apply this to a pointed analytic isomorphism from $\mc E_q$ to any other
algebraization, using the points $(\xi,1,1)$. The isomorphism respects the actions
and the lifts since it does so after analytification.
\end{proof}

\subsection{Three constructions of the cyclic cover \texorpdfstring{$\pi_q$}{\unichar{960}\_q}}

For $q > 2$ one has $\mu_q^*(\Q) = \varnothing$, so $\mc E_q^{\alg}$ cannot be pulled back to a
$\Q$-rational slice of $\mu_q^*$. Weil restriction along the finite \'etale
map $p\colon\mu_q^*\to\Spec\Q$ gives the $\varphi(q)$-dimensional torus of
the introduction. On any $\Q$-algebra $A$ it has the functorial description
\[
  \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(A)=(A[X]/\Phi_q)^\times.
\]
Each $\psi_u \in \Psi_{q'}$ induces a $\Q$-torus endomorphism
$\psi_u\colon \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ characterized on geometric points by
$(\psi_u(f))(\xi^u) = f(\xi)^u$ ($\xi \in \mu_q^*$). Put
$(\Z/q\Z)^{\mu_q^*} \coloneqq \Res_{\mu_q^*/\Q}(\Z/q\Z)$, which identifies canonically over $\Q$
with the $q$-torsion subgroup scheme $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[q] = \Res_{\mu_q^*/\Q}(\mu_q)$ via the
isomorphism $\underline{\Z/q\Z}_{\mu_q^*} \xrightarrow{\sim} \mu_{q,\mu_q^*}$ sending
$1 \mapsto \mathbf{x}$ on $\mu_q^*$. Define the canonical \emph{trace map}
\[
  \tr_q\colon (\Z/q\Z)^{\mu_q^*} \surj \Z/q\Z,
  \qquad (c_\xi)_{\xi \in \mu_q^*} \longmapsto \sum_{\xi \in \mu_q^*} c_\xi,
\]
and let $[q]$ induce the isogeny
\[
  \pi_q\colon\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}\coloneqq\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}/\ker(\tr_q)
     \longrightarrow\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}.
\]
Let $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_f$ denote the fibre of $\pi_q$ over $f$.

The $S$-points of $\Res_{\mu_q^*/\Q}\mc E_q^{\alg}$ are the morphisms
$S\times_\Q\mu_q^*\to\mc E_q^{\alg}$ over $\mu_q^*$.
Its analytification is the product of the root covers on the individual
slices, over $(\C^\times)^{\mu_q^*(\C)}$.
Let
$\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}) = \bigoplus_{\xi \in \mu_q^*} \Z e_\xi$ denote the character lattice of
$\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$, where $e_\xi(f) = f(\xi)$ and $g \cdot e_\xi = e_{g\xi}$ for $g \in G_{\Q}$.
Recalling from Section~\ref{sec:kernel} the Stickelberger element
$\theta_q = \sum_{a \in (\Z/q\Z)^\times} \fpart{a/q}\,\sigma_a^{-1} \in
\Q[(\Z/q\Z)^\times]$, the pullback of $e_\eta$ ($\eta \in \mu_q^*$) along the torus endomorphism
$q\theta_q\colon \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ is
\begin{gather*}
  (q\theta_q)^* e_\eta
  = \sum_{a \in (\Z/q\Z)^\times} q\fpart{a/q}\,e_{\sigma_a^{-1}(\eta)}
   \in \Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}),
  \\
  \theta_q^* e_\eta \coloneqq \frac{1}{q}(q\theta_q)^* e_\eta
   \in \Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}) \otimes_{\Z} \Q.
\end{gather*}
Morphisms between pointed covering spaces of $((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^{\an},1)$
are basepoint-preserving covering maps over $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^{\an}$.

\begin{theorem}\label{thm:universal-cover}
The pointed finite \'etale $\Z/q\Z$-torsor $\pi_q\colon \widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$
over $\Q$ arises canonically from three equivalent constructions:
\begin{enumerate}[(i)]
  \item the pushout of the $(\Z/q\Z)^{\mu_q^*}$-torsor obtained by Weil restriction
    $\Res_{\mu_q^*/\Q}\mc E_q^{\alg} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ along the trace map
    $\tr_q\colon (\Z/q\Z)^{\mu_q^*} \surj \Z/q\Z$;
  \item the unique pointed $\Q$-algebraization of the initial object in the category of pointed
    connected covering spaces of $((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^{\an}, 1)$ admitting
    pointed lifts of every $\psi_u\in\Psi_{q'}$ commuting with all deck transformations;
  \item the isogeny of $\Q$-tori dual to the $G_{\Q}$-stable overlattice
    $\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}) + \Z \cdot \theta_q^* e_{\zeta_q} \subset
    \Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}) \otimes_{\Z} \Q$ defined by the Cartier dual
    \[
      \begin{aligned}
        \tr_q^\vee\colon \mu_q = (\Z/q\Z)^\vee &\hook (\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[q])^\vee =
          \Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})/q\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}), \\
        \eta &\longmapsto \bigl[(q\theta_q)^* e_\eta\bigr] \bmod q\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})
          \qquad (\eta \in \mu_q^*).
      \end{aligned}
    \]
\end{enumerate}
For a field $K$ of characteristic zero and $f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, the fibre over $f$
is represented by functions $T$ on $\mu_q^*$ with values in
$\mathbb G_{\mathrm m}$ satisfying
\[
  \frac{T^u}{\sigma_u(T)}=(u-\sigma_u)\theta_q(f)
  \qquad (u>0,\ \gcd(u,q)=1).
\]
It suffices to take $u=1+q$ and positive representatives of generators of
$(\Z/q\Z)^\times$. After adjoining $\eta\in\mu_q^*$, evaluation $t=T(\eta)$ gives
\[
  t^q=q\theta_q(f)(\eta)
     =\prod_{a\in(\Z/q\Z)^\times}f\bigl(\sigma_a^{-1}(\eta)\bigr)^{q\fpart{a/q}},
  \qquad m\cdot t=\eta^m t .
\]
\end{theorem}

\begin{proof}
For (i), a section above $f$ is exactly a function $r$ on the primitive roots
with $r^q=f$. Thus Weil restriction gives the Kummer cover $[q]$ of the torus
\cite[\stacktag{03PK}]{stacks-project}. Over $\overline{\Q}$ its action is
$(c\cdot r)(\xi)=\xi^{c_\xi}r(\xi)$. Pushing out along $\tr_q$ amounts to
dividing by $\ker(\tr_q)$.

For (ii), the fundamental group of $(\C^\times)^{\mu_q^*(\C)}$ at $1$ is free abelian on the
loops $\ell_\xi$ ($\xi\in\mu_q^*(\C)$) winding once counterclockwise in the $\xi$-factor and
constant in the remaining factors, and $(\psi_u)_*\ell_\xi=u\ell_{\xi^u}$. A connected
pointed cover corresponds to a quotient of this group, and pointed covering maps from a
connected cover are unique. A pointed lift commuting with deck transformations exists precisely
when the quotient map is unchanged by $(\psi_u)_*$. Thus the images of the $\ell_\xi$ satisfy the
relations of Theorem~\ref{thm:slice-torsor}(b). Their universal quotient sends
$\ell_{\zeta_q^s}$ to $s^{-1}\bmod q$, making the corresponding cover initial; this agrees with
the monodromy of (i) since $\ell_{\zeta_q^s}$ winds only in the $\zeta_q^s$-factor. The pointed
descent argument in Theorem~\ref{thm:slice-torsor}(c) gives uniqueness over $\Q$.

For (iii), put $T=q\theta_q(r)$. Since $\sigma_a^{-1}(\eta)^{q\fpart{a/q}}=\eta$
for each primitive root $\eta$, we have
\[
  q\theta_q(c\cdot r)(\eta)=\eta^{\tr_q(c)}T(\eta).
\]
Thus $T$ descends to the quotient. On $q$-torsion the same identity says exactly
that $\tr_q^\vee(\eta)=[(q\theta_q)^*e_\eta]$. Put $X=\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})$.
Under $q^{-1}X/X\simeq X/qX$, the characters of the intermediate torus modulo
$X$ are the annihilator of $\ker(\tr_q)$, namely $\tr_q^\vee(\mu_q)$.
Taking $\eta=\zeta_q$ gives the asserted lattice.

The coefficient of $\sigma_a^{-1}$ in $(u-\sigma_u)\theta_q$ is
$u\fpart{a/q}-\fpart{ua/q}=\lfloor u\fpart{a/q}\rfloor$. Hence the operator
is integral and applying it to $r^q=f$ gives the displayed equations for $T$.
To prove sufficiency, choose $r$ and $\eta$ \'etale locally. Divide any solution
by $q\theta_q(r)$ and call the ratio $\lambda$. The equation for $1+q$ gives
$\lambda^q=1$. The others give $\lambda(\xi^u)=\lambda(\xi)^u$ on generators,
hence on all units modulo $q$. Writing $\lambda(\eta)=\eta^m$ for a unique locally
constant $m\in\Z/q\Z$ therefore gives $\lambda(\xi)=\xi^m$ for every $\xi$.
The solution comes from the unique translate $m\cdot[r]$ of the class of $r$,
so the local inverses glue. In particular evaluation at $\eta$ identifies the
fibre with the stated root torsor. This argument works over any base on which
$q$ is invertible.
\end{proof}

For example, the fibre over $1$ for $q=3$ has three rational points over
$\Q$. The equation $t^3=1$ alone has only one. Evaluation at a primitive
root gives the latter presentation over $\Q(\zeta_3)$.

\subsection{Descent of the cyclic cover to quotient tori}

By a \emph{quotient map} we mean a surjective homomorphism
$\pi'\colon \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}\surj T'$ of $\Q$-tori with connected kernel.
A morphism from $\pi'_1$ to $\pi'_2$ is a homomorphism $h$ of their targets such that
$\pi'_2=h\circ\pi'_1$. We identify isomorphic quotient maps.
The cover of Theorem~\ref{thm:universal-cover} \emph{descends} along $\pi'$ if it is
isomorphic over $\Q$, as a pointed $\Z/q\Z$-torsor, to the pullback along $\pi'$
of a pointed finite \'etale $\Z/q\Z$-torsor over $T'$.
Let $\operatorname{rad}\colon \Z_{>0} \to \Z_{>0}$ and $\omega\colon \Z_{>0} \to \Z_{\ge 0}$
denote the functions assigning to each integer $n \ge 1$ the product and the number of
its distinct prime divisors, respectively. For a
cyclic Galois extension $L/k$ of degree $m \ge 1$ with Galois group $C_m$, define the
$\varphi(m)$-dimensional \emph{Voskresenski\u\i{} cyclotomic torus} over $k$ by
\[
  T_m(L/k)
  \coloneqq \bigcap_{\substack{\ell \text{ prime}\\ \ell \mid m}}
  \ker\!\left(\Norm_{L/L^{C_\ell}}\colon \Res_{L/k}\mathbb{G}_{\mathrm{m}}
  \longrightarrow \Res_{L^{C_\ell}/k}\mathbb{G}_{\mathrm{m}}\right),
\]
understood as $\mathbb{G}_{\mathrm{m},k}$ when $m = 1$. For any $k$-torus $T$, denote its cocharacter lattice
by $\Char_*(T) \coloneqq \operatorname{Hom}_{\Z}(\Char^*(T), \Z)$ and its Voskresenski\u\i{} flasque
class by $[\Char^*(T)]^{\fl}$ \cite[Ch.~II, \S4.6]{Vos98}. The realization of $T_m(L/k)$ as an
intersection of norm kernels is classical \cite[Thm.~5.8(i) and Rem.~5.11]{MRS07}; see also
\cite[Thm.~2.15, Prop.~3.4, and \S5.2]{Suw17} for the sculpture and Kummer isogeny problems on
Weil restrictions. Here the pointed $\Z/q\Z$-torsor $\pi_q$ is fixed in advance, and we classify
all quotient maps with connected kernel along which $\pi_q$ descends.

Now fix a prime power $q = p^r$. When $p$ is odd, $\Gal(\Q(\zeta_q)/\Q) \cong C_{p-1} \times
C_{p^{r-1}}$ is cyclic of order $p^{r-1}(p-1)$; let $g_{p-1}$ generate its unique subgroup of order
$p - 1$, define $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ to be the quotient $\Q$-torus of $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ whose
saturated character sublattice in $\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})$ is $\ker\Phi_{p-1}(g_{p-1})$, put
$m \coloneqq \operatorname{rad}(p-1)$, and set $E_q \coloneqq \Q(\zeta_q)^{C_m}$ for the unique
subgroup $C_m \le \Gal(\Q(\zeta_q)/\Q)$ of order $m$. When $q = 2^r$ ($r \ge 2$), define the
quotient $\Q$-torus
\[
  (\Res_{\mu_{2^r}^*/\Q}\mathbb{G}_{\mathrm{m}})^- \coloneqq \Res_{\mu_{2^r}^*/\Q}\mathbb{G}_{\mathrm{m}} \big/ \Res_{\Q(\zeta_{2^r}+\zeta_{2^r}^{-1})/\Q}\mathbb{G}_{\mathrm{m}}.
\]
At $q = 7$, define the homomorphism of $\Q$-tori
\[
  \overline{\pi}_7\colon \Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}
  \longrightarrow \Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}},
  \qquad
  \bigl(\overline{\pi}_7(f)\bigr)(\xi) \coloneqq \frac{f(\xi^4)\,f(\xi^6)}{f(\xi^3)\,f(\xi)}
  \quad (\xi \in \mu_7^*),
\]
and for $(u,v) \in \mathbb{A}_{\Q}^2 = \Spec\Q[u,v]$, set
\[
  f_{u,v}(X) \coloneqq 1 + u(X + X^2) + v(X^3 - X - 1) \in \Q[u,v][X].
\]
Since $f_{0,0} = 1$, the class of $f_{u,v}$ modulo $\Phi_7$ defines a point of
$\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}$ on a nonempty principal open subset of
$\mathbb{A}_{\Q}^2$ containing $(0,0)$, and hence a rational map
$(u,v) \mapsto \overline{\pi}_7(f_{u,v})$.

\pagebreak[2]
\begin{theorem}\label{thm:minimal-tori}
\begin{enumerate}[(a)]
  \item Let $q = p^r$ be an odd prime power ($r \ge 1$).
    \begin{enumerate}[(i)]
      \item Let $\pi_{\min}$ be the projection onto
        $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$.
        The cover of Theorem~\ref{thm:universal-cover} descends along a quotient map $\pi'$
        if and only if there is a unique homomorphism $h$ with
        \[
          \pi_{\min}=h\circ\pi'.
        \]
        Thus $\pi_{\min}$ is terminal among these quotient maps. Its target has minimum dimension
        $p^{r-1}\varphi(p-1)$ (strictly less than $\varphi(q)/2$ for every non-Fermat odd prime
        $p$), cocharacter lattice
        $\Char_*(\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}) \cong \Z[\zeta_{p-1}][C_{p^{r-1}}]$.
        The chosen generator $g_{p-1}$ induces a $\Q$-isomorphism
        \[
          \overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \cong \Res_{E_q/\Q}\Bigl(T_m\bigl(\Q(\zeta_q)/E_q\bigr)\Bigr).
        \]
      \item For every odd prime power $q = p^r$, the flasque class
        $[\Char^*(\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}})]^{\fl} = 0$ vanishes, so $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ is
        stably rational and retract rational over $\Q$.
      \item Whenever $\omega(p - 1) \le 2$, that is, $p - 1 = 2^a \ell^b$ with an odd prime
        $\ell$ and integers $a \ge 1$, $b \ge 0$ (covering all odd primes $p \le 29$ and $18$
        of the $24$ odd primes below $100$), $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$
        is $\Q$-rational
        ($\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \cong_{\mathrm{bir}}
        \mathbb{A}_{\Q}^{p^{r-1}\varphi(p-1)}$). At $q = 7$, the homomorphism $\overline{\pi}_7$
        maps $\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}$ onto $T_6(\Q(\zeta_7)/\Q)$ with connected
        kernel and identifies
        $\overline{\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}} \xrightarrow{\sim}
        T_6(\Q(\zeta_7)/\Q)$; the rational map $(u,v) \mapsto \overline{\pi}_7(f_{u,v})$ is a
        $\Q$-birational equivalence $\mathbb{A}_{\Q}^2 \dashrightarrow T_6(\Q(\zeta_7)/\Q)$
        sending $(0,0)$ to $1$; and
        $\pi_7\colon \widetilde{\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}} \to
        \Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}$ arises by pullback along $\overline{\pi}_7$
        from a pointed $\Z/7\Z$-torsor over $T_6(\Q(\zeta_7)/\Q)$ whose fibre over any
        $K$-point $z \in T_6(\Q(\zeta_7)/\Q)(K)$, for a field $K$ of characteristic zero, becomes
        isomorphic after adjoining $\zeta_7$ to
        \[
          S^7 = z(\zeta_7)^2\, z(\zeta_7^2)^3.
        \]
      \item When $\omega(p - 1) \ge 3$, $\Q$-rationality of
        $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$ follows from $E_q$-rationality of
        $T_m(\Q(\zeta_q)/E_q)$ in Voskresenski\u\i{}'s rationality conjecture
        \cite[Ch.~II, \S5.1, p.~61 and \S6.3, p.~71]{Vos98}. At $q = 31$ ($E_{31} = \Q$),
        $\overline{\Res_{\mu_{31}^*/\Q}\mathbb{G}_{\mathrm{m}}} \cong T_{30}(\Q(\zeta_{31})/\Q)$
        has dimension $8$, so its $\Q$-rationality is equivalent to that of
        $T_{30}(\Q(\zeta_{31})/\Q)$.
    \end{enumerate}
  \item Let $q=2^r$ with $r\ge2$ and put $N=q/4$.
    The projection $\pi^-$ onto
    $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^-$ is the unique quotient map
    of minimum target dimension $N$ along which the cover descends.
    Its target is $\Q$-rational. For $q=4$ this projection is terminal.
    For $q\ge8$ no terminal quotient exists. Among the quotient maps $\pi'$
    along which the cover descends but through which $\pi^-$ does not factor,
    the least target dimension is $N+1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $D=\ker\pi'$ and put $M=\pi'^*\Char^*(T')$. Set
$\Gamma_q=\Gal(\Q(\zeta_q)/\Q)\cong(\Z/q\Z)^\times$, with
$\sigma_s(\zeta_q)=\zeta_q^s$. We identify
\[
  X_q\coloneqq\Char^*(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})
  \cong\Z[\Gamma_q],\qquad e_{\zeta_q^s}\longleftrightarrow\sigma_s.
\]
By the contravariant equivalence for tori \cite[Thm.~12.23]{Milne2017},
$M$ is a saturated $\Gamma_q$-sublattice of $X_q$. A morphism of quotient maps
exists precisely when the second lattice is contained in the first, and is then unique.

By Theorem~\ref{thm:universal-cover}(i) the cover is obtained from multiplication
by $q$ by extension of the structure group along $\tr_q$. If the cover descends,
its restriction to $D$ is trivial. A trivialization over $\overline{\Q}$ therefore
gives a map from the source of $[q]\colon D\to D$ to $\Z/q\Z$ under which
translation by $a\in D[q]$ adds $\tr_q(a)$. Since $D$ is connected, the map is
constant, so $\tr_q$ kills $D[q]$. Conversely, in this case $\tr_q$ factors
uniquely through $T'[q]$. Indeed, $\pi'$ is surjective on geometric $q$-torsion,
since the $q$th power of any lift lies in $D$ and has a $q$th root there.
Extend the structure group of $[q]$ on $T'$ along this factor. Applying $\pi'$
to roots gives a pointed equivariant map from the original cover to the pullback,
hence an isomorphism.

Let $\nu_s$ be the cocharacter dual to $e_{\zeta_q^s}$. For $v=\sum_s v_s\nu_s$ put
\[
  \lambda(v)\coloneqq\tr_q(v(\zeta_q))=\sum_s v_s s^{-1}\bmod q,
  \qquad \lambda(\sigma_t v)=t^{-1}\lambda(v).
\]
Indeed, $\zeta_q^{v_s}=(\zeta_q^s)^{v_s s^{-1}}$. Set $x_\theta=(q\theta_q)^*e_{\zeta_q}$. For $v\in\Char_*(D)$
the points $v(\zeta_q)$ exhaust $D[q](\overline{\Q})$. Hence descent is equivalent to
\[
  \lambda(\Char_*(D))=0
  \quad\Longleftrightarrow\quad
  x_\theta\in M+qX_q.
\]
The equivalence follows since $\lambda(v)=\langle x_\theta,v\rangle\bmod q$
and $\Char_*(D)$ is the integral dual of the free group $X_q/M$.

We can compute the entire trace image in the group ring. Put
\[
  I=\operatorname{Ann}_{X_q}(M),\qquad
  \epsilon\colon X_q\longrightarrow\Z/q\Z,\quad\sigma_s\longmapsto s.
\]
Then $\tr_q(D[q])=\epsilon(I)$. Indeed, the pairing taking $a,b$ to the
coefficient of $1$ in $ab$ is unimodular and identifies $\nu_s$ with
$\sigma_s^{-1}$. The orthogonal complement of $M$ is $I$, since $M$ contains
all translates of its elements. Under this identification $\lambda$ is
$\epsilon$. In particular, the cover descends precisely when $\epsilon(I)=0$.

(a) Suppose $p$ is odd. Put $H_{p-1}=\langle g_{p-1}\rangle$ and, for each
prime $\ell\mid m$, set
\[
  h_\ell=g_{p-1}^{(p-1)/\ell},\qquad
  N_\ell=\sum_{i=0}^{\ell-1}h_\ell^i,\qquad
  J=\sum_{\ell\mid m}N_\ell X_q,\qquad
  U=\prod_{\ell\mid m}(1-h_\ell),
\]
where the sum and product defining $J$ and $U$ run over primes.
The reduction of $\epsilon(h_\ell)$ modulo $p$ has order $\ell$, so
$\epsilon(U)$ is a unit and $\epsilon(J)=0$. Multiplication by $U$ gives
\[
  X_q/J\xrightarrow{\ \sim\ } M_{\min}
  \coloneqq\bigcap_{\ell\mid m}\ker N_\ell
  =\ker\Phi_{p-1}(g_{p-1}).
\]
Indeed, on $\Z[C_\ell]$ multiplication by $1-h_\ell$ has kernel $\Z N_\ell$
and image the augmentation ideal, generated by differences of adjacent basis
vectors. Tensor these maps over $\Z$ using $C_m=\prod_{\ell\mid m}C_\ell$,
then sum over the cosets of $C_m$ in $\Gamma_q$. Each augmentation ideal
is a direct summand as an abelian group, so their tensor product is the
intersection of the indicated kernels. The last equality follows over
$\C$ since a character of $H_{p-1}$ is faithful exactly when it is nontrivial
on every subgroup of prime order. Both lattices are saturated.

In particular $\operatorname{Ann}_{X_q}(M_{\min})=J$, so the cover descends
if $M_{\min}\subseteq M$. Conversely, set $\gamma=\sigma_{1+p}$.
It generates $C_{p^{r-1}}$, since the binomial theorem gives
$v_p((1+p)^{p^j}-1)=j+1$ by induction. The rational regular representation
of the cyclic group $\Gamma_q$ has one constituent for each divisor of
its order, by cyclotomic factorization. Those faithful on $H_{p-1}$ have
orders $(p-1)p^j$ for $0\le j<r$. Let $S$ consist of the indices of these
constituents present in $M_{\Q}$. Then
\[
  U\prod_{j\in S}\Phi_{p^j}(\gamma)\in I.
\]
Indeed $U$ kills the constituents unfaithful on $H_{p-1}$, and the remaining
factors kill the others in $M_{\Q}$. Each $\Phi_{p^j}(1+p)$ has valuation
one by the same binomial identity. If any index is missing, the displayed
element therefore has nonzero image under $\epsilon$. Thus descent is
equivalent to $M_{\min}\subseteq M$ by saturation, or equivalently to the
unique factorization $\pi_{\min}=h\circ\pi'$.

The rank of $M_{\min}$ is $[\Gamma_q:C_m]\varphi(m)=p^{r-1}\varphi(p-1)$,
strictly less than $\varphi(q)/2$ when $p-1$ has an odd prime divisor.
Sending $g_{p-1}$ to $\zeta_{p-1}$ and retaining the $p$-part induces a
surjection $X_q/J\to\Z[\zeta_{p-1}][C_{p^{r-1}}]$, hence an isomorphism
by freeness and equality of ranks. The cocharacter lattice is also $X_q/J$.
Indeed, restriction of the standard pairing on $X_q$ to $M_{\min}$ gives a
surjection $X_q\to\operatorname{Hom}_{\Z}(M_{\min},\Z)$ by saturation, with kernel $J$ since
inversion preserves each $N_\ell$.

Finally, the pullbacks of characters under the defining norms of
$T_m(\Q(\zeta_q)/E_q)$ are the translates of $N_\ell$ in $\Z[C_m]$.
Weil restriction repeats these relations on every coset of $C_m$.
The resulting character group is $X_q/J$, which is torsion free.
Thus the intersection of norm kernels is connected, and multiplication
by $U$ gives the asserted isomorphism of tori by duality. This proves (i).

For (ii), let $\varepsilon_\ell\colon P_\ell \coloneqq \Z[C_\ell]\surj\Z$
denote the augmentation and put $I_\ell\coloneqq\ker\varepsilon_\ell$
for each prime $\ell\mid m$. By (i) and $C_m=\prod_{\ell\mid m} C_\ell$,
\[
 \Char^*\bigl(T_m(\Q(\zeta_q)/E_q)\bigr)
 \cong \bigotimes_{\ell\mid m} I_\ell \cong \Z[\zeta_m].
\]
We show by induction that this tensor product is the kernel of a
surjection of permutation lattices. For the empty product take
$\Z\to 0$. Suppose that $M=\bigotimes_{s\mid d,\ s\ \mathrm{prime}} I_s$
is the kernel of such a surjection $\alpha\colon P\surj Q$ for
$C_d$, where $d\mid m$. For a prime $\ell\mid m/d$ we have an exact
sequence of $C_d\times C_\ell$-lattices
\[
 0\longrightarrow M\otimes I_\ell\longrightarrow P\otimes P_\ell
 \longrightarrow (Q\otimes P_\ell)\oplus P\longrightarrow Q
 \longrightarrow 0.
\]
The two middle maps send $x$ to $((\alpha\otimes 1)x,(1\otimes
\varepsilon_\ell)x)$ and $(u,v)$ to $(1\otimes\varepsilon_\ell)u-\alpha v$.
Exactness follows by splitting $\alpha$ and $\varepsilon_\ell$ over $\Z$.
The last surjection splits equivariantly. Indeed, the first summand
lifts $\ell\id_Q$ by tensoring with $\sum_{g\in C_\ell}g$. In the second
summand the negative of the sum of the $C_d$-conjugates of a $\Z$-linear
section of $\alpha$ lifts $d\id_Q$. Since $m$ is squarefree, a B\'ezout
combination gives a section. Adjoining it to the preceding map gives
\[
 0\longrightarrow M\otimes I_\ell\longrightarrow
 (P\otimes P_\ell)\oplus Q\longrightarrow (Q\otimes P_\ell)\oplus P
 \longrightarrow 0,
\]
which completes the induction
(see also \cite[Ch.~II, \S4.7, Thm.~2 and \S5.1, Cor.]{Vos98}).

Inducing from $C_m$ to
$\Gamma_q$ preserves exactness and transitive permutation lattices, so
$[\Char^*(\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}})]^{\fl} = 0$. Dualizing gives a
surjection of quasi-trivial $\Q$-tori onto $\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$
with quasi-trivial kernel; its generic fibre has a rational point by Hilbert's Theorem~90,
giving stable rationality and, by specializing the complementary affine factor at a general
$\Q$-point, retract rationality over $\Q$.

For (iii), put $L \coloneqq \Q(\zeta_q)$ and $k \coloneqq E_q = L^{C_m}$, let
$\tau = \sigma_{-1} \in C_m$ denote the unique involution, and denote $\tau(P)$ by $\bar{P}$.
Identifying functorial $R$-points of $\Res_{L/k}\mathbb{G}_{\mathrm{m}}$ with elements of
$(R \otimes_k L)^\times$ via evaluation at $\zeta_q$, the case $\omega(p - 1) = 1$ ($m = 2$) is
the norm-one torus $T_2(L/k) = \ker(\Norm_{L/k}\colon \Res_{L/k}\mathbb{G}_{\mathrm{m}} \to
\mathbb{G}_{\mathrm{m},k})$, which is $k$-rational via
$u \mapsto (1 + u\zeta_q)/(1 + u\zeta_q^{-1})$ with inverse
$z \mapsto (z - 1)/(\zeta_q - \zeta_q^{-1}z)$. Suppose now that $\omega(p - 1) = 2$, so
$m = 2\ell$ for an odd prime $\ell = 2d + 1$ ($d \ge 1$; compare \cite{Kly89},
\cite[Ch.~II, \S6.3]{Vos98}, and \cite[Thm.~2.1 and Prop.~3.1]{FvG17}). Put
$B \coloneqq L^{C_\ell}$ and $\sigma \coloneqq h_\ell^{-1}$, which generates $C_\ell$, and define
the homomorphism of $k$-tori
\[
  \pi\colon \Res_{L/k}\mathbb{G}_{\mathrm{m}} \longrightarrow T_m(L/k),
  \qquad
  \pi(P) \coloneqq \frac{\sigma(P/\bar{P})}{P/\bar{P}}.
\]
Pulling back the evaluation character at $1\in C_m$ gives the group-ring element
$(\sigma - 1)(1 - \tau) = \sigma U$ in $\Z[C_m]$, whose translates generate the saturated
lattice $U\Z[C_m]$ of (i), so $\pi$ is surjective with connected kernel. Choose $s \in L$ so
that $1, s, \dots, s^d, \bar{s}, \dots, \bar{s}^d$ is a $B$-basis of $L$ (for instance
$s = \zeta_q$, since multiplying by $\zeta_q^d$ gives $1, \zeta_q, \dots, \zeta_q^{2d}$ and
$[B(\zeta_q) : B] = \ell$), and put $W \coloneqq \bigoplus_{j=0}^d B s^j \subset L$. On the
nonempty open subset of $\Res_{B/k}\mathbb{A}_B^d$ containing $0$ where
$P = 1 + \sum_{j=1}^d b_j s^j$ is invertible, define the $k$-rational map
\[
  \phi\colon \Res_{B/k}\mathbb{A}_B^d \dashrightarrow T_m(L/k),
  \qquad
  (b_1, \dots, b_d) \longmapsto \pi\!\left(1 + \sum_{j=1}^d b_j s^j\right).
\]
For $z \in T_m(L/k)$, set
\[
  A(z) \coloneqq \sum_{j=0}^{\ell-1} \prod_{i=0}^{j-1} \sigma^i(z),
\]
where the empty product is $1$. With $r \coloneqq P/\bar{P}$, the $j$-th summand at
$z = \pi(P)$ is $\sigma^j(r)/r$, yielding the trace identity
\[
  A\bigl(\pi(P)\bigr) P = \Tr_{L/B}(P/\bar{P})\,\bar{P}.
\]
For $P\in W$ let $P_0$ denote its constant coefficient. Consider the
$B$-linear map
\[
 W\longrightarrow B\oplus (L/\bar W),\qquad
 P\longmapsto (P_0,A(z)P\bmod\bar W).
\]
At $z=1$ it is an isomorphism since $A(1)=\ell$ and the classes of
$s,\ldots,s^d$ form a basis of $L/\bar W$. Hence on a $k$-open
neighbourhood of $1$ we can recover $P$ by taking the inverse image
of $(1,0)$. Indeed, the determinant over $k$ is nonzero at $1$, and
the trace identity shows that for $z=\pi(P)$ the normalized $P$ is
a solution. Its nonconstant coefficients give a rational left inverse
$\psi$ to $\phi$. Since source and target are geometrically integral
of the same dimension $2d=\varphi(m)$, $\phi$ is dominant and $\psi$
is its birational inverse. Applying $\Res_{k/\Q}$ to a dense open subset isomorphic to one in
$\mathbb{A}_k^{\varphi(m)}$ gives $\Q$-rationality of
$\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}$.

At $q = 7$ ($m = 6$, $k = E_7 = \Q$, $\ell = 3$, $d = 1$), take $g_6 = \sigma_3$, so
$h_3 = \sigma_2$, $\sigma = \sigma_4$, and $\pi$ is $\overline{\pi}_7$, mapping
$\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}$ onto $T_6(\Q(\zeta_7)/\Q)$ with connected kernel and
identifying $\overline{\Res_{\mu_7^*/\Q}\mathbb{G}_{\mathrm{m}}} \xrightarrow{\sim}
T_6(\Q(\zeta_7)/\Q)$. Put $\alpha \coloneqq \zeta_7 + \zeta_7^2 + \zeta_7^4 \in B = \Q(\alpha)
= \Q(\sqrt{-7})$ and $s \coloneqq \alpha - \zeta_7^4 = \zeta_7 + \zeta_7^2$. Since $\zeta_7^4$
has degree $3$ over $B$, the elements $1, \zeta_7^4, \zeta_7^{-4}$ (and hence $1, s, \bar{s}$)
form a $B$-basis of $\Q(\zeta_7)$. Let $\lambda_1$ denote the coefficient
of $s$ in this basis, so that $A(z)P\in\bar W$ amounts to
$\lambda_1(A(z)P)=0$. Because $\alpha s = \zeta_7^3 - \zeta_7 - 1$, writing
$b_1 = u + v\alpha$ gives $1 + b_1 s = f_{u,v}(\zeta_7)$, so $\phi$ is the $\Q$-birational map
$(u,v) \mapsto \overline{\pi}_7(f_{u,v})$ sending $(0,0)$ to $1$; since
$z\,\sigma_4(z) = (\sigma_2(z))^{-1} = \sigma_5(z)$ on $T_6(\Q(\zeta_7)/\Q)$, its rational
inverse is
\[
  A(z) = 1 + z + \sigma_5(z),
  \qquad
  u + v\alpha = -\frac{\lambda_1(A(z))}{\lambda_1(s A(z))}.
\]
Direct expansion verifies the identity
\[
  7\theta_7(f)(\zeta_7)
  = \bigl(\overline{\pi}_7(f)(\zeta_7)\bigr)^2\,\bigl(\overline{\pi}_7(f)(\zeta_7^2)\bigr)^3
    \cdot \bigl(f(\zeta_7^2)\,f(\zeta_7^3)\,f(\zeta_7^6)\bigr)^7,
\]
so the character $z \mapsto z(\zeta_7)^2 z(\zeta_7^2)^3$ on $T_6(\Q(\zeta_7)/\Q)$ pulls back to
$(7\theta_7)^*e_{\zeta_7}$ modulo $7X_7$, and the seventh-power factor takes the value $1$ at
$f = 1$. Since $M_{\min}$ is saturated, pullback is injective modulo $7$, so the lattice
criterion gives the descended pointed $\Z/7\Z$-torsor with fibre equation
$S^7 = z(\zeta_7)^2 z(\zeta_7^2)^3$ after adjoining $\zeta_7$, proving (iii).

For (iv), when $\omega(p - 1) \ge 3$, Weil restriction $\Res_{E_q/\Q}$ carries any
$E_q$-birational equivalence $T_m(\Q(\zeta_q)/E_q) \dashrightarrow
\mathbb{A}_{E_q}^{\varphi(m)}$ to a $\Q$-birational equivalence
$\overline{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \dashrightarrow
\mathbb{A}_{\Q}^{p^{r-1}\varphi(p-1)}$. At $q = 31$, we have $m = 30 = 2 \cdot 3 \cdot 5$ and
$E_{31} = \Q$, so (i) gives
$\overline{\Res_{\mu_{31}^*/\Q}\mathbb{G}_{\mathrm{m}}} \cong T_{30}(\Q(\zeta_{31})/\Q)$ of
dimension $\varphi(30) = 8$ (see~\cite[Ch.~II, \S5.1, p.~61 and \S6.3, p.~71]{Vos98}
and~\cite[Conj.~2.2]{FvG17}).

(b) Let $q=2^r$ with $r\ge2$, $c=\sigma_{-1}$ and $\gamma=\sigma_5$.
Successive squaring gives $5^{2^j}\equiv1+2^{j+2}\mod{2^{j+3}}$ for $j\ge0$.
Thus $\Gamma_q=\langle c\rangle\times\langle\gamma\rangle$ with
$\gamma$ of order $N=2^{r-2}$. Let $V_{\pm,j}$ denote the rational constituent
on which $c$ acts by the indicated sign and $\Phi_{2^j}(\gamma)=0$,
$0\le j\le r-2$. Each occurs once, with dimension $\varphi(2^j)$.
The standard pairing on $X_q$ identifies each with its dual.

Put $L=\Q(\zeta_q)$ and $B_r=L^{\langle c\rangle}$. The kernel of $\pi^-$
is $\Res_{B_r/\Q}\mathbb{G}_{\mathrm{m}}$, whose cocharacters are fixed by $c$.
Their terms cancel in inverse pairs under $\lambda$, so the cover descends.
The character lattice of the quotient retains exactly the negative constituents
over $\Q$. Over $B_r$, division by scalars identifies
$\Res_{L/B_r}\mathbb{G}_{\mathrm{m}}/\mathbb{G}_{\mathrm{m}}$ with the open subset of
the projective line on which the norm is nonzero. Intersecting with an affine
chart and applying Weil restriction gives a dense open in $\mathbb{A}^N_{\Q}$.

For an arbitrary quotient let $D_\pm\in\Z[Z]$ be the products of the
factors $\Phi_{2^j}$ for which $V_{\pm,j}$ occurs in $M_{\Q}$. Put
$d_\pm=\deg D_\pm$ and put $I_-=\{j:V_{-,j}\subseteq M_{\Q}\}$.
For $A,B\in\Z[Z]$ we have
\[
  A(\gamma)+cB(\gamma)\in I
  \quad\Longleftrightarrow\quad D_+\mid A+B,\quad D_-\mid A-B .
\]
Indeed, divisibility over $\Q$ suffices by monic division, and both
$D_\pm$ divide $Z^N-1$. The two polynomials $A+B,A-B$ may be chosen
independently subject only to congruence modulo two. Since
$D_\pm\equiv(Z-1)^{d_\pm}\mod{2}$, the possible differences $A-B$ form the ideal
\[
  (D_-)\cap(2,D_+)
  =D_-\bigl(2,(Z-1)^{\max(d_+-d_-,0)}\bigr).
\]
Now $\epsilon$ evaluates $A-B$ at $5$. Thus $\epsilon(I)$ is generated
modulo $q$ by $D_-(5)$ if $d_+\le d_-$ and by $2D_-(5)$ otherwise.
As $\Phi_1(5)=4$ and $v_2(\Phi_{2^j}(5))=1$ for $j>0$, we obtain
\[
  \tr_q(D[q])=2^v(\Z/q\Z),\qquad
  v=\min\bigl(r,\,2\mathbf{1}_{0\in I_-}
      +\#(I_-\setminus\{0\})+\mathbf{1}_{d_+>d_-}\bigr).
\]

Consequently the cover descends exactly when all negative constituents
are present, or just one $V_{-,j}$ with $j>0$ is missing and $d_+>d_-$.
In the first case the quotient maps to $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})^-$, with
equality in dimension only for $\pi^-$ up to isomorphism. This proves
terminality at $q=4$. In the second case $d_-\ge N/2$, so
$d_-+d_+\ge N+1$.

For $q\ge8$ put $h=\sigma_{q/2-1}$. It sends $\zeta_q$ to $-\zeta_q^{-1}$,
so $E=\Q(\zeta_q-\zeta_q^{-1})=L^{\langle h\rangle}$ by the quadratic
equation for $\zeta_q$ over $E$. Take as kernel the norm-one torus
\[
  D=\ker\bigl(\Norm_{E/\Q}\colon
      \Res_{E/\Q}\mathbb{G}_{\mathrm{m}}\longrightarrow\mathbb{G}_{\mathrm{m}}\bigr).
\]
Its cocharacters are generated by differences of the sums over pairs
$\{\sigma_s,h\sigma_s\}$, represented by $(1+h)(\sigma_s-1)$ in the group ring.
Their images under $\epsilon$ vanish since $\epsilon(1+h)=q/2$ and $s$ is
odd. Thus the cover descends to the quotient of dimension $2N-(N-1)=N+1$.
But $(1+h)(1-c)$ is nonzero and negated by $c$, so $D$ is not contained
in $\ker\pi^-$. A terminal quotient would receive a map from $\pi^-$,
necessarily an isomorphism by minimality and saturation. This contradiction
proves both nonexistence and sharpness. Restricting $\Norm_{L/\Q}$ to
$\Res_{E/\Q}\mathbb{G}_{\mathrm{m}}$ would instead give the square of
$\Norm_{E/\Q}$ and a disconnected kernel.
\end{proof}

\section{Arithmetic of the cyclic covers}
\label{sec:specialization}

\subsection{A criterion for abelian fibres}

Fix a number field $K$ with a fixed complex embedding, and let $q \ge 2$ be an integer. View $\Gal(K(\zeta_q)/K)$ as a subgroup
of $(\Z/q\Z)^\times$ via $\sigma(\zeta_q) = \zeta_q^{k(\sigma)}$, and denote by
$\mu(K(\zeta_q))$ the finite cyclic group of all roots of unity contained in $K(\zeta_q)$, of
order $w_{K,q}\coloneqq\#\mu(K(\zeta_q))$. For any pointed geometrically connected finite \'etale cover
$(Y, y_0) \to ((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{K}, 1)$ over $K$ (where $y_0 \in Y(K)$ lies above $1 \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, with morphisms given by basepoint-preserving $K$-morphisms over $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_K$), let
$\Aut(Y_{\overline{K}} / (\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{\overline{K}})$ denote its geometric deck transformation group. For
each $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ denote by $K(Y_f) \subseteq \overline{K}$ the splitting field over $K$ of the
fibre $Y_f$. Over $\Q$, the equation $v^2 = \prod_{\xi \in \mu_q^*} f(\xi)$ defines the quadratic norm
cover of $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ obtained by extracting a square root of $\Norm_{\mu_q^*/\Q}(f)$,
with base point $v = 1$ over $f = 1$.

\begin{theorem}\label{thm:abelian-fibres}
\begin{enumerate}[(a)]
  \item For any pointed geometrically connected finite \'etale cover
    $(Y, y_0) \to ((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{K}, 1)$ over $K$, the following are equivalent:
    \begin{enumerate}[(i)]
      \item for every $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, the fibre splitting field $K(Y_f)$ lies in $K^{\ab}$;
      \item for every sufficiently large positive integer $n$, the fibre splitting field
        $K(Y_{X+n})$ lies in $K^{\ab}$;
      \item $G_K$ acts trivially on $\Aut(Y_{\overline{K}} / (\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{\overline{K}})$.
    \end{enumerate}
  \item The category of pointed geometrically connected finite \'etale covers of
    $((\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_K,1)$ satisfying \textup{(i)--(iii)} has an initial
    object, whose geometric deck group is canonically
    \[
      \bigl(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[w_{K,q}](\overline K)\bigr)_{G_K}.
    \]
    Choosing one representative of each $\Gal(K(\zeta_q)/K)$-orbit on $\mu_q^*$
    identifies this group with a product of copies of $\mu_{w_{K,q}}$, one for each orbit.
  \item Over $K = \Q$, this initial cover has deck transformation group
    $\Z / \operatorname{lcm}(2, q)\Z$: it coincides with $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$
    when $q$ is even, and with the fibre product over $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ of $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \to \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ and the
    quadratic norm cover $v^2 = \prod_{\xi \in \mu_q^*} f(\xi)$ when $q$ is odd. In particular,
    when $q = p^r$ is a prime power, $(\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}},1) \to (\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}},1)$ is the initial object in the category of pointed
    geometrically connected $p$-power finite \'etale covers of $(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}, 1)$ over $\Q$ satisfying
    \textup{(i)--(iii)}.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $N$ be the degree of $Y$. The fundamental group of the complex torus
is abelian, so its transitive monodromy group on $N$ sheets acts regularly
(all point stabilizers coincide). Thus $[N]$ kills the monodromy and lifts to
$Y$ as a pointed map, defined over $K$ by Theorem~\ref{thm:slice-torsor}(c)
and its descent argument. The translations by $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[N](\overline K)$ that
preserve this lift form a $G_K$-stable subgroup. By the correspondence for
intermediate covers, $Y$ is the quotient by this subgroup and its geometric
deck group $A$ is a $G_K$-equivariant quotient of $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}[N](\overline K)$.
On any fibre $Y_f$ ($f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$)
with a chosen geometric point $y \in Y_f(\overline{K})$, writing $g(y) = b_g \cdot y$ ($b_g \in A$)
shows that $G_K$ acts on $Y_f(\overline{K}) \cong A$ by the affine transformations
\[
  x \longmapsto b_g + g(x) \qquad (x \in A,\ g \in G_K).
\]
Under (iii) these are translations, giving (i), which implies (ii).

Conversely assume (ii). It suffices to find arbitrarily large $n$ for which
the Galois image on $Y_{X+n}$ contains all translations. Indeed, conjugation
by the displayed affine map sends translation by $a$ to translation by $g(a)$,
and the image is abelian for large $n$.

Take $F=K(\mu_{\operatorname{lcm}(N,q)})$. The proof of
Proposition~\ref{prop:weight-holomorphic-rigidity}(a) gives arbitrarily
large $n$ and, for each $\xi\in\mu_q^*$, a prime $\mathfrak P_\xi$ of
$F$ with $v_{\mathfrak P_\xi}(n+\eta)=\delta_{\xi,\eta}$
for all $\eta\in\mu_q^*$.

Choose $r_\xi^N=n+\xi$. Over $F$ the Galois image on the $[N]$-fibre consists
of translations by a subgroup of $(\mu_N)^{\mu_q^*}$. If it were proper,
a nontrivial character would annihilate it, so some monomial
$\prod_\xi r_\xi^{e_\xi}$ with $0\le e_\xi<N$, not all zero, would belong
to $F$. Taking valuations of its $N$-th power gives $N\mid e_\xi$ for every
$\xi$, a contradiction. All translations therefore occur, also on the
quotient $Y_{X+n}$. This proves (iii).

(b) Suppose $G_K$ acts trivially on $A$. The image in $A$ of each factor
$\mu_N$ (indexed by $\xi\in\mu_q^*$) is cyclic, say of order $r$. As a $G_{K(\zeta_q)}$-module this
image is isomorphic to $\mu_r$, by the power map with exponent $N/r$.
Consequently $r\mid w_{K,q}$. Since these images generate $A$, $w_{K,q}$ kills
the monodromy. The argument in (a) now shows that $[w_{K,q}]$ dominates $Y$.

Among the quotients of $[w_{K,q}]$, the largest with trivial action on the deck
group is obtained by dividing the source by the kernel of the projection to
$G_K$-coinvariants. This quotient therefore dominates every such cover, and
pointedness gives uniqueness of the maps, making it initial. On each orbit,
transport every entry to the chosen representative
and multiply. This identifies the coinvariants with one copy of $\mu_{w_{K,q}}$,
with inverse induced by inclusion at the representative. Indeed, the stabilizer
$G_{K(\zeta_q)}$ acts trivially on $\mu_{w_{K,q}}$, so the transport is independent of
the choice of lift.

(c) Over $\Q$ there is one orbit. Since $q\mid w_{\Q,q}$ and
$\Q(\zeta_{w_{\Q,q}})=\Q(\zeta_q)$, equality of the two Euler totients gives
$w_{\Q,q}=\operatorname{lcm}(2,q)$. The trace cover has constant deck group of order
$q$, so it is the initial cover when $q$ is even. For odd $q$, the quadratic norm cover
is geometrically connected since the norm character has exponent one on each basis
character $e_\xi$. Its fibre product with the trace cover is geometrically connected
by coprimality of the degrees and has the full degree $2q$. For $q=p^r$ the
initial cover of $p$-power degree is therefore $\pi_q$ in both cases.
\end{proof}

For $q=3$ over $\Q$, take $f=X+3$. By~\eqref{eq:intro-Dq},
\[
  3\theta_3(f)(\zeta_3)=(3+\zeta_3)(3+\zeta_3^2)^2=7(3+\zeta_3^2).
\]
Both conjugates have real part $35/2>0$. Put $t\coloneqq\Exp(\zeta_3,7(3+\zeta_3^2))$.
Then $t^3=7(3+\zeta_3^2)$ and $t\overline{t}=7$. At the point of the trace fibre
with $T(\zeta_3)=t$, the fibre equations give $T(\zeta_3^2)=7/t=\overline{t}$.
The function $T(\zeta_3)+T(\zeta_3^2)$ is defined over $\Q$ and its value
$x\coloneqq t+7/t$ satisfies
\[
  x^3-21x=t^3+\overline{t}^{\,3}=35.
\]
The cubic is Eisenstein at $7$ with discriminant $63^2$, so the degree-three
fibre algebra is the cyclic cubic field $\Q(x)$. The root $t$ itself
generates $\Q(t)=\Q(x,\zeta_3)$, since $\zeta_3=2-t^3/7$ and $t$ satisfies
$t^2-xt+7=0$. The initial cover of degree~$6$ gives the totally real field $\Q(x,\sqrt7)$.
Thus the two sextic fields have different quadratic subfields.

\subsection{The inverse cyclotomic character in \texorpdfstring{$\mathrm{E}_K$}{E\_K}}

For any root of unity $\eta \in \mu_\infty \setminus \set{1}$ and any $u \in \C^\times$, an
\emph{analytic continuation value} $\Exp_*(\eta, u) \in \C^\times$ denotes the value at $(\eta, u)$
obtained by analytically continuing $\Exp_{(1,1)}$ along a chosen path in $\C^\times \times \C^\times$ from
$(1,1)$ to $(\eta, u)$, that is, $\Exp_*(\eta, u) = \mathrm{e}^{2\pi\iu xy}$ for some $x, y \in \C$ with $\mathrm{e}^{2\pi\iu x} = \eta$
and $\mathrm{e}^{2\pi\iu y} = u$. Fix a number field $K$ with a fixed complex embedding.
We extend the product~\eqref{eq:intro-VK} to all $w\in K(\eta)^\times$ by the same formula
\[
  \mathrm{E}_K(\eta, w)
  = \prod_{\sigma \in \Gal(K(\eta)/K)} \Exp_*\bigl(\sigma^{-1}\eta,\, \sigma w\bigr).
\]
The continuation values are chosen independently at the points of the contragredient orbit
$\scomp{(\sigma^{-1}\eta, \sigma w)}{\sigma \in \Gal(K(\eta)/K)}$.
For an integer $q \ge 2$ and a continuous permutation action
$\rho\colon G_K \to \operatorname{Sym}(\mu_q^*)$, if $E/K$ is a finite Galois extension in
$\overline{K}$ containing $\mu_q$ such that $\rho|_{G_E}$ is trivial, a tuple
$(u_\eta)_{\eta \in \mu_q^*} \in (\ints_E \setminus \set{0})^{\mu_q^*}$ is called
\emph{$\rho$-equivariant} if
\[
  u_{\rho_g(\eta)} = g(u_\eta) \qquad (g \in G_K,\ \eta \in \mu_q^*).
\]

\begin{theorem}\label{thm:contragredient-product}
Let $K$ be a number field with a fixed complex embedding.
\begin{enumerate}[(a)]
  \item For every root of unity $\eta \in \mu_\infty \setminus \set{1}$, every
    $w \in K(\eta)^\times$, and every pointwise choice of continuation branches $\Exp_*$, one has
    $\mathrm{E}_K(\eta, w) \in K^{\ab}$.
    If $\eta = \zeta_q^{s_0} \in \mu_q^*$ ($q \ge 2$, $s_0 \in (\Z/q\Z)^\times$) and $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$
    is the unique unit taking value $\sigma(w)$ at $\sigma(\sigma_{s_0}^{-1}(\zeta_q))$ for
    $\sigma \in \Gal(K(\zeta_q)/K)$ and $1$ outside that orbit, then fixing the first-variable
    logarithm in $(0, 2\pi\iu)$ gives $\mathrm{E}_K(\eta, w)^q = q\theta_q(f)(\zeta_q)$ (so
    $\mathrm{E}_K(\eta, w)$ agrees up to $\mu_q$ with any $q$-th root of $q\theta_q(f)(\zeta_q)$), while
    varying both logarithm branches multiplies $\mathrm{E}_K(\eta, w)$ by an element of $K(\zeta_q)^\times$.
  \item For every pointwise assignment of continuation branches $\Exp_*$,
    \[
      K^{\ab}
      = K\bigl(\mathrm{E}_K(\eta, w) : q\text{ a prime power},\ \eta \in \mu_q^*,\
        w \in \ints_{K(\eta)} \setminus \set{0}\bigr).
    \]
    It suffices to take $\eta=\zeta_q$ for each $q$.
  \item Fix an integer $q \ge 2$, a continuous permutation action
    $\rho\colon G_K \to \operatorname{Sym}(\mu_q^*)$, and a finite Galois extension $E/K$
    containing $\mu_q$ with $\rho|_{G_E}$ trivial. If for every $\rho$-equivariant tuple
    $(u_\eta)_{\eta \in \mu_q^*} \in (\ints_E \setminus \set{0})^{\mu_q^*}$ there exists at least
    one choice of continuation branches $\Exp_*$ such that
    $\prod_{\eta \in \mu_q^*} \Exp_*(\eta, u_\eta) \in K^{\ab}$, then
    \[
      \rho_g(\eta) = g^{-1}(\eta) \qquad (g \in G_K,\ \eta \in \mu_q^*).
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $q \ge 2$ be the multiplicative order of $\eta$, so $\eta = \zeta_q^{s_0}$ for a
unique $s_0 \in (\Z/q\Z)^\times$ and $K(\eta) = K(\zeta_q)$. Since $\Gal(K(\zeta_q)/K)$ acts freely
on $\mu_q^*$, there is a unique $\Gal(K(\zeta_q)/K)$-equivariant tuple on $\mu_q^*$ equal to
$\sigma(w)$ at $\sigma(\sigma_{s_0}^{-1}(\zeta_q))$ for $\sigma \in \Gal(K(\zeta_q)/K)$ and $1$ on
all other orbits, descending to $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$. For each $\sigma \in \Gal(K(\zeta_q)/K)$
with $\sigma(\zeta_q) = \zeta_q^{k(\sigma)}$, let $b_\sigma \in \set{1,\dots,q-1}$ represent
$s_0 k(\sigma)^{-1} \bmod q$, so $\sigma^{-1}\eta = \zeta_q^{b_\sigma}$ and
$\sigma(\sigma_{s_0}^{-1}(\zeta_q)) = \sigma_{b_\sigma}^{-1}(\zeta_q)$. Choosing any
$y_\sigma \in \C$ with $\mathrm{e}^{2\pi\iu y_\sigma} = \sigma(w)$, any continuation branch at
$(\sigma^{-1}\eta, \sigma w)$ has the form
\[
  \exp\!\bigl(2\pi\iu(b_\sigma/q+m_\sigma)(y_\sigma+n_\sigma)\bigr)
  = \exp\bigl(2\pi\iu b_\sigma y_\sigma/q\bigr)
    (\sigma^{-1}\eta)^{n_\sigma}\,(\sigma w)^{m_\sigma}
\]
for $m_\sigma,n_\sigma\in\Z$.
When $m_\sigma = 0$ (first-variable logarithm fixed in $(0, 2\pi\iu)$), the product
\[
  t_0 \coloneqq \prod_{\sigma \in \Gal(K(\zeta_q)/K)}
  \exp\bigl(2\pi\iu b_\sigma y_\sigma/q\bigr)\,(\sigma^{-1}\eta)^{n_\sigma}
\]
satisfies
\[
  t_0^q = \prod_{\sigma \in \Gal(K(\zeta_q)/K)} (\sigma w)^{b_\sigma} = q\theta_q(f)(\zeta_q).
\]
For arbitrary $m_\sigma, n_\sigma \in \Z$, the ratio $\mathrm{E}_K(\eta, w) / t_0 =
\prod_\sigma (\sigma w)^{m_\sigma}$ belongs to $K(\zeta_q)^\times \subseteq K^{\ab}$, and
$t_0 \in K^{\ab}$ by Proposition \ref{prop:weight-holomorphic-rigidity}(a), so
$\mathrm{E}_K(\eta, w) \in K^{\ab}$.

(b) This follows from~\eqref{eq:explicit-generation} and the comparison at each fixed exponent in
the proof of Theorem~\ref{thm:generation}. Of the present theorem only part~(a) enters
that proof.

(c) Fix $\eta_0\in\mu_q^*$. Choose a prime $\mathfrak P$ of $E$ above a
rational prime splitting completely in the normal closure of $E/\Q$,
as in the proof of Proposition~\ref{prop:weight-holomorphic-rigidity}(a).
By the Chinese remainder theorem choose $a\in\ints_E$ with
$v_{\mathfrak P}(a)=1$ and $v_{\sigma\mathfrak P}(a)=0$ for
$1\ne\sigma\in\Gal(E/K)$. Set
\[
 u_\eta\coloneqq
 \prod_{\substack{\sigma\in\Gal(E/K)\\ \rho_\sigma(\eta_0)=\eta}}\sigma(a)
 \qquad(\eta\in\mu_q^*),
\]
with empty product $1$. This tuple is $\rho$-equivariant and satisfies
$v_{g\mathfrak P}(u_\eta)=\delta_{\eta,\rho_g(\eta_0)}$.
For $\eta=\zeta_q^{s_\eta}$ the value $v\in K^{\ab}$ supplied by the
hypothesis satisfies
\[
 v^q\in\Bigl(\prod_\eta u_\eta^{s_\eta}\Bigr)(E^\times)^q .
\]
Thus for $g(\zeta_q)=\zeta_q^k$ the valuation congruence in the proof of
Proposition~\ref{prop:weight-holomorphic-rigidity}(a) gives
$s_{\eta_0}\equiv k s_{\rho_g(\eta_0)}\mod{q}$.
Equivalently, $g(\rho_g(\eta_0))=\eta_0$, as required.
\end{proof}

\begin{example}
Using the direct Galois action $\sigma \mapsto (\sigma\eta, \sigma w)$ instead of the contragredient
action fails already over $K = \Q$ at $q = 5$: for the direct orbit
$\scomp{(\zeta_5^s, 2 + \zeta_5^s)}{s \in (\Z/5\Z)^\times}$, one has $\Phi_5(-2) = 11$, so the four
factors $2 + \zeta_5^s$ generate the four distinct prime ideals of $\Z[\zeta_5]$ above $11$. Thus
$A = \prod_{s=1}^4 (2 + \zeta_5^s)^s$ has valuation tuple $(1, 2, 3, 4)$ above $11$, and under
$g(\zeta_5) = \zeta_5^2$ one finds $v_{\mathfrak{P}_1}(g(A)) = v_{\mathfrak{P}_3}(A) = 3 \not\equiv
2 = 2\,v_{\mathfrak{P}_1}(A) \mod{5}$, so $g(A) \not\equiv A^2 \mod{(\Q(\zeta_5)^\times)^5}$ and no
branch choice produces an abelian number over $\Q$.
\end{example}

\subsection{Frobenius lifts on the integral model}

Let $K$ be a number field with a fixed complex embedding, and let $q \ge 2$ be an integer. Let
\[
  \delta_q\colon \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K) \longrightarrow H^1(K, \Z/q\Z)
  = \operatorname{Hom}_{\mathrm{cont}}(G_K, \Z/q\Z)
\]
denote the connecting homomorphism of the exact sequence
\[
  0\to\Z/q\Z\to\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_{K}
  \xrightarrow{\pi_q}(\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}})_{K}\to1 .
\]
For $\chi\in H^1(K,\Z/q\Z)$ put $L_\chi\coloneqq\overline{K}^{\ker\chi}\subseteq K^{\ab}$.

Over $\ints_K[1/q]$ we again denote the scheme of primitive $q$-th roots
of unity by $\mu_q^*$. It is finite \'etale since $q$ is invertible.
The integral model of the torus is the Weil restriction characterized on
$\ints_K[1/q]$-algebras $A$ by
\[
  \Res_{\mu_q^*/\ints_K[1/q]}\mathbb{G}_{\mathrm{m}}(A)
   = (A[X]/\Phi_q)^\times.
\]
The kernel of the $q$-th power map $[q]$ identifies with
$(\Z/q\Z)^{\mu_q^*}$ via $1\mapsto X\bmod\Phi_q$ on $\mu_q^*$.
Taking the quotient by the kernel of the trace gives
\[
  \pi_q\colon
  \bigl(\Res_{\mu_q^*/\ints_K[1/q]}\mathbb{G}_{\mathrm{m}}\bigr)/\ker(\tr_q)
  \longrightarrow \Res_{\mu_q^*/\ints_K[1/q]}\mathbb{G}_{\mathrm{m}},
  \qquad [f]\longmapsto f^q .
\]
Each $\psi_u\in\Psi_{q'}$ extends to the endomorphism
\[
  \psi_u\colon
  \Res_{\mu_q^*/\ints_K[1/q]}\mathbb{G}_{\mathrm{m}}
  \longrightarrow\Res_{\mu_q^*/\ints_K[1/q]}\mathbb{G}_{\mathrm{m}},
  \qquad f\longmapsto\sigma_u^{-1}(f)^u.
\]
On geometric points this gives $(\psi_u(f))(\xi^u)=f(\xi)^u$.
It commutes with $[q]$ and satisfies $\tr_q(\psi_u(c))=\tr_q(c)$ on the
$q$-torsion, so it induces a $\Z/q\Z$-equivariant lift $\widetilde{\psi}_u$
on the quotient.

For a nonzero prime ideal $\p\nmid q$ of $\ints_K$, put $\F_\p=\ints_K/\p$ and $\Norm\p=\#\F_\p$.
Then $\psi_{\Norm\p}\in\Psi_{q'}$ and $(\Norm\p-\sigma_{\Norm\p})\theta_q$ is
integral by Theorem~\ref{thm:universal-cover}. Let $\Frob_\p$ denote arithmetic
Frobenius at $\p$ on finite abelian extensions unramified there.

\begin{proposition}\label{prop:frobenius-lift}
\begin{enumerate}[(a)]
  \item The morphism $\pi_q$ over $\ints_K[1/q]$ is a pointed finite \'etale
    $\Z/q\Z$-torsor of smooth commutative group schemes extending the cover over $K$.
  \item For every prime ideal $\p\nmid q$ of $\ints_K$, the reductions of
    $\psi_{\Norm\p}$ and $\widetilde{\psi}_{\Norm\p}$ are the relative
    $\Norm\p$-power Frobenius endomorphisms of the torus and its cover over $\F_\p$,
    respectively.
  \item For every prime ideal $\p\nmid q$ of $\ints_K$ and every $f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$
    extending to an $\ints_{K,\p}$-point of the integral model, the extension
    $L_{\delta_q(f)}/K$ is unramified at $\p$. For every prime ideal
    $\mathfrak{P}\mid\p$ of $\ints_{K(\zeta_q)}$ one has
    \[
      \zeta_q^{\Norm\p\,\delta_q(f)(\Frob_\p)}
       \equiv
      (\Norm\p - \sigma_{\Norm\p})\theta_q(f)(\zeta_q)
      \mod{\mathfrak{P}},
    \]
    which uniquely determines $\delta_q(f)(\Frob_\p) \in \Z/q\Z$ without invoking class field
    theory.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Over $\ints_K[1/q]$ the torus splits \'etale locally, and $[q]$ is finite
\'etale surjective since $q$ is invertible. Extension of the structure group
along the surjective trace on the $q$-torsion gives the pointed $\Z/q\Z$-torsor
$\pi_q$, with the image of the identity as base point. Its source is a
commutative group scheme, smooth since it is \'etale over the torus.
The construction commutes with passage to the generic fibre.

(b) Put $u=\Norm\p$ and pick $u^* \in
\Z_{>0}$ with $u u^* \equiv 1 \mod{q}$. For any $\F_\p$-algebra $B$ and any
$g(X) = \sum_j b_j X^j \in (B[X]/\Phi_q)^\times = \Res_{\mu_q^*/\F_\p}\mathbb{G}_{\mathrm{m}}(B)$, raising to the
$\Norm\p$-th power in $B[X]/\Phi_q$ gives
\[
  \psi_{\Norm\p}(g)
  = g\bigl(X^{u^*}\bigr)^{\Norm\p}
  = \sum_j b_j^{\Norm\p} X^{j u^* \Norm\p}
  = \sum_j b_j^{\Norm\p} X^j,
\]
since $X^q = 1$ in $B[X]/\Phi_q$ and $u^*\Norm\p \equiv 1 \mod{q}$. The right-hand side
is precisely the relative $\Norm\p$-power Frobenius endomorphism
of the torus over $\F_\p$ on $B$-points. The corresponding identity
on the quotient follows by precomposing with the quotient map, which is an
epimorphism, and using naturality of Frobenius.

(c) Pulling back $\pi_q$ along $f$ gives a finite \'etale torsor over
$\ints_{K,\p}$, so inertia acts trivially. Choose a geometric point $T$ of
the fibre as in Theorem~\ref{thm:universal-cover} and reduce at a prime above
$\mathfrak P$. All its values on $\mu_q^*$ are units. Frobenius translates the reduced
point by $\delta_q(f)(\Frob_\p)$ and carries $\bar\zeta_q$ to $\bar\zeta_q^u$.
Equivariance of evaluation gives
\[
  \overline T(\bar\zeta_q)^u
  =\bar\zeta_q^{u\,\delta_q(f)(\Frob_\p)}\overline T(\bar\zeta_q^u).
\]
Divide by the last factor and apply the fibre equation for $u$. This proves
the congruence, which determines the character value since reduction is
injective on $\mu_q$ and $u$ is coprime to $q$.
\end{proof}

The unit hypothesis is essential. For $K=\Q$, $q=2$, $f=9$ and $\p=(3)$,
the character is trivial but $(3-\sigma_3)\theta_2(f)(-1)=9$ reduces to zero.

For example, at $K = \Q$, $q = 5$, $f(X) = X + 2$, and $\p = (2)$ ($\Norm\p = 2$), one has
$(2 - \sigma_2)\theta_5 = \sigma_3^{-1} + \sigma_4^{-1} = \sigma_2 + \sigma_4$, so
$(2 - \sigma_2)\theta_5(X + 2)(\zeta_5) = (2 + \zeta_5^2)(2 + \zeta_5^4) =
4 + 2(\zeta_5^2 + \zeta_5^4) + \zeta_5 \equiv \zeta_5 \mod{2}$; Proposition
\ref{prop:frobenius-lift}(c) gives $\zeta_5^{2\,\delta_5(X+2)(\Frob_2)} \equiv \zeta_5 \mod{2}$,
whence $\delta_5(X+2)(\Frob_2) = 3 \bmod 5$ without extracting fifth roots. Assembling these local
Frobenius congruences across primes to prove triviality on principal ray ideals for odd prime
powers~$q$ is a global reciprocity question outside this local lift.

\begin{remark}
If one allows finite linear combinations in addition to the product~\eqref{eq:intro-VK}, analytic continuation
of $\Exp$ and winding numbers recover the bounded-exponent subfield $K^{\ab}[q]$ directly for a
fixed exponent $q \ge 2$ without any dyadic doubling step. For each $a \in K(\zeta_q)^\times$, choosing paths from
$1$ to $\sigma(a)$ ($\sigma \in \Gal(K(\zeta_q)/K)$) gives logarithms $L_\sigma$ and branches
$r_\sigma = \mathrm{e}^{L_\sigma/q} = \Exp_*(\zeta_q, \sigma a)$. Recording all tuples
$d = (d_\sigma) \in \set{0,\dots,q-1}^{\Gal(K(\zeta_q)/K)}$ for which
$\prod_\sigma (\sigma a)^{d_\sigma} = b_d^q$ in $K(\zeta_q)^\times$ along with their integer winding
numbers $j_d = (\sum_\sigma d_\sigma L_\sigma - q\log b_d)/(2\pi\iu) \in \Z$ determines every
multiplicative relation $\prod_\sigma r_\sigma^{d_\sigma} = b_d \zeta_q^{j_d}$ over $K(\zeta_q)$,
determining the Galois group $G$ of $M_a \coloneqq K(\zeta_q)(r_\sigma : \sigma \in
\Gal(K(\zeta_q)/K))$ over $K$. Projecting monomials $\zeta_q^j \prod_\sigma r_\sigma^{d_\sigma}$ by
averaging over $N \coloneqq [G,G]G^q$ yields $M_a^N$, and cyclic Kummer descent
\cite[\stacktag{09I6}]{stacks-project} shows $K^{\ab}[q] = \bigvee_{a \in K(\zeta_q)^\times} M_a^N$.
Requiring single radical evaluations without finite sums is precisely what introduces the
$2$-power norm obstruction studied in Sections
\ref{sec:cycle-inversion}--\ref{sec:dyadic}.
\end{remark}

\section{Realizing characters by specialization}
\label{sec:cycle-inversion}

Sections~\ref{sec:cycle-inversion} and~\ref{sec:self-duality} construct all abelian extensions
of an arbitrary number field $K$ with a fixed complex embedding, without invoking
global Artin reciprocity, the class-field existence theorem, the Chebotarev density theorem, or
$L$-functions. We use the fibre equations to compare characters and show how
to choose an admissible representative of a given character in the image of
$\delta_q$. We then determine this image by inverting the difference
$\psi_{1-2p}-1$ on the subgroup of tuples satisfying $z_{\xi^{-1}}=z_\xi^{-1}$.

\subsection{The connecting homomorphism}

Let $K$ be a number field with a fixed complex embedding, algebraic closure
$\overline{K} \subset \C$, and absolute Galois group $G_K \coloneqq \Gal(\overline{K}/K)$. Fix a
prime power $q=p^r$. We use $\zeta_q=\mathrm{e}^{2\pi\iu/q}\in\mu_q^*(\C)\cap\iu\C^-$
and the logarithm of Section~\ref{sec:kernel}. From
Theorem~\ref{thm:universal-cover}, the universal $\Z/q\Z$-cover sits in a short exact sequence
of commutative $\Q$-group schemes for the \'etale topology,
\begin{equation}\label{eq:uq-ses}
  0 \longrightarrow \Z/q\Z \longrightarrow \widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}} \longrightarrow \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}
  \longrightarrow 1,
\end{equation}
where $\Z/q\Z$ is the constant group scheme and $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}$ is the torus of Section~\ref{sec:covers}.
Over $K$, the group
\[
  \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K) = \bigl(K[X]/\Phi_q\bigr)^\times
\]
consists of classes represented by polynomials $f \in K[X]$ that are nonzero at every
$\xi \in \mu_q^*$. Taking Galois cohomology of~\eqref{eq:uq-ses} yields the \emph{connecting
homomorphism}
\begin{equation}\label{eq:delta-q}
  \delta_q \colon \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K) \longrightarrow H^1(K,\Z/q\Z)
  \coloneqq \operatorname{Hom}_{\mathrm{cont}}(G_K,\Z/q\Z),
\end{equation}
which sends $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ to the class of the fibre $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_{f}$ over
$f$. For any character $\chi \in H^1(K,\Z/q\Z)$, let $L_\chi \coloneqq \overline{K}^{\ker\chi}$
denote the fixed field of $\ker\chi$.

Concretely, the root-extraction torsor $P_f$ over $\Spec K$ has geometric points
consisting of tuples $r = (r_\xi)_{\xi\in\mu_q^*} \in (\overline{K}^\times)^{\mu_q^*}$ with
$r_\xi^q = f(\xi)$, equipped with the Galois action $(gr)_\xi \coloneqq g(r_{g^{-1}\xi})$
(equivalently $(gr)_{g\xi} = g(r_\xi)$) and the $(\Z/q\Z)^{\mu_q^*}$-torsor action
$(a \cdot r)_\xi \coloneqq \xi^{a_\xi} r_\xi$. Writing
\begin{equation}\label{eq:root-labels}
  g(r_\xi) = (g\xi)^{a_\xi(g)}\, r_{g\xi}
  \qquad \bigl(g \in G_K,\ \xi \in \mu_q^*,\ a_\xi(g) \in \Z/q\Z\bigr),
\end{equation}
the pushout $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_{f} = P_f/\ker(\tr_q)$ along the trace map
$\tr_q \colon (\Z/q\Z)^{\mu_q^*} \surj \Z/q\Z$, $(a_\xi)_\xi \mapsto \sum_{\xi\in\mu_q^*} a_\xi$,
satisfies $g[r] = [r] + \delta_q(f)(g)$ with
\begin{equation}\label{eq:delta-q-sum}
  \delta_q(f)(g) = \sum_{\xi\in\mu_q^*} a_\xi(g) \in \Z/q\Z.
\end{equation}
Since $g$ acts by translation by $\delta_q(f)(g)$, the splitting field of
the fibre is $L_{\delta_q(f)}$. Thus
\[
  K_{\pi_q}=\bigvee_{\lambda\in\operatorname{im}\delta_q}L_\lambda .
\]
Recall from Section~\ref{sec:kernel} the integral multiple
$q\theta_q = \sum_{a \in (\Z/q\Z)^\times} q\fpart{a/q}\,\sigma_a^{-1}$ in
$\Z[(\Z/q\Z)^\times]$ of the Stickelberger element, which acts on $\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ by
\begin{equation}\label{eq:D-eta-def}
  q\theta_q(f)(\eta)
  = \prod_{a \in (\Z/q\Z)^\times} f\bigl(\sigma_a^{-1}(\eta)\bigr)^{q\fpart{a/q}}
  \qquad (\eta \in \mu_q^*).
\end{equation}
At $q=2$, one has $\mu_2^* = \{-1\}$, $\Res_{\mu_2^*/\Q}\mathbb{G}_{\mathrm{m}}(K) = K^\times$, $2\theta_2 = \sigma_1^{-1} =
\id$, $2\theta_2(f)(-1) = f(-1)$, and $\delta_2(f) = \kappa_2(f(-1))$, where
$\kappa_2 \colon K^\times \to H^1(K,\Z/2\Z)$ denotes the \emph{quadratic Kummer homomorphism}
defined by $g(\sqrt{c})/\sqrt{c} = (-1)^{\kappa_2(c)(g)}$ for $c \in K^\times$.

\begin{proposition}\label{prop:marked-torsor}
For every $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, there is a canonical $G_K$-equivariant isomorphism
\begin{equation}\label{eq:marked-torsor}
  \begin{aligned}
    \mu_q^* \times \widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_{f}
      &\xrightarrow{\;\sim\;}
      \scomp{(\eta,t) \in \mu_q^* \times \overline{K}^\times}{t^q = q\theta_q(f)(\eta)},\\
    (\eta,[r]) &\longmapsto
      \Bigl(\eta,\ \prod_{a\in(\Z/q\Z)^\times}r_{\sigma_a^{-1}(\eta)}^{q\fpart{a/q}}\Bigr),
  \end{aligned}
\end{equation}
under which the translation action of $c \in \Z/q\Z$ on $\widetilde{\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}}_{f}$ corresponds
to $(\eta, t) \mapsto (\eta, \eta^c t)$. In particular, for every $\eta \in \mu_q^*$ and every
$t \in \overline{K}^\times$ with $t^q = q\theta_q(f)(\eta)$, one has
\begin{equation}\label{eq:marked-field}
  g(t)/t = \eta^{\delta_q(f)(g)} \quad \bigl(g \in G_{K(\zeta_q)}\bigr),
  \qquad K(\zeta_q)(t) = K(\zeta_q) L_{\delta_q(f)} \subseteq K^{\ab},
\end{equation}
and if $f \in \ints_K[X]$, then $t$ is an algebraic integer. Moreover, $\delta_q(f h^q) =
\delta_q(f)$ for all $h \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:marked-torsor} is evaluation at $\eta\in\mu_q^*$
in Theorem~\ref{thm:universal-cover}. For $T=q\theta_q(r)$, equivariance gives
\[
  g\bigl(T(\eta)\bigr)=(gT)(g\eta)
    =(g\eta)^{\delta_q(f)(g)}T(g\eta).
\]
Thus the stabilizer of $(\eta,t)$ is $G_{K(\zeta_q)}\cap\ker\delta_q(f)$,
proving~\eqref{eq:marked-field}. For integral $f$ the exponents
in~\eqref{eq:D-eta-def} are positive, so $t^q$ and hence $t$ are integral.
Finally $\delta_q$ kills $q$-th powers since its target is killed by $q$.
\end{proof}

\medskip\noindent\textbf{Recognizing a given character.}
Let $\chi\in H^1(K,\Z/q\Z)$ and let $M/K$ be any finite Galois extension
containing $K(\zeta_q)L_\chi$. Then $\delta_q(f)=\chi$ if and only if
there is a root $t\in M$ of $t^q=q\theta_q(f)(\zeta_q)$ satisfying
\[
  \tau(t)\,(u-\sigma_u)\theta_q(f)(\zeta_q)
    =\zeta_q^{u\chi(\tau)}t^u
\]
for each generator $\tau$ of $\Gal(M/K)$, where $\tau(\zeta_q)=\zeta_q^u$
and $1\le u<q$. Indeed, by~\eqref{eq:marked-field} the root equation alone
has a solution in $M$ exactly when $\delta_q(f)$ factors through $\Gal(M/K)$.
In that case, applying
the preceding equivariance formula to a lift of $\tau$ and using the fibre
equation for $u$ gives
\[
  \frac{\tau(t)}{t^u}(u-\sigma_u)\theta_q(f)(\zeta_q)
    =\zeta_q^{u\delta_q(f)(\tau)}.
\]
The right side is independent of the root and determines the character
on the generator. In particular, to check whether $\delta_q(f)=\delta_q(g)$ for a fixed $q$,
apply the criterion
to $f/g$ with $\chi=0$ and $M=K(\zeta_q)$, including the equations for the
generators of $\Gal(M/K)$.

For example, over $\Q$ the inputs $1$ and $X^2$ at $q=8$ both give radicand
$1$ at $\zeta_8$. For $X^2$ take $t=1$. At $u=3,7$ the left side is
$\zeta_8^{2(3+5+14)}=-1$ and $\zeta_8^{2(6+20+42)}=1$, respectively.
These two automorphisms generate the group, so $L_{\delta_8(X^2)}=\Q(\sqrt2)$
whereas $\delta_8(1)=0$.

\subsection{Admissibility and the choice of a polynomial}

For $f\in\ints_K[X]$ and $\eta\in\mu_q^*$ put $w=q\theta_q(f)(\eta)$, using
the product~\eqref{eq:D-eta-def} even when a factor vanishes. We call $f$
\emph{admissible at $\eta$} if $\jmath(w)\in\iu\C^-$ for every embedding
$\jmath\colon K(\zeta_q)\hook\C$, and \emph{$q$-admissible} if this holds at
$\zeta_q$. The latter condition makes $\Exp(\zeta_q,q\theta_q(f)(\zeta_q))$
a well-defined $q$-th root in $K^{\ab}$.

\medskip\noindent\textbf{A test for one input.}
Let $m_{w^2}$ be the minimal polynomial of $w^2$ over $\Q$. Then
\[
  f\text{ is admissible at }\eta
  \quad\Longleftrightarrow\quad
  m_{w^2}(x)\ne0\quad\text{for all real }x\le0 .
\]
Indeed, the $\Q$-conjugates of $w$ are closed under complex conjugation, so they
meet the cut precisely when one lies on the imaginary axis. Their squares
give all conjugates of $w^2$ by extension of embeddings. This proves the test,
including $w=0$, and makes it effective by Sturm's theorem.

The choice of primitive root $\eta\in\mu_q^*$ matters. Over $K=\Q(\zeta_{12})$ take
$f=1+\zeta_{12}-\zeta_4(\zeta_{12}-1)X$. Its values at $\zeta_4,-\zeta_4$
are $2\zeta_{12},2$, so the respective values of $4\theta_4(f)$ are $16\zeta_{12}$ and
$16\zeta_4$. Only the first lies in $\iu\C^-$ under every embedding,
since $-16\iu$ is conjugate to $16\zeta_4$. Requiring admissibility at every
$\eta\in\mu_4^*$ would discard this $4$-admissible polynomial.

\medskip\noindent\textbf{Enumerating all inputs.}
Fix $g\in\ints_K[X]$. For one embedding $\jmath$ at each infinite place of
$K(\zeta_q)$ take the coefficientwise real part
\[
  P_\jmath(Z)=\Re\!
    \prod_{a\in(\Z/q\Z)^\times}
    \bigl(Z+\jmath(g(\sigma_a^{-1}(\zeta_q)))\bigr)^{q\fpart{a/q}} .
\]
The exceptional integers $m$ for which $g+m$ fails to be $q$-admissible
are exactly the integer roots of these monic polynomials of degree
$q\varphi(q)/2$. To find them, expand each polynomial in a rational basis
of its coefficient field and take the integer roots of the greatest common
divisor of the resulting rational polynomials.

Choose an integral basis of $K$ beginning with $1$, possible since
$\ints_K/\Z$ is torsion-free. Every polynomial has a unique expression
$g+m+\Phi_q h$ with $g,h\in\ints_K[X]$, $\deg g<\varphi(q)$ and the coefficient of~$1$
in the constant term of $g$ equal to zero. Enumerating these data
by increasing bounds on $q$, $\deg h$, and the coordinates in the integral basis
gives all admissible pairs without repetition. For fixed $q$, if $s$ is
the number of infinite places of $K(\zeta_q)$, the proportion of excluded
remainders in $[-B,B]^{[K:\Q]\varphi(q)}$ is at most
$sq\varphi(q)/(2(2B+1))$, by counting on each line parallel to $1$.

\medskip\noindent\textbf{Keeping the character fixed.}
Addition can change $\delta_q$, as $1$ and $2$ show over $\Q$ at $q=2$.
Multiplication by a $q$-th power lets us both preserve the character
and separate all $\eta\in\mu_q^*$.
Given a primitive integral element $c \in \ints_K$ of $K/\Q$ (taking $c = 0$ when $K = \Q$), a
polynomial $f \in K[X]$ nonzero on $\mu_q^*$, and a positive integer $N$ with
$N^q f \in \ints_K[X]$, we set
\[
  d_q \coloneqq q \sum_{a \in (\Z/q\Z)^\times} q\fpart{a/q}
  = \tfrac12 q^2\varphi(q),\qquad n\coloneqq [K:\Q]\varphi(q),
\]
and put $f_m(X) \coloneqq N^q f\cdot(X + c + m)^q \in \ints_K[X]$ for each $m \in \Z$.

\begin{lemma}\label{lem:admissibility}
There exists an integer $m$ with
\begin{equation}\label{eq:admissibility-bound}
  0 \le m \le d_q n(n-1)
\end{equation}
such that $f_m\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, $\delta_q(f_m)=\delta_q(f)$ and
\[
  \Q\bigl[(q\theta_q(f_m))^2\bigr]=K[X]/\Phi_q.
\]
Then $f_m$ is admissible at every $\eta\in\mu_q^*$. Every root $t$ of
$t^q=q\theta_q(f_m)(\eta)$ is an algebraic integer and satisfies
\begin{equation}\label{eq:mark-separation}
  \Q\Bigl(\bigl(q\theta_q(f_m)(\eta)\bigr)^2\Bigr) = K(\zeta_q),
  \qquad \Q(t) = K(t) = K(\zeta_q) L_{\delta_q(f)} \subseteq K^{\ab}.
\end{equation}
\end{lemma}

\begin{proof}
We separate all the squared values at once. For each embedding
$\jmath\colon K\hook\C$ and each $\eta\in\mu_q^*$ define
\[
  P_{\jmath,\eta}(T) \coloneqq q\theta_q(\jmath f)(\eta)
  \prod_{a \in (\Z/q\Z)^\times}
  \bigl(T + \jmath(c) + \sigma_a^{-1}(\eta)\bigr)^{q^2\fpart{a/q}} \in \C[T],
\]
which has degree $d_q$ and nonzero leading coefficient $q\theta_q(\jmath f)(\eta)$ because any
extension of $\jmath$ to $K(\zeta_q)$ permutes $\mu_q^*$ bijectively. For any
embedding $\widetilde{\jmath} \colon K(\zeta_q) \hook \C$ with $\jmath \coloneqq \widetilde{\jmath}|_K$ and
$\eta' \coloneqq \widetilde{\jmath}(\eta) \in \mu_q^*$, we have
\begin{equation}\label{eq:nu-D-eta}
  \widetilde{\jmath}\bigl(q\theta_q(f_m)(\eta)\bigr) = N^{d_q}\, P_{\jmath,\eta'}(m) \qquad (m \in \Z).
\end{equation}

The $n$ geometric points of $A=K[X]/\Phi_q$ over $\Q$ are exactly the
pairs $(\jmath,\eta)$, with the two entries independent. The distinct roots of
$P_{\jmath,\eta}$ have mean $-\jmath(c)$ minus the mean of the primitive roots.
This recovers $\jmath$ since $\Q(c)=K$. The unique root of multiplicity $q$
is $-\jmath(c)-\eta$, which then recovers $\eta$. Hence the polynomials
$P_{\jmath,\eta}^2$ are pairwise distinct.

Two distinct squares agree for at most $2d_q$ integer arguments, excluding
at most $2d_q\binom n2=d_q n(n-1)$ integers in all. Choose a remaining
$m$ in~\eqref{eq:admissibility-bound}. By~\eqref{eq:nu-D-eta} the images
of $b(m)\coloneqq(q\theta_q(f_m))^2\in A$ are the $n$ distinct numbers
$N^{2d_q}P_{\jmath,\eta}(m)^2$. Indeed, for each $\jmath$ we may fix one
extension $\widetilde{\jmath}$ and vary $\eta$ over all primitive roots.
Any rational polynomial annihilating $b(m)$ vanishes at all $n$ numbers.
Thus $1,b(m),\ldots,b(m)^{n-1}$ form a basis of $A$.

None of the radicands vanishes. For $q>2$ a zero factor would make all
$\varphi(q)>1$ images above the same $\jmath$ vanish. For $q=2$ a zero
would require $\jmath(c)=1-m$, forcing $K=\Q$, where $c=m=0$. A nonzero
purely imaginary radicand would give two different conjugate values with
the same square, also impossible. This proves admissibility at every $\eta\in\mu_q^*$.
The factor $N^q(X+c+m)^q$ is now a $q$-th power in the torus, so the
character is unchanged.
Evaluation at $\eta$ maps $A$ onto $K(\zeta_q)$, generated therefore by
$b(m)(\eta)=t^{2q}$. Proposition~\ref{prop:marked-torsor} now gives
\eqref{eq:mark-separation} and integrality.
\end{proof}

\begin{remark}\label{rem:rational-shifts}
To generate $K(\zeta_q)L_{\delta_q(f)}$ over $K$ rather than over $\Q$, the shifted
polynomials $N^q f\cdot(X + m)^q$ (for $q > 2$) and $N^2 f\cdot(m + N^2 f(-1))^2$ (for $q = 2$) with
$0 \le m \le d_q\bigl([K:\Q]\,\varphi(q)\bigr)^2$ already achieve admissibility for every
$\eta \in \mu_q^*$ and, denoting the resulting polynomial by $f_m$, give
$K\bigl((q\theta_q(f_m)(\eta))^2\bigr) = K(\zeta_q)$,
$K(t) = K(\zeta_q) L_{\delta_q(f)}$. Indeed, for $q > 2$ the distinct root multiplicities of
$q\theta_q(\jmath f)(\eta)\prod_{a \in (\Z/q\Z)^\times}(T+\sigma_a^{-1}(\eta))^{q^2\fpart{a/q}}$
still separate all $\eta$ at each $\jmath$ and prevent identically zero real parts, while for
$q = 2$ the polynomial $N^2 (\jmath f)(-1)(T + N^2 (\jmath f)(-1))^2$ cannot have identically zero
real part because a purely imaginary leading coefficient $N^2 (\jmath f)(-1)$ yields the nonreal
root $-N^2 (\jmath f)(-1)$. Thus for each $\jmath$ the real parts and the
pairwise differences of the squares exclude at most
$d_q\varphi(q)+2d_q\binom{\varphi(q)}2=d_q\varphi(q)^2$ integers.
\end{remark}

\subsection{A norm criterion for realizing a character}

Assume now that $q = p^r > 2$. Define the subgroup of points over
$\overline{K}$ by
\[
  \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^- \coloneqq
  \scomp{z \in (\overline{K}^\times)^{\mu_q^*}}{z_{\xi^{-1}} = z_\xi^{-1}\text{ for all }
  \xi \in \mu_q^*},
\]
with Galois action $(gz)_{g\xi} \coloneqq g(z_\xi)$ for $g \in G_K$. Define the ratio map
and the $G_K$-equivariant diagonal embedding by
\[
  \begin{aligned}
    \pi\colon (\overline{K}^\times)^{\mu_q^*} &\longrightarrow \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-,
      &\qquad (\pi y)_\xi &\coloneqq y_\xi / y_{\xi^{-1}}, \\
    \iota\colon \Z/q\Z &\hook \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-,
      &\qquad \iota(a)_\xi &\coloneqq \xi^a \quad (a \in \Z/q\Z).
  \end{aligned}
\]

By Theorem~\ref{thm:center}, the central endomorphisms $\psi_a \in \Cent(\End(\Gamma_{\Exp}))$
($a \in \Z$, $\gcd(a,q)=1$) act on graphs over $\mu_q^*$ via $(z,w) \mapsto (z^a, w^a)$,
inducing the $G_K$-equivariant endomorphism
$\psi_a\colon (\overline{K}^\times)^{\mu_q^*} \to (\overline{K}^\times)^{\mu_q^*}$ given by
\begin{equation}\label{eq:psi-action}
  (\psi_a y)_{\xi^a} \coloneqq y_\xi^a
  \qquad \bigl(y \in (\overline{K}^\times)^{\mu_q^*},\ \xi \in \mu_q^*\bigr).
\end{equation}
Since $\psi_a$ commutes with inversion $\xi \mapsto \xi^{-1}$ and satisfies
$(\psi_a \iota(c))_{\xi^a} = (\xi^c)^a = (\xi^a)^c = \iota(c)_{\xi^a}$, it preserves
$((\overline{K}^\times)^{\mu_q^*})^-$ and fixes $\iota(\Z/q\Z)$ pointwise. Writing endomorphism
sums of the multiplicative group $((\overline{K}^\times)^{\mu_q^*})^-$ additively and denoting
\[
  [n]\colon \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^- \longrightarrow \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-,
  \qquad y \longmapsto y^n,
\]
consider the difference operator
\[
  \psi_{1-2p} - 1\colon \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^- \longrightarrow \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-,
  \qquad \bigl((\psi_{1-2p} - 1)y\bigr)_{\xi^{1-2p}} = y_\xi^{1-2p} / y_{\xi^{1-2p}}.
\]

To state the norm obstruction uniformly for a prime power $q = p^r > 2$, set
$k \coloneqq 1 - 2p$ and
\[
  (b, \ell) \coloneqq
  \begin{cases}
    \bigl((p-1)/2,\ p^{r-1}\bigr) & (p\text{ odd}),\\
    (1,\ q/4) & (p = 2).
  \end{cases}
\]
In $\Gal(K(\zeta_q)/K)\subseteq(\Z/q\Z)^\times$, the subgroup fixing
$K(\zeta_q+\zeta_q^{-1})$ consists of the elements acting by $1$ or $-1$.
For $h\mid q$ we regard $H^1(K,\Z/h\Z)$ as a subgroup of $H^1(K,\Z/q\Z)$
via $x\bmod h\mapsto(q/h)x\bmod q$. Under the identification
$x\bmod n\mapsto x/n\bmod\Z$ this leaves the character unchanged.
For a solution $y$ of $gy/y=\iota(\chi(g))$
with $\chi\in H^1(K,\Z/q\Z)$, define the pair product at $\{\zeta_q,\zeta_q^{-1}\}$ by
\[
  t_0\colon (\overline{K}^\times)^{\mu_q^*} \longrightarrow \overline{K}^\times,
  \qquad t_0(y) \coloneqq y_{\zeta_q} y_{\zeta_q^{-1}},
\]
and let $\beta_q(\chi)$ denote the class of $t_0(y)$ modulo norms from
$K(\zeta_q)$ to $K(\zeta_q+\zeta_q^{-1})$. Part~(b) proves that this
\emph{norm obstruction} is well defined. Even when there are several
$G_K$-orbits of inverse pairs, a single class suffices. Raising both entries
to a common power transports solutions from one pair to any other.

\pagebreak[3]
\begin{theorem}
\label{thm:cycle-inversion}
Let $q = p^r > 2$ be a prime power, with $k$, $b$, and $\ell$ as above.
\begin{enumerate}[(a)]
  \item One has $k^\ell = 1 + qA$ for an integer $A$ satisfying $p \nmid bA$, and on
  $\bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-$ the difference operator $\psi_k - 1$
  satisfies the telescoping identity
  \begin{equation}\label{eq:telescoping}
    (1 + \psi_k + \cdots + \psi_k^{\ell-1})(\psi_k - 1) = \psi_{k^\ell} - 1 = [qA].
  \end{equation}
  Consequently, a character $\chi \in H^1(K,\Z/q\Z)$ lies in $\operatorname{im}\delta_q$ if
  and only if there exists $z \in \bigl((\overline{K}^\times)^{\mu_q^*}\bigr)^-$ such that
  \begin{equation}\label{eq:anti-invariant-criterion}
    gz/z = \iota(\chi(g)) \qquad \text{for all } g \in G_K.
  \end{equation}
  \item Every $\chi \in H^1(K,\Z/q\Z)$ admits a solution $y \in (\overline{K}^\times)^{\mu_q^*}$
  of $gy/y = \iota(\chi(g))$ ($g \in G_K$); its pair product $t_0(y)$ lies in
  $K(\zeta_q+\zeta_q^{-1})^\times$, and the resulting class
  \begin{equation}\label{eq:obs-q-def}
    \beta_q(\chi) = [t_0(y)] \in
    \Bigl(K(\zeta_q+\zeta_q^{-1})^\times \big/
    \Norm_{K(\zeta_q)/K(\zeta_q+\zeta_q^{-1})}\bigl(K(\zeta_q)^\times\bigr)
    \Bigr)^{\Gal(K(\zeta_q+\zeta_q^{-1})/K)}
  \end{equation}
  is independent of $y$ and defines a group homomorphism $\beta_q$ from $H^1(K,\Z/q\Z)$ into a
  group of exponent dividing $2$. One has $\chi \in \operatorname{im}\delta_q$ if and only if
  $\beta_q(\chi) = 1$; in particular, $\delta_q$ is surjective whenever $p$ is odd or
  $-1 \notin \Gal(K(\zeta_q)/K)$ (equivalently, $\iu \in K(\zeta_q+\zeta_q^{-1})$ when $p = 2$).
  \item Let $q=2^r\ge4$. For $\chi\in H^1(K,\Z/q\Z)$ and a real place $v$
    of the number field $K$, every representative of $\beta_q(\chi)$ has
    the same sign at all places above $v$. The sign is positive if
    $\chi(c_v)=0$ and negative otherwise, where $c_v$ is a complex
    conjugation at $v$. In particular, the class is totally positive
    if and only if $\chi$ is even at every real place of $K$.

    Over any field $K$ of characteristic zero, let $h\mid q$ with $h\ge4$,
    $\chi\in H^1(K,\Z/h\Z)$ and $a\in K^\times$. If $\beta_h(\chi)=[t_0]$,
    then in the norm quotient of~\eqref{eq:obs-q-def} at exponent $q$ we have
    \begin{equation}\label{eq:obs-doubling}
      \beta_q\bigl(\chi+\kappa_2(a)\bigr)=[a t_0].
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}
The fibre isomorphism and field identity of Proposition~\ref{prop:marked-torsor},
parts~\textup{(a)} and~\textup{(b)} of Theorem~\ref{thm:cycle-inversion}
and~\eqref{eq:obs-doubling} hold over any field of characteristic zero.
In their proofs one works in an algebraic closure of $K$ with
compatible roots of unity. No embedding into $\C$ is needed.
\end{remark}

\begin{proof}
(a) For an integer $x\ne1$ with $v_p(x-1)\ge v_p(2p)$ the binomial expansion
gives $v_p(x^p-1)=v_p(x-1)+1$, since the linear term has strictly
smaller valuation than all higher terms. Starting with $k=1-2p$ gives
$k^\ell=1+qA$ with $p\nmid bA$. Thus $\psi_{k^\ell}=[1+qA]$,
proving~\eqref{eq:telescoping}. No power of $k$ is $-1$ modulo $q$,
as is seen modulo $p$ for odd $p$ and modulo $4$ for $p=2$.
Hence $k$ acts on the inverse pairs in $b$ cycles of length $\ell$.

Put
\[
 W\coloneqq 1+\psi_k+\cdots+\psi_k^{\ell-1},\qquad R\coloneqq\sum_a\psi_a ,
\]
where $a$ runs through representatives of the cosets of $\langle k,-1\rangle$
in $(\Z/q\Z)^\times$. On a $q$-torsion tuple with $y_{\xi^{-1}}=y_\xi^{-1}$,
write $y_\xi=\xi^{d_\xi}$. Then $d_{\xi^{-1}}=d_\xi$ and each $\psi_a$
just permutes the exponents by~\eqref{eq:psi-action}. Thus $W$ adds the
exponents in each cycle and $R$ adds the resulting constants across cycles.

Given $f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, choose $r=(r_\xi)_\xi$
with $r_\xi^q=f(\xi)$ and put $v\coloneqq\pi(r)$. The exponent of $gv/v$ at $g\xi$ is
$a_\xi(g)+a_{\xi^{-1}}(g)$ by~\eqref{eq:root-labels}. Hence
\[
 \frac{g(RW(v))}{RW(v)}=RW(gv/v)=\iota\bigl(\delta_q(f)(g)\bigr)
\]
by~\eqref{eq:delta-q-sum}. In particular $z=RW(v)$
satisfies~\eqref{eq:anti-invariant-criterion} for $\chi=\delta_q(f)$.

Conversely, suppose $z \in ((\overline{K}^\times)^{\mu_q^*})^-$ satisfies
\eqref{eq:anti-invariant-criterion}. Put $u \coloneqq (\psi_k - 1)z$. Since $\psi_k$ commutes
with $G_K$ and fixes $\iota(\Z/q\Z)$ pointwise, we have $g(u)/u = (\psi_k - 1)(gz/z) = 1$, so
$u$ is $G_K$-invariant ($g(u_\xi) = u_{g\xi}$). Define
\[
  f(\xi) \coloneqq
  \begin{cases}
    1 + u_\xi & (u_\xi \ne -1), \\
    \xi - \xi^{-1} & (u_\xi = -1)
  \end{cases}
  \qquad (\xi \in \mu_q^*).
\]
Because $q > 2$, $\xi \ne \xi^{-1}$ for every $\xi \in \mu_q^*$; thus $f(\xi) \ne 0$,
$f(\xi)/f(\xi^{-1}) = u_\xi$, and $g(f(\xi)) = f(g\xi)$ for all $g \in G_K$. By the
isomorphism $K[X]/\Phi_q \xrightarrow{\sim} (\overline{K}^{\mu_q^*})^{G_K}$, these
values uniquely define $f \in \Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ with $\pi(f) = u = (\psi_k - 1)z$.

Again take $r^q=f$, $v=\pi(r)$, so $v^q=u$. Put $w\coloneqq W(v)/z^A$.
By~\eqref{eq:telescoping},
\[
 w^q=\frac{W(u)}{z^{qA}}=1,\qquad
 (\psi_k-1)w=\frac{v^{qA}}{u^A}=1 .
\]
Thus the exponents of $w$ are constant on each cycle. Consequently
$R(w)\in\iota(\Z/q\Z)$ is fixed by $G_K$. Since $RW(v)=R(w)R(z)^A$
and each $\psi_a$ fixes $\iota$ pointwise, the same computation gives
$\delta_q(f)=bA\chi$. Taking $m$ with $mbA\equiv1\mod{q}$ gives
$\delta_q(f^m)=\chi$, as required.

\medskip
\noindent(b) Put $F\coloneqq K(\zeta_q)$ and
$B\coloneqq K(\zeta_q+\zeta_q^{-1})$. The stabilizer of any inverse pair
$\{\xi,\xi^{-1}\}$ is $G_B$, since $g\xi=\xi^{\pm1}$ if and only if
$g\zeta_q=\zeta_q^{\pm1}$.

It suffices to solve $g(y_\xi)=(g\xi)^{\chi(g)}y_{g\xi}$ for $g\in G_B$
on the pair $\{\zeta_q,\zeta_q^{-1}\}$. Indeed, raising both entries to
the power $a$ gives a solution on $\{\zeta_q^a,\zeta_q^{-a}\}$ for any
$a$ prime to $q$. Keep the initial pair, choose one such pair in each
remaining $G_K$-orbit and extend by
\[
 y_{g\xi}=(g\xi)^{-\chi(g)}g(y_\xi).
\]
This is well defined by the equation on the stabilizer and the character
law. It preserves the condition that the pair product be $1$.

By independence of automorphisms some member $u$ of any $K$-basis of $L_\chi$ satisfies
\[
 y_{\zeta_q}\coloneqq\sum_{\sigma\in\Gal(L_\chi/K)}
                  \zeta_q^{-\chi(\sigma)}\sigma(u)\ne0 .
\]
If $[F:B]=2$, use the same sum at $\zeta_q^{-1}$. Reindexing by
$g\sigma$ gives the required equation, and an element interchanging the
roots shows that the second sum is also nonzero. If $F=B$, take
$y_{\zeta_q^{-1}}=1/y_{\zeta_q}$, since $G_B$ fixes both roots.

The product $t_0\coloneqq y_{\zeta_q}y_{\zeta_q^{-1}}$ belongs to $B^\times$,
as the two character factors cancel. The ratio of two solutions on the
pair is $G_B$-equivariant. For $[F:B]=2$ such ratios are precisely the
pairs consisting of an element of $F^\times$ and its conjugate.
For $F=B$ they are arbitrary pairs in $B^\times$. In either case
their products run through $\Norm_{F/B}(F^\times)$. Thus $[t_0]$ is
well defined, multiplication of solutions adds characters, and the
quotient has exponent dividing two since it kills squares.

For $g\in G_K$ write $g\zeta_q=\zeta_q^a$ with $a$ odd, adding $q$ if
necessary when $q$ is odd. Compare the entries of the extended solution
on this pair with the $a$-th powers of the initial entries. Their products
differ by a norm, so $[g(t_0)]=[t_0^a]=[t_0]$. This proves the invariance
in~\eqref{eq:obs-q-def}.

In particular, $\beta_q(\chi)=1$ precisely when the initial pair can be
chosen with product $1$. By the extension above and part~(a), this is
equivalent to $\chi\in\operatorname{im}\delta_q$. For odd $p$ one can
take $z=\pi(y)^{(q+1)/2}$ directly, since $\pi(\iota(c))=\iota(2c)$.
The obstruction is also trivial if inversion is absent, for then $F=B$.
When $p=2$ this last condition is equivalent to $\iu\in B$, since
$\iu=\zeta_q^{q/4}$ and inversion negates $\iu$.

\medskip
\noindent(c) Extend a real place $v$ of $K$ to an embedding
$\jmath\colon\overline K\hook\C$ and let $c_v$ be the corresponding
complex conjugation. Since $c_v(\zeta_q)=\zeta_q^{-1}$, the fibre equation
gives
\[
  \jmath(t_0(y))=\jmath(\zeta_q)^{\chi(c_v)}
                \bigl|\jmath(y_{\zeta_q})\bigr|^2.
\]
As $2\chi(c_v)=\chi(c_v^2)=0$, the exponent is $0$ or $q/2$.
It is independent of the extension of $v$ since $\chi$ is a character.
Every embedding of $K(\zeta_q+\zeta_q^{-1})$ above $v$ is real, and
norms from $K(\zeta_q)$ are positive there. This proves the sign assertion.

For~\eqref{eq:obs-doubling}, take $\zeta_h=\zeta_q^{q/h}$ and choose
a lift $y$ of $\chi$ at exponent $h$ as in~\textup{(b)}. Pull back along
$\eta\mapsto\eta^{q/h}$ and multiply by a square root of $a$, setting
\[
  Y_\eta\coloneqq\sqrt a\,y_{\eta^{q/h}}\qquad(\eta\in\mu_q^*).
\]
For $g\in G_K$ let $x$ and $d$ represent $\chi(g)$ modulo $h$ and
$\kappa_2(a)(g)$ modulo $2$, respectively. Since $(g\eta)^{q/2}=-1$,
\[
  g(Y_\eta)=(g\eta)^{(q/h)x+(q/2)d}\,Y_{g\eta}.
\]
This is the fibre equation for $\chi+\kappa_2(a)$. The product at
$\zeta_q$ and its inverse is $a\,y_{\zeta_h}y_{\zeta_h^{-1}}$.
A norm for $K(\zeta_h)/K(\zeta_h+\zeta_h^{-1})$ remains a norm for
$K(\zeta_q)/K(\zeta_q+\zeta_q^{-1})$: if complex conjugation lies in
$\Gal(K(\zeta_q)/K)$, it restricts nontrivially to $K(\zeta_h)$, and
otherwise the upper norm quotient is trivial. This proves~\eqref{eq:obs-doubling}.
\end{proof}

\begin{lemma}[Invariant norm classes]\label{lem:invariant-norm-classes}
Let $K$ be a field of characteristic zero, $q=2^r\ge4$,
$B_r=K(\zeta_q+\zeta_q^{-1})$, $F_r=K(\zeta_q)$,
and $D_r=B_r^\times/\Norm_{F_r/B_r}(F_r^\times)$.
The pair product induces isomorphisms
\[
 \begin{aligned}
   H^1(K,\Z/q\Z)/\operatorname{im}\delta_q
     &\xrightarrow{\ \sim\ }D_r^{\Gal(B_r/K)},\\
   H^1(K,\Z/q\Z)/\bigl(\operatorname{im}\delta_q+H^1(K,\Z/2\Z)\bigr)
     &\xrightarrow{\ \sim\ }D_r^{\Gal(B_r/K)}/\operatorname{im}K^\times .
 \end{aligned}
\]
Here $K^\times$ maps to $D_r$ by inclusion into $B_r^\times$ followed
by passage to norm classes. These isomorphisms commute with the
coefficient inclusions and the maps induced by $B_r\subseteq B_{r+1}$.
\end{lemma}

\begin{proof}
Work in an algebraic closure of $K$ with compatible roots of unity.
By Theorem~\ref{thm:cycle-inversion}(b),
$\ker\beta_q=\operatorname{im}\delta_q$. If $F_r=B_r$, then $D_r=0$
and the first assertion follows. Now assume $[F_r:B_r]=2$.

Put $A\coloneqq((-3)^{q/4}-1)/q$, an odd integer by
Theorem~\ref{thm:cycle-inversion}(a). Take $[t]\in D_r^{\Gal(B_r/K)}$. We construct a character
with this pair product modulo norms. On each $G_K$-orbit of inverse
pairs assign $t$ to one pair and extend equivariantly, choosing
$\{\zeta_q,\zeta_q^{-1}\}$ on its orbit. This defines a $G_K$-invariant tuple $d$ since
the stabilizer of each pair is $G_{B_r}$. Every entry represents $[t]$.

The pair product map $y\mapsto(y_\xi y_{\xi^{-1}})_{\{\xi,\xi^{-1}\}}$
commutes with $\psi_{-3}$, acting on pairs by~\eqref{eq:psi-action}.
All entries of $(\psi_{-3}-1)d$ are norms since $[t]^{-3}=[t]$.
Hence this tuple is the pair product of a $G_K$-fixed tuple $u$.
Indeed, on each orbit choose a norm preimage in $F_r^\times$, use it
and its conjugate on the chosen pair, and extend equivariantly.

Choose $y$ with pair product $d$. Then $u/((\psi_{-3}-1)y)$ has pair
product $1$. On the subgroup of such tuples $\psi_{-3}-1$ is surjective
by~\eqref{eq:telescoping}, since $[qA]$ is surjective over $\overline K$.
Multiplying $y$ by a preimage of this ratio therefore gives
\[
 (\psi_{-3}-1)y=u,\qquad y_\xi y_{\xi^{-1}}=d_{\{\xi,\xi^{-1}\}} .
\]
For every $g\in G_K$ the tuple $gy/y$ has pair product $1$ and is fixed
by $\psi_{-3}$, hence is killed by $qA$. Thus $g(y^A)/y^A$ is a fixed
$q$-torsion point of $\psi_{-3}$. There is only one cycle on the pairs,
so its exponents are constant, as in Theorem~\ref{thm:cycle-inversion}(a).
It equals $\iota(\chi(g))$ for a unique $\chi(g)\in\Z/q\Z$.
This gives a continuous character since the action on $\iota(\Z/q\Z)$
is trivial. We have $\beta_q(\chi)=[t^A]=[t]$ since $A$ is odd.

Finally, taking $h=q$ and $\chi=0$ in~\eqref{eq:obs-doubling} gives
$\beta_q(\kappa_2(a))=[a]$, proving the second assertion. Taking $a=1$
gives compatibility with the coefficient inclusions and extension of scalars.
\end{proof}

\section{Quadratic norms and the proof of \texorpdfstring{Theorem~\ref*{thm:main-I}}{Theorem A}}
\label{sec:self-duality}

We derive the quadratic Hasse norm theorem and Hilbert's quadratic product formula
together from the finiteness of the ideal class group and Dirichlet's $S$-unit theorem
\cite[Ch.~I, (6.3), (7.4), (11.7)]{Neukirch}. The same calculation detects norms
and determines which lists of local symbols occur. The proof of Theorem~\ref{thm:generation}
uses Lemma~\ref{lem:self-duality}(b)(iii), which follows from~(b)(i). The biquadratic
identity~\eqref{eq:rank-one-det} is needed only for~(ii).

For the product formula and the quadratic norm criterion see
Furtw\"angler~\cite[\S6, S\"atze~17--18]{Furtwaengler13}.
He states both results for algebraic integers. Multiplying each argument by
a square clears denominators without changing any symbol or the norm condition.
For the formulation in terms of quadratic forms see Hasse
\cite[S\"atze~5--6]{Hasse24} and for cyclic extensions of arbitrary degree see Hasse
\cite[\S1]{Hasse31}. Distinct quadratic extensions of the same field
are linearly disjoint. For this pair, part~(b)(ii) is a special case of the multinorm principle of Prasad and Rapinchuk
\cite[Prop.~4.2]{PrasadRapinchuk} and Pollio and Rapinchuk
\cite[Thm., p.~803]{PollioRapinchuk}.

\subsection{Square classes of \texorpdfstring{$S$}{S}-units}

Let $D$ be a number field. For each place $v$ of $D$, let $[-,-]_v\colon D_v^\times \times D_v^\times \to \F_2$
denote the additive \emph{local quadratic norm symbol}. For $c, z \in D_v^\times$ we have $[c, z]_v = 0$ if
$z \in \Norm_{D_v(\sqrt{c})/D_v}(D_v(\sqrt{c})^\times)$, and $[c, z]_v = 1$ otherwise (so
$[c, z]_v = 0$ whenever $D_v \cong \C$ or $c \in (D_v^\times)^2$). When $v$ is finite, let
$\ints_{D_v}$ be the valuation ring of $D_v$ with maximal ideal $\m_v$, residue cardinality
$q_v \coloneqq \#(\ints_{D_v}/\m_v)$, and absolute dyadic ramification index $e_v \coloneqq v(2)$
(normalized by $v(\pi_v) = 1$ for a uniformizer $\pi_v$ of $D_v$).

For a finite set $S$ of places of $D$, let $S_\infty(D)$ and $S_2(D)$ denote the sets of
archimedean and dyadic places of $D$, respectively. Denote by $\Cl_S(D)$ the $S$-class group of
$\ints_{D,S}$ and by $S_L$ the set of places of a finite extension $L/D$ lying above $S$.
When $S \supseteq S_\infty(D) \cup S_2(D)$, define the \emph{local square-class space}
\[
  V_D(S) \coloneqq \bigoplus_{v \in S} D_v^\times / (D_v^\times)^2,
\]
equipped with the $\F_2$-valued pairing
$\langle -,- \rangle_S\colon V_D(S) \times V_D(S) \to \F_2$ defined by
\[
  \langle x, y \rangle_S \coloneqq \sum_{v \in S} [x_v, y_v]_v
  \qquad \bigl(x = (x_v)_{v \in S},\ y = (y_v)_{v \in S} \in V_D(S)\bigr),
\]
and let $J_D(S) \subseteq V_D(S)$ denote the diagonal image of
$\ints_{D,S}^\times / (\ints_{D,S}^\times)^2$, with orthogonal complement $J_D(S)^\perp$ under
$\langle -,- \rangle_S$. For $c \in D^\times$ and $L = D(\sqrt{c})$, set
\[
  N_v(c) \coloneqq \Norm_{L_w/D_v}(L_w^\times) / (D_v^\times)^2
  \subseteq D_v^\times / (D_v^\times)^2
  \qquad (w \mid v).
\]
Let $\bar c$ denote the square class of $c$ and $\bar c_v$ its localization.
For a local field $M$ of characteristic zero, $[-,-]_M$ also denotes its
quadratic norm symbol. For a number field $K$ and integers $j \ge r_0 \ge 2$
with $h_0 = 2^{r_0} \ge 4$, put
$D_j \coloneqq K(\zeta_{2^j}+\zeta_{2^j}^{-1})$ (in particular
$D_0 \coloneqq D_{r_0} = K(\zeta_{h_0}+\zeta_{h_0}^{-1})$). Similarly, when
$D = K(\zeta_h+\zeta_h^{-1})$ ($h = 2^m \ge 4$) and
$K(\zeta_{2h}+\zeta_{2h}^{-1}) = D(\sqrt{d})$ ($d \in D^\times$), the fields
$P = D(\iu) = K(\zeta_h)$ and $C = D(\sqrt{-d})$ have compositum $PC = K(\zeta_{2h})$.

\begin{lemma}[Biquadratic norm factorization, local counts, and $S$-unit self-duality]
\label{lem:self-duality}
\leavevmode
\begin{enumerate}[(a)]
  \item For every field $D$ of characteristic not $2$ and every $x, y \in D^\times$,
  \begin{equation}\label{eq:rank-one-det}
    D^\times \cap
    \Norm_{D(\sqrt{x},\sqrt{y})/D(\sqrt{xy})}\bigl(D(\sqrt{x},\sqrt{y})^\times\bigr)
    = \Norm_{D(\sqrt{x})/D}\bigl(D(\sqrt{x})^\times\bigr) \cdot
      \Norm_{D(\sqrt{y})/D}\bigl(D(\sqrt{y})^\times\bigr).
  \end{equation}
  For a number field $D$ and each place $v$ of $D$, the square-class quotient has cardinality
  \begin{equation}\label{eq:local-square-count}
    \#\bigl(D_v^\times / (D_v^\times)^2\bigr) =
    \begin{cases}
      2 & (v\text{ real}), \\
      1 & (v\text{ complex}), \\
      4 & (v \nmid 2\infty), \\
      4 q_v^{e_v} = 2^{2 + [D_v : \Q_2]} & (v \mid 2),
    \end{cases}
  \end{equation}
  every quadratic extension $L_w/D_v$ satisfies $[D_v^\times : \Norm_{L_w/D_v}(L_w^\times)] = 2$,
  and $[-,-]_v$ is a nondegenerate symmetric $\F_2$-bilinear pairing on
  $D_v^\times / (D_v^\times)^2$. Moreover, for any finite extension $D_w/U$ of local fields of
  characteristic $0$, $a \in D_w^\times$, and $b \in U^\times$,
  \begin{equation}\label{eq:local-projection}
    [a, b]_{D_w} = [\Norm_{D_w/U}(a), b]_U.
  \end{equation}
  If $S \supseteq S_\infty(D) \cup S_2(D)$ is a finite set of $r = \#S$ places of $D$ such
  that $\Cl_S(D)$ has odd order, and $L/D$ is a quadratic extension unramified outside $S$ in
  which $s$ places of $S$ split, then
  \begin{equation}\label{eq:global-norm-codim}
    \dim_{\F_2}\bigl(\ints_{D,S}^\times / \Norm_{L/D}(\ints_{L,S_L}^\times)\bigr)
    = r - s - 1
  \end{equation}
  (in particular, $r-1$ when no place of $S$ splits in $L$). Thus $s<r$, and localization
  $\ints_{D,S}^\times / (\ints_{D,S}^\times)^2 \to V_D(S)$ is injective with image of
  dimension $r$. If $L=D(\sqrt c)$ with $c\in\ints_{D,S}^\times$ and $\Cl_{S_L}(L)$
  also has odd order, any $S$-unit $u$ satisfying $\bar u_v\in\{0,\bar c_v\}$ at every
  $v\in S$ has $\bar u\in\{0,\bar c\}$.
  \item Let $S \supseteq S_\infty(D) \cup S_2(D)$ be a finite set of places of $D$ with
  $\Cl_S(D)$ of odd order. Then $\dim_{\F_2} V_D(S) = 2\,\#S$ and
  \begin{equation}\label{eq:self-duality}
    J_D(S) = J_D(S)^\perp \qquad \text{inside } V_D(S).
  \end{equation}
  The product formula $\sum_v [a,b]_v=0$ holds for all $a,b\in D^\times$, and we
  have the following norm criteria.
  \begin{enumerate}[(i)]
    \item (Quadratic norm principle.) For $c \in D^\times \setminus (D^\times)^2$ and
    $L = D(\sqrt{c})$, an element $b \in D^\times$ belongs to $\Norm_{L/D}(L^\times)$ if and only
    if $[c, b]_v = 0$ for every place $v$ of $D$.
    \item (Multinorm principle for two quadratic extensions.) For $x, y \in D^\times$ with $P = D(\sqrt{x})$ and $C = D(\sqrt{y})$,
    an element $t_0 \in D^\times$ belongs to
    $\Norm_{P/D}(P^\times) \cdot \Norm_{C/D}(C^\times)$ if and only if $[x, t_0]_v = 0$ at every
    place $v$ of $D$ where $N_v(x) = N_v(y) \subsetneq D_v^\times/(D_v^\times)^2$.
    \item (Norms in the real cyclotomic tower.) Let $b \in D_0^\times$ be positive at all real
    places of $D_0$ (with $D_0 = K(\zeta_{h_0}+\zeta_{h_0}^{-1})$, $h_0 = 2^{r_0} \ge 4$, and
    $D_j = K(\zeta_{2^j}+\zeta_{2^j}^{-1})$ for $j \ge r_0$). For
    all sufficiently large $j \ge r_0$, $[-1, b]_w = 0$ at every place $w$ of $D_j$, so
    $b \in \Norm_{K(\zeta_{2^j})/D_j}(K(\zeta_{2^j})^\times)$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the local norm index and the dimension of the global unit norm quotient
from the same sequence of square classes. The key point is that, after enlarging $S$,
we may delete any one nonsplit place and the remaining norm tests are independent.
This gives both the norm principle and the product formula.

\smallskip
\noindent\emph{Biquadratic factorization.}
Put $P=D(\sqrt{x})$, $C=D(\sqrt{y})$, $H=D(\sqrt{xy})$, and $E=PC$. If either parameter
is a square, both sides of~\eqref{eq:rank-one-det} are $D^\times$. If the two nonsquare
classes coincide, both sides are the norm group of $P/D$. Otherwise
$P\otimes_D C\simeq E$, and the involution over $H$ changes the signs of both square
roots. The coefficient of $\sqrt{xy}$ in
\[
  \Norm_{E/H}\bigl(a+b\sqrt{x}+d\sqrt{y}+e\sqrt{xy}\bigr)
\]
is $2(ae-bd)$. Thus a nonzero element of $E$ has norm in $D$ precisely when its
coefficient matrix has rank one, or equivalently when it is a product of an element of
$P^\times$ and an element of $C^\times$. On these factors the norm to $H$ is the
respective norm to $D$, proving~\eqref{eq:rank-one-det}.

\smallskip
\noindent\emph{Restriction and norm on square classes.}
Let $L=D(\sqrt c)$ be quadratic and set $N=\Norm_{L/D}$. For local fields take
$U=D^\times$ and $U'=L^\times$. For number fields take $U=\ints_{D,S}^\times$ and
$U'=\ints_{L,S_L}^\times$, with $S$ as in~(a), $\Cl_S(D)$ of odd order, and $L/D$
unramified outside $S$. In the latter case any element of $D^\times$ with even
valuations off $S$ represents the square class of an $S$-unit. Indeed, half its divisor
off $S$ has class killed by two, hence is principal. Dividing by the square of a
generator gives the desired unit. This applies to $c$ since it is a square in $L$ and
the ramification indices off $S$ are one. We may therefore take $c\in U$ in both cases.

Restriction and norm give an exact sequence
\[
  0\longrightarrow\langle\bar c\rangle\longrightarrow U/U^2
   \xrightarrow{\mathrm{res}}U'/(U')^2\xrightarrow{N}U/U^2
   \longrightarrow U/NU'\longrightarrow 0 .
\]
Squaring $a+b\sqrt c$ gives the kernel of restriction, since $2ab=0$ if the square
lies in $D$. To see exactness in the middle,
suppose $z\in U'$ and $Nz=y^2$ with $y\in U$. Choose the sign of $y$ so that $z+y\ne0$.
Then
\[
   a=\Tr_{L/D}(z)+2y=\frac{(z+y)^2}{z}\in D^\times,
   \qquad
   \frac{z}{a}=\left(\frac{z}{z+y}\right)^2 .
\]
In the number field case $a$ has even valuations off $S_L$, hence off $S$ by
unramifiedness. The preceding divisor argument lets us replace $a$ by an $S$-unit
in the same square class. A square root of a unit is again a unit. This gives the
required preimage in $U/U^2$. The rest follows from $Nu=u^2$ for $u\in U$. With
$d(U)=\dim_{\F_2}(U/U^2)$, we obtain
\[
  \dim_{\F_2}(U/NU')=2d(U)-d(U')-1.
\]

\smallskip
\noindent\emph{Local calculation.}
At a finite place put $e=e_v$, $\m=\m_v$, and $q=q_v$. Squaring maps
$1+\m^{e+1}$ onto $1+\m^{2e+1}$. Indeed, for $y\in\m^{2e+1}$ the map
$z\mapsto(y-z^2)/2$ preserves $\m^{e+1}$ and increases the valuation of differences
by at least one. Its fixed point gives $(1+z)^2=1+y$.
In the unit group modulo $\m^{2e+1}$ the kernel of squaring consists of the lifts of
$\pm1$ modulo $\m^{e+1}$. If $v(u-1)+v(u+1)\ge 2e+1$, one valuation exceeds $e$
and the other equals $e$, since the two arguments differ by $2$. The converse is
immediate. The two classes are distinct and have $q^e$ lifts each. The index of the
squares in this finite group equals the size of the kernel, and the lifting argument
gives the same index in the full unit group. Valuation parity contributes a further
factor of two. This proves~\eqref{eq:local-square-count} at finite places, and the
real and complex counts are immediate.

For a quadratic extension of local fields these counts give $d(U')=2d(U)-2$, so the
norm index is two. Thus $[c,b]$ is linear in the square class of $b$. It is symmetric
because its vanishing is equivalent to a nontrivial zero of $X^2-cY^2-bZ^2$.
A zero with $Z=0$ forces $c$ to be a square. The index proves nondegeneracy.
At an odd finite place a nonsquare unit defines the unramified quadratic extension.
Its norms have even valuation and hence exhaust this subgroup of index two.
In particular two units pair trivially.

\smallskip
\noindent\emph{Projection.}
Let $M/F$ denote the local extension in~\eqref{eq:local-projection}. If $b\in F^\times$
is a square in $M$, both characters of $M^\times$ in that formula vanish by norm
transitivity through $F(\sqrt b)$. Otherwise, taking norms from $M(\sqrt b)$ to $F$
in two ways gives
\[
   \ker[-,b]_M\ \subseteq\
   \ker\bigl(a\mapsto[\Norm_{M/F}a,b]_F\bigr).
\]
Since both characters take values in $\F_2$ and the first is nonzero, it suffices
to show that the second is nonzero. In odd degree its
restriction to $F^\times$ is $[-,b]_F$. In degree two write $M=F(\sqrt d)$.
The classes of $b$ and $d$ are distinct and nonzero. By nondegeneracy their norm
hyperplanes are distinct, so the norms from $M$ cannot all be norms from $F(\sqrt b)$.

For arbitrary degree take a normal closure $T/F$. Choose a Sylow $2$-subgroup $P_0$
of $\Gal(T/M)$ and a Sylow $2$-subgroup $Q_0$ of $\Gal(T/F)$ containing $P_0$.
With $A=T^{P_0}$ and $B=T^{Q_0}$, both $[A:M]$ and $[B:F]$ are odd, and $A/B$ is a
tower of quadratic steps since every maximal subgroup of a finite $2$-group has index
two. Applying the two cases along these towers, for $a\in M^\times$ we get
\[
  [a,b]_M=[a,b]_A=[\Norm_{A/F}a,b]_F=[\Norm_{M/F}a,b]_F,
\]
where the first and last equalities use $\Norm_{A/M}a=a^{[A:M]}$.
In particular a symbol with both arguments in $F$ vanishes over every extension of
even degree.

\smallskip
\noindent\emph{Global dimensions.}
Return to the number field case with $r=\#S$ and $s$ split places in $S$.
The $S$-unit theorem gives $d(U)=r$ and $d(U')=r+s$, since $\#S_L=r+s$ and the
cyclic group of roots of unity contributes one dimension in each field. Our count
gives~\eqref{eq:global-norm-codim}, so $s<r$. Every nonsquare $S$-unit defines a
quadratic extension unramified off $S$, by the odd-place calculation. It must
therefore remain nonsquare somewhere in $S$. This proves injectivity of localization.

Identify $U/U^2$ with $J=J_D(S)$ in $V=V_D(S)$. Let $S_f$ denote the set of finite places
in $S$ and $r_1$ the number of real places of $D$. Then
\[
   \dim V=r_1+2\#S_f+\sum_{v\mid 2}[D_v:\Q_2]=2r=2\dim J .
\]
If $\Cl_{S_L}(L)$ also has odd order, localization is injective upstairs as well.
A class in $J$ whose component at each $v\in S$ is zero or $\bar c_v$ becomes locally
square everywhere above $S$, hence square in $L$. By the restriction kernel it is
zero or $\bar c$. This proves the last assertion of~(a).

\smallskip
\noindent\emph{One relation among the local symbols.}
Let $T=\bigoplus_{v\in S}T_v$ be a complement of $J$ in $V$ with
each $T_v$ contained in the summand at $v$. We claim that $T^\perp$
is also a complement of $J$. Otherwise, since $\dim T^\perp=r$, take
$0\ne u\in J\cap T^\perp$ and put $I=\{v\in S:u_v\ne0\}$. The map
\[
 V\longrightarrow\F_2^I,\qquad z\longmapsto([u_v,z_v]_v)_{v\in I}
\]
is onto by local nondegeneracy and kills $T$ component by component.
It is therefore onto on $J$. But there it factors through the unit norm
quotient for the quadratic extension defined by $u$, of dimension
$\#I-1$ by~\eqref{eq:global-norm-codim}, a contradiction.

For any $r$-dimensional sum $T$ of local subspaces, $T^\perp$ is
another such sum. Applying the claim to both and using nondegeneracy gives
\[
 V=J\oplus T\quad\Longleftrightarrow\quad
 V=J\oplus T^\perp\quad\Longleftrightarrow\quad V=J^\perp\oplus T .
\]
Take the union of bases of the local summands. The same sublists give
bases modulo $J$ and modulo $J^\perp$. Use one such sublist for both
quotients. Over $\F_2$, entry $(i,j)$ of the matrix of either projection
is one exactly when replacing the $i$-th vector of this sublist by the $j$-th
vector of the full list still gives a basis in the quotient.
The matrices are equal, so their kernels coincide, proving~\eqref{eq:self-duality}.

Now fix a nonsquare $c\in U$, put $L=D(\sqrt c)$ and
$I=\{v\in S:\bar c_v\ne0\}$, and suppose $\Cl_{S_L}(L)$ also has odd
order. A relation $(t_v)_{v\in I}$ among the local tests $[c,-]_v$ on
$J$ means precisely that $(t_v\bar c_v)_v$, extended by zero, lies in
$J^\perp=J$. By~(a) the only nonzero relation is their sum.
Thus deleting any one test leaves $\#I-1$ independent tests. By
\eqref{eq:global-norm-codim} this proves exactness of
\begin{equation}\label{eq:unit-norm-symbols}
  0\longrightarrow U/NU'
    \xrightarrow{\ b\mapsto([c,b]_v)_{v\in I}\ }\F_2^I
    \xrightarrow{\ \sum\ }\F_2\longrightarrow 0 .
\end{equation}

For $c,b\in D^\times$ with $c$ nonsquare, enlarge $S$ to contain their supports
and the places below the prime divisors of ideals representing generators
of the class groups of $D$ and $L=D(\sqrt c)$. Both class groups off the
enlarged sets are then trivial. If $b$ is a local norm everywhere, injectivity
in~\eqref{eq:unit-norm-symbols} makes it the norm of an $S_L$-unit. The
converse follows by base change. This proves~(b)(i). For the product formula it suffices to take $S$
containing the supports of $c,b$ with $\Cl_S(D)$ of odd order.
Self-duality gives zero sum on $S$ and two units pair trivially
elsewhere. Thus for all $c,b\in D^\times$
\begin{equation}\label{eq:global-product}
   \sum_v[c,b]_v=0 .
\end{equation}

\smallskip
\noindent\emph{The multinorm principle.}
By~\eqref{eq:rank-one-det}, the condition in~(b)(ii) is that $t_0$ be a norm from
$E=H(\sqrt x)$ to $H=D(\sqrt{xy})$. Apply~(i) over $H$, with the condition automatic
if $E=H$. At $w\mid v$, projection~\eqref{eq:local-projection} gives
\[
   [x,t_0]_w=[H_w:D_v]\,[x,t_0]_v .
\]
Only places where $xy$ is locally square can contribute. There $x$ and $y$ have
the same local square class, and a zero class imposes no condition. By nondegeneracy,
equality of the two nonzero classes is equivalent to equality of their proper norm
hyperplanes. This proves~(ii), including the case $H=D$.

\smallskip
\noindent\emph{Norms in the real cyclotomic tower.}
For~(b)(iii) put $\eta_j\coloneqq\zeta_{2^j}+\zeta_{2^j}^{-1}$.
Consider just the places $v$ of $D_0$ with $[-1,b]_v\ne0$. By positivity
and the unit calculation these lie over $2$ or in the finite support of $b$.
For $w\mid v$ the degree $[D_{j,w}:D_{0,v}]$ is a power of two since
$\eta_{m+1}^2=2+\eta_m$. Hence by~\eqref{eq:local-projection}
\[
 [-1,b]_w\ne0\quad\Longleftrightarrow\quad \eta_j\in D_{0,v}.
\]
This gives the exact test for a given $j$. It also gives a bound.
At an odd place, $\iu\notin D_{0,v}$, so if $\eta_j\in D_{0,v}$,
Frobenius interchanges the roots of $X^2-\eta_jX+1$.
Reduction preserves their order, whence $2^j\mid q_v+1$.
Conversely, under this divisibility Frobenius acts by inversion on
$\mu_{2^j}$ in the unramified quadratic extension, so it fixes $\eta_j$.
At a dyadic place, $\eta_3^2=2$ and the same recursion give
$v(\eta_j)=v(2)/2^{j-2}$ for $j\ge3$. Thus $2^{j-2}\mid v(2)$
would be necessary there. For the exact test one can check successively
whether $2+\eta_m$ is a square in $D_{0,v}$ by the unit calculation
above. Either choice of a square root generates the same next layer.
For $j$ large enough both divisibilities fail at all the relevant places.
Apply~(i), allowing the identity norm if $\iu\in D_j$.
\end{proof}

\smallskip
\noindent\emph{The multinorm torus and the norm quotients.}
For a finite \'etale $D$-algebra $L$, the norm-one torus is
\[
  \Res^{(1)}_{L/D}\mathbb G_{\mathrm m}
  =\ker\!\left(\Norm_{L/D}\colon
     \Res_{L/D}\mathbb G_{\mathrm m}\longrightarrow\mathbb G_{\mathrm m}\right).
\]
For $L=P\times C$ this is the multinorm torus
\cite[p.~803 and \S5]{PollioRapinchuk}. Set $G=D^\times$,
$N_P=\Norm_{P/D}(P^\times)$ and $N_C=\Norm_{C/D}(C^\times)$.
The product of the norms has image $N_PN_C$ on $D$-points.
In the category of abelian groups the quotient $G/(N_PN_C)$ is the pushout of
\[
                 G/N_P\longleftarrow G\longrightarrow G/N_C .
\]
Indeed, the common composite of any compatible pair of homomorphisms kills
both norm groups and therefore factors uniquely through $G/(N_PN_C)$.
One can equally replace $G$ in the diagram by $G/G^2$ and take the pushout
in $\F_2$-vector spaces. By~\eqref{eq:rank-one-det}, restriction to $H=D(\sqrt{xy})$
embeds this quotient into $H^\times/\Norm_{PC/H}((PC)^\times)$.
The arithmetic assertion in~(b)(ii) is that localization on $G/(N_PN_C)$ is
injective. Indeed, two distinct local norm hyperplanes span the local square-class
space, so only coincident proper hyperplanes impose a condition.

\subsection{From characters to generators of \texorpdfstring{$K^{\ab}$}{K\string^ab}}

The field in~\eqref{eq:marked-field} is generated by a root together with the
root of unity $\zeta_q$. Omitting $\zeta_q$ can shrink the field. For instance, at
$K=\Q$, $q=3$ and $f=1$, the root $t=1$ gives
\[
  K(t)=\Q\subsetneq\Q(\zeta_3)=K(\zeta_3)(t).
\]
Lemma~\ref{lem:admissibility} lets us retain the same character and recover
$\zeta_q$ from every root of a suitably chosen input. We use this to compare
the three generating families at each exponent, then pass to sufficiently
high powers of two to remove the norm obstruction.

\pagebreak[3]
\begin{theorem}[Special values generating $K^{\ab}$]\label{thm:generation}
Let $K$ be a number field with a fixed complex embedding.
For each $(q,f)\in\AdmissiblePairs{K}$, let
$t_{q,f} \in \overline{K}^\times$ be an arbitrarily chosen $q$-th root satisfying
$t_{q,f}^q = q\theta_q(f)(\zeta_q)$, and let $\Exp_*$ be any pointwise assignment of analytic
continuation branches in the product~\eqref{eq:intro-VK}. Then
\begin{equation}\label{eq:explicit-generation}
\begin{aligned}
  K^{\ab}
  &= K\Bigl(\Exp(\zeta_q,q\theta_q(f)(\zeta_q)) :
     (q,f)\in\AdmissiblePairs{K}\Bigr) \\
  &= K\bigl(\mathrm{E}_K(\eta,w) :
     q\in\PrimePowers,\ \eta\in\mu_q^*,\ w\in\ints_{K(\eta)}\setminus\set{0}\bigr).
\end{aligned}
\end{equation}
The first equality also holds if each value of $\Exp$ is replaced by the corresponding
$t_{q,f}$. More precisely, for every finite abelian extension $E/K$ one can choose an
explicit finite set of admissible pairs in advance so that the corresponding roots
generate a field containing $E$ for every independent choice of the roots.
\end{theorem}

\begin{proof}
Fix $q=p^r$ and put $F\coloneqq K(\zeta_q)$. For any $f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ and any
root $t$ of $T^q-q\theta_q(f)(\zeta_q)$, formula~\eqref{eq:marked-field} gives
\[
  K(t)\subseteq F(t)=F L_{\delta_q(f)}\subseteq K^{\ab}.
\]
The root is integral if $f\in\ints_K[X]$. Conversely, for each
$\lambda\in\operatorname{im}\delta_q$, Lemma~\ref{lem:admissibility} gives a
$q$-admissible $f$ with $\delta_q(f)=\lambda$ for which
$\bigl(q\theta_q(f)(\zeta_q)\bigr)^2=t^{2q}$ generates $F$ over $\Q$. For this $f$ we have
$K(t)=F L_\lambda$ by~\eqref{eq:mark-separation}
for \emph{every} root. Thus even for admissible inputs alone, arbitrary
independent choices of roots generate
\[
  K_{\pi_q}(\mu_q)=\bigvee_{\lambda\in\operatorname{im}\delta_q} F L_\lambda .
\]
This includes the values of $\Exp$ since $\log\zeta_q=2\pi\iu/q$.

The values of the product~\eqref{eq:intro-VK} generate the same field. Indeed, by
Theorem~\ref{thm:contragredient-product}(a), each $\mathrm{E}_K(\eta,w)$ with $\eta\in\mu_q^*$
is a root as above times an element of $F^\times$, so lies in $K_{\pi_q}(\mu_q)$.
For the converse, one orbit suffices to realize the full character. For every positive $a$ prime
to $q$, replacing $(\xi,r_\xi)$ by $(\xi^a,r_\xi^a)$ in~\eqref{eq:root-labels}
leaves the exponent $a_\xi(g)$ unchanged. Thus $\psi_a$ permutes the summands
in~\eqref{eq:delta-q-sum}, so $\delta_q(\psi_a f)=\delta_q(f)$.
For an admissible $f$, let $f_O$ agree with
$f$ on the $\Gal(F/K)$-orbit $O$ and be $1$ elsewhere.
Choose $\xi_O\in O$ and $a_O>0$ with $\xi_O^{a_O}=\zeta_q$. Then
\[
 f'\coloneqq\prod_O\psi_{a_O}f_O,\qquad
 \delta_q(f')=\sum_O\delta_q(f_O)=\delta_q(f).
\]
Now $f'$ equals $1$ off the orbit of $\zeta_q$, and
$w\coloneqq f'(\zeta_q)=\prod_O f(\xi_O)^{a_O}$ lies in $\ints_F\setminus\set{0}$.
By Theorem~\ref{thm:contragredient-product}(a) and~\eqref{eq:marked-field},
\[
 F\bigl(\mathrm{E}_K(\zeta_q,w)\bigr)=F L_{\delta_q(f)}
\]
for every choice of branches.

To recover $F$ itself, take $f=X$. We have
\begin{equation}\label{eq:cyclotomic-bootstrap}
  q\theta_q(X)(\zeta_q)
  = \prod_{a\in(\Z/q\Z)^\times}\sigma_a^{-1}(\zeta_q)^{q\fpart{a/q}}
  = \zeta_q^{\varphi(q)}=\zeta_p^{-1}.
\end{equation}
All conjugates have order $p$, and the only root of unity on the cut is $-\iu$, of order~$4$.
Thus $X$ is $q$-admissible. Each orbit contributes $\xi_O^{a_O}=\zeta_q$, so
$w=\zeta_q^{\varphi(q)/[F:K]}\in\mu_q$. For any branch, the factor indexed by
$\sigma$ in $\mathrm{E}_K(\zeta_q,w)$ has $q$-th power $\sigma^{-1}(\sigma w)=w$. Hence
\[
  \mathrm{E}_K(\zeta_q,w)^q=w^{[F:K]}=\zeta_q^{\varphi(q)}=\zeta_p^{-1}.
\]
Every $q$-th root of $\zeta_p^{-1}$ has order $pq$, so
\[
  K\bigl(\mathrm{E}_K(\zeta_q,w)\bigr)=K(t_{q,X})=K(\zeta_{pq})\supseteq F.
\]
This proves the comparison with first argument fixed to $\zeta_q$.

It remains to show that $L_\chi$ is contained in the generated field for
each $\chi\in H^1(K,\Z/q_0\Z)$ with $q_0=p^{r_0}$.
We do not require $\chi$ to be surjective. For $q_0=2$ a constant polynomial
realizes $\chi$ by quadratic Kummer theory. For $q_0>2$ with $p$ odd or
$-1\notin\Gal(K(\zeta_{q_0})/K)$, Theorem~\ref{thm:cycle-inversion}(b)
gives $\chi\in\operatorname{im}\delta_{q_0}$. In both cases a single input
from~\eqref{eq:mark-separation} suffices.

Suppose $q_0=2^{r_0}\ge4$ and inversion occurs. Put
$D_j\coloneqq K(\zeta_{2^j}+\zeta_{2^j}^{-1})$ for $j\ge r_0$.
Take $y$ as in Theorem~\ref{thm:cycle-inversion}(b) for $\chi$ and put
$t_0\coloneqq y_{\zeta_{q_0}}y_{\zeta_{q_0}^{-1}}\in D_{r_0}^\times$.
By invariance of its norm class, every $\gamma(t_0)/t_0$ is a sum of
two squares. Choose $w=1\pm t_0^{-1}$ so that
$a\coloneqq\Tr_{D_{r_0}/K}(t_0w^2)\ne0$. The two traces differ by
$4[D_{r_0}:K]$. Then
\[
 a t_0=t_0^2\sum_{\gamma\in\Gal(D_{r_0}/K)}
          \frac{\gamma(t_0)}{t_0}\,\gamma(w)^2
\]
is a nonzero sum of squares, hence totally positive. This argument up
to the sum of squares works over any field of characteristic zero.
Any $a\in K^\times$ making $a t_0$ totally positive works below. In
particular, for constant real signature we may take $a=1$ or $-1$
by Theorem~\ref{thm:cycle-inversion}(c), and with no real places take $a=1$.

By Lemma~\ref{lem:self-duality}(b)(iii), for sufficiently large $j\ge r_0$
and $q=2^j$ the element $a t_0$ is a norm from $K(\zeta_q)$ to $D_j$.
View $\chi$ and $\kappa_2(a)$ in $H^1(K,\Z/q\Z)$ and put
$\lambda=\chi+\kappa_2(a)$. By~\eqref{eq:obs-doubling} with $h=q_0$,
$\beta_q(\lambda)=[a t_0]=1$. Hence $\lambda\in\operatorname{im}\delta_q$
by Theorem~\ref{thm:cycle-inversion}(b). Since the coefficient inclusion
is injective,
\[
  \ker\lambda\cap\ker\kappa_2(a)\subseteq\ker\chi,
  \qquad L_\chi\subseteq L_\lambda K(\sqrt a).
\]
By~\eqref{eq:mark-separation} one admissible input recovers $K(\zeta_q)L_\lambda$.
An admissible shift of the constant $a$ at $2$ recovers $K(\sqrt a)$.
For $a=\pm1$ the latter field lies in $K(\zeta_q)$, so the first input suffices.

To construct the inputs, evaluate the sum for $y_{\zeta_{q_0}}$ in the
proof of Theorem~\ref{thm:cycle-inversion}(b) on successive members of
a $K$-basis of $L_\chi$ until it is nonzero. This takes at most
$[L_\chi:K]$ trials. At $q_0=2$ the same sum satisfies
$g(y_{-1})=(-1)^{\chi(g)}y_{-1}$, so $y_{-1}^2$ represents the
quadratic character.

In the case requiring a norm, choose $j$ by the bound in the proof of
Lemma~\ref{lem:self-duality}(b)(iii). It remains to find just one
representation $a t_0=x_1^2+x_2^2$ over $D_j$. Enumeration in $D_j^2$
terminates by that lemma. At exponent $q$, use the lift
$Y_\eta=\sqrt a\,y_{\eta^{q/q_0}}$ of Theorem~\ref{thm:cycle-inversion}(c).
Dividing its two entries at $\zeta_q,\zeta_q^{-1}$ by $x_1+\iu x_2,x_1-\iu x_2$
gives the required pair of product $1$, also when $\iu\in D_j$.
In the other cases put $q=q_0$. For $q>2$ the formulas of
Theorem~\ref{thm:cycle-inversion}
give the polynomial by interpolation, and Lemma~\ref{lem:admissibility}
gives the final inputs.

Let $E/K$ be finite abelian of exponent $n$ and let $\Char(E/K)$ denote $\Gal(E/K)^\vee$.
By the Chinese remainder theorem, $m\mapsto\Char(E/K)[m]$ takes finite joins in $(\mathbb{N},\mid)$ to sums of subgroups.
The maximal prime powers dividing $n$ are pairwise coprime and have~join~$n$,~so
\[
  \Char(E/K)=\bigoplus_{p\mid n}\Char(E/K)[p^{v_p(n)}].
\]
Choose generators $\chi$ of each summand and view them as characters of $G_K$
by inflation. Finite abelian duality gives $E=\bigvee_\chi L_\chi$.
Since $K(\sqrt a)\subseteq K_{\pi_2}$, each $L_\chi$ above lies in
$K_{\pi_q}K_{\pi_2}$ for some $q$. Hence $K^{\ab}=\bigvee_q K_{\pi_q}$.
Taking the union of these finite sets of admissible pairs before choosing any roots proves the finite
assertion and, by the fixed-exponent comparison, \eqref{eq:explicit-generation}.
Allowing all roots of unity $\eta\ne1$ in the last field
of~\eqref{eq:explicit-generation} does not enlarge it, since every additional
value $\mathrm{E}_K(\eta,w)$ belongs to $K^{\ab}$ by
Theorem~\ref{thm:contragredient-product}(a). This gives the second equality
of Theorem~\ref{thm:main-I}.
\end{proof}

\subsection{Real places and the number of special values}

Let $r_1(K)$ denote the number of real places of $K$, and define $M_{>2} \subseteq K^{\ab}$ to
be the subfield generated over $K$ by all roots $t_{q,f}$ (equivalently, all
$\Exp(\zeta_q, q\theta_q(f)(\zeta_q))$) as $q = p^r > 2$ ranges over prime powers strictly
greater than $2$ and $f$ ranges over $q$-admissible polynomials in $\ints_K[X]$.

\begin{corollary}[Index of the subfield generated at prime powers $q > 2$]\label{cor:real-place-index}
One has $K^{\ab} = M_{>2}$ if $r_1(K) \le 1$, and in general
\begin{equation}\label{eq:real-place-index}
  [K^{\ab} : M_{>2}] = 2^{\max(r_1(K) - 1,\ 0)}.
\end{equation}
Specifically, $M_{>2}$ is the fixed field in $K^{\ab}$ of the subgroup
$H \subseteq \Gal(K^{\ab}/K)$ generated by all products $c_v c_w$ of complex conjugations at
real places $v, w$ of $K$.
\end{corollary}

\begin{proof}
For any $q=p^r>2$, every $c_v$ acts by inversion on $K(\zeta_q)$. Every
$\lambda\in\operatorname{im}\delta_q$ vanishes on $c_v$, by odd order if $p$
is odd and by Theorem~\ref{thm:cycle-inversion}(b)--(c) if $p=2$.
Thus $c_vc_w$ fixes $K(\zeta_q)L_{\delta_q(f)}$ and hence $t_{q,f}$
by~\eqref{eq:marked-field}. It follows that $M_{>2}\subseteq(K^{\ab})^H$.

Conversely, it suffices to treat cyclic prime-power characters $\chi$ trivial
on $H$, since these separate the finite quotients of $\Gal(K^{\ab}/K)/H$.
For odd order the proof of Theorem~\ref{thm:generation} realizes $L_\chi$ at
an odd prime power. For $2$-power order use coefficients $\Z/2^s\Z$ with
$s\ge2$, embedding $\Z/2\Z$ into $\Z/4\Z$ for a quadratic character.
This does not change $L_\chi$. The values $\chi(c_v)$ are constant since
$\chi(c_vc_w)=0$ and $c_w^2=1$. The same proof therefore uses only a power
$2^j\ge 2^s$, with $a=1$ or $-1$ if a correction is needed. Indeed
$K(\sqrt a)\subseteq K(\zeta_{2^j})$ in either case, and with no real places
one may take $a=1$. This proves $M_{>2}=(K^{\ab})^H$.

For $r_1(K)\le1$ the group $H$ is trivial. Otherwise put $r_1=r_1(K)$
and let $\tau_1,\dots,\tau_{r_1}$ denote the real embeddings, with places
$v_1,\dots,v_{r_1}$.
The group $H$ is an elementary abelian $2$-group generated by the $r_1 - 1$ elements
$c_{v_{j-1}} c_{v_j}$ ($2 \le j \le r_1$), so $\#H \le 2^{r_1 - 1}$. Choose a primitive element
$\gamma \in K$ with $K = \Q(\gamma)$ and order the embeddings so that $\tau_1(\gamma) < \tau_2(\gamma) < \cdots
< \tau_{r_1}(\gamma)$, and for each $2 \le k \le r_1$ pick an integer $a_k$ and a positive
integer $b_k$ with $\tau_{k-1}(\gamma) < a_k/b_k < \tau_k(\gamma)$. Setting
$u_k \coloneqq b_k \gamma - a_k \in K^\times$, we have $\tau_i(u_k) < 0 \iff i < k$, hence
\[
  \kappa_2(u_k)(c_{v_{j-1}} c_{v_j}) =
  \begin{cases}
    1 & (j = k), \\
    0 & (j \ne k)
  \end{cases}
  \qquad (2 \le j, k \le r_1).
\]
Hence the elements $c_{v_{j-1}} c_{v_j}$ ($2 \le j \le r_1$) are $\F_2$-linearly independent in
$H$, giving $[K^{\ab} : M_{>2}] = \#H = 2^{r_1 - 1}$.
\end{proof}

We now characterize precisely when a single admissible pair $(q, f)$ suffices for a nontrivial
cyclic prime-power extension $L/K$. We say that $L/K$ is \emph{realized by one admissible value}
if there exists an admissible pair $(q,f)$ such that $L \subseteq K(t_{q,f})$ for
every choice of
$q$-th root $t_{q,f}^q = q\theta_q(f)(\zeta_q)$, and that $L/K$ \emph{requires two admissible
values} if no single admissible pair $(q, f)$ contains $L$ in $K(t_{q,f})$ while two admissible
pairs suffice. When $L/K$ is cyclic of $2$-power degree $2^s \ge 4$, let $\iota \in \Gal(L/K)$
denote its unique involution, let $E \coloneqq L^{\langle \iota \rangle}$ be its unique index-$2$
subfield, and define
\[
  a_{L/K}\colon L \setminus E \longrightarrow K,
  \qquad a_{L/K}(w_0) \coloneqq \Tr_{L/K}\bigl((w_0 - \iota w_0)^2\bigr).
\]

\begin{proposition}\label{prop:dichotomy}
Let $L/K$ be a nontrivial cyclic extension of prime-power degree $p^s > 1$.
\begin{enumerate}[(a)]
  \item Every such extension $L/K$ is realized by either one or two admissible values.
  \item If $p$ is odd, or $p^s = 2$, or $p = 2$ with $s \ge 2$ and $c_v|_L$ independent of the
  real place $v$ of $K$ (including $r_1(K) \le 1$), then $L/K$ is realized by one admissible
  value.
  \item If $p = 2$ and $s \ge 2$, then $L/K$ requires two admissible values if and only if $L/K$
  has mixed real signature, that is, there exist real places $v, w$ of $K$ such that
  $c_v|_L \ne c_w|_L$ (one real and one complex above $K$). In this case $r_1(K) \ge 2$, and
  for every $w_0 \in L \setminus E$ the element
  \begin{equation}\label{eq:trace-twist}
    a = a_{L/K}(w_0) = \Tr_{L/K}\bigl((w_0 - \iota w_0)^2\bigr)
  \end{equation}
  lies in $K^\times$ and satisfies $\operatorname{sgn}_v(a) = +1$ if $c_v|_L = 1$ and
  $\operatorname{sgn}_v(a) = -1$ if $c_v|_L = \iota$ for every real place $v$ of $K$;
  consequently, $L$ is realized by a $2^j$-admissible pair (for some $j \ge s$) together
  with a $2$-admissible shift of the constant polynomial $a$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a character $\chi\in H^1(K,\Z/p^s\Z)$ with $L_\chi=L$. The construction
in Theorem~\ref{thm:generation} gives at most two admissible values. For $p$
odd or $p^s=2$ it gives one at $q=p^s$. For $p=2$ and $s\ge2$ with constant
real signature, use $a=\pm1$ in the dyadic construction, taking $q=2^j$ with
$j\ge s$. If inversion is absent, simply put $q=2^s$, $a=1$ and $\lambda=\chi$.
In either case the single input $f$ from~\eqref{eq:mark-separation} for
$\lambda$ gives, for every root,
\[
  L\subseteq L_\lambda K(\sqrt a)\subseteq K(\zeta_q)L_\lambda=K(t_{q,f}).
\]
This proves~(a) and~(b).

Suppose now that $[L:K]=2^s\ge4$ and $c_v|_L\ne c_w|_L$ for two real places.
Then $c_vc_w|_L=\iota$, so $L\not\subseteq M_{>2}$ by
Corollary~\ref{cor:real-place-index}. An input at $2$ gives degree at most
two over $K$. Thus one input cannot suffice, and the converse follows from~(b).

For any $w_0\in L\setminus E$ put $w_1=w_0-\iota w_0$. Then $w_1\ne0$ and
$\iota w_1=-w_1$. Let $\tau_v\colon K\hook\R$ represent a real place $v$.
For each $\jmath\colon L\hook\C$ above $v$, we have $\overline{\jmath(w_1)}=\jmath(c_v w_1)$, with the same
restriction $c_v|_L$ for all such $\jmath$ since $L/K$ is abelian. Thus
\[
  \tau_v\bigl(a_{L/K}(w_0)\bigr)=\sum_{\jmath\mid v}\jmath(w_1)^2
  =
  \begin{cases}
    \phantom{-}\sum_{\jmath\mid v}|\jmath(w_1)|^2 & \text{if }c_v|_L=1,\\
    -\sum_{\jmath\mid v}|\jmath(w_1)|^2 & \text{if }c_v|_L=\iota .
  \end{cases}
\]
Thus~\eqref{eq:trace-twist} gives a nonzero $a$ with the required signs.
Using it in Theorem~\ref{thm:generation} gives the claimed two inputs.
\end{proof}

\begin{example}
\label{ex:quartic-two-values}
Let $K = \Q(u)$ with $u = \sqrt{2}$, let
$E \coloneqq K(\alpha) = \Q(\zeta_{16}+\zeta_{16}^{-1})$
with $\alpha = \sqrt{2 + u}$, and set
\[
  y_1^2 \coloneqq u(2 + \alpha) \in E^\times,
  \qquad L \coloneqq K(y_1).
\]
Since $\alpha = y_1^2/u - 2 \in K(y_1^2)$ and $(2+\alpha)(2-\alpha) = 4 - (2+u) =
2 - u$, letting $\sigma \in \Gal(E/K)$ satisfy $\sigma(\alpha) = -\alpha$, the formula
$\sigma(y_1) \coloneqq (2 - u)\alpha / y_1$ satisfies
\[
  \begin{aligned}
    \sigma(y_1)^2
    &= \frac{(2-u)^2 (2+u)}{u(2+\alpha)}
     = \frac{2(2-u)(2-\alpha)}{u(2-u)}
     = u(2 - \alpha) = \sigma(y_1^2), \\
    \sigma^2(y_1)
    &= \frac{(2-u)(-\alpha)}{(2-u)\alpha/y_1} = -y_1.
  \end{aligned}
\]
Hence $L/K$ is a cyclic quartic extension with $\Gal(L/K) = \langle \sigma \rangle \cong
\Z/4\Z$ and $\iota = \sigma^2$. At the real place $v_+$ where $u = +\sqrt{2}$, we have
$2 + \alpha = 2 \pm \sqrt{2+\sqrt{2}} > 0$ so $y_1^2 > 0$ (thus $c_{v_+}|_L = 1$); at the real
place $v_-$ where $u = -\sqrt{2}$, we have $\alpha = \pm\sqrt{2-\sqrt{2}} \in (-1, 1)$ so
$2 + \alpha > 0$ and $y_1^2 < 0$ (thus $c_{v_-}|_L = \iota$). By Proposition~\ref{prop:dichotomy}(c),
$L/K$ requires two admissible values. The element~\eqref{eq:trace-twist} at $w_0 = y_1$
is
\[
  a = \Tr_{L/K}\bigl((2y_1)^2\bigr)
  = 8\,\Tr_{E/K}\bigl(u(2+\alpha)\bigr)
  = 32 u = (4\sqrt{2})^2\sqrt{2} \equiv \sqrt{2} \mod{(K^\times)^2},
\]
recovering the sign-correcting quadratic twist $K(\sqrt{a}) = \Q(\sqrt[4]{2})$. Concretely,
by~\eqref{eq:cyclotomic-bootstrap} we have $16\theta_{16}(X)(\zeta_{16}) = -1$, while
$2\theta_2(u)(-1) = u \notin \iu(-\infty,0]$, so both polynomials are admissible in $\ints_K[X]$
without shifting. For every independent choice of roots $t_{16,X}^{16} = -1$ and $t_{2,u}^2 = u$,
we have $K(t_{16,X}) = \Q(\zeta_{32})$ and $K(t_{2,u}) = \Q(\sqrt[4]{2})$. Using
$(\zeta_{32} + \zeta_{32}^{-1})^2 = 2 + \zeta_{16} + \zeta_{16}^{-1} = 2 + \alpha$, we obtain
\[
  y_1 = \pm t_{2,u} (\zeta_{32} + \zeta_{32}^{-1})
  \in K\bigl(t_{16,X},\ t_{2,u}\bigr),
\]
so $L\subseteq K(t_{16,X},t_{2,u})$ for every choice of the two roots.
\end{example}

\section{The obstruction at a fixed power of two}
\label{sec:dyadic}

At a fixed power of two, a character need not come from $\delta_q$, even up to
a quadratic twist. We compute the obstruction by evaluating the norm class
of Theorem~\ref{thm:cycle-inversion} at the dyadic places. The proof of
Theorem~\ref{thm:dyadic-cokernel} uses the quadratic norm calculations of
Lemma~\ref{lem:self-duality} and requires no class field theory.
Proposition~\ref{prop:brauer-kummer}(b) relates the answer to the local and global
Brauer invariants. The same quadratic norm calculations suffice both to
compute the effect of adjoining roots of unity in Theorem~\ref{thm:truncation}
and to prove sharpness.

\subsection{The cokernel in terms of Hilbert symbols}

Let $K$ be a number field and $q=2^r\ge4$. Put
\[
  \eta_q\coloneqq\zeta_q+\zeta_q^{-1},\qquad
  B\coloneqq K(\eta_q),\qquad F\coloneqq K(\zeta_q).
\]
The \emph{noncyclic dyadic places} form the set
\[
  S_q(K)\coloneqq
  \scomp{v}{v\mid 2,\ \Gal(K_v(\zeta_q)/K_v)\text{ is noncyclic}}.
\]
A subgroup of $(\Z/q\Z)^\times$ missing $-1$ embeds in the cyclic quotient
by $\{\pm1\}$. A subgroup containing $-1$ is the direct product of
$\{\pm1\}$ and its subgroup of exponents congruent to $1$ modulo~$4$.
Thus $v\mid 2$ belongs to $S_q(K)$ precisely when the decomposition group
contains inversion and $[B_w:K_v]>1$ for $w\mid v$.

For every place $v$ of $K$, let $g_v=[B:K]/[B_w:K_v]$ count the places
of $B$ above $v$. Define
\[
  \bigl(\F_2^{S_q(K)}\bigr)_0\coloneqq
  \scomp{(x_v)\in\F_2^{S_q(K)}}{\sum_{v\in S_q(K)} g_v x_v=0}.
\]
This kernel is a hyperplane if some weight is odd and the whole space
otherwise. It is zero when $S_q(K)$ is empty, in particular for $q=4$.

For $\chi\in H^1(K,\Z/q\Z)$ choose $a\in K^\times$ with
$\chi\bmod 2=\kappa_2(a)$. For $v\in S_q(K)$ and $w\mid v$ put
$u_v\coloneqq\Norm_{B_w/K_v}(2+\eta_q)$ and define
\begin{equation}\label{eq:lambda-def}
  \Lambda_{q,v}(\chi)\coloneqq[-1,\beta_q(\chi)]_{B_w}\in\F_2 .
\end{equation}
Here the symbol is evaluated on any representative of the norm class.
Since $K_v(\zeta_q)=B_w(\iu)$ and $\beta_q(\chi)$ is $\Gal(B/K)$-invariant
by~\eqref{eq:obs-q-def}, the symbol is independent of the representative and
of $w$. We use the fixed $\zeta_q$ to form $u_v$ at the chosen $w$.
These homomorphisms form the map
$\Lambda_q=(\Lambda_{q,v})_{v\in S_q(K)}$. As in
Theorem~\ref{thm:cycle-inversion}, we include quadratic characters by
$1\bmod 2\mapsto q/2\bmod q$.

\begin{theorem}[The $2$-power Kummer cokernel]\label{thm:dyadic-cokernel}
Let $K$ be a number field and $q=2^r\ge4$.
\begin{enumerate}[(a)]
  \item If $\chi\in H^1(K,\Z/q\Z)$ and $\chi\bmod 2=\kappa_2(a)$, then
  for every $v\in S_q(K)$ and $w\mid v$ one has
  \begin{equation}\label{eq:lambda-local-formula}
    \Lambda_{q,v}(\chi)=[-1,\beta_q(\chi)]_{B_w}=[a,u_v]_{K_v}.
  \end{equation}
  The image of $\Lambda_q$ satisfies $\sum_{v\in S_q(K)}g_v\Lambda_{q,v}(\chi)=0$.
  \item There is an exact sequence of abelian groups
  \begin{equation}\label{eq:dyadic-cokernel}
    0\longrightarrow\operatorname{im}\delta_q+H^1(K,\Z/2\Z)
      \longrightarrow H^1(K,\Z/q\Z)
      \xrightarrow{\ \Lambda_q\ }\bigl(\F_2^{S_q(K)}\bigr)_0
      \longrightarrow 0 .
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
If $-1\notin\Gal(F/K)$, then $S_q(K)$ is empty and $\delta_q$ is
surjective by Theorem~\ref{thm:cycle-inversion}(b). Assume henceforth that
inversion belongs to $\Gal(F/K)$, so $F=B(\iu)$ is quadratic over $B$.
For a solution $y$ as in that theorem we have
\[
  g(y_\xi)=(g\xi)^{\chi(g)}y_{g\xi},
  \qquad t_0\coloneqq y_{\zeta_q}y_{\zeta_q^{-1}},
  \qquad \beta_q(\chi)=[t_0].
\]

\medskip
\noindent\emph{A single cochain for the global and local formulas.}
We calculate first with $U=D=B$, $E=F$, and also with
$U=K_v$, $D=B_w$, $E=K_v(\zeta_q)$ for $v\in S_q(K)$, using an
embedding $\overline K\hook\overline{K_v}$ inducing $w$.
In both cases $E=D(\iu)$ and inversion generates $\Gal(E/D)$.
Consequently $H\coloneqq\Gal(E/U(\iu))$ maps isomorphically to
$\Gal(D/U)$. Its order $m=[D:U]$ is one over $B$ and even in the local case.

Set $\Norm=\Norm_{D/U}$ and put
\[
  \lambda\coloneqq\prod_{\sigma\in H}(1+\sigma\zeta_q),
  \qquad
  Y_\pm\coloneqq\prod_{\sigma\in H}y_{\sigma(\zeta_q^{\pm1})}.
\]
The pair products are equivariant, so $Y_+Y_-=\Norm t_0$.
Denoting inversion on $E$ by a bar, we have
\[
  \nu\coloneqq\frac{\lambda}{\bar\lambda}
    =\prod_{\sigma\in H}\sigma\zeta_q,\qquad
  \lambda^q=(-1)^m\bigl(\Norm(2+\eta_q)\bigr)^{q/2},
\]
by multiplying the identities
$(1+\zeta_q)/(1+\zeta_q^{-1})=\zeta_q$ and
$(1+\zeta_q)^2=\zeta_q(2+\eta_q)$ over $H$.

For $g\in G_U$ take the least nonnegative representatives
$x_g=\widetilde\chi(g)$ and $e_g=\epsilon(g)$ of the restrictions of
$\chi$ and $\epsilon\coloneqq\kappa_2(-1)$, respectively. Put
\[
  \delta(\chi)(g,h)\coloneqq\frac{x_g+x_h-x_{gh}}q,
  \qquad C_+(g)\coloneqq(g\lambda)^{x_g}Y_-^{e_g}.
\]
The action of $g$ interchanges the two sets of indices exactly when $e_g=1$.
It follows that
\[
  \frac{g\lambda}{gh\lambda}=(g\nu)^{e_h},\qquad
  gY_-=(g\nu)^{-x_g}Y_-^{1-2e_g}(\Norm t_0)^{e_g}.
\]
In the coboundary of $C_+$ the powers $(g\nu)^{x_ge_h}$ and
$(g\nu)^{-x_ge_h}$ cancel. Since $e_{gh}=e_g+e_h-2e_ge_h$ and
$\lambda^q\in U^\times$, we obtain
\begin{equation}\label{eq:brauer-cocycle-id}
  (\lambda^q)^{\delta(\chi)(g,h)}(\Norm t_0)^{e_ge_h}
    =\frac{C_+(g)\,g(C_+(h))}{C_+(gh)}.
\end{equation}
Write $x_g=2j_g+p_g$ with $p_g\in\{0,1\}$. The two carries are related by
\[
  \frac q2\,\delta(\chi)(g,h)=p_gp_h+j_g+j_h-j_{gh}.
\]

Over $B$ we have $\lambda=1+\zeta_q$ and
$C_+(g)=(1+g\zeta_q)^{x_g}y_{\zeta_q^{-1}}^{e_g}$.
For $\psi\in H^1(B,\Z/q\Z)$ and $b\in B^\times$, let $[\psi,b]_B$ denote
the class of $b^{\delta(\psi)}$. Modulo two this convention gives the
quaternion class $[\kappa_2(c),b]_B=[(c,b)_B]$.
In the carry identity the terms $j_g+j_h-j_{gh}$ give a coboundary
after exponentiation. Since a quaternion class is killed by two,
\eqref{eq:brauer-cocycle-id} gives in $\operatorname{Br}(B)$
\begin{equation}\label{eq:brauer-kummer}
  \begin{aligned}
    [(-1,t_0)_B]
      &=[\chi|_{G_B},(1+\zeta_q)^q]_B\\
      &=[\chi|_{G_B},-1]_B+[\kappa_2(a)|_{G_B},2+\eta_q]_B .
  \end{aligned}
\end{equation}

Locally $m$ is even, so $\lambda^q=u_v^{q/2}$. Dividing $C_+(g)$ by
$u_v^{j_g}(\Norm t_0)^{e_g}$ in~\eqref{eq:brauer-cocycle-id} gives a
cochain with coboundary
\[
   \frac{u_v^{p_gp_h}}{(\Norm t_0)^{e_ge_h}} .
\]
Thus the two quadratic cocycles are trivial in cohomology simultaneously.
For a quadratic character $\kappa_2(c)$ with values $d_g\in\{0,1\}$,
the cocycle $b^{d_gd_h}$ is a coboundary exactly when $b$ is a norm
from $U(\sqrt c)$. Indeed, if the character is nontrivial, Hilbert~90
allows us to modify a trivializing cochain by a coboundary so that it
is one on the kernel. Taking either argument in the kernel then shows
that the cochain is constant on cosets and has values fixed by the kernel.
Its value on the other coset has norm $b$, and conversely such a value
defines a trivialization. For the trivial character both conditions
hold automatically. The two norm symbols are therefore equal, and
\eqref{eq:local-projection} gives
\[
   [a,u_v]_U=[-1,\Norm t_0]_U=[-1,t_0]_D .
\]
This proves~\eqref{eq:lambda-local-formula}.

\medskip
\noindent\emph{The weighted sum and the kernel.}
By Lemma~\ref{lem:invariant-norm-classes}, quotienting $H^1(K,\Z/q\Z)$
by $\operatorname{im}\delta_q+H^1(K,\Z/2\Z)$ gives the group of
$\Gal(B/K)$-invariant norm classes over $B$
modulo scalars from $K$. By Lemma~\ref{lem:self-duality}(b)(i), a class
$[t_0]$ comes from a scalar if and only if some $b\in K^\times$ satisfies
\begin{equation}\label{eq:local-killing-criterion}
   [-1,b]_{B_w}=[-1,t_0]_{B_w}
   \qquad\text{for every place $w$ of $B$}.
\end{equation}
If $B=K$, take $b=t_0$. Then $S_q(K)$ is empty and both assertions
follow. Otherwise $[B:K]$ is even.

Over either $K$ or $B$, the symbols with $-1$ identify the norm quotient
for adjoining $\iu$ with the finitely supported families in $\F_2$ of sum
zero on the nonsplit places. Indeed, take the set of places
in~\eqref{eq:unit-norm-symbols} large enough to include the support,
the infinite and dyadic places and to trivialize both class groups
off the chosen sets. The remaining unit symbols vanish, and injectivity
follows from Lemma~\ref{lem:self-duality}(b)(i).

Over $B$, $\Gal(B/K)$-invariance means that the family is constant on the places $w\mid v$
above each place $v$ of $K$. When $w$ is nonsplit in $F/B$, the decomposition group in
$F/K$ contains inversion, and its projection to $\Gal(B/K)$ is nontrivial precisely when that
decomposition group is noncyclic. This occurs at $v\in S_q(K)$, since $F/K$ is
unramified at odd places and archimedean decomposition groups are cyclic.
Every other place $v$ with nonsplit places $w\mid v$ has $B_w=K_v$ and $[B:K]$ places
above $v$, with $[B:K]$ even.
Thus the sum is $\sum_{v\in S_q(K)}g_v\Lambda_{q,v}(\chi)$, proving
\textup{(a)}. Conversely, assign each entry of a vector in
$\bigl(\F_2^{S_q(K)}\bigr)_0$ to all places $w\mid v$ above $v$ and zero elsewhere.
The resulting $\Gal(B/K)$-invariant family has sum zero, so its class lifts to a
character by Lemma~\ref{lem:invariant-norm-classes}.

For $b\in K^\times$, symmetry and~\eqref{eq:local-projection} give
\[
    [-1,b]_{B_w}=[B_w:K_v]\,[-1,b]_{K_v}.
\]
Hence any element of $K^\times$ vanishes above every $v\in S_q(K)$. Conversely, if these
entries vanish, take the common values above the remaining nonsplit places over $K$.
To correct their sum, take the involution of $F/K$ acting nontrivially
on both $B$ and $\iu$. It exists since $\Gal(F/K)$ is the product of
inversion and a nontrivial cyclic $2$-group fixing $\iu$. The quadratic
extension of its fixed field has a nonsplit place
by~\eqref{eq:global-norm-codim}, since splitting everywhere would give
dimension $-1$. At the place $v_*$ below it on $K$ the decomposition group
contains this involution. Thus $\iu\notin K_{v_*}$ and $[B_{w_*}:K_{v_*}]$
is even. Choose the entry at $v_*$ to make the sum zero and put zero
elsewhere. The resulting family is realized by some $b\in K^\times$.
The extra entry disappears over $B$, giving~\eqref{eq:local-killing-criterion}
and proving \textup{(b)}.
\end{proof}

\begin{corollary*}
The exact sequence~\eqref{eq:dyadic-cokernel} splits if and only if
$\bigl(\F_2^{S_q(K)}\bigr)_0=0$. In fact, if $\Lambda_{q,v}(\chi)\ne0$,
then $\chi|_{G_{K_v}}$ has order $q$.
\end{corollary*}

\begin{proof}
If the local order of $\chi$ at $v$ is less than $q$, then
$\chi\bmod2$ vanishes there, so $\Lambda_{q,v}(\chi)=0$
by~\eqref{eq:lambda-local-formula}. Thus a nonzero component forces
local order $q$, whereas the image
of any section is killed by two and lies in $\ker\Lambda_q$.
This proves both assertions. It also gives
\[
 H^1(K,\Z/(q/2)\Z)\ \subseteq\
 \operatorname{im}\delta_q+H^1(K,\Z/2\Z)
\]
by~\eqref{eq:dyadic-cokernel}, since the coefficient inclusion doubles
the values of a character.
\end{proof}

\subsection{The Brauer class of the norm obstruction}

Retain the notation of Theorem~\ref{thm:dyadic-cokernel} and assume that
$-1\in\Gal(F/K)$. For $\chi\in H^1(K,\Z/q\Z)$ put
\[
  \alpha\coloneqq[\chi|_{G_B},(1+\zeta_q)^q]_B\in\operatorname{Br}(B).
\]
On $\operatorname{Br}(B_w)[2]$ we denote by $2\operatorname{inv}_{B_w}$
the composite
\[
  \operatorname{Br}(B_w)[2]\xrightarrow{\ \operatorname{inv}_{B_w}\ }
  \tfrac12\Z/\Z\xrightarrow{\ \sim\ }\F_2,\qquad
  j/2+\Z\longmapsto j\bmod 2.
\]
At a real place we use the usual invariant of the Hamilton quaternions,
$1/2+\Z$, and at a complex place the invariant is zero.

\pagebreak[3]
\begin{proposition}\label{prop:brauer-kummer}
For every representative $t_0\in B^\times$ of $\beta_q(\chi)$ the following hold.
\begin{enumerate}[(a)]
  \item The coboundary identity~\eqref{eq:brauer-cocycle-id} over $B$ gives
  $\alpha=[(-1,t_0)_B]\in\operatorname{Br}(B)[2]$.
  \item For $v\in S_q(K)$ and $w\mid v$ one has
  \[
    \begin{aligned}
      2\operatorname{inv}_{B_w}(\operatorname{res}_w\alpha)
        &=[-1,t_0]_{B_w}=\Lambda_{q,v}(\chi),\\
      \sum_{w\mid v}2\operatorname{inv}_{B_w}(\operatorname{res}_w\alpha)
        &=g_v\Lambda_{q,v}(\chi).
    \end{aligned}
  \]
  If $B\ne K$, the global sum of the invariants gives precisely the
  weighted relation of Theorem~\ref{thm:dyadic-cokernel}\textup{(a)}.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a) start with a solution $y$ as in Theorem~\ref{thm:cycle-inversion}(b).
Write $t_0/t_0(y)=\Norm_{F/B}(z)$ with $z\in F^\times$.
Multiply $y_{\sigma\zeta_q}$ by $\sigma z$ for every $\sigma\in\Gal(F/K)$,
leaving the other orbits unchanged. The multiplier is equivariant, so this
is still a solution, now with pair product $t_0$. Apply
\eqref{eq:brauer-cocycle-id} and~\eqref{eq:brauer-kummer} to this solution.

For~(b), at each finite $w$ the local invariant is an isomorphism
\cite[Ch.~XIII, \S3, Prop.~6]{SerreLF}. A quaternion algebra is split
exactly when the second entry is a norm from adjoining a square root of
the first \cite[Ch.~XIV, \S1, Cor.~1 to Prop.~2, and \S2, p.~207]{SerreLF}.
Thus $2\operatorname{inv}_{B_w}(\operatorname{res}_w\alpha)=[-1,t_0]_{B_w}$,
also at infinity by the real norm criterion. The two formulas follow
from~\eqref{eq:lambda-def}. Since $F$ splits $\alpha$, the global invariant
formula for $F/B$ \cite[Ch.~VII, \S3, Thm.~8]{AT} gives
\[
   \sum_w\operatorname{inv}_{B_w}(\operatorname{res}_w\alpha)=0
   \quad\text{in }\Q/\Z.
\]
If $B\ne K$, every place of $K$ outside $S_q(K)$ that does not split in $F/B$ has an even number of places of $B$ above it, as in
the proof of Theorem~\ref{thm:dyadic-cokernel}. Applying the displayed
identification of $\tfrac12\Z/\Z$ with $\F_2$ leaves exactly
$\sum_{v\in S_q(K)}g_v\Lambda_{q,v}(\chi)=0$. If $B=K$, the latter
relation is empty.
\end{proof}

\begin{example}[A single dyadic place of weight two]\label{ex:ms-34}
For noncyclic $\Gal(F/K)$ the group of special projective conorms
$S_K$ of Martinais and Schneps \cite[pp.~184--185, Lem.~3.1]{MS}
identifies with
\[
  \bigl(B^\times/\Norm_{F/B}(F^\times)\bigr)^{\Gal(B/K)}
    \big/ \operatorname{im}(K^\times)
    \simeq \bigl(\F_2^{S_q(K)}\bigr)_0 .
\]
Indeed, if $c$ is inversion and $\gamma$ generates $\Gal(F/K(\iu))$,
their group consists of $u\in F^\times$ of norm one over $K$, modulo
products of $\gamma(x)/x$ and $c(y)/y$ with $x,y\in F^\times$.
By Hilbert~90, $u c(u)=\gamma(z)/z$ for some $z\in B^\times$ unique
modulo $K^\times$. Replacing $u$ by $u\gamma(x)/x$ multiplies $z$
by $\Norm_{F/B}(x)$ modulo $K^\times$, and two choices of $u$ for
the same $z$ differ by $c(y)/y$. Conversely, invariance of $[z]$ gives
such a $u$, necessarily of norm one over $K$. This proves the first
identification. The second follows from surjectivity of $\beta_q$ and
the description of quadratic twists in Theorem~\ref{thm:dyadic-cokernel}.

Take $K=\Q(\sqrt{34})$ and $q=16$. Since $K$ ramifies at $17$, it is
disjoint from $\Q(\zeta_{16})$ over $\Q$. Thus $[B:K]=4$.
There is just one dyadic place $v$, and $K_v=\Q_2(\sqrt2)$ since
$17\equiv1\bmod8$. For $w\mid v$ we have
\[
  \Gal(K_v(\zeta_{16})/K_v)=\langle -1,9\rangle\cong(\Z/2\Z)^2,
  \qquad B_w=\Q_2(\eta_{16}),\qquad [B_w:K_v]=2 .
\]
Hence $S_{16}(K)=\{v\}$ and $g_v=2$. In particular $S_K\simeq\F_2$,
contrary to the single-place assertion in
\cite[Thm.~3.6(ii), pp.~187--188]{MS}. The two equal local symbols above
$v$ sum to zero even when both are nonzero.

For an explicit representative take
$z=1+\eta_{16}+\eta_{16}^2=3+\sqrt2+\eta_{16}$. We have
\[
  \Norm_{\Q(\eta_{16})/\Q(\sqrt2)}(z)=9+5\sqrt2,\qquad
  \Norm_{\Q(\eta_{16})/\Q}(z)=31 .
\]
The element $z$ is totally positive. At odd places away from $31$ it is
a unit. Since $34^{15}\equiv-1\bmod31$, the prime $31$ is inert in $K$,
so the completions above it contain $\iu$. Thus the only nonzero symbols
are at the two dyadic places of $B$, where~\eqref{eq:local-projection} gives
\[
    [-1,z]_{B_w}=[-1,31]_{\Q_2}=1 .
\]
Indeed, scaling a pair in $\Q_2^2$ by a power of two to make it integral
and primitive gives a sum of squares congruent to $1$ or $2$ modulo four.
If the original sum is a unit the scaling is trivial and the sum is $1\bmod4$. The list is invariant,
and scalars from $K^\times$ have zero symbols at these two places.
Thus $[z]$ represents the nonzero element of the quotient.

At $q=32$ the local degree over $B_w$ doubles, so the image of this
particular class becomes trivial by~\eqref{eq:local-projection} and
Lemma~\ref{lem:self-duality}(b)(i). The new cokernel still has order two.
Indeed the global and local degrees of the real cyclotomic extension
both double, leaving one noncyclic place of weight two.
At each exponent the index remains two after adjoining all roots of
unity. In the notation of Theorem~\ref{thm:truncation}(b), $m_v=1$.
Since $K\subset\Q(\zeta_{8\cdot17})$, the odd factors away from $17$
are independent of the factors at $2$ and $17$ and contribute only even
values on $\sigma_2$, as in the proof of that theorem. On the latter
two factors $\sigma_2$ has components $(1,2)$. After discarding the
pro-$17$ kernel, which every $2$-power character kills, this element
has order eight since $2^4\equiv-1\bmod17$. Its image in $\Z/q\Z$ is
therefore even for both $q=16$ and $q=32$.
\end{example}

\subsection{Jumps and stabilization in the cyclotomic tower}

Fix a dyadic power $q = 2^r \ge 8$ and a number field $K$, and set $e \coloneqq v_2([K : \Q])$.
Let $K^{\ab}[q] \subseteq K^{\ab}$ denote the maximal abelian extension of $K$ of exponent
dividing $q$ (so $\Gal(K^{\ab}[q]/K)^\vee \cong H^1(K,\Z/q\Z)$ by Pontryagin duality).
For $r+1\le j\le\infty$ put $M_j\coloneqq\Q(\mu_{2'},\mu_{2^j})$, where
$\mu_{2'}$ denotes all roots of unity of odd order and
$\mu_{2^\infty}\coloneqq\bigcup_{j\ge1}\mu_{2^j}$. Set
\[
  K_{\pi_2,\pi_q,j}\coloneqq K^{\ab}[q]\cap
  \bigl(K_{\pi_2}K_{\pi_q}M_j\bigr).
\]
For $4\le h\mid q$, Lemma~\ref{lem:invariant-norm-classes} carries
$\operatorname{im}\delta_h$ into $\operatorname{im}\delta_q$ under the
coefficient inclusion, so $K_{\pi_h}\subseteq K_{\pi_q}$.
By the proof of Theorem~\ref{thm:generation}, the values at admissible pairs $(h,f)$
generate $K_{\pi_h}(\mu_h)$ over $K$. Since $\mu_h\subseteq M_j$ for $h\mid q$,
the values with $2\le h\mid q$ therefore generate $K_{\pi_2}K_{\pi_q}M_j$ over $KM_j$.
We start at $j=r+1$ because $\mu_{2^{r+1}}\subseteq K_{\pi_q}(\mu_q)$
by~\eqref{eq:cyclotomic-bootstrap}.

Let $H_{K,j}\coloneqq
\Gal(M_j / (K \cap M_j)) \cong \Gal(K M_j / K) \le \Gal(M_j / \Q) \cong
\Z_2^\times / (1 + 2^j\Z_2) \times \prod_{\ell\ne2}\Z_\ell^\times$
(with $1 + 2^\infty\Z_2\coloneqq \{1\}$).
Let $\sigma_2 \coloneqq (1, 2) \in \Z_2^\times \times \prod_{\ell\ne2}\Z_\ell^\times$ act trivially on $\mu_{2^\infty}$ and as $\Frob_2$ on
$\mu_{2'}$, and let $d_0 \ge 1$ be the minimal positive integer such that
$\sigma_2^{d_0} \in H_{K,\infty}$ (since $\operatorname{ord}_{2^d-1}(2)=d$ identifies
$\overline{\langle \sigma_2 \rangle} \cong \widehat{\Z}$ and $[K:\Q]<\infty$ ensures
$d_0<\infty$, giving $H_{K,\infty} \cap \overline{\langle \sigma_2 \rangle} =
\overline{\langle \sigma_2^{d_0} \rangle}$). For each $v \in S_q(K)$, let
$K_v \cap \Q_2(\zeta_q+\zeta_q^{-1}) = \Q_2(\zeta_{2^{s_v}}+\zeta_{2^{s_v}}^{-1})$ ($2 \le s_v < r$)
and put $m_v \coloneqq [K_v(\zeta_q+\zeta_q^{-1}) : \Q_2(\zeta_q+\zeta_q^{-1})] =
[K_v : \Q_2] / 2^{s_v - 2} \in \Z_{>0}$; as shown in the proof below, $d_0 \mid m_v$ for all
$v \in S_q(K)$, so we may define the canonical binary vector $\lambda_0 \in \F_2^{S_q(K)}$ by
\[
  (\lambda_0)_v \coloneqq \frac{m_v}{d_0} \bmod 2 \qquad \bigl(v \in S_q(K)\bigr).
\]
Finally, define $j_0\colon \Z_{\ge 3} \times \Z_{\ge 0} \to \Z_{>0}$ by
\[
  j_0(r, e) \coloneqq
  \begin{cases}
    r + 1 & \text{if } e = 0 \text{ or } (r, e) = (3, 1), \\
    r + e + 2 - \mathbf{1}_{r=3} & \text{otherwise.}
  \end{cases}
\]

\begin{theorem}\label{thm:truncation}
Let $K$ be a number field, let $q = 2^r \ge 8$, and let $e = v_2([K:\Q])$.
\begin{enumerate}[(a)]
  \item For every $r + 1 \le j \le \infty$, Pontryagin duality gives a canonical isomorphism
  \begin{equation}\label{eq:truncation-duality}
    \Gal\bigl(K^{\ab}[q] / K_{\pi_2,\pi_q,j}\bigr)^\vee
     \simeq
    \frac{\bigl(\F_2^{S_q(K)}\bigr)_0}{\Lambda_q\Bigl(H^1\bigl(\Gal(K(\mu_{2'},
    \mu_{2^j})/K),\ \Z/q\Z\bigr)\Bigr)}.
  \end{equation}
  \item For every $j$, the cyclotomic image
  $\Lambda_q\bigl(H^1(\Gal(K(\mu_{2'},\mu_{2^j})/K),\Z/q\Z)\bigr)$ is contained in
  the at-most-$1$-dimensional subspace $\F_2 \lambda_0 \cap (\F_2^{S_q(K)})_0$. Consequently,
  adjoining all roots of unity reduces the cokernel index
  $[K^{\ab}[q] : K_{\pi_2,\pi_q,r+1}]$ by a factor of $1$ or $2$.
  \item Let $G=\widehat{\Z}^{\times}$, $H=H_{K,\infty}$ and $x=(5,1)$.
  For finite $j>r+1$, the tower $K_{\pi_2,\pi_q,j}$ has a strict jump at $j$
  if and only if
  \[
    \lambda_0\ne0\qquad\text{and}\qquad
    \sigma_2^{d_0q/2}\equiv x^{2^{j-3}}\not\equiv1\pmod{H^q}.
  \]
  There is at most one such jump, of index two. For fixed $r,e$ the possible
  levels are exactly $r+3\le j\le j_0(r,e)$, or $r+3\le j\le r+e+1$
  if we require $S_8(K)\ne\varnothing$.
  Every level in either range occurs for a totally real cyclic field
  of degree $2^e$ over $\Q$, linearly disjoint from $\Q(\mu_{2^\infty})$.
  In particular,
  \begin{equation}\label{eq:stopping-bound}
    K_{\pi_2,\pi_q,j} = K_{\pi_2,\pi_q,j_0(r,e)}
    \qquad \text{for all } j \ge j_0(r, e).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By quadratic Kummer theory, $\operatorname{im}\delta_2=H^1(K,\Z/2\Z)$.
Thus the description of the fibre splitting fields in Section~\ref{sec:cycle-inversion} gives
\[
  K_{\pi_2}K_{\pi_q}M_j
   =\bigvee_{\lambda\in\operatorname{im}\delta_q+H^1(K,\Z/2\Z)} K M_j L_\lambda .
\]

Under Pontryagin duality the character group of this compositum is the sum
of the characters factoring through $K M_j/K$ and the subgroup
$\operatorname{im}\delta_q+H^1(K,\Z/2\Z)$. Intersecting the field with
$K^{\ab}[q]$ takes the $q$-torsion of the sum. Since $q$ kills the second
summand, only the cyclotomic term needs to be restricted. Thus the character
group of $K_{\pi_2,\pi_q,j}/K$ is
\[
  \operatorname{im}\delta_q+H^1(K,\Z/2\Z)+H^1(H_{K,j},\Z/q\Z)
  \subseteq H^1(K,\Z/q\Z),
\]
where we use inflation and the coefficient inclusion. Taking the quotient
by this subgroup and using exactness of~\eqref{eq:dyadic-cokernel}
as a sequence of abelian groups gives~\eqref{eq:truncation-duality}.

\medskip
\noindent(b) Fix $v\in S_q(K)$ and a place above $v$, inducing $w$ on $B$.
Put $U\coloneqq\Q_2(\eta_q)$ and $b\coloneqq 2+\eta_q$.
For $\psi\in H^1(H_{K,j},\Z/q\Z)$ let $\kappa_2(a)$ be the inflation
of $\psi\bmod 2$ to $G_K$. By~\eqref{eq:lambda-local-formula}
and two applications of~\eqref{eq:local-projection},
\[
 \Lambda_{q,v}(\psi)=[a,u_v]_{K_v}=[a,b]_{B_w}=[\Norm_{B_w/U}a,b]_U .
\]
Take representatives $\tau$ of the $m_v$ left cosets of $G_{B_w}$ in $G_U$.
Then $y\coloneqq\prod_\tau\tau(\sqrt a)$ satisfies $y^2=\Norm_{B_w/U}a$.
For $g\in G_U$ write $g\tau=\tau' h_\tau$ with $h_\tau\in G_{B_w}$.
Since $\tau\mapsto\tau'$ is a permutation and the cyclotomic image is abelian,
\[
  \prod_\tau (h_\tau|_{M_\infty})=(g|_{M_\infty})^{m_v}\in H_{K,\infty},
  \qquad
  \frac{g(y)}{y}=(-1)^{\psi((g|_{M_j})^{m_v})}.
\]
Indeed the second equality follows by multiplying the signs
$h_\tau(\sqrt a)/\sqrt a$.

Over $U$ the odd-order roots of unity generate the maximal unramified
extension, whereas the $2$-power roots generate a totally ramified
extension. Thus the two Galois groups form a direct product. Since the
residue field is $\F_2$, arithmetic Frobenius on the first factor and
the identity on the second give $\sigma_2$. In particular $d_0\mid m_v$.

Pairing with $b$ evaluates any quadratic character of this product at
$\sigma_2$. Indeed $b$ is a uniformizer, since its norm to $\Q_2$ is
$\Phi_q(-1)=2$, so it is not a norm from the unramified quadratic extension.
On the other hand, for $l\ge r$ take $\xi^{2^{l-r}}=-\zeta_q$. Then
\[
 \Norm_{\Q_2(\xi)/\Q_2(\zeta_q)}(1-\xi)=1+\zeta_q,\qquad
 \Norm_{\Q_2(\zeta_q)/U}(1+\zeta_q)=b .
\]
Thus $b$ is a norm from every quadratic subextension of the second tower.
By bilinearity, applying this evaluation to $\kappa_2(\Norm_{B_w/U}a)$ gives
\[
  \Lambda_{q,v}(\psi)
  = \psi(\sigma_2^{m_v}) \bmod 2
  = \Bigl(\frac{m_v}{d_0} \bmod 2\Bigr)\bigl(\psi(\sigma_2^{d_0}) \bmod 2\bigr)
  = (\lambda_0)_v \cdot \bigl(\psi(\sigma_2^{d_0}) \bmod 2\bigr).
\]
Hence $\Lambda_q(\psi) \in \F_2 \lambda_0 \cap (\F_2^{S_q(K)})_0$, proving that adjoining all roots
of unity reduces the index by at most a factor of $2$.
Equivalently, local reciprocity evaluates $\psi\bmod 2$ on the Artin
symbol of $u_v$, whose cyclotomic action is that of
$\Norm_{B_w/\Q_2}b=2^{m_v}$ over $\Q_2$
\cite[Ch.~XIII, \S4, Props.~10(a), 12--13, and Ch.~XIV, \S2, Prop.~6]{SerreLF}.

\medskip
\noindent(c) By~\eqref{eq:truncation-duality} and \textup{(b)},
a jump occurs precisely when the cyclotomic image grows from zero
to $\F_2\lambda_0$. We may therefore assume $\lambda_0\ne0$.

Let $I=1+4\Z_2$ act only at two, so $I=\overline{\langle x\rangle}$.
For finite $j$ we have $H_{K,j}\cong H/(H\cap I^{2^{j-2}})$. Thus an
element of $H$ maps to a $q$-th power at level $j$ exactly when it
belongs to $H^q I^{2^{j-2}}$.
Continuous characters into $\Z/q\Z$ separate classes modulo $q$-th powers
in any profinite abelian group. Indeed the power subgroup is compact,
and a nontrivial class survives in a finite quotient of exponent dividing
$q$, hence in one of its cyclic factors. By \textup{(b)}, $\Lambda_q(\chi)\ne0$
if and only if $\chi(\sigma_2^{d_0})$ is odd, equivalently $\chi(\sigma_2^{d_0q/2})\ne0$.
Consequently
\[
  \Lambda_q\bigl(H^1(H_{K,j},\Z/q\Z)\bigr)\ne0
  \iff
  \sigma_2^{d_0q/2}H^q\notin\langle x^{2^{j-2}}H^q\rangle .
\]
At infinity the subgroup on the right is trivial. At finite levels it is
a finite cyclic $2$-group since $H$ is open. Each step replaces it by
its subgroup of squares. The class $\sigma_2^{d_0q/2}H^q$ has order at
most two, so it leaves the subgroup exactly when it generates the preceding
group of order two. This proves the criterion. At $j=r+2$ the congruence
would identify the distinct images of $1$ and $x^{q/2}$ in $I/I^q$.

Put $N=[G:H]=[K\cap M_\infty:\Q]$ and
\[
  A_r=G^q/H^q,\qquad X_r=I^qH^q/H^q,\qquad w_r=\sigma_2^{q/2}H^q .
\]
The $q$-th power map $G/H\twoheadrightarrow A_r$ gives
$\#A_r\mid N\mid[K:\Q]$. Over $\Q$ we have $S_q(\Q)=\{2\}$ and
$g_2=m_2=1$. By \textup{(b)} and the weighted relation, every continuous
character $G\to\Z/q\Z$ is even on $\sigma_2$, hence $w_r\in A_r$ by
separation. The same parity holds on any subproduct of the odd-prime
factors by projection.

For finite $j$ set $a=\max(0,j-r-2)$. Since $I$ is a direct factor of $G$,
$G^q\cap I^{2^{j-2}}=I^{q2^a}$. The preceding test therefore becomes
\[
  w_r^{d_0}\notin X_r^{2^a}
  \iff
  \operatorname{ord}_{A_r/X_r^{2^a}}(w_r)=2d_0 .
\]
Indeed the order of $\sigma_2H^q$ is a multiple of $d_0$ dividing $qd_0$.
Thus $w_r^{d_0}\ne1$ precisely when this order is $qd_0$, or equivalently
$w_r$ has order $2d_0$. Any nontrivial intersection of $\langle w_r\rangle$
with the $2$-group $X_r^{2^a}$ then contains $w_r^{d_0}$, its unique involution.

If $w_r^{d_0}=1$, all images vanish. If $w_r^{d_0}\notin X_r$, the initial
image is nonzero. In the remaining case let $2^c=\#X_r$. The unique
involution $w_r^{d_0}$ of $X_r$ belongs to $X_r^{2^a}$ exactly when $a<c$,
so the jump occurs at $r+2+c$ with $1\le c\le e$.

If $v\in S_8(K)$, the local group modulo eight is full. Lift $5\bmod8$
to $(z,t)\in H$ in the decomposition group at $v$. Then $(z,1)$ generates
$I$ topologically and $(1,t)\in\overline{\langle\sigma_2\rangle}$ by
unramifiedness of the odd-order roots of unity at two.
Thus $IH/H\subseteq\langle\sigma_2H\rangle$, so $X_r\subseteq\langle w_r^2\rangle$.
At a jump $2^c\mid d_0$ and $2d_0\mid\#A_r$, giving $c\le e-1$.
For $r=3$ a nonzero image already requires $S_8(K)\ne\varnothing$.
Thus~\eqref{eq:stopping-bound} holds, with no jump for $e=0$ or $(r,e)=(3,1)$.

Suppose the image at infinity is nonzero and put $2^{c_H}=[I:I\cap H]$.
If $N=2d_0$, the power map is an isomorphism onto $\langle w_r\rangle$
since $\operatorname{ord}(w_r)=N$. If $S_8(K)\ne\varnothing$, it is injective on
$\langle\sigma_2H\rangle\supseteq IH/H$ since $w_r^2$ has order $d_0$.
In either case $\#X_r=2^{c_H}$ and $X_r\subseteq\langle w_r\rangle$.
The first nonzero level is $r+1$ for $c_H=0$ and $r+2+c_H$ otherwise.

To realize all the levels, take $0\le\delta<e$ with $r+\delta\ge4$
and put $j_*=r+e+2-\delta$. We need a prime $p\equiv1\mod{2^{r+e}}$
for which $2$ is a square but not a fourth power.
In $K_0=\Q(\zeta_{2^{r+e}})$ the element $u=\sqrt2=\zeta_8+\zeta_8^{-1}$
is not a square by Example~\ref{ex:separation}(1), and $17u$ has valuation
one above the unramified prime $17$.
Enlarge the set $S$ of archimedean places and those above $2$ and $17$
until the $S$-class groups of $K_0$ and $K_0(\sqrt{17u})$ are trivial.
By Lemma~\ref{lem:self-duality}(a), at some place in $S$ the square
class of $u$ is neither trivial nor that of $17u$.
Since $K_0$ is totally imaginary and $17$ is a square in $\Q_2$, this
place lies above an odd prime $p$. By Hensel's lemma the unit $u$
has nonsquare reduction $\bar u$.

The subgroup $\langle\bar u\rangle$ has odd index in the cyclic
multiplicative group of the residue field. It therefore contains the
reduction of $\zeta_{2^{r+e}}$, still of order $2^{r+e}$. As $r+e\ge4$,
$\zeta_8$ is an even power of $\zeta_{2^{r+e}}$, so its reduction lies in
$\langle\bar u^2\rangle=\langle2\rangle\subseteq\F_p^\times$.
Thus $\bar u$ itself lies in $\F_p^\times$, whence $2^{r+e}\mid p-1$.
Both square roots $\pm\bar u$ of $2$ are nonsquares in $\F_p$
since $-1$ is a square.

Choose a primitive root $g$ modulo $p$ and an odd integer $d$ with
$2\equiv g^{2d}\mod{p}$. Using the exponents on the roots of unity of
orders $2^{j_*}$ and $p$, consider the surjection
\[
  \rho\colon G\longrightarrow\Z/(2^e q)\Z,\qquad
  (\pm5^u,g^v)\longmapsto v-2^\delta u\bmod 2^e q .
\]
It is well defined since $2^\delta 2^{j_*-2}=2^e q\mid p-1$.
Let $K$ be the fixed field of $H=\ker(\rho\bmod 2^e)$ in $M_\infty$.
Then $K/\Q$ is cyclic of degree $2^e$. Complex conjugation fixes $K$,
since $2^e\mid(p-1)/2$. The congruence $v\equiv2^\delta u\mod{2^e}$
is soluble for every $u$, so $H$ projects onto the full dyadic factor
and $K\cap\Q(\mu_{2^\infty})=\Q$.

At two the decomposition group $D_2\le G$ projects onto
$\Z_2^\times\times\langle g^{2d}\rangle$ in $\Z_2^\times\times\F_p^\times$
by total ramification and Frobenius. Thus $v$ runs through the even
classes modulo $2^e$ independently of $u$.
Put $b=\min(1,\delta)$. The image of $D_2$ in $G/H$ is $2^b\Z/2^e\Z$,
giving $2^b$ places of local degree $2^{e-b}$. In $D_2\cap H$ the possible
$u$ are the multiples of $2^{1-b}$. It follows that at each dyadic
place~$v$ we have
\[
  \Gal(K_v(\zeta_q)/K_v)=\langle-1,5^{2^{1-b}}\bmod q\rangle,
  \qquad g_v=2^{1-b},\qquad m_v=2^{e-1}=d_0 .
\]
Indeed the local group contains inversion and has index $2^{1-b}$,
and $\sigma_2$ maps to $2d\bmod 2^e$. The group is noncyclic since
$r+b\ge4$. It is full modulo eight precisely when $\delta\ge1$.
Thus every entry of $\lambda_0$ is one. The weighted relation leaves
a one-dimensional kernel, with one place of weight two or two of weight one.

On $G^q$, division of $\rho$ by $q$ kills $H^q$ and induces a surjection
$A_r\to\Z/2^e\Z$, necessarily an isomorphism since $\#A_r\le[G:H]=2^e$.
It sends the two sides of the congruence at $j_*$ to $d\,2^{e-1}$
and $-2^{e-1}$ modulo $2^e$. They agree and are nonzero.
On $H$, division of the same homomorphism by $2^e$ gives the character
$\chi_*\colon\Gal(\Q(\zeta_{2^{j_*}},\zeta_p)/K)\to\Z/q\Z$ defined by
\begin{equation}\label{eq:sharp-chi-star}
  \chi_*(\pm 5^u,\ g^v) \coloneqq \frac{v - 2^\delta u}{2^e} \bmod q .
\end{equation}
Since $\chi_*(\sigma_2^{m_v})=d\bmod q$ is odd, the index in~\eqref{eq:truncation-duality}
drops from two to one at $j_*$. Varying $\delta$ realizes every asserted
level, with $\delta=\mathbf{1}_{r=3}$ giving the bound in~\eqref{eq:stopping-bound}.
\end{proof}

\begin{example}
\label{ex:truncation-witnesses}
Take $q = 16$ ($r = 4$) and put $\eta_{16} \coloneqq \zeta_{16} + \zeta_{16}^{-1} =
\sqrt{2 + \sqrt{2}}$.
\begin{enumerate}[(a)]
  \item Let $K=\Q(\sqrt{17})$.
  Since $17\equiv1\bmod8$, the two completions at $2$ are both $\Q_2$.
  For $q=16,32$ both weights are one, so
  $(\F_2^{S_q(K)})_0=\langle(1,1)\rangle$ and $m_v=1$ at both places.
  Since $K\subset\Q(\zeta_{17})$,
  \[
    H_{K,\infty}=\Z_2^\times\times(\Z_{17}^\times)^2
                  \times\prod_{\ell\ne2,17}\Z_\ell^\times .
  \]
  The $2$-Sylow subgroup of $(\Z_{17}^\times)^2$ has order eight.
  For odd $\ell\ne17$, either $v_2(\ell-1)\le2$ or $\ell\equiv1\bmod8$
  and $2$ is a square in $\Z_\ell^\times$. Thus every continuous
  $\psi\colon H_{K,\infty}\to\Z/q\Z$ takes an even value on $\sigma_2$.
  By Theorem~\ref{thm:truncation}(b) and its proof, $\Lambda_q(\psi)=0$.
  Hence~\eqref{eq:truncation-duality} gives
  $[K^{\ab}[q]:K_{\pi_2,\pi_q,\infty}]=2$ for both exponents.

  At $q=16$ use $z=1+\eta_{16}+\eta_{16}^2$ from Example~\ref{ex:ms-34}.
  Since $17^{15}\equiv-1\bmod31$, the same argument gives the two dyadic
  symbols $(1,1)$ and zero elsewhere. By the proof of
  Theorem~\ref{thm:dyadic-cokernel} this class lifts to a character
  $\chi$ with $L_\chi\not\subseteq K_{\pi_2,\pi_{16},\infty}$.
  Regard the same character $\chi$ modulo $32$. Its kernel is unchanged.
  By~\eqref{eq:obs-doubling} with $a=1$, the class $\beta_{32}(\chi)$
  is still represented by $z$. Both dyadic local degrees have doubled,
  so~\eqref{eq:local-projection} and Lemma~\ref{lem:self-duality}(b)(i)
  give $\beta_{32}(\chi)=1$. Hence $\chi\in\operatorname{im}\delta_{32}$.

  \item Let $K=\Q(\sqrt{194})$.
  Since $97\equiv1\bmod8$, there is one dyadic place $v$, with $K_v=\Q_2(\sqrt2)$.
  Thus $S_{16}(K)=\{v\}$, $g_v=2$ and $m_v=1$.

  In the proof of Theorem~\ref{thm:truncation}(c) take $r=4$, $e=1$, $p=97$,
  $g=5$ and $d=17$. Indeed, $(5^{32},5^{34},5^{48})\equiv(35,2,-1)\mod{97}$,
  so $5$ has order $96$. The pairs $(\pm5^u,5^{v'})$ fixing $K$ are those
  with $u\equiv v'\bmod2$, by their actions on $\sqrt2$ and $\sqrt{97}$.
  At $j=7$, \eqref{eq:sharp-chi-star} gives
  $\chi_*(\pm5^u,5^{v'})=(v'-u)/2\bmod16$, so $\chi_*(1,5^{34})$ is odd.
  At $j=6$, $(25,1)$ has order eight, so every $\Z/16\Z$-valued character
  is even on $(1,5^{34})=(5,5^{17})^2(25,1)^{-1}$. Such characters kill
  the pro-$97$ kernel of reduction modulo $97$. The other odd factors
  contribute even values on $\sigma_2$ as in (a). The proof of
  Theorem~\ref{thm:truncation}(b) now gives $\Lambda_{16,v}(\chi_*)=1$
  and $\Lambda_{16,v}(\psi)=0$ for every cyclotomic character $\psi$ at $j=6$.
  Hence by~\eqref{eq:truncation-duality},
  \[
    [K^{\ab}[16]:K_{\pi_2,\pi_{16},6}]=2,\qquad K_{\pi_2,\pi_{16},7}=K^{\ab}[16].
  \]

  To identify the full class in~\eqref{eq:obs-q-def}, put
  $z_*\coloneqq1-3\eta_{16}+3\eta_{16}^2=3(\eta_{16}-\tfrac12)^2+\tfrac14$.
  We claim that $\beta_{16}(\chi_*)=[-z_*]\ne[z_*]$.
  The real places determine the sign. By abelianity over $\Q$, all complex
  conjugations map to $c=(-1,5^{48})$ and $\chi_*(c)=8$. Thus
  $\jmath(t_0)=-|\jmath(y_{\zeta_{16}})|^2$ for every embedding
  $\jmath\colon\overline K\hook\C$, whereas $z_*$ is totally positive.

  The successive norms of $z_*$ from $\Q(\eta_{16})$ through $\Q(\sqrt2)$
  to $\Q$ are $49+33\sqrt2$ and $223$. At both $w\mid v$ we have
  $B_w=\Q_2(\eta_{16})$ of degree four over $\Q_2$. By~\eqref{eq:local-projection}
  and symmetry, $[-1,\pm z_*]_{B_w}=[-1,223]_{\Q_2}=1$ since $223\equiv3\bmod4$.

  At places above $97$ or $223$, Hensel's lemma gives $\iu\in B_w$ from
  $22^2+1=5\cdot97$ and $(10\sqrt{194})^2+1=87\cdot223$.
  At every remaining nonsplit odd place $z_*$ is a unit. Inertia fixes both
  entries of the pair since $\chi_*$ and $\mu_{16}$ are unramified there.
  A local lift of inversion interchanges the entries up to roots of unity,
  so their valuations are equal integers. Thus $t_0$ has even valuation
  and both $t_0$ and $-z_*$ are norms from the unramified quadratic extension.
  Hence $t_0/(-z_*)$ is a local norm everywhere, proving the claim by
  Lemma~\ref{lem:self-duality}(b)(i). Multiplying all entries of $y$ by $\iu$
  realizes the twist by $\kappa_2(-1)$ under $1\mapsto8$, so
  $\beta_{16}(\chi_*+\kappa_2(-1))=[z_*]$.
\end{enumerate}
\end{example}

\section{The proof of \texorpdfstring{Theorem~\ref*{thm:main-III}}{Theorem C}}
\label{sec:pythagorean}

For number fields the proof of Theorem~\ref{thm:generation} chooses a quadratic
twist to correct the signs of the pair product. Lemma~\ref{lem:self-duality}(b)(iii)
then makes the corrected product a norm at every sufficiently high dyadic exponent.
Over an arbitrary field $K$ of characteristic~$0$ this cancellation can fail.
We determine the remaining obstruction by passing to the infinite
real-cyclotomic dyadic tower, and construct an explicit field $K$ with a fixed complex embedding
for which $[K^{\ab}:\bigvee_q K_{\pi_q}]=\infty$.

\subsection{Invariant norm classes and sums of squares}
\label{subsec:pythagorean-defect}

Let $K$ be any field of characteristic zero. Fix an algebraic closure
$\overline K$ and compatible primitive roots of unity $\zeta_h$ in it.
Let $G_K$ denote $\Gal(\overline K/K)$. No complex embedding is needed here.
For each prime power $q=p^r$, an element $f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ is represented by
a polynomial in $K[X]$ nonvanishing on $\mu_q^*$. As in Section~\ref{sec:cycle-inversion},
$K_{\pi_q}$ is the compositum of the splitting fields $L_{\delta_q(f)}$ of the
fibres of $\pi_q$ over these points. After adjoining $\zeta_q$ the fibre over $f$ has equation
$t^q=q\theta_q(f)(\zeta_q)$, where
\begin{equation}
  q\theta_q(f)(\zeta_q)
   = \prod_{a \in (\Z/q\Z)^\times} f\bigl(\sigma_a^{-1}(\zeta_q)\bigr)^{q\fpart{a/q}}
   \in K(\zeta_q)^\times .
\end{equation}
We will use the equality
\begin{equation}\label{eq:fibre-radicals}
  K_{\pi_q}(\mu_q)=K\Bigl(\sqrt[q]{q\theta_q(f)(\zeta_q)}:f\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)\Bigr)
\end{equation}
for arbitrary choices of the roots, proved in Lemma~\ref{lem:radical-subfields}(a) below.
To isolate the infinite dyadic obstruction, set
\begin{equation}
  B_l \coloneqq K(\zeta_{2^l}+\zeta_{2^l}^{-1}),\qquad
  F_l \coloneqq K(\zeta_{2^l})=B_l(\iu)\qquad(l\ge2),
\end{equation}
with norm quotient
$D_l\coloneqq B_l^\times/\Norm_{F_l/B_l}(F_l^\times)$, and form the unions along the dyadic
cyclotomic tower:
\begin{equation}
  L \coloneqq K(\mu_{2^\infty}^+) = \bigcup_{l\ge2} B_l,\qquad
  L(\iu) = K(\mu_{2^\infty}) = \bigcup_{l\ge2} F_l.
\end{equation}
We take continuous cohomology with discrete coefficients.
For a field $E$ of characteristic zero, let $\Sigma E^2$ denote the multiplicative
group of nonzero sums of squares and $D_E(2)$ its subgroup of sums of two
squares~\cite[\S4, p.~264]{BGvG14}. Indeed,
\[
  D_E(2)=\Norm_{E(\iu)/E}\bigl(E(\iu)^\times\bigr).
\]
For $\iu\notin E$ this is the formula for the quadratic norm. If $\iu\in E$,
both sides equal $E^\times$, since $4u=(u+1)^2+\iu^2(u-1)^2$.
Thus $D_l=B_l^\times/D_{B_l}(2)$. Every square belongs to $D_L(2)$, so $L^\times/D_L(2)$ and
$\Sigma L^2/D_L(2)$ are killed by~$2$.

Set
\[
  \Char(K)\coloneqq\operatorname{Hom}_{\mathrm{cont}}(G_K,\Q/\Z),
  \qquad \Char(E/K)\coloneqq\Gal(E/K)^\vee\subseteq \Char(K)
  \quad(K\subseteq E\subseteq K^{\ab}),
\]
using inflation for the inclusion. Via $1\bmod n\mapsto 1/n\bmod\Z$
we identify $H^1(K,\Z/n\Z)$ with $\Char(K)[n]$. Let $\Char(K)\{2'\}$
denote the subgroup of characters of odd order.

\begin{lemma}\label{lem:radical-subfields}
Let $K$ be a field of characteristic zero.
\begin{enumerate}[(a)]
  \item For every prime power $q=p^r$, \eqref{eq:fibre-radicals} holds and
    $\mu_{pq}\subseteq K_{\pi_q}(\mu_q)\subseteq K^{\ab}$. Moreover,
    \[
      \bigvee_q K_{\pi_q}(\mu_q)=\bigvee_q K_{\pi_q}.
    \]
  \item Allowing arbitrary composite integers $h\ge2$ and polynomials $f\in\Res_{\mu_h^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$
    produces the same compositum
    $\bigvee_{h\ge2} K(\sqrt[h]{h\theta_h(f)(\zeta_h)}:f\in\Res_{\mu_h^*/\Q}\mathbb{G}_{\mathrm{m}}(K))=\bigvee_q K_{\pi_q}$.
  \item For every $l\ge2$, the norm obstruction $\beta_{2^l}$ of
    Theorem~\ref{thm:cycle-inversion} defines a short exact sequence
    \begin{equation}\label{eq:obs-exact-seq}
      0\longrightarrow \operatorname{im}\delta_{2^l}+\Char(K)[2]
       \longrightarrow \Char(K)[2^l]\xrightarrow{\;\beta_{2^l}\;}
       \frac{D_l^{\Gal(B_l/K)}}{\operatorname{im}K^\times}
       \longrightarrow 0,
    \end{equation}
    where $\beta_{2^l}$ is followed by the quotient map.
    The inclusion $\Char(K)[2^l]\subseteq \Char(K)[2^{l+1}]$ induces the map on
    these quotients coming from $B_l^\times\hookrightarrow B_{l+1}^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Taking $f(X)=X\in\Res_{\mu_q^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$, each $a\in(\Z/q\Z)^\times$ satisfies
$\sigma_a^{-1}(\zeta_q)^{q\fpart{a/q}}=\zeta_q$, whence
\begin{equation}
  q\theta_q(X)(\zeta_q) = \prod_{a\in(\Z/q\Z)^\times}
  \sigma_a^{-1}(\zeta_q)^{q\fpart{a/q}} = \zeta_q^{\varphi(q)} = \zeta_p^{-1}.
\end{equation}
Any $q$-th root of $\zeta_p^{-1}$ has order~$pq$. Thus the right side
of~\eqref{eq:fibre-radicals} contains $\mu_{pq}$ and is independent of the
choices of roots. By~\eqref{eq:marked-field}, adjoining any one root over
$K(\mu_q)$ gives $K(\mu_q)L_{\delta_q(f)}$. Taking composita proves
\eqref{eq:fibre-radicals} and the stated inclusions.

By the proof of Theorem~\ref{thm:generation} over $\Q$,
$\Q^{\ab}=\bigvee_q\Q_{\pi_q}$. Each fibre over a rational point with
splitting field $E$ has splitting field $KE$ after base change to $K$.
Thus $K(\mu_\infty)\subseteq K\Q^{\ab}\subseteq\bigvee_q K_{\pi_q}$.

(b) Let $h=\prod_{p\mid h} q_p$ be the prime-power factorization of $h\ge2$ with
$q_p=p^{v_p(h)}$ and $n_p=h/q_p$. Since $\gcd(q_p,n_p)=1$, the homomorphism
$K[X]/\Phi_{q_p}\to K[X]/\Phi_h$, $X\mapsto X^{n_p}$, makes the target a finite \'etale
algebra of rank $\varphi(n_p)$, and the relative norm sends $f\in\Res_{\mu_h^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ to
$f^{(q_p)}\in\Res_{\mu_{q_p}^*/\Q}\mathbb{G}_{\mathrm{m}}(K)$ with
\begin{equation}
  f^{(q_p)}(\eta) = \prod_{\substack{\xi\in\mu_h^*\\ \xi^{n_p}=\eta}} f(\xi)
  \qquad(\eta\in\mu_{q_p}^*).
\end{equation}
For every $a\in(\Z/h\Z)^\times$ and $\xi\coloneqq\sigma_a^{-1}(\zeta_h)\in\mu_h^*$, putting
$\eta\coloneqq\xi^{n_p}\in\mu_{q_p}^*$ gives
$\eta^{h\fpart{a/h}}=(\xi^{h\fpart{a/h}})^{n_p}=\zeta_h^{n_p}=\zeta_{q_p}$, so
$h\fpart{a/h}\equiv q_p\fpart{b/q_p}\mod{q_p}$ where
$b\coloneqq a\bmod q_p\in(\Z/q_p\Z)^\times$ (that is,
$\eta=\sigma_b^{-1}(\zeta_{q_p})$). Grouping the product $h\theta_h(f)(\zeta_h)$ along
the fibres $\xi^{n_p}=\eta$ therefore gives
\begin{equation}
\begin{aligned}
  h\theta_h(f)(\zeta_h)
  & \equiv \prod_{b\in(\Z/q_p\Z)^\times}
  \Biggl(\prod_{\substack{\xi\in\mu_h^*\\ \xi^{n_p}=\sigma_b^{-1}(\zeta_{q_p})}} f(\xi)\Biggr)^{q_p\fpart{b/q_p}} \\
  & = q_p\theta_{q_p}\bigl(f^{(q_p)}\bigr)(\zeta_{q_p})
  \mod{\bigl(K(\mu_h)^\times\bigr)^{q_p}}.
\end{aligned}
\end{equation}
Thus if $t^h=h\theta_h(f)(\zeta_h)$, then
$(t^{n_p})^{q_p}\in q_p\theta_{q_p}(f^{(q_p)})(\zeta_{q_p})\,(K(\mu_h)^\times)^{q_p}$,
whence $t^{n_p}\in\bigvee_q K_{\pi_q}$ for every $p\mid h$. Since $\gcd_{p\mid h}(n_p)=1$, B\'ezout's
identity forces $t\in\bigvee_q K_{\pi_q}$.

(c) Apply Lemma~\ref{lem:invariant-norm-classes} at $q=2^l$. It gives
\begin{equation}
  \Char(K)[q]/\operatorname{im}\delta_q
    \xrightarrow[\ \beta_q\ ]{\ \sim\ } D_l^{\Gal(B_l/K)}.
\end{equation}
Quotienting by the image of $\Char(K)[2]$ gives~\eqref{eq:obs-exact-seq}.
For the transition from $q$ to $2q$, the pullback in the proof
of~\eqref{eq:obs-doubling} with $a=1$ gives
\begin{equation}
  Y_\xi=y_{\xi^2}\quad(\xi\in\mu_{2q}^*),\qquad
  Y_{\zeta_{2q}}Y_{\zeta_{2q}^{-1}}=y_{\zeta_q}y_{\zeta_q^{-1}} .
\end{equation}
In particular, as subgroups of $\Char(K)$,
\begin{equation}
  \operatorname{im}\delta_{2^l}\subseteq
  \operatorname{im}\delta_{2^{l+1}}\qquad(l\ge2).
\end{equation}
\end{proof}

\begin{lemma}[Cyclotomic characters]\label{lem:cyclotomic-gauss}
Every $2$-primary character of $\Gal(K(\mu_\infty)/K)$ cuts out a
subfield of $\bigvee_{r\ge1}K_{\pi_{2^r}}$. Moreover,
\begin{equation}\label{eq:xgen-dyadic}
  \Char\Bigl(\bigl(\bigvee_q K_{\pi_q}\bigr)/K\Bigr)=\Char(K)\{2'\}\oplus
  \bigcup_{l\ge2}\bigl(\operatorname{im}\delta_{2^l}+\Char(K)[2]\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\chi$ be a $2$-primary cyclotomic character of $K$.
By continuity it factors through a finite group
$\Gal(K(\zeta_m)/K)\subseteq\Gal(\Q(\zeta_m)/\Q)$.
Since $\Q/\Z$ is divisible, we can extend $\chi$ to the larger group.
Taking the $2$-primary part of the extension gives a character
$\widetilde\chi\in \Char(\Q)$ of $2$-power order restricting to $\chi$.

Use the character identity in the proof of Theorem~\ref{thm:generation}
over $\Q$. For some $l\ge2$, $f\in\Res_{\mu_{2^l}^*/\Q}\mathbb{G}_{\mathrm{m}}(\Q)$ and $a\in\Q^\times$,
the construction of the twisted lift there gives
\begin{equation}
  \widetilde\chi=\delta_{2^l,\Q}(f)+\kappa_{2,\Q}(a)
  \qquad\text{in }\Char(\Q).
\end{equation}
For a character killed by two take $f=1$ and $l=2$. Restriction of the fibre
equations to $G_K$ commutes with both connecting homomorphisms. Thus
\begin{equation}
  \chi=\delta_{2^l,K}(f)+\kappa_{2,K}(a)
  \qquad\text{in }\Char(K).
\end{equation}
Here restriction uses the algebraic closure of $\Q$ inside $\overline K$.
The subscripts on the maps indicate the base field. Since
$\operatorname{im}\delta_2=\Char(K)[2]$, the first assertion follows.

Put $M(K)=\bigvee_q K_{\pi_q}$. Since the fibre over $f$ has splitting
field $L_{\delta_q(f)}$, finite abelian duality and passage to the union give
\begin{equation}
              \Char(M(K)/K)=\sum_q\operatorname{im}\delta_q .
\end{equation}
All odd prime-power characters are in the corresponding images by
Theorem~\ref{thm:cycle-inversion}(b).
The images for powers of two $2^l\ge4$ are nested by
Lemma~\ref{lem:radical-subfields}(c), giving~\eqref{eq:xgen-dyadic}.
\end{proof}

\begin{lemma}[Trace and descent of sums of squares]
\label{lem:trace-positivity}
For any field $K$ of characteristic zero and $L=K(\mu_{2^\infty}^+)$, the natural inclusion $\Sigma L^2\hookrightarrow L^\times$ induces an
isomorphism
\begin{equation}\label{eq:trace-as-iso}
  \Phi\colon
  \operatorname{coker}\!\left(
    \Sigma K^2 \xrightarrow{\ a\mapsto[a]\ }
    \bigl(\Sigma L^2/D_L(2)\bigr)^{\Gal(L/K)}
  \right)
  \xrightarrow{\;\sim\;}
  \frac{\bigl(L^\times/D_L(2)\bigr)^{\Gal(L/K)}}
  {\operatorname{im}\bigl(K^\times\longrightarrow L^\times/D_L(2)\bigr)}.
\end{equation}
\end{lemma}

\begin{proof}
If $\iu\in L$, both sides vanish. Otherwise let $t\in L^\times$
represent a class in the target. Choose $l$ with $t\in B_l^\times$
and, as in the proof of Theorem~\ref{thm:generation}, multiply $t$ by
one of the squares $(1\pm t^{-1})^2$ so that $a\coloneqq\Tr_{B_l/K}(t)\ne0$.
This preserves its norm class. By invariance each $\gamma(t)/t$ is a sum
of two squares in $L$. Hence
\begin{equation}
  \frac{a}{t}=\sum_{\gamma\in\Gal(B_l/K)}\frac{\gamma(t)}{t},
\end{equation}
and the same class modulo scalars has a representative
\begin{equation}\label{eq:trace-positivity-id}
  at=t^2\sum_{\gamma\in\Gal(B_l/K)}\frac{\gamma(t)}{t}\in\Sigma L^2 .
\end{equation}
This proves surjectivity.

For injectivity it suffices to prove $\Sigma L^2\cap K^\times=\Sigma K^2$,
since every norm from $L(\iu)$ belongs to $\Sigma L^2$. A representation
as a sum of squares uses only one finite layer. Each proper step
$B_{j+1}/B_j$ adjoins a square root of
\[
 d=2+\zeta_{2^j}+\zeta_{2^j}^{-1}
   =\Norm_{F_j/B_j}(1+\zeta_{2^j})\in\Sigma B_j^2 .
\]
If $\sum_i(x_i+y_i\sqrt d)^2$ belongs to $B_j$, with $x_i,y_i\in B_j$,
it equals its constant term $\sum_i(x_i^2+d y_i^2)$.
Descending to $B_2=K$ proves the equality.
\end{proof}

\begin{theorem}[A criterion in terms of sums of squares]
\label{thm:pythagorean-defect}
For every field $K$ of characteristic zero and $L=K(\mu_{2^\infty}^+)$, there are canonical
isomorphisms of $\F_2$-vector spaces
\begin{equation}\label{eq:pythagorean-iso}
\begin{aligned}
  \Gal\Bigl(K^{\ab}\Big/\bigvee_q K_{\pi_q}\Bigr)^\vee
  &\cong H^1\bigl(\Gal(L/K),D_L(2)\bigr) \\
  &\cong \operatorname{coker}\!\left(
    \Sigma K^2 \xrightarrow{\ a\mapsto[a]\ }
    \bigl(\Sigma L^2/D_L(2)\bigr)^{\Gal(L/K)}
  \right).
\end{aligned}
\end{equation}
Thus $\bigvee_q K_{\pi_q}=K^{\ab}$ if and only if every $\Gal(L/K)$-invariant class
in $\Sigma L^2/D_L(2)$ has a representative in $\Sigma K^2$.
In particular, this equality holds if $L$ has Pythagoras number at most two, that is, if
\begin{equation}\label{eq:pythagoras-two}
  \Sigma L^2 = D_L(2) = \Norm_{L(\iu)/L}\bigl(L(\iu)^\times\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Set $M(K)=\bigvee_q K_{\pi_q}$. Pontryagin duality gives
\begin{equation}
  \Gal\bigl(K^{\ab}/M(K)\bigr)^\vee \cong \Char(K)/\Char(M(K)/K).
\end{equation}
By~\eqref{eq:xgen-dyadic}, \eqref{eq:obs-exact-seq} and exactness of
filtered colimits,
\begin{equation}
  \frac{\Char(K)}{\Char(M(K)/K)}\cong
  \varinjlim_{l\ge2}\frac{\Char(K)[2^l]}{\operatorname{im}\delta_{2^l}+\Char(K)[2]}
  \cong \varinjlim_{l\ge2}\frac{D_l^{\Gal(B_l/K)}}{\operatorname{im}K^\times}.
\end{equation}
The last colimit is the target of~\eqref{eq:trace-as-iso}.
Indeed, an invariant class in $L^\times/D_L(2)$ has a representative
$t\in B_l^\times$ for some $l$. Only finitely many ratios $\sigma(t)/t$
occur for $\sigma\in\Gal(L/K)$. Their representations as sums of two
squares therefore all exist at one finite level, where $[t]$ is already
invariant. Conversely, if $t=a(x^2+y^2)$ with $a\in K^\times$ and $x,y\in L$,
this equality holds at a finite level. This proves injectivity as well.

Apply continuous cohomology to the short exact sequence
\[
  1\longrightarrow D_L(2)\longrightarrow L^\times\longrightarrow L^\times/D_L(2)\longrightarrow 1.
\]
By Hilbert's Theorem~90, $H^1(\Gal(L/K),L^\times)=0$, yielding the exact
sequence~\cite[Thms.~1.3.2 and~6.2.1]{NSW}
\[
  K^\times \longrightarrow \bigl(L^\times/D_L(2)\bigr)^{\Gal(L/K)}
  \longrightarrow H^1\bigl(\Gal(L/K),D_L(2)\bigr)\longrightarrow 0.
\]
The resulting isomorphism
\begin{equation}\label{eq:hilbert90-iso}
  \frac{\bigl(L^\times/D_L(2)\bigr)^{\Gal(L/K)}}
  {\operatorname{im}\bigl(K^\times\longrightarrow L^\times/D_L(2)\bigr)}
  \xrightarrow{\;\sim\;} H^1\bigl(\Gal(L/K),D_L(2)\bigr)
\end{equation}
sends the class of $t\in L^\times$ to the class $[\xi_t]$ of the continuous
$1$-cocycle $\xi_t(\sigma)\coloneqq\sigma(t)/t$ (multiplying $t$ by a scalar in
$K^\times$ leaves $\xi_t$ unchanged, and multiplying it by an element of
$D_L(2)$ changes $\xi_t$ by a coboundary). Combining~\eqref{eq:hilbert90-iso}
with the colimit identification gives the first isomorphism
in~\eqref{eq:pythagorean-iso}, and composing with $\Phi^{-1}$
from~\eqref{eq:trace-as-iso} gives the second.
\end{proof}

\begin{corollary}[{Classical classes with $H^1(\Gal(L/K),D_L(2))=0$}]
\label{cor:pythagorean-classes}
Condition~\eqref{eq:pythagoras-two}, and hence $\bigvee_q K_{\pi_q}=K^{\ab}$, holds whenever $K$ is:
\begin{enumerate}[(a)]
  \item a number field;
  \item a nonarchimedean local field of characteristic~$0$, $\R$, or $\C$;
  \item the function field of an algebraic curve over $\R$ or $\C$; or
  \item a $C_1$-field of characteristic~$0$ (in particular any totally imaginary $C_1$-field).
\end{enumerate}
\end{corollary}

\begin{proof}
If $\iu\in L$, then $L(\iu)=L$ and~\eqref{eq:pythagoras-two} is automatic; this covers $\C$, curves
over $\C$, and nonarchimedean local fields of characteristic~$0$ of odd residue characteristic~$p$
(where $\Q_p(\mu_{2^\infty}^+)$ already contains the unique unramified quadratic extension
$\Q_p(\iu)$ when $p\equiv3\mod{4}$, while $\iu\in\Q_p$ when $p\equiv1\mod{4}$). For $K/\Q_2$ finite
with $\iu\notin L$, $\mu_{2^\infty}(B_l(\iu))$ is finite whereas $L/B_l$ is an infinite
$2$-extension, so we may choose $m>l$ with $B_m\supsetneq B_l$; then $[B_m:B_l]$ is even, and
Lemma~\ref{lem:self-duality}(a) gives
$[-1,b]_{B_m}=[\Norm_{B_m/B_l}(-1),b]_{B_l}=[(-1)^{[B_m:B_l]},b]_{B_l}=0$ for every $b\in B_l^\times$,
whence $b\in\Norm_{F_m/B_m}(F_m^\times)$ and $L^\times=\Norm_{L(\iu)/L}(L(\iu)^\times)$.
For $K=\R$, one has $L=\R$, $\Sigma L^2=\R_{>0}=\Norm_{\C/\R}(\C^\times)$.

For a number field $K$, any $b\in\Sigma B_l^2$ is positive at every real embedding of $B_l$, and
enlarging $l$ to $m\ge l$ forces $[B_{m,w}:B_{l,v}]$ to be even at every dyadic place and every
finite place in the support of $b$ where $\iu\notin B_{l,v}$ (since
$\mu_{2^\infty}\cap B_{l,v}(\iu)$ is finite), whence Lemma~\ref{lem:self-duality} yields
$b\in\Norm_{F_m/B_m}(F_m^\times)$. For a function field $K$ of a curve over $\R$, one has
$L=K(\mu_{2^\infty}^+)=K$, and by Witt's theorem on sums of squares in real algebraic function
fields~\cite[p.~4 and~I, p.~8]{Witt34}, every element of $\Sigma K^2$ is a sum of two squares in $K$. Finally, if $K$ is a
$C_1$-field of characteristic~$0$, then $L$ is algebraic over $K$ and hence also a $C_1$-field;
applying the $C_1$ condition to the ternary quadratic form $X^2+Y^2-bZ^2=0$ over $L$ for
$b\in L^\times$ yields a nontrivial zero $(x,y,z)$. If $z=0$, then $\iu\in L$; if $z\ne0$, then
$b=(x/z)^2+(y/z)^2\in\Norm_{L(\iu)/L}(L(\iu)^\times)$.
\end{proof}

\begin{example}
\label{ex:rational-function-separation}
Over $K=\Q(X)$, set $L=\Q(\mu_{2^\infty}^+)(X)$ and consider
\begin{equation}
  b(X) \coloneqq X^2+3+\sqrt{2}
   = X^2+\Bigl(1+\frac{1}{\sqrt{2}}\Bigr)^2+1^2+\Bigl(\frac{1}{\sqrt{2}}\Bigr)^2
   \in \Sigma L^2.
\end{equation}
Under every ordering of $\Q(\mu_{2^\infty}^+)\subset\R$, one has $3+\sqrt{2}>0$, so $b$ is
irreducible in $\Q(\mu_{2^\infty}^+)[X]$. At the discrete valuation $v$ of $L$ defined by $b$,
the residue field is $\kappa(v)=\Q(\mu_{2^\infty}^+)(\iu\sqrt{3+\sqrt{2}})$. If $\iu\in\kappa(v)$,
then $\iu=\alpha+\gamma\iu\sqrt{3+\sqrt{2}}$ with $\alpha,\gamma\in\Q(\mu_{2^\infty}^+)\subset\R$
forces $\alpha=0$ and $\sqrt{3+\sqrt{2}}=\gamma^{-1}\in\Q(\mu_{2^\infty}^+)$; this is impossible
because $\Norm_{\Q(\sqrt{2})/\Q}(3+\sqrt{2})=7$ ramifies in $\Q(\sqrt{2},\sqrt{3+\sqrt{2}})$
whereas $\Q(\mu_{2^\infty}^+)/\Q$ is unramified outside~$2$. Hence $v$ is inert in $L(\iu)/L$, so
every norm in $\Norm_{L(\iu)/L}(L(\iu)^\times)$ has even valuation at~$v$, whereas $v(b)=1$.
Thus $\Sigma L^2/D_L(2)\ne0$. On the other hand, letting $L_\Q$ denote $\Q(\mu_{2^\infty}^+)$, we
obtain from Proposition~\ref{prop:rational-retraction} below
\[
  H^1\bigl(\Gal(L/\Q(X)),D_L(2)\bigr)
  \cong H^1\bigl(\Gal(L_\Q/\Q),D_{L_\Q}(2)\bigr) = 0.
\]
Thus the condition $H^1(\Gal(L/K),D_L(2))=0$ is strictly weaker than~\eqref{eq:pythagoras-two}.
\end{example}

\subsection{Counterexamples over function fields of conics}
\label{subsec:conic-counterexamples}

For any field $E$ of characteristic~$0$, put $L_E\coloneqq E(\mu_{2^\infty}^+)$.
We first verify that pure transcendental adjunction leaves $H^1(\Gal(L_E/E),D_{L_E}(2))$ unchanged,
settling Example~\ref{ex:rational-function-separation} and providing the base case for the tower of conics constructed below.

\begin{proposition}[Invariance under rational function fields]
\label{prop:rational-retraction}
For any field $k$ of characteristic~$0$ and any indeterminate $X$, the natural inclusion
$k\hookrightarrow k(X)$ induces an isomorphism
\begin{equation}
  H^1\bigl(\Gal(L_k/k),D_{L_k}(2)\bigr) \xrightarrow{\;\sim\;}
  H^1\bigl(\Gal(L_{k(X)}/k(X)),D_{L_{k(X)}}(2)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
We have $L_{k(X)}=L_k(X)$ and
$\Gal(L_k(X)/k(X))=\Gal(L_k/k)$ by restriction. If $\iu\in L_k$, both
groups vanish. Otherwise use~\eqref{eq:hilbert90-iso}. Taking the ratio
of leading coefficients of numerator and denominator commutes with
multiplication, with the Galois action and with norms, and takes
$k(X)^\times$ to $k^\times$. It therefore gives a left inverse to the
map on invariant norm classes modulo scalars.

Factor $t\in L_k(X)^\times$ over $L_k(\iu)$ into a constant $t_0$ and
integer powers of monic irreducibles. Distinct conjugate factors over
$L_k$ occur with equal exponents and together contribute a norm.
Each factor fixed by conjugation has even exponent in every norm, and
its square is a norm. Thus
\begin{equation}
 t\equiv t_0\prod_{i=1}^sP_i
 \mod{\Norm_{L_k(\iu)(X)/L_k(X)}\bigl(L_k(\iu)(X)^\times\bigr)},
\end{equation}
where $t_0$ is the ratio of leading coefficients and the $P_i$ are precisely
the fixed factors of odd exponent. Invariance of $[t]$ forces $\Gal(L_k/k)$
to permute them. Their product lies in $k[X]$, so $t$ and $t_0$ represent
the same class modulo scalars.
\end{proof}

We now construct an explicit characteristic-$0$ subfield $K\subset\C$ with
$[K^{\ab}:\bigvee_q K_{\pi_q}]=\infty$. Choose infinitely many distinct rational primes
\begin{equation}
  q_j \equiv 5\mod{8},\qquad r_j \equiv 3\mod{8}\qquad(j\ge1),
\end{equation}
and for each $j\ge1$ define the smooth projective conic $C_j\subset\mathbb{P}_\Q^2$ by
\begin{equation}
  C_j\colon X_j^2-2Y_j^2 = q_j r_j Z_j^2.
\end{equation}
Put $K_0\coloneqq\Q$ and $K_n\coloneqq\Q(C_1\times\cdots\times C_n)$ for $n\ge1$. Since each $C_j$
is geometrically integral over $\Q$ (with $C_j(\R)\ne\varnothing$ as $q_j r_j>0$) and $\C$ has
infinite transcendence degree over $\Q$, choosing a sequence of $\C$-rational generic points
recursively embeds $K_n$ into $\C$ compatibly with $K_{n-1}\hookrightarrow K_n$; define
\begin{equation}\label{eq:conic-tower-K}
  K \coloneqq \varinjlim_{n\ge1} K_n = \bigcup_{n\ge1} K_n \overset{\jmath_0}{\hookrightarrow} \C.
\end{equation}
For $1\le j\le n$, set $K_n^{(j)}\coloneqq\Q\bigl(\prod_{1\le i\le n,\,i\ne j} C_i\bigr)$, so that
$K_n=K_n^{(j)}(C_j)$. Moreover, since $q_j\equiv1\mod{4}$ and
$(-2/r_j)=(-1/r_j)(2/r_j)=(-1)(-1)=+1$ for $r_j\equiv3\mod{8}$, the Euclidean rings $\Z[\iu]$ and
$\Z[\sqrt{-2}]$ provide integers $a_j,b_j,u_j,v_j$ with
\begin{equation}\label{eq:lambda-factorization}
  q_j = a_j^2+b_j^2,\qquad r_j = u_j^2+2v_j^2,\qquad
  \lambda_j \coloneqq (u_j+v_j\sqrt{-2})(a_j+b_j\iu) \in \Q(\zeta_8)^\times.
\end{equation}
Also set $x_j\coloneqq(X_j+\sqrt{2}\,Y_j)/Z_j\in K_n(\sqrt{2})^\times$ ($j\le n$) and define the
$\Q(\sqrt{2})$-rational point
\begin{equation}\label{eq:Pj-point}
  P_j \coloneqq \Bigl[\frac{q_j r_j+1}{2}:\frac{q_j r_j-1}{2\sqrt{2}}:1\Bigr]
   \in C_j\bigl(\Q(\sqrt{2})\bigr).
\end{equation}

\begin{lemma}
\label{lem:conic-no-points}
For every $n\ge1$ and $1\le j\le n$, the conic $C_j$ satisfies
\begin{equation}
  C_j\bigl(K_n^{(j)}(\iu)\bigr) = \varnothing,\qquad
  C_j\bigl(K_n^{(j)}(\sqrt{-2})\bigr) = \varnothing,
\end{equation}
whereas $P_j\in C_j(\Q(\sqrt{2}))$ gives $C_j(\Q(\sqrt{2}))\ne\varnothing$.
\end{lemma}

\begin{proof}
Substitution verifies the assertion about $P_j$. For the two
nonexistence assertions take $p=q_j$ and $p=r_j$, respectively.
The corresponding constant field $\Q(\iu)$ or $\Q(\sqrt{-2})$ embeds
in $\Q_p$ by the splitting just noted. In either case $2$ is a
nonsquare modulo $p$. Hence the norms from $\Q_p(\sqrt 2)$ are exactly
the elements of even valuation, by Lemma~\ref{lem:self-duality}(a).
There is no point at infinity over $\Q_p$, and on the affine chart
the equation is a norm equation. Thus for $1\le i\le n$,
\begin{equation}
 C_i(\Q_p)\ne\varnothing\quad\Longleftrightarrow\quad
 v_p(q_ir_i)\equiv0\mod{2}\quad\Longleftrightarrow\quad i\ne j .
\end{equation}

Over $\Q_p$ these other conics are therefore projective lines.
Their product is geometrically integral, so the field in question
embeds in its function field over $\Q_p$, a purely transcendental
extension of $\Q_p$. A point of $C_j$ over this extension would
specialize to a point over the infinite field $\Q_p$, by avoiding the
poles of the coordinates in an affine chart. This is impossible.
\end{proof}

Now let $k$ be any field of characteristic~$0$ linearly disjoint from $\Q(\mu_{2^\infty})$ over
$\Q$, put $B_{k,l}\coloneqq k(\zeta_{2^l}+\zeta_{2^l}^{-1})$ and $F_{k,l}\coloneqq k(\zeta_{2^l})$
for $l\ge3$, and let $C/k$ be a smooth projective conic satisfying
$C(k(\iu))=C(k(\sqrt{-2}))=\varnothing$ and possessing a point $P\in C(k(\sqrt{2}))$. By
the Hilbert~90 isomorphism~\eqref{eq:hilbert90-iso}, every cohomology class in
$H^1(\Gal(L_{k(C)}/k(C)),D_{L_{k(C)}}(2))$ is the class $[\xi_t]$ of the continuous $1$-cocycle
$\xi_t(\sigma)\coloneqq\sigma(t)/t$ attached to a representative $t\in B_{k,l}(C)^\times$ at some
layer $l\ge3$ such that $\gamma(t)/t$ lies in $\Norm_{F_{k,l}(C)/B_{k,l}(C)}(F_{k,l}(C)^\times)$
for every $\gamma\in\Gal(B_{k,l}/k)$ at that layer. For any such
layer-$l$ representative $t$, let $Z_t$ be the formal sum of all closed points $Q\in C$ of degree
$\equiv2\mod{4}$ over $k$ above which $t$ has odd valuation at the points of $C_{B_{k,l}}$ that
remain nonsplit in $C_{F_{k,l}}/C_{B_{k,l}}$, and
define the parity invariant
\begin{equation}\label{eq:partial-C-def}
  \partial_C([\xi_t]) \coloneqq \frac{\deg_k(Z_t)}{2}\bmod2 \in \F_2.
\end{equation}

\begin{lemma}
\label{lem:conic-divisor-homomorphism}
With $k$, $B_{k,l}$, $F_{k,l}$, $C/k$, $P\in C(k(\sqrt{2}))$, and $\partial_C([\xi_t])$ as defined
above:
\begin{enumerate}[(a)]
  \item Every closed point $Q\in C$ has even degree over $k$; moreover, for every $l\ge3$, the base
    change of $Q$ to $B_{k,l}$ stays nonsplit in $F_{k,l}$ whenever $\deg_k(Q)\equiv2\mod{4}$.
  \item Equation~\eqref{eq:partial-C-def} defines a well-defined $\F_2$-linear homomorphism
    \[
      \partial_C\colon H^1\bigl(\Gal(L_{k(C)}/k(C)),D_{L_{k(C)}}(2)\bigr)\longrightarrow\F_2
    \]
    whose kernel lies in the image of the natural map
    \[
      H^1\bigl(\Gal(L_k/k),D_{L_k}(2)\bigr)
      \longrightarrow H^1\bigl(\Gal(L_{k(C)}/k(C)),D_{L_{k(C)}}(2)\bigr).
    \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Over any of $k$, $k(\iu)$ and $k(\sqrt{-2})$, a divisor $D$
on $C$ of degree zero or one is linearly equivalent to an effective
divisor. Indeed, after adjoining $\sqrt 2$ the conic is a projective
line, so take $f\ne0$ with $D+\operatorname{div}(f)\ge0$. If $\sigma$
negates $\sqrt 2$, at least one of $f+\sigma f$ and $\sqrt 2(f-\sigma f)$
is nonzero and has the same property over the original field.
Thus every degree-zero divisor is principal. An odd-degree point would
give a degree-one divisor by subtracting a multiple of a hyperplane
section, hence a rational point, contrary to the hypotheses.

If $\deg_k(Q)\equiv2\mod{4}$, the field $k(Q)\cap F_{k,l}$ has degree
at most two over $k$. It cannot be $k(\iu)$ or $k(\sqrt{-2})$, since
$k(Q)$ would have odd degree over that field. The only other quadratic
subfield of $F_{k,l}$ is $k(\sqrt 2)$, by linear disjointness. Thus the
involution $c$ of $F_{k,l}/B_{k,l}$ fixes $k(Q)\cap F_{k,l}$ pointwise.
It extends to $k(Q)F_{k,l}$ fixing $k(Q)$, which proves nonsplitting.

(b) At a nonsplit point every norm has even valuation. Since each
$\gamma(t)/t$ is a norm, transitivity of $\Gal(B_{k,l}/k)$ makes the
parity constant above each $Q$ with nonsplit points. Let $D_0$ be the
sum of the $Q$ with this parity odd. By~(a),
$\deg_k(D_0)\equiv\deg_k(Z_t)\mod{4}$. Passing to a higher level
preserves valuations under extension of constants and keeps every
point of degree $2\bmod4$ nonsplit. Multiplication by a norm does not
affect the parities. Multiplication by a function in $k(C)^\times$
changes them by the coefficients of a principal divisor, whose degree
is zero and whose omitted split points have degree divisible by four.
This proves that~\eqref{eq:partial-C-def} is well defined and additive.

Suppose $\partial_C([\xi_t])=0$. For a hyperplane section $H$ the
degree-zero divisor $D_0-(\deg_k(D_0)/2)H$ is principal by~(a), say
$\operatorname{div}_C(a)$. The coefficient of $H$ is even, so $t/a$
has even valuation at every nonsplit point. Choose a coordinate on
$C_{B_{k,l}}\simeq\mathbb P^1_{B_{k,l}}$ using $P$. By the factorization
in the proof of Proposition~\ref{prop:rational-retraction}, applied to
$F_{k,l}/B_{k,l}$, we have
\[
 t/a=t_0\,\Norm_{F_{k,l}(C)/B_{k,l}(C)}(z),
 \qquad t_0\in B_{k,l}^\times,\quad z\in F_{k,l}(C)^\times .
\]
As $a\in k(C)^\times$, every $\gamma(t_0)/t_0$ is a norm of a rational
function. Comparing leading coefficients makes it a norm from
$F_{k,l}^\times$. Thus~\eqref{eq:hilbert90-iso} identifies $[\xi_t]$
with the image of $[\xi_{t_0}]$ from $H^1(\Gal(L_k/k),D_{L_k}(2))$.
\end{proof}

For each $n\ge1$ and $1\le j\le n$, set
$\xi_j(\sigma)\coloneqq\sigma(x_j)/x_j$ for $\sigma\in\Gal(L_{K_n}/K_n)$. As verified in the proof
below, $\xi_j$ takes values in $D_{L_{K_n}}(2)$ and therefore defines a cohomology class
$[\xi_j]\in H^1(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2))$.

\begin{theorem}
\label{thm:conic-counterexample}
For the field $K=\varinjlim_{n\ge1} K_n$ with the fixed embedding $\jmath_0\colon K\hook\C$
of~\eqref{eq:conic-tower-K}, one has
\begin{equation}\label{eq:conic-N-basis}
  H^1\bigl(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2)\bigr) = \bigoplus_{j=1}^n \F_2 \cdot [\xi_j] \cong \F_2^n
  \qquad (n \ge 1),
\end{equation}
and
\begin{equation}\label{eq:conic-galois-product}
  \Gal\Bigl(K^{\ab}\Big/\bigvee_q K_{\pi_q}\Bigr) \cong (\Z/2\Z)^{\mathbb{N}},
  \qquad \Bigl[K^{\ab}:\bigvee_q K_{\pi_q}\Bigr] = \infty.
\end{equation}
\end{theorem}

\begin{proof}
By geometric integrality, $K_n\cap\Q(\zeta_8)=\Q$. The group
$\Gal(K_n(\zeta_8)/K_n)$ is generated by the involutions $s$ and $c$
changing the sign of $\sqrt 2$ and $\iu$, respectively, each fixing
the other element. Thus $c(x_j)=x_j$ and
$s(x_j)=U_j\coloneqq(X_j-\sqrt 2\,Y_j)/Z_j=q_jr_j/x_j$.
By~\eqref{eq:lambda-factorization}, $\lambda_j c(\lambda_j)=q_jr_j$, so
\begin{equation}\label{eq:xj-norm-invariant}
  \frac{s(x_j)}{x_j} = \frac{q_j r_j}{x_j^2} =
  \Norm_{K_n(\zeta_8)/K_n(\sqrt{2})}\Bigl(\frac{\lambda_j}{x_j}\Bigr).
\end{equation}
Hence the class of $x_j$ in
$K_n(\sqrt{2})^\times/D_{K_n(\sqrt{2})}(2)$ is fixed by
$\Gal(K_n(\sqrt{2})/K_n)$. Its image at the limit corresponds under
\eqref{eq:hilbert90-iso} to $[\xi_j]\in H^1(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2))$.

For each $j\in\{1,\dots,n\}$, view $K_n=K_n^{(j)}(C_j)$ as the function field of $C_j$ over
$k=K_n^{(j)}$. Since $K_n^{(j)}\cap\Q(\mu_{2^\infty})=\Q$, Lemma~\ref{lem:conic-no-points}
verifies every hypothesis of Lemma~\ref{lem:conic-divisor-homomorphism}, yielding a homomorphism
$\partial_j\coloneqq\partial_{C_j}\colon H^1(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2))\to\F_2$. For $i\ne j$, $x_i$ is
constant along $C_j$, so $\operatorname{div}_{C_j}(x_i)=0$ and $\partial_j([\xi_i])=0$. For $i=j$,
on $Z_j=1$ one has $x_j(X_j-\sqrt{2}\,Y_j)=q_jr_j\ne0$, so $x_j$ has neither zeros nor poles off
$Z_j=0$. Dehomogenizing at $Y_j=1$ via $w=X_j/Y_j$, $u=Z_j/Y_j$ gives
$(w-\sqrt{2})(w+\sqrt{2})=q_jr_ju^2$, so the closed infinity point $\infty_j\coloneqq(Z_j=0)$ of
degree~$2$ over $K_n^{(j)}$ splits over $K_n^{(j)}(\sqrt{2})\subseteq B_{k,l}$ ($l\ge3$) into
$P_{j,+}=[\sqrt{2}:1:0]$ and $P_{j,-}=[-\sqrt{2}:1:0]$ with
\begin{equation}
  \operatorname{div}_{C_{j,B_{k,l}}}(x_j) = P_{j,-}-P_{j,+}.
\end{equation}
Since $P_{j,\pm}$ are $B_{k,l}$-rational (with $\iu\notin B_{k,l}$), both points are nonsplit in
$C_{j,F_{k,l}}/C_{j,B_{k,l}}$, giving
$\partial_j([\xi_j])=\deg(\infty_j)/2\bmod2=1$. Thus $\partial_j([\xi_i])=\delta_{ij}$ for all
$1\le i,j\le n$, proving linear independence of $[\xi_1],\dots,[\xi_n]$ in
$H^1(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2))$.

Conversely, Lemma~\ref{lem:conic-divisor-homomorphism}(b) for $C_n$
over $K_{n-1}$ bounds the dimension of $\ker\partial_n$ by the
dimension at the preceding step. The latter starts at zero over
$\Q$ by Corollary~\ref{cor:pythagorean-classes}(a). Thus the dimension
increases by at most one at each step, proving~\eqref{eq:conic-N-basis}.

Finally, geometric integrality identifies $\Gal(L_{K_n}/K_n)$ with
$\Gal(L_\Q/\Q)$ by restriction for every $n$, and likewise for $\Gal(L_K/K)$.
As in the proof of Theorem~\ref{thm:pythagorean-defect}, a representative
$t\in L_K^\times$ and the finitely many norm equations for its conjugate
ratios are defined over some $K_n$. The same holds for a relation
$t=a\,\Norm_{L_K(\iu)/L_K}(w)$ with $a\in K^\times$. The transition maps
preserve each $[\xi_j]$, so
\begin{equation}
  H^1\bigl(\Gal(L/K),D_L(2)\bigr) \cong \varinjlim_{n\ge1} H^1\bigl(\Gal(L_{K_n}/K_n),D_{L_{K_n}}(2)\bigr)
  \cong (\Z/2\Z)^{\oplus\mathbb{N}},
\end{equation}
and taking Pontryagin duals in Theorem~\ref{thm:pythagorean-defect} yields
\begin{equation}
  \Gal\Bigl(K^{\ab}\Big/\bigvee_q K_{\pi_q}\Bigr)
   \cong H^1\bigl(\Gal(L/K),D_L(2)\bigr)^\vee \cong (\Z/2\Z)^{\mathbb{N}},
\end{equation}
whence $[K^{\ab}:\bigvee_q K_{\pi_q}]=\infty$.
\end{proof}

\begin{example}
\label{ex:octic-missing-extension}
Retaining the notation of Theorem~\ref{thm:conic-counterexample}, for each $j\ge1$ put
\begin{equation}
  \gamma_j \coloneqq \lambda_j x_j,\qquad
  w_j \coloneqq \frac{\gamma_j^3}{s(\gamma_j)} \in K(\zeta_8)^\times.
\end{equation}
From~\eqref{eq:lambda-factorization} and $s(\lambda_j)=(u_j-v_j\sqrt{-2})(a_j+b_j\iu)$ we obtain
\begin{equation}
  \gamma_j c(\gamma_j) = q_jr_jx_j^2 = x_j^3 U_j,\qquad
  \gamma_j s(\gamma_j) = q_jr_j^2(a_j+b_j\iu)^2,
\end{equation}
whence $w_j=\gamma_j^4/(q_jr_j^2(a_j+b_j\iu)^2)\equiv q_j\mod{K(\zeta_8)^{\times2}}$,
$w_j c(w_j)=x_j^8$, and $s(w_j)=\gamma_j^8/w_j^3$. Since the odd prime $q_j$ is not a square in
$\Q(\zeta_8)$ (and $K\cap\overline{\Q}=\Q$), $z_j^8=w_j$ defines a Kummer cyclic octic extension
$K(\zeta_8)(z_j)/K(\zeta_8)$. The formulas
\begin{equation}
  \tau(z_j) = \zeta_8 z_j,\qquad
  \tilde{c}(z_j) = \frac{x_j}{z_j},\qquad
  \tilde{s}(z_j) = \frac{\gamma_j}{z_j^3}
\end{equation}
define commuting automorphisms of $K(\zeta_8)(z_j)/K$ lifting $\id,c,s$ with
$\tilde{c}^2=\tilde{s}^2=1$ (using
$\tilde{s}\tau(z_j)=\zeta_8^5 \gamma_j/z_j^3=\zeta_8^{-3}\gamma_j/z_j^3=\tau\tilde{s}(z_j)$ and
$\tilde{c}\tilde{s}(z_j)=\tilde{s}\tilde{c}(z_j)=U_jz_j^3/\gamma_j$). Thus
$\Gal(K(\zeta_8)(z_j)/K)\cong(\Z/8\Z)\times(\Z/2\Z)^2$. Let
$E_j\coloneqq K(\zeta_8)(z_j)^{\langle\tilde{c},\tilde{s}\rangle}$ and let
$\chi_j\in H^1(K,\Z/8\Z)$ be given by $\tau\mapsto1\bmod8$ and $\tilde{c},\tilde{s}\mapsto0$.
To compute $\beta_8(\chi_j)$ take $y_{\zeta_8}=z_j$ and extend by
$y_{g\zeta_8}=g(z_j)$ for $g\in\langle\tilde c,\tilde s\rangle$.
The action of $\tau$ gives the fibre equation, and
$z_j\tilde c(z_j)=x_j$ gives $\beta_8(\chi_j)=[x_j]$.
Thus the image of $\chi_j$ in~\eqref{eq:pythagorean-iso} is $[\xi_j]$,
of order two. The characters of $E_j/K$ trivial on
$\Gal(K^{\ab}/\bigvee_q K_{\pi_q})$ are precisely the multiples of
$2\chi_j$. Hence $E_j\cap\bigvee_q K_{\pi_q}=L_{2\chi_j}$, the unique
quartic subfield of $E_j/K$. Since the $[\xi_j]$ form a basis,
\[
  K^{\ab} = \Bigl(\bigvee_q K_{\pi_q}\Bigr) \cdot \bigvee_{j\ge1} E_j.
\]
\end{example}

\section{Restrictions on the inputs and alternative constructions}
\label{sec:complexity}

Sections~\ref{sec:kernel}--\ref{sec:pythagorean} show that the single bivariate exponential
function $\Exp$ generates $K^{\ab}$ for every number field $K$ equipped with a
fixed complex embedding. They also determine the $2$-power Kummer cokernels and the
group $H^1(\Gal(L/K),D_L(2))$ of Theorem~\ref{thm:main-III}. In this section we measure the
arithmetic complexity required of the second arguments of $\Exp$ and $\mathrm{E}_K$ and of the
input polynomials, prove lower bounds on polynomial degrees without class field theory, examine
the restrictions that algebraic difference equations and linear relations among translates impose
on generation at the integers (Theorem~\ref{thm:interpolation-separation}(b)--(c)), and conclude
with a finite-sum construction.

\subsection{Necessary cyclotomic coefficient fields}
\label{subsec:input-fields}

We first show that in the product~\eqref{eq:intro-VK} used in Theorem~\ref{thm:generation}
(and equivalently in the second arguments $q\theta_q(f)(\zeta_q)$ of $\Exp$), any family of intermediate
fields between $K$ and $K(\mu_\infty)$ whose values generate $K^{\ab}$ must contain every
prime-power cyclotomic field $K(\zeta_q)$, even if all roots of unity $\mu_\infty$ are adjoined to
$K$ in advance.

Let $K$ be a field of characteristic~$0$, set $C\coloneqq K(\mu_\infty)$, and suppose $t\in K^{\ab}$
satisfies $w\coloneqq t^h\in C^\times$ for some integer $h\ge1$; denote by
$n\coloneqq[C(t):C]$ the relative degree over $C$.

\begin{lemma}[Kummer descent to the ground field of a power]
\label{lem:kummer-descent}
Under the hypotheses above on $K$, $C=K(\mu_\infty)$, $t\in K^{\ab}$, $w=t^h\in C^\times$, and
$n=[C(t):C]$, one has
\begin{equation}
  \mu_n \subseteq K(w).
\end{equation}
\end{lemma}

\begin{proof}
Since $\mu_h\subseteq C$, the Kummer homomorphism $s\mapsto s(t)/t$ embeds $\Gal(C(t)/C)$ into
$\mu_h$. Pick $s\in\Gal(K^{\ab}/C)$ such that $\zeta\coloneqq s(t)/t$ has order~$n$.
For any $g\in\Gal(K^{\ab}/K(w))$, one has $g(t^h)=g(w)=w=t^h$, so
$u\coloneqq g(t)/t\in\mu_h\subseteq C$. Because $s$ fixes $C$ pointwise and commutes with $g$ on
$K^{\ab}$, we obtain
\begin{equation}
  g(s(t)) = s(g(t)) = s(u\,t) = u\,s(t) = \frac{g(t)}{t}\,s(t) = g(t)\,\zeta,
\end{equation}
whence $g(\zeta)=g(s(t))/g(t)=\zeta$. Thus every $g\in\Gal(K^{\ab}/K(w))$ fixes $\zeta$, proving
$\mu_n\subseteq K(w)$.
\end{proof}

Fix a number field $K$ other than $\Q$ and let $\{T_i\}_{i\in I}$ be any family of intermediate fields
$K\subseteq T_i\subseteq K(\mu_\infty)$ (not assumed nested). Define
\begin{equation}
  A_K\bigl(\{T_i\}_{i\in I}\bigr) \coloneqq
  K(\mu_\infty)\Bigl(t\in K^{\ab} :
  \exists\,h\ge2\text{ with }t^h\in\bigcup_{i\in I}T_i^\times\Bigr).
\end{equation}

\begin{theorem}[Minimality of prime-power cyclotomic coefficient fields]
\label{thm:input-fields}
For a number field $K$ other than $\Q$ and any family $\{T_i\}_{i\in I}$ of intermediate fields
$K\subseteq T_i\subseteq K(\mu_\infty)$, the following three conditions are equivalent:
\begin{enumerate}[(a)]
  \item For every prime power $q=p^r$, there exists $i\in I$ such that $K(\zeta_q)\subseteq T_i$.
  \item The values $\mathrm{E}_K(\eta,w)$ with $\eta\in\mu_\infty\setminus\{1\}$ and
    $w\in\bigl(\ints_{K(\eta)}\setminus\{0\}\bigr)\cap\bigcup_{i\in I}T_i$ (even restricting to
    prime-power orders $\operatorname{ord}(\eta)=q$ and allowing arbitrary independent branch choices)
    generate $K^{\ab}$ over $K$.
  \item One has $A_K(\{T_i\}_{i\in I})=K^{\ab}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The implication $\text{(a)}\Rightarrow\text{(b)}$ is immediate from Theorem~\ref{thm:generation},
because whenever $K(\zeta_q)\subseteq T_i$, all second arguments
$w\in\ints_{K(\zeta_q)}\setminus\{0\}$ already lie in $T_i$. Since every $T_i/K$ is abelian and
hence normal, for $w\in T_i\cap K(\eta)$ with $\operatorname{ord}(\eta)=h$, all $K$-conjugates
$\sigma(w)$ lie in $T_i$, so $\mathrm{E}_K(\eta,w)^h\in T_i^\times$ (Theorem~\ref{thm:contragredient-product}); thus
$\text{(b)}\Rightarrow\text{(c)}$.

To prove $\text{(c)}\Rightarrow\text{(a)}$, suppose that for some prime $p$
the first power for which~(a) fails is $p^{b+1}$. Put
$A\coloneqq A_K(\{T_i\}_{i\in I})$ and $C\coloneqq K(\mu_\infty)$.
Every finite $p$-group quotient of $\Gal(A/C)$ has exponent dividing
$p^b$. Indeed, for every generator $s$ in the definition of $A$,
Lemma~\ref{lem:kummer-descent} gives $\mu_{[C(s):C]}\subseteq T_i$
for some $i$. The bound follows by taking finite composita.
Put $m\coloneqq p^b$. Every character $\chi$ with $m\chi=0$ satisfies
$L_\chi\subseteq A$. This is clear for $m=1$. Otherwise, by minimality
of $p^{b+1}$, choose $i$ with $\mu_m\subseteq T_i$. The cyclic group
$\Gal(T_iL_\chi/T_i)$ has order dividing $m$. Since $X^m-1$ splits
over $T_i$ with distinct roots, a generator admits an eigenbasis of
$T_iL_\chi$ over $T_i$. Each basis vector lies in $K^{\ab}$ and has
$m$-th power in $T_i^\times$, hence belongs to $A$ by definition.
Thus $T_iL_\chi\subseteq A$.

For each $n\ge1$ take $q=p^{b+n}$ and
$F=K(\zeta_q,t_1,\ldots,t_{n-1})$, where the $t_j$ are chosen inductively.
Choose a rational prime $\ell\nmid q$ splitting completely in the normal
closure of $F/\Q$ as in Proposition~\ref{prop:weight-holomorphic-rigidity}(a).
Since $K\ne\Q$, there are two distinct primes $v_1,v_2$ of $K$ over $\ell$.
Fix $\mathfrak P\mid v_1$ in $F$. As $K_{v_1}=F_{\mathfrak P}=\Q_\ell$,
the Chinese remainder theorem gives $a\in\ints_K$ with
\begin{equation}
  v_{\mathfrak P}(a+\zeta_q)=1,\qquad a\equiv0\mod{v_2}.
\end{equation}
Adding a sufficiently large positive multiple of $\ell^2$ to $a$
also makes the pair $(q,X+a)$ admissible, since each conjugate of
$q\theta_q(X+a)(\zeta_q)$ is monic in the added integer.
Take $t_n^q=q\theta_q(X+a)(\zeta_q)$. The primitive roots are distinct
modulo $\mathfrak P$, so the right side has valuation one there and is a
unit above $v_2$. Put $d=[FC(t_n):FC]\le q$. Since $\mu_q\subseteq FC$,
the Galois group of this extension acts on $t_n$ by $d$-th roots of
unity, so $y\coloneqq t_n^d\in FC$.

Let $E$ be the normal closure of $F/\Q$. Fix a prime $\mathfrak Q$
of $E$ above $\mathfrak P$ and choose $g\in\Gal(\overline{\Q}/\Q)$
with $g\mathfrak Q$ above $v_2$. Write $g(\zeta_q)=\zeta_q^k$.
Every $\tau\in\Gal(\overline{\Q}/E)$ commutes with $g$ on $E(\mu_\infty)$,
by normality of $E/\Q$ and commutativity on roots of unity.
Thus $\tau g(y)/g(y)=g(\tau(y)/y)=(\tau(y)/y)^k$, since $\tau(y)/y\in\mu_q$.
Hence $g(y)/y^k\in E$. Complete splitting of $\ell$ in $E$ gives
\[
 d=v_{g\mathfrak Q}\bigl(g(y^q)/y^{kq}\bigr)
   =q\,v_{g\mathfrak Q}\bigl(g(y)/y^k\bigr),\qquad\text{so }d=q.
\]

By~\eqref{eq:marked-field}, $C(t_n)=CL_{\chi_n}$ for
$\chi_n\coloneqq\delta_q(X+a)$. The degrees just computed give
\[
 G\coloneqq\Gal(C(t_1,t_2,\ldots)/C)
       \xrightarrow{\ \sim\ }\prod_{n\ge1}\Z/p^{b+n}\Z,\qquad
 g\longmapsto(\chi_n(g))_n .
\]
Indeed each finite projection is surjective.
The image of $\Gal(K^{\ab}/A)$ in $G$ is closed and the quotient is a
pro-$p$ quotient of $\Gal(A/C)$, so the image contains $mG$ by the
exponent bound. Conversely, $m p^n\chi_n=0$ gives
$L_{p^n\chi_n}\subseteq A$. Thus the $n$-th coordinate of the image
lies in $m(\Z/p^{b+n}\Z)$ for every $n$. The image is therefore $mG$, and
$\Gal(K^{\ab}/A)$ has a quotient isomorphic to
$\prod_{n\ge1}\Z/p^n\Z$, contradicting~(c).
\end{proof}

\begin{remark}
The hypothesis $K\ne\Q$ in Theorem~\ref{thm:input-fields} is necessary: over $K=\Q$, one already
has $\Q(\mu_\infty)=\Q^{\ab}$, so the singleton family $\{T_0\}=\{\Q\}$ satisfies
$A_\Q(\{\Q\})=\Q^{\ab}$ without containing any nontrivial cyclotomic field $\Q(\zeta_q)$.
\end{remark}

\subsection{No uniform bound on the polynomial degree}
\label{subsec:degree-barriers}

Theorem~\ref{thm:input-fields} constrains the cyclotomic field generated by $q\theta_q(f)(\zeta_q)$
rather than the polynomial degree of $f\in K[X]$. We next show, without invoking class field theory
or Chebotarev's density theorem, that polynomial degree~$1$ and arbitrary-degree Laurent binomials
already fail over the fixed field $K=\Q(\sqrt{-17})$, and that no uniform polynomial degree bound
holds across all number fields.

Both results use the same test on valuations. Let $\ell$ be a prime,
$k=\Q(\zeta_\ell)$ and $K/k$ cyclic of degree $\ell$. Suppose that
$K\cap\Q(\zeta_{\ell^r})=k$ for every $r\ge2$, and put
\[
 E_r\coloneqq\Q(\zeta_{\ell^r}),\quad F_r\coloneqq K E_r,\quad
 S\coloneqq\scomp{\q\nmid\ell}{v_\ell(\Norm\q-1)=1},\quad
 \lambda_\q\coloneqq\frac{\Norm\q-1}{\ell}\bmod\ell .
\]
Here $\q$ runs over the finite primes of $K$. We use the representatives
$1,\dots,\ell-1$ for $\lambda_\q$ on $S$. Suppose also that $K$ is totally
imaginary with a unique prime over $\ell$, at which its completion is
$\Q_\ell(\zeta_{\ell^2})$.

Let $T$ consist of the primes $\p$ of $k$ below $S$. Since $\mu_\ell\subset k$,
$(\Norm\p)^\ell\equiv1\mod{\ell^2}$. Thus all $\q\mid\p$ have residue degree one
and lie in $S$ with common weight $\lambda_\p$. At a fixed level $r\ge1$,
choose a prime $R_\p\mid\p$ in $E_r$ for each $\p\in T$ and set
\[
 \Sigma_\lambda(w)\coloneqq\sum_{\p\in T}\lambda_\p
 v_{R_\p}\bigl(\Norm_{F_r/E_r}(w)\bigr)\qquad(w\in F_r^\times).
\]
Extending the $R_\p$ to $E_s$ for $s\ge r$ leaves the sum unchanged.
Indeed, restriction identifies $\Gal(F_s/E_s)$ with $\Gal(F_r/E_r)$ via
$\Gal(K/k)$, so the norms agree on $F_r^\times$, and $E_s/E_r$ is unramified away from $\ell$.

\smallskip\noindent\textbf{The input polynomials.}
For $h=nM$ with $n=\ell^s$, $s\ge2$ and $\ell\nmid M$, let $f$ be a
polynomial of degree $<\ell$ or a Laurent binomial over $K$, nonvanishing on
$\mu_h^*$. For $\eta\in\mu_n^*$ denote by $\eta_1$ the unique element of
$\mu_n^*$ with $\eta_1^M=\eta$. The relative norm of
Lemma~\ref{lem:radical-subfields}(b) is
\begin{equation}\label{eq:mobius-binomial}
 f^{(n)}(\eta)=\prod_{\substack{\xi\in\mu_h^*\\ \xi^M=\eta}} f(\xi)
             =\prod_{\zeta\in\mu_M^*}f(\eta_1\zeta).
\end{equation}
The second equality follows by separating the parts of orders $n$ and $M$.
For $M=1$ take $\mu_1^*=\{1\}$. Every factor is nonzero. Put
$w\coloneqq n\theta_n(f^{(n)})(\zeta_n)$. We claim that either
$n\mid v_{\mathfrak P}(w)$ for every prime $\mathfrak P$ of $F_s$ above $S$
or $w\in\mu_\infty (K^\times)^{n/\ell}$. In the first case $n\mid\Sigma_\lambda(w)$
by the ideal norm formula. A monomial contributes a root of unity
times an $n$-th power in $K^\times$, since the least positive representatives
of the units modulo $n$ sum to $n\varphi(n)/2$.

Fix $\mathfrak P$ above $\q\in S$ and extend $v_{\mathfrak P}$ to a valuation $v$
on $K(\zeta_h)$. Since $F_s/K$ is unramified at $\q$, we have $v|_K=v_\q$.
Reduction preserves the $\ell$-part of the order of
each root of unity, even if the residue characteristic divides $M$. Thus the
reduction of a primitive $h$-th root has degree at least $\ell$ over $\kappa(\q)$,
since $(\Norm\q)^j\not\equiv1\mod{\ell^2}$ for $1\le j<\ell$.
For $\deg f<\ell$, scale $f$ to have integral coefficients at $\q$ and
nonzero reduction. All the factors in~\eqref{eq:mobius-binomial} are now units,
which proves the first alternative by the monomial calculation.

For a Laurent binomial, factor out a monomial to leave $X^d+c$ with $d>0$
and $c\in K^\times$, unless the input was itself a monomial. If
$n/\gcd(n,d)\ge\ell^2$, the reduction of $\xi^d$ lies outside $\kappa(\q)$ for every
$\xi\in\mu_h^*$. Hence $v(\xi^d+c)=\min\{0,v_\q(c)\}$ independently of $\xi$.
Summing the weights again gives the first alternative. Otherwise, for
$\eta=\sigma_a^{-1}(\zeta_n)$, the element $\eta_1^d\in\mu_\ell\subset K$
depends only on $a\bmod\ell$. The product of $\eta_1^d\zeta^d+c$ over
$\zeta\in\mu_M^*$ therefore belongs to $K^\times$ and has the same dependence.
For $\ell=2$ it is constant. For odd $\ell$ the sum of the weights in each
residue class $b$ is
\[
 \sum_{j=0}^{n/\ell-1}(b+j\ell)\equiv b\,n/\ell\mod{n}
 \qquad(1\le b<\ell).
\]
This proves the second alternative.

\smallskip\noindent\textbf{Scalars and powers.}
For $a\in K^\times$ the rational number $\Norm_{K/\Q}(a)$
divided by $\ell^{v_\ell(\Norm_{K/\Q}(a))}$ is
$1\bmod\ell^2$. Indeed, in $\Q(\zeta_{\ell^2})$ every prime away from $\ell$
has norm $1\bmod\ell^2$, since its residue field contains $\mu_{\ell^2}$.
The same congruence holds for the norm of any algebraic integer prime to
$\ell$, by positivity and ideal factorization. There is only one prime
over $\ell$, so by density and continuity it holds for the local norm of
every unit in $\Q_\ell(\zeta_{\ell^2})$. The uniformizer $1-\zeta_{\ell^2}$
has norm $\ell$. Our hypothesis on the completion of $K$ proves the assertion.
At $r=1$, the ideal norm formula and expansion of
$\prod_{\q\nmid\ell}(\Norm\q)^{v_\q(a)}$ modulo $\ell^2$ give
\[
 \Sigma_\lambda(a)=\sum_{\p\in T}\lambda_\p v_\p\bigl(\Norm_{K/k}(a)\bigr)
                  =\sum_{\q\in S}\lambda_\q v_\q(a)\equiv0\mod{\ell}.
\]

We also have $\Sigma_\lambda(W)\equiv0\mod{\ell^r}$ for $r\ge2$ whenever
$W\in F_r^\times$ is an $\ell^r$-th power in $K(\mu_\infty)$.
Write $W=y^{\ell^r}$ with $y\in K(\mu_\infty)$ and put $D\coloneqq F_r(y)$.
Since $K/k$ is cyclic, $K(\mu_\infty)/k$ and hence $D/k$ are abelian.
Lift a generator of
$\Gal(F_r/E_r)$ to $\sigma\in\Gal(D/E_r)$ and put
$z\coloneqq\prod_{j=0}^{\ell-1}\sigma^j(y)$. Then
\[
 z^{\ell^r}=\Norm_{F_r/E_r}(W),\qquad
 \frac{\tau(z)}z=\frac{\tau^\ell(y)}y\qquad(\tau\in\Gal(D/E_r)).
\]
If $\tau$ fixes $F_r$, then $\tau(y)/y\in\mu_{\ell^r}\subset E_r$.
By commutativity $\tau$ multiplies every factor of $z$ by this same
root of unity, so $\tau(z)/z=(\tau(y)/y)^\ell=\tau^\ell(y)/y$.
Otherwise $\tau$ also restricts to a generator, since $[F_r:E_r]=\ell$
is prime. Replacing $\sigma$ by $\tau$ gives a product $z'$ with the
same $\ell^r$-th power as $z$. Thus $z'/z\in\mu_{\ell^r}\subset E_r$
and cancellation gives $\tau(z)/z=\tau(z')/z'=\tau^\ell(y)/y$.

For $\p\in T$ above $p$, fix a prime $\mathfrak Q$ of $D$ above
$R_\p$. At $\mathfrak Q$ take $\tau$ in the inertia group
over $E_r$ and $g$ lifting arithmetic Frobenius over $k$
\cite[Ch.~I, (9.4)]{Neukirch}. Since $\tau$ commutes with $g$ and fixes
the residues of the units $\rho\coloneqq\tau(y)/y$ and $u\coloneqq g(y)/y$,
\[
 g(\rho)/\rho=\tau(u)/u\equiv1,\qquad
 \tau(z)/z=\tau^\ell(y)/y=\textstyle\prod_{j=0}^{\ell-1}\tau^j(\rho)\equiv\rho^\ell\mod{\mathfrak Q}.
\]
Thus $\bar\rho\in\kappa(\p)^\times$, so $\bar\rho^\ell$ has order prime to
$\ell$ by $v_\ell(\Norm\p-1)=1$. Reduction preserves the order of
$\tau(z)/z\in\mu_{\ell^r}$ since $p\ne\ell$.
Hence inertia fixes $z$, so its valuation normalized on $E_r$ is integral.
Thus $\ell^r\mid v_{R_\p}\bigl(\Norm_{F_r/E_r}(W)\bigr)$ for each
$\p\in T$, as required.

\smallskip\noindent\textbf{The necessary congruence.}
Let $w_0\in F_{e_0}^\times$, $e_0\ge2$. If an $\ell^{e_0}$-th root of $w_0$
belongs to the compositum over $C=K(\mu_\infty)$ of the $h$-th roots of
$h\theta_h(f)(\zeta_h)$ for the inputs above, allowing every $h\ge2$ and omitting
zero radicands, then for every choice of the $R_\p$ in $E_{e_0}$
\begin{equation}\label{eq:kummer-descent-identity}
                 \Sigma_\lambda(w_0)\equiv0\mod{\ell^{e_0}} .
\end{equation}
Indeed, only finitely many inputs are needed. By
Lemma~\ref{lem:radical-subfields}(b) their $\ell$-primary parts are given by
$\ell^{s_i}$-th roots of $w_i\coloneqq\ell^{s_i}\theta_{\ell^{s_i}}
(f_i^{(\ell^{s_i})})(\zeta_{\ell^{s_i}})$, where $\ell^{s_i}\parallel h_i$
and $s_i\ge1$. The Kummer characters of these roots generate the
$\ell$-primary character group of the finite compositum over $C$, since
together they separate its $\ell$-primary subgroup. Thus for some integers
$a_i$ and $r\ge\max\{e_0,s_i\}$,
\[
 W=w_0^{\ell^{r-e_0}}\prod_i w_i^{-a_i\ell^{r-s_i}}\in(C^\times)^{\ell^r}.
\]
Extend the chosen primes to $E_r$. At their restrictions to $E_{s_i}$,
the input calculation and the scalar congruence give $\ell^{s_i}\mid\Sigma_\lambda(w_i)$,
since $w_i\in K^\times$ when $s_i=1$. Thus $\ell^r\mid\Sigma_\lambda(W)$
gives $\ell^r\mid\ell^{r-e_0}\Sigma_\lambda(w_0)$ at the original primes,
proving~\eqref{eq:kummer-descent-identity}.

For $K=\Q(\sqrt{-17})$ and each integer $q\ge2$, let $\mc B_q\subseteq(K[X]/\Phi_q)^\times$
consist of the classes represented by Laurent polynomials over $K$ with at most two nonzero terms.
Let $K_{\pi,\mc B}$ denote the compositum of the splitting fields of the fibres $f^*\pi_q$
for all $q\ge2$ and $f\in\mc B_q$. By Theorem~\ref{thm:universal-cover},
$K_{\pi,\mc B}(\mu_\infty)$ is generated over $K(\mu_\infty)$ by all $q$-th roots of
$q\theta_q(f)(\zeta_q)$ for these pairs $(q,f)$. Put
\begin{equation}
  f_0(X) \coloneqq X^2+X-2-\sqrt{-17} \in \ints_K[X].
\end{equation}

\begin{theorem}
\label{thm:linear-failure}
With $K=\Q(\sqrt{-17})$, $K_{\pi,\mc B}(\mu_\infty)$, and $f_0\in\ints_K[X]$ as above:
\begin{enumerate}[(a)]
  \item The quadratic trinomial $f_0(X)=X^2+X-2-\sqrt{-17}$ vanishes nowhere on $\mu_8^*$,
    satisfies $\jmath(8\theta_8(f_0)(\zeta_8))\notin\iu(-\infty,0]$ for every complex embedding
    $\jmath\colon K(\zeta_8)\hookrightarrow\C$, and every $8$-th root $t$ of
    $8\theta_8(f_0)(\zeta_8)$ satisfies
    \begin{equation}\label{eq:trinomial-sqrt-17}
      t \in K^{\ab} \setminus K_{\pi,\mc B}(\mu_\infty).
    \end{equation}
  \item In particular, $K_{\pi,\mc B}(\mu_\infty)$ is strictly contained in $K^{\ab}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $\ell=2$ and $k=\Q$. Ramification at $17$ gives
$K\cap\Q(\zeta_{2^r})=\Q$ for every $r$. Since $17\equiv1\mod{8}$ is
a square in $\Q_2$, the unique completion over $2$ is $\Q_2(\iu)$.
Thus $S=\scomp{\q\nmid2}{\Norm\q\equiv3\mod{4}}$ and every weight is $1$.
In particular the scalar congruence reads
\begin{equation}\label{eq:sqrt17-norm-parity}
  \sum_{\q\in S}v_\q(c_0)\equiv0\mod{2}\qquad(c_0\in K^\times).
\end{equation}

Put $c\coloneqq2+\sqrt{-17}$, so that $f_0(X)=X^2+X-c$, and let
$w_0\coloneqq8\theta_8(f_0)(\zeta_8)$. For $\xi\in\mu_8^*$ we have $\xi^4=-1$, whence
\begin{equation}
  f_0(\xi)f_0(-\xi)=(\xi^2-c)^2-\xi^2=(c^2-1)-(2c+1)\xi^2.
\end{equation}
The two primes of $K$ above $3$ are $\q_{3,1}=(3,1-\sqrt{-17})$ and
$\q_{3,2}=(3,1+\sqrt{-17})$, both of norm~$3$. The coefficients on the right generate the ideal
\begin{equation}
  (c^2-1,2c+1)=(3,c-1)=\q_{3,2}.
\end{equation}
Indeed, $(2c-1)(2c+1)-4(c^2-1)=3$ and $3c-(2c+1)=c-1$.
The reverse inclusion follows from $c^2-1=(c-1)(c+1)$ and $2c+1=2(c-1)+3$.

Let $\mathfrak P$ be a prime of $F_3$ above $\q\in S$. Since $-1$ is not a square
in $\kappa(\q)$, the reductions of $1$ and $\xi^2$ at $\mathfrak P$ are linearly
independent over $\kappa(\q)$. As $\mathfrak P/\q$ is unramified, dividing the
two coefficients by the largest common power of a uniformizer at $\q$ gives
\begin{equation}
  v_{\mathfrak P}\bigl(f_0(\xi)f_0(-\xi)\bigr)
  =v_\q\bigl((c^2-1,2c+1)\bigr)
  =\begin{cases}
     1 & \text{if }\q=\q_{3,2},\\
     0 & \text{otherwise.}
   \end{cases}
\end{equation}
In particular, $f_0$ vanishes nowhere on $\mu_8^*$, and only $\q_{3,2}$ contributes
to $\Sigma_\lambda(w_0)$. At any $\mathfrak P\mid\q_{3,2}$ the two valuations in each
pair are $0$ and $1$. Since $\kappa(\q_{3,2})=\F_3$, we have
$f_0(\xi^3)\equiv f_0(\xi)^3\mod{\mathfrak P}$, so $f_0(\xi)$ and $f_0(\xi^3)$
have the same valuation. Thus the valuations of $f_0(\zeta_8^a)$ for $a=1,3,5,7$
are $(1,1,0,0)$ or $(0,0,1,1)$. Each $a$ is its own inverse modulo~$8$, so
$v_{\mathfrak P}(w_0)$ is $1+3=4$ or $5+7=12$. Since $3$ splits in $K$,
the chosen $R\mid3$ in $E_3$ splits in $F_3$ with exactly one prime
$\mathfrak P$ above $\q_{3,2}$. Hence
\begin{equation}\label{eq:sqrt17-descent}
  \Sigma_\lambda(w_0)=v_R\bigl(\Norm_{F_3/E_3}(w_0)\bigr)
                     =v_{\mathfrak P}(w_0)\equiv4\mod{8}.
\end{equation}
Complex conjugation exchanges $\q_{3,2}$ and $\q_{3,1}$, so
$v_{\mathfrak P}(\overline{w_0})=0$ at every $\mathfrak P\mid\q_{3,2}$.
Thus $\overline{w_0}\ne-w_0$. Since $F_3/\Q$ is abelian, $\Re\jmath(w_0)\ne0$
for every complex embedding $\jmath$.

By Lemma~\ref{lem:radical-subfields}(a), every eighth root $t$ of $w_0$ lies
in $K^{\ab}$. If $t\in K_{\pi,\mc B}(\mu_\infty)$, then~\eqref{eq:kummer-descent-identity}
with $e_0=3$ contradicts~\eqref{eq:sqrt17-descent}. This proves~\eqref{eq:trinomial-sqrt-17}.
Part~(b) follows from Lemma~\ref{lem:radical-subfields}(a)--(b), since a Laurent
binomial on $\mu_q^*$ can be reduced modulo $X^q-1$.
\end{proof}

Over varying number fields $K$, no fixed polynomial degree bound suffices at all.

\begin{proposition}
\label{prop:unbounded-degree}
For every integer $B\ge1$, there exists a number field $K$ such that the compositum over all
$q\ge2$ of $K(\mu_\infty)$ with all $q$-th roots of $q\theta_q(f)(\zeta_q)$ arising from
polynomials $f\in K[X]$ of degree at most~$B$ and arbitrary-degree Laurent binomials $aX^m+bX^n$
($a,b\in K^\times$, $m,n\in\Z$) is strictly contained in $K^{\ab}$.
\end{proposition}

\begin{proof}
Choose an odd prime $\ell>B$. Put $k\coloneqq\Q(\zeta_\ell)$ and $N\coloneqq\ell^2+1$, and take
\[
  \alpha^\ell=\zeta_\ell-\ell^N,\qquad K\coloneqq k(\alpha),\qquad
  f_0(X)\coloneqq X^\ell-\ell+\alpha X.
\]
Since $N>2$, Hensel's lemma at $1$ shows that $1-\ell^N/\zeta_\ell$ is an $\ell$-th power
in $\Q_\ell(\zeta_\ell)$. Adjoining $\alpha$ locally therefore gives
$\Q_\ell(\zeta_{\ell^2})$, of relative degree $\ell$. Thus $K/k$ is cyclic of degree
$\ell$ and $K$ has a unique prime above $\ell$.

Put $a\coloneqq\ell-\zeta_\ell$, so $\Norm_{k/\Q}(a)=\Phi_\ell(\ell)\equiv1+\ell\mod{\ell^2}$.
For each $\p\mid a$ the residue of $\ell$ has order $\ell$. Hence $\Norm\p\equiv1\mod{\ell}$
and $\p\nmid N$ (otherwise $\ell^4\equiv1\mod{\p}$). Since $\zeta_\ell^N=\zeta_\ell$
and $(\ell^N-\zeta_\ell^N)/a\equiv N\mod{\p}$, we have $v_\p(\alpha^\ell)=v_\p(a)$.
Whenever $(\Norm\p)^{v_\p(a)}\not\equiv1\mod{\ell^2}$, we have
$v_\ell(\Norm\p-1)=1$ and $\ell\nmid v_\p(a)$. Thus $\p$ is totally ramified in $K/k$
and lies in $T$. At least one such prime exists by the norm congruence.
Since $E_r/k$ is unramified there, $K\cap E_r=k$ for all $r$.
The scalar congruence gives
\begin{equation}\label{eq:cross-field-norm-sum}
  \sum_{\q\in S} \lambda_\q v_\q(c_0) \equiv 0 \mod{\ell}
  \qquad\text{for all } c_0\in K^\times.
\end{equation}

For $\xi\in\mu_{\ell^2}^*$, both $\alpha$ and $\xi$ reduce to $1$ above $\ell$, so
$f_0(\xi)$ reduces to $2$. All conjugates of $w_0\coloneqq\ell^2\theta_{\ell^2}(f_0)(\zeta_{\ell^2})$
therefore have the same nonzero reduction in odd characteristic. None is purely imaginary,
so $(\ell^2,f_0)$ is admissible. For $\eta\coloneqq\xi^\ell$, since $[F_2:E_2]=\ell$,
\[
  \Norm_{F_2/E_2}(f_0(\xi))=(\eta-\ell)^\ell+\eta\alpha^\ell\in k.
\]
At $\p\in T$ the residue degree is one, so $\alpha$ reduces into $\kappa(\p)$,
where $\eta$ has no $\ell$-th root since $v_\ell(\Norm\p-1)=1$.
Thus the norm vanishes modulo $\p$ only if both terms do. Then
$\eta\equiv\ell\mod{\p}$ and $\eta=\eta^N\equiv\ell^N\equiv\zeta_\ell\mod{\p}$,
so $\eta=\zeta_\ell$ and $\p\mid a$. In this case the two valuations at $R_\p$
are $\ell v_\p(a)$ and $v_\p(a)$ since $E_2/k$ is unramified there.

By~\eqref{eq:intro-Dq}, the weights for $\xi^\ell=\zeta_\ell$ are $1+j\ell$
for $0\le j<\ell$. Expanding $\prod_{\p\mid a}(\Norm\p)^{v_\p(a)}$ modulo $\ell^2$ gives
$\sum_{\p\in T}\lambda_\p v_\p(a)\equiv1\mod{\ell}$. Hence
\begin{equation}\label{eq:cross-field-descent}
  \Sigma_\lambda(w_0)
    =\sum_{\p\in T}\lambda_\p v_\p(a)\sum_{j=0}^{\ell-1}(1+j\ell)
    \equiv\ell\mod{\ell^2}.
\end{equation}
By Lemma~\ref{lem:radical-subfields}(a)--(b), the stated compositum and every
$\ell^2$-th root of $w_0$ lie in $K^{\ab}$. Since $B<\ell$, membership of any
such root in the compositum would contradict~\eqref{eq:kummer-descent-identity}.
\end{proof}

\subsection{Interpolation and recurrences at the integers}
\label{subsec:interpolation-separation}

We now make precise the contrast between interpolating a countable sequence of algebraic numbers
at the nonnegative integers by an entire function and imposing structured functional equations.

Let $K$ be a number field with a fixed embedding $\jmath_0\colon K\hook\C$. Let $\{\alpha_n\}_{n\ge0}$ be a Turing-computable
enumeration of all roots (isolated in $\C$ using $\jmath_0$) of monic
polynomials $P\in\ints_K[X]$ whose splitting fields are abelian over $K$, an enumeration that
inspects finite Galois groups of polynomials without invoking class field theory, and choose
computable integers $N_n\ge2^n\bigl(1+\max_{\sigma}|\sigma(\alpha_n)|\bigr)$ from Cauchy's root
bound. Set $b_n\coloneqq\alpha_n/N_n$ and form the Whittaker cardinal series~\cite{Whittaker1915}
\begin{equation}\label{eq:interpolant-F}
  F(z) \coloneqq \sum_{n=0}^\infty b_n\,\frac{\sin(\pi(z-n))}{\pi(z-n)}.
\end{equation}

\begin{theorem}
\label{thm:interpolation-separation}
Let $K$ be a number field with a fixed complex embedding, and let $F$ be as in~\eqref{eq:interpolant-F}.
\begin{enumerate}[(a)]
  \item \emph{(Interpolation at the nonnegative integers.)} The series~\eqref{eq:interpolant-F} defines a
    Turing-computable entire function $F\colon\C\to\C$ of exponential type at most~$\pi$ satisfying $F(n)=b_n$
    for all $n\in\Z_{\ge0}$ and $K(F(\Z_{\ge0}))=K^{\ab}$.
  \item \emph{(Algebraic difference equations and $d$-smoothness.)} Suppose
    $f\colon\Z_{\ge0}\to\C$ satisfies $P(f(n+k),\dots,f(n))=0$ for every $n\ge0$, where
    $k\ge1$, $P\in K[Y_k,\dots,Y_0]$ and $d=\deg_{Y_k}P\ge1$. Assume that
    $P(Y,f(n+k-1),\dots,f(n))$ is a nonzero polynomial in $Y$ for every $n\ge0$.
    This holds in particular if $P$ is monic in $Y_k$.

    Then every finite subextension of $K(f(n):n\ge0)/K(f(0),\dots,f(k-1))$ has
    $d$-smooth degree (all prime factors at most~$d$). For each prime $\ell>d$, the field
    $K(f(n):n\ge0)$ omits $\zeta_{\ell^r}$ for all sufficiently large $r$. In particular,
    it cannot contain $K^{\ab}$.
  \item \emph{(Translate relations and periodicity at finite exponential type.)} Suppose
    $H\colon\C\to\C$ is an entire function of finite exponential type (that is, there exist real
    constants $C,A>0$ such that $|H(z)|\le C\mathrm{e}^{A|z|}$ for all $z\in\C$) satisfying a
    nontrivial linear relation among translates
    \begin{equation}\label{eq:translate-relation}
      \sum_{j=0}^m c_j H(z+j\tau) = 0 \qquad (z\in\C)
    \end{equation}
    for some $\tau\in\C^\times$, integer $m\ge0$, and $c_0,\dots,c_m\in\C$ not all zero (in
    particular, any $\tau$-periodic entire function of finite exponential type). Then $H$ is a
    finite exponential polynomial $H(z)=\sum_{s=1}^r P_s(z)\mathrm{e}^{\beta_s z}$
    ($P_s\in\C[z]$, $\beta_s\in\C$), and the algebraic closure of $K$ inside $K(H(n):n\in\Z)$ is
    a finite extension of $K$. In particular, $K(H(n):n\in\Z)$ cannot contain $K^{\ab}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Given any monic $P\in\ints_K[X]$, computing its splitting field $L_P/K$ and testing whether
$\Gal(L_P/K)$ is abelian are finite effective procedures over the number field $K$; isolating
each root in $\C$ and choosing $N_n\ge2^n(1+\max_\sigma|\sigma(\alpha_n)|)$ from Cauchy's bound on
the coefficients of $P$ gives a Turing-computable sequence $b_n=\alpha_n/N_n$ with
$|b_n|\le2^{-n}$ and $K(b_n)=K(\alpha_n)$. By the primitive element theorem,
$K(\{\alpha_n\}_{n\ge0})=K^{\ab}$. Using the integral representation
$\frac{\sin(\pi w)}{\pi w}=\frac{1}{2}\int_{-1}^1 \mathrm{e}^{\iu\pi t w}\dif t$ ($w\in\C$), every
$n\ge0$ and $z\in\C$ satisfy
\begin{equation}
  \Bigl|\frac{\sin(\pi(z-n))}{\pi(z-n)}\Bigr|
   = \Bigl|\frac{1}{2}\int_{-1}^1 \mathrm{e}^{\iu\pi t(z-n)}\dif t\Bigr|
   \le \mathrm{e}^{\pi|\Im z|} \le \mathrm{e}^{\pi|z|},
\end{equation}
so the terms of~\eqref{eq:interpolant-F} are bounded uniformly by $2^{-n}\mathrm{e}^{\pi|z|}$. Hence the
series~\eqref{eq:interpolant-F} converges uniformly on compact subsets of $\C$ to an entire
function $F$ satisfying $|F(z)|\le2\mathrm{e}^{\pi|z|}$ (exponential type at most~$\pi$), with
explicitly computable tail error on Taylor coefficients at $z=0$. Since
$\sin(\pi(k-n))/(\pi(k-n))=\delta_{kn}$ for $k,n\in\Z_{\ge0}$, we get
$F(k)=b_k$ and $K(F(\Z_{\ge0}))=K^{\ab}$.

(b) Set $F_n\coloneqq K(f(0),\dots,f(n+k-1))$ for $n\ge0$. The specialized polynomial lies in
$F_n[Y]$, has degree at most $d$ and vanishes at $f(n+k)$. Since it is nonzero,
$[F_{n+1}:F_n]\le d$. Every finite subextension $E/F_0$ in $\bigcup_n F_n$ lies in some $F_N$,
since a basis of $E$ over $F_0$ has only finitely many elements. Thus
\[
 [E:F_0]\mid [F_N:F_0]=\prod_{n=0}^{N-1}[F_{n+1}:F_n],
\]
so $[E:F_0]$ is $d$-smooth.

Choose a transcendence basis $\mathbf t$ of $F_0/\Q$. Since $F_0$ is finitely generated
over $\Q$, $m\coloneqq[F_0:\Q(\mathbf t)]$ is finite. If $\ell>d$ is prime and
$\zeta_{\ell^r}\in\bigcup_n F_n$, apply the preceding assertion to $E=F_0(\zeta_{\ell^r})$.
The cyclotomic polynomial $\Phi_{\ell^r}$ remains irreducible over the purely transcendental
extension $\Q(\mathbf t)$. Hence
\[
 \ell^{r-1}(\ell-1)=[\Q(\mathbf t,\zeta_{\ell^r}):\Q(\mathbf t)]\mid m[E:F_0].
\]
As $\ell\nmid[E:F_0]$, we obtain $r\le1+v_\ell(m)$. Since $K(\zeta_{\ell^r})/K$ is abelian
for every $r\ge1$, the union cannot contain $K^{\ab}$.

Both restrictions matter. For compatible roots $f(n)=\zeta_{p^{n+1}}$, the equation
$f(n+1)^p=f(n)$ gives the entire $p$-power cyclotomic tower. Without the specialization
hypothesis, $f(2n)=b_n$ and $f(2n+1)=0$ give $f(n)f(n+3)=f(n+1)f(n+2)$ and still
generate $K^{\ab}$ by~(a). For odd $n$ the specialized polynomial is identically zero.

(c) In fact the shifts $\tau_j=j\tau$ may be replaced by any distinct
complex numbers $\tau_j$. Put $Q(t)\coloneqq\sum_j c_j\mathrm{e}^{\tau_j t}$.
This function is not identically zero, by the Vandermonde determinant
of the derivatives at~$0$. Cauchy's estimate on $|z|=n$ gives
$|H^{(n)}(0)|\le C\mathrm{e}^{An}$ for $n\ge1$. On functions holomorphic
on a neighbourhood of $|t|\le R$, with $R>\mathrm{e}^A$, the linear functional
\[
 \Lambda\Bigl(\sum_{n\ge0}a_nt^n\Bigr)
      \coloneqq\sum_{n\ge0}a_n H^{(n)}(0)
\]
is therefore continuous for the uniform norm, since
$|a_n|\le R^{-n}\max_{|t|\le R}|\sum_j a_j t^j|$.
We have $\Lambda(\mathrm{e}^{zt})=H(z)$ and
$\Lambda(t^nQ)=\sum_j c_j H^{(n)}(\tau_j)=0$ by the translate relation.
Taylor approximation shows that $\Lambda$ vanishes on every holomorphic
multiple of $Q$ on this disk.

Such multiples are exactly the functions whose derivatives of orders
$0,\ldots,m_s-1$ vanish at each zero $\beta_s$ of $Q$ in the disk, where
$m_s$ is its multiplicity. There are only finitely many such zeros.
Thus $\Lambda$ factors through the finite list of derivative values
and is a linear combination of them. Applying it to $\mathrm{e}^{zt}$
gives $H(z)=\sum_s P_s(z)\mathrm{e}^{\beta_s z}$ with $\deg P_s<m_s$.

Finally, let $E_0\subset\C$ be the subfield generated over $K$ by all coefficients of
$P_1,\dots,P_r$ together with $\mathrm{e}^{\beta_1},\mathrm{e}^{-\beta_1},\dots,\mathrm{e}^{\beta_r},\mathrm{e}^{-\beta_r}$.
Then $K(H(n):n\in\Z)\subseteq E_0$. Since $E_0/K$ is finitely generated, choosing a transcendence
basis $t_1,\dots,t_d$ of $E_0/K$ gives $[E_0:K(t_1,\dots,t_d)]<\infty$ while
$K(t_1,\dots,t_d)\cap\overline{K}=K$, so $[E_0\cap\overline{K}:K]\le[E_0:K(t_1,\dots,t_d)]<\infty$.
Because $K^{\ab}/K$ has infinite degree, $K^{\ab}\not\subseteq K(H(n):n\in\Z)$.
\end{proof}

\begin{remark}
The finite-exponential-type hypothesis in Theorem~\ref{thm:interpolation-separation}(c) cannot be
dropped. With $b_n$ ($|b_n|\le2^{-n}$) as in~\eqref{eq:interpolant-F}, the canonical product
$E(w)\coloneqq\prod_{k=0}^\infty(1-w/2^k)$ is entire with simple zeros at $2^n$ and
$|2^n E'(2^n)|=\prod_{k\ne n}|1-2^{n-k}|\ge\prod_{j=1}^\infty(1-2^{-j})>0$, so the Lagrange series
\[
  H_0(w) \coloneqq \sum_{n=0}^\infty \frac{b_n\,E(w)}{E'(2^n)\,(w-2^n)}
\]
converges uniformly on compact subsets of $\C$ to an entire function satisfying $H_0(2^n)=b_n$ for
all $n\ge0$. The composite $G(z)\coloneqq H_0(2^z)$ is then a $(2\pi\iu/\log 2)$-periodic entire
function of infinite exponential type satisfying $G(n)=b_n$ and $K(G(\Z_{\ge0}))=K^{\ab}$.
\end{remark}

\subsection{Finite Galois sums}
\label{subsec:literature-scope}

We conclude by recording a complementary analytic route that recovers the maximal exponent-$q$
subfield $K^{\ab}[q]$ from $\Exp$ when finite sums are permitted.

Fix an integer $q\ge2$ and a field $K$ of characteristic~$0$ with a fixed complex embedding, and put
$F\coloneqq K(\zeta_q)$
and $\Delta\coloneqq\Gal(F/K)$. For $a\in F^\times$ and each $\sigma\in\Delta$, choose a path in
$\C^\times$ from $1$ to $\sigma(a)$, set $L_\sigma\coloneqq\int_1^{\sigma(a)}\dif w/w$ and
$r_\sigma\coloneqq\mathrm{e}^{L_\sigma/q}=\Exp_*(\zeta_q,\sigma(a))$, and put
$M_a\coloneqq F(r_\sigma:\sigma\in\Delta)$ with $G_a\coloneqq\Gal(M_a/K)$ and
$N_a\coloneqq[G_a,G_a]G_a^q\trianglelefteq G_a$. Whenever a tuple
$d=(d_\sigma)_\sigma\in\{0,\dots,q-1\}^\Delta$ satisfies
$\prod_{\sigma\in\Delta}\sigma(a)^{d_\sigma}=b_d^q$ for some $b_d\in F^\times$ with chosen path
logarithm $L(b_d)$, define the integer winding number
\begin{equation}
  j_d \coloneqq \frac{\sum_{\sigma\in\Delta} d_\sigma L_\sigma-q L(b_d)}{2\pi\iu} \in \Z,
  \qquad c_d \coloneqq b_d\,\zeta_q^{j_d} \in F^\times,
\end{equation}
and for $\alpha\in\Delta$ put $(\alpha d)_{\alpha\sigma}\coloneqq d_\sigma$.

\begin{proposition}
\label{prop:winding-projection}
With the notation above for $q\ge2$, a field $K$ of characteristic~$0$ with a fixed complex embedding,
$a\in F^\times$, $M_a$, $G_a$, $N_a$, and $c_d$:
\begin{enumerate}[(a)]
  \item One has $c_d=\prod_{\sigma\in\Delta}r_\sigma^{d_\sigma}$ independently of $b_d$ and its
    logarithm, and $G_a$ consists precisely of the pairs $(\alpha,u)\in\Delta\times(\Z/q\Z)^\Delta$
    acting via $r_\sigma\mapsto\zeta_q^{u_\sigma}r_{\alpha\sigma}$ and satisfying
    $\zeta_q^{\sum_\sigma u_\sigma d_\sigma}c_{\alpha d}=\alpha(c_d)$ for all such tuples~$d$.
  \item The Galois sums over $N_a$ of monomials in the values $r_\sigma$ generate the maximal
    exponent-$q$ abelian extension:
    \begin{equation}\label{eq:winding-kabq}
      K^{\ab}[q] = K\Biggl(\sum_{g\in N_a}
      g\Bigl(\zeta_q^j\prod_{\sigma\in\Delta}r_\sigma^{d_\sigma}\Bigr)
      :\; a\in F^\times,\; 0\le j<q,\; 0\le d_\sigma<q\Biggr).
    \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Exponentiating the definition of $j_d$ gives
$c_d=\prod_\sigma r_\sigma^{d_\sigma}$. The field $M_a$ is normal over $K$,
since it contains all roots of every $T^q-\sigma(a)$.
Every automorphism therefore gives a pair as stated, and applying it to
$c_d$ gives the displayed relation.

Fix a lift of $\alpha$ to $G_a$. It remains to determine the possible
differences of the exponent tuples for two lifts. Under the standard
pairing on $(\Z/q\Z)^\Delta$, the annihilator of the exponent tuples
of $\Gal(M_a/F)$ consists precisely of the $d$ for which
$\prod_\sigma r_\sigma^{d_\sigma}\in F^\times$, that is, the tuples
in the statement. The displayed relations say exactly that the difference
from the chosen lift annihilates every such $d$. By finite abelian
duality it is the exponent tuple of an automorphism over $F$.
Indeed, if the chosen lift acts on $\zeta_q$ by the power $b$, composing
on the right adds $b$ times such a tuple, and $b$ is a unit modulo $q$.

(b) The monomials in~\eqref{eq:winding-kabq} span $M_a$ over $K$.
Their sums over $N_a$ therefore span $M_a^{N_a}$, since summation acts
there by the nonzero scalar $\#N_a$. This fixed field is the maximal
abelian subextension of exponent dividing $q$ in $M_a/K$.
Conversely, let $L/K$ be cyclic of degree dividing $q$ and choose a
faithful character $\chi\colon\Gal(L/K)\to\Z/q\Z$. By independence of
automorphisms choose $u\in L$ with
\[
 y=\sum_{\sigma\in\Gal(L/K)}\zeta_q^{-\chi(\sigma)}\sigma(u)\ne0 .
\]
Then $g(y)=\zeta_q^{\chi(g|_L)}y$ for $g\in\Gal(FL/F)$, so
$a\coloneqq y^q\in F^\times$ and $F(y)=FL$. Since $r_{\id}/y\in\mu_q\subset F$,
we have $L\subseteq M_a$ and hence $L\subseteq M_a^{N_a}$.
Finite abelian duality gives~\eqref{eq:winding-kabq}.
\end{proof}

\begin{remark}
\label{rem:winding-scope}
Proposition~\ref{prop:winding-projection} shows that permitting finite Galois sums recovers
$K^{\ab}[q]$ directly over arbitrary fields $K$ of characteristic~$0$ with a fixed
complex embedding, bypassing both the $2$-power norm obstruction $\beta_q(\chi)$ of
Sections~\ref{sec:cycle-inversion}--\ref{sec:dyadic} and the cohomology group
$H^1(\Gal(L/K),D_L(2))$ ($L=K(\mu_{2^\infty}^+)$) of Section~\ref{sec:pythagorean} (in particular,
the missing cyclic octic extensions of Example~\ref{ex:octic-missing-extension} are recovered once
finite sums over $N_a$ are allowed). By contrast, generating extensions directly from individual
values $\Exp(\zeta_q,q\theta_q(f)(\zeta_q))$ (or $\mathrm{E}_K(\eta,w)$) without finite sums
isolates the quotient torus $(\Res_{\mu_{2^r}^*/\Q}\mathbb{G}_{\mathrm{m}})^-$ and the difference
operator $\psi_{1-2p}-1$ of Theorem~\ref{thm:cycle-inversion}. For their relation to earlier Kummer
constructions see Section~\ref{subsec:intro-related-work}.
Theorem~\ref{thm:dyadic-cokernel} computes the obstruction
by $S$-unit self-duality. Example~\ref{ex:ms-34} discusses the single-place
assertion in~\cite[Thm.~3.6(ii)]{MS}.
\end{remark}

\printbibliography
\end{document}